\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs,array,longtable}
\usepackage[a4paper,textwidth=162mm,textheight=243mm,headheight=14pt,headsep=14pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inklink}{RGB}{19,67,103}
\usepackage[unicode,colorlinks,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  bookmarksnumbered,bookmarksdepth=2,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={A Frey--Mazur bound over \unichar{8474} via Arithmetic Tensor Geometry},
  pdfauthor={Ruixin Wang},pdfsubject={Elliptic curves and Galois representations},
  pdfkeywords={Frey-Mazur, isogenies, arithmetic tensor geometry, spectral heights}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\parbox{.68\textwidth}{\centering\Large\bfseries\@title\par}\end{center}}
\makeatother
\numberwithin{equation}{section}
\newtheorem*{mainthm}{Main theorem}
\newtheorem*{descentthm}{Geometric isogeny descent}
\newcommand{\legendre}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\nC}{\mathcal N}

\newcommand{\boxnote}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\GQ}{G_{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\HH}{\mathfrak H}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\e}{\mathrm e}

\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{\varphi}
\newcommand{\vord}{\nu_\ell}
\newcommand{\al}{\alpha}

\newcommand{\cL}{\mathcal L}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}

\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\mS}{\mathfrak S}
\newcommand{\mT}{\mathfrak T}
\newcommand{\mC}{\mathfrak C}
\newcommand{\mR}{\mathfrak R}
\newcommand{\mB}{\mathfrak B}

\newcommand{\fm}{\mathfrak m}
\DeclareMathOperator{\area}{area}

\newcommand{\wt}{\widetilde}
\newcommand{\wh}{\widehat}
\newcommand{\ov}{\overline}

\newcommand{\mf}{\mathsf F}
\newcommand{\Del}{\Delta^*}
\newcommand{\eqn}[1]{\label{eq:#1}}
\newcommand{\Eq}[1]{\eqref{eq:#1}}
\newcommand{\Sec}[1]{\S\ref{s:#1}}
\newcommand{\Secs}[2]{\S\S\ref{s:#1}--\ref{s:#2}}
\newcommand{\slabel}[1]{\label{s:#1}}
\newcommand{\half}{\tfrac12}
\newcommand{\twoby}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SLg}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Fr}{Fr}

\DeclareMathOperator{\Spec}{Spec}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks[2]
\newcommand{\cS}{\mathcal S}

\title[A Frey--Mazur bound over \(\mathbb Q\)]{A Frey--Mazur bound over \(\mathbb Q\)\\via Arithmetic Tensor Geometry}
\author{Ruixin Wang}
\date{}
\subjclass[2020]{Primary 11G05. Secondary 11F80, 11G50, 11G18}
\keywords{Elliptic curves, Galois representations, isogenies, arithmetic tensor geometry,
spectral heights, modular curves}
\begin{document}
\begin{abstract}
We prove that, for every prime \(p\ge317\), elliptic curves over
\(\mathbb Q\) with isomorphic \(p\)-torsion Galois modules are
isogenous over \(\mathbb Q\). Both square classes of Weil
multiplier are allowed. We compare a spectral height inequality
on covers of the \(j\)-line with local orders of isogeny
correspondences and theta determinants on a product of modular
curves. For geometrically isogenous curves we prove descent
for every prime \(p\ge19\), using the leading coefficient of
a correspondence along the diagonal for \(p\ge211\) and a
determinant of Taylor coefficients with a finite computation
at the smaller levels. As a corollary, we prove the strong form
of Serre's uniformity conjecture over \(\mathbb Q\): for every
non-CM elliptic curve \(E/\mathbb Q\) and every prime \(p>37\),
the mod \(p\) Galois representation is surjective.
\end{abstract}
\maketitle
\section*{Introduction}
Let \(\GQ=\Gal(\Qbar/\Q)\). For an elliptic curve \(E/\Q\), write
\(E[p]\) for the two-dimensional \(\Fp\)-space of geometric
\(p\)-torsion points with its action of \(\GQ\).
How large must a prime \(p\) be for this one representation
to determine the rational isogeny class of \(E\), uniformly in
\(E\)? This is the uniform Frey--Mazur question. For the
congruences that motivate it and the interpretation on a
modular surface, see \cite[pp.~44--45]{Maz}.

\begin{mainthm}
Let \(p\ge317\) be prime. If \(E,F\) are elliptic curves
over \(\Q\) and
\[
                    E[p]\simeq F[p]\quad
                         \text{as }\Fp[\GQ]\text{-modules},
\]
then there is an isogeny \(E\to F\) over \(\Q\).
\end{mainthm}

We use the full modules. We call a specified isomorphism
\(\vp\) in the hypothesis a \emph{marking}. Its multiplier for
the Weil pairing can be either a square or a nonsquare. There is
no assumption on the heights, reduction types, or endomorphism
rings of the curves. We ask for an isogeny between the curves,
without prescribing its map on torsion.

\subsection*{Geometric isogeny and descent}
There are two questions about a marked pair. Does an isogeny
exist over \(\Qbar\)? If it does, must some isogeny be defined
over \(\Q\)? The second question admits a larger range in our
argument.

\begin{descentthm}
For every prime \(p\ge19\), if \(E,F/\Q\) admit a marking
and \(\Hom_{\Qbar}(E,F)\ne0\), then \(\Hom_\Q(E,F)\ne0\).
\end{descentthm}

We prove this in Theorem~\ref{thm:descent}. For curves without
complex multiplication, the geometric homomorphisms form a
rank-one lattice whenever one of them is nonzero. Galois can
act on this lattice only by signs. A nontrivial action would
give a nonzero endomorphism of \(E[p]\) transforming by the
same signs. The endomorphism can have rank one, which matters
at \(37\). After treating that possibility, the obstruction is
an invariant nonsplit Cartan structure on one elliptic curve.
Conversely such a structure gives a marking with a nontrivial
quadratic twist. This gives strong Serre uniformity over \(\Q\)
as a consequence of descent, for non-CM curves and \(p>37\)
(Corollary~\ref{cor:serre}).
This answers affirmatively the question raised by Serre in 1981
\cite[\S8.4, Question~2]{Serre1981}.

\subsection*{Two estimates for a marked pair}
The proof compares an upper bound on height with lower bounds
on orders of vanishing. To indicate why the two have to be
constructed together, write \(j/1728=V/N\) in lowest terms and
\(U=N-V\). On auxiliary covers of this line we apply a spectral
height inequality from arithmetic tensor geometry. For example,
the resulting inequality \Eq{2.1} for
\(\log\max(|U|,|V|,N)\) retains separate charges at primes
dividing \(U\) once, \(V\) once or twice, and at each small
positive pole order of \(j\). The cost of a prime in the
height bound must be recovered at the \emph{same} prime in
the product formula. Controlling only the total number of bad
primes would lose the information that makes this possible.

On the geometric side we work on the product of two modular
curves with full level \(p\). Isogenies of given degree with a
restriction on their matrices modulo \(p\) define curves on
this surface. We construct functions with prescribed positive
multiplicities on such curves. To arrange a principal divisor
we pair two spaces of matrices orthogonal under the
polarization of the determinant. A Poisson identity cancels
the action of the correspondences on first cohomology.
We use finite rational relations with exact cancellation
before taking any limit in the product formula.

If the curves are geometrically nonisogenous, we use the
line of the marking and its three-dimensional orthogonal
complement. The functions are nonzero at the given pair.
At an integral place one counts maps between the reductions
and measures how far they lift. At a common pole one needs
two orders and a congruence between them. Additional theta
determinants give bounds at these poles and at reductions
with extra automorphisms. The same linear combination of
determinants must work at all places. In one character case
it is important to retain a common line in the Eisenstein
integers modulo \(p\) while summing the multiplicities.

For descent we use the same correspondence construction on
two copies of a single curve, with the commuting and
anticommuting planes of a nonsplit Cartan structure. Integer
multiplications force a zero along the diagonal. Removing its
full multiplicity gives a nonzero normal coefficient on a
non-CM curve. This changes both the bound at a cusp and the
contribution at \(p\). The resulting comparison works on the
whole range \(p\ge211\).

For \(19\le p<211\) we use another consequence of the spectral
bound. On the curve classifying nonsplit Cartan structures a
determinant of Taylor coefficients bounds the product of
primes at which a non-CM point can have the same marked
reduction as a given rational CM point. The determinant has
additional blocks at elliptic points. Their orders of
vanishing pay for the primes charged in the height estimate.
Reduction of modular units in finite fields forces a larger
product. This calculation uses all \(39\) primes in the
indicated range.

\subsection*{Related work}
A uniform bound already occurs in the Lean project of
Alp\"oge, an anonymous collaborator and Claude \cite{AAC},
in the edition described by Sutherland \cite{Suth}.
The rational statement there has \(p>2^{2^{161}}\).
We explain the comparison of conclusions. Its output is an
equivariant homomorphism on geometric points with finite kernel
and a rational formula for the abscissa off the kernel.
The Zariski closure of its graph is a subgroup of \(E\times F\)
defined over \(\Q\). It has dimension at most one by the equation
between the abscissas after clearing denominators, apart from
finitely many points over the kernel. Both projections are
infinite. The identity component therefore maps isogenously
to both curves, since there are only finitely many components.
Composing one projection with the dual of the other gives a
rational isogeny. The use of a line of matrices and its
determinant-orthogonal complement here draws on the auxiliary
functions of \cite{AAC}.

For lifting of torsion maps and local restrictions on congruences
see Pineda Montoya \cite{PM}. Zhang and Yang \cite{ZY} obtain
an explicit bound under an integer Jacobian inequality.
Li \cite{Li} treats a varying family of CM curves. For geometric
and function field results see \cite{BT,Goel,Sajadi}.
For the image problem and the structure of subgroups of the
nonsplit normalizer see \cite{Zyw,FL}. We will need only the
classification specified in \Sec{1.4}.

\subsection*{Inputs and organization}
The main external inequality is the independent-orders theorem
of \cite{SHT}, based on \cite{ATG,SAC}. We use it with the
relative change of coefficient field. Different frequencies
on one component impose conditions successively on the same
two inputs. We retain the kernel of the earlier conditions,
including when a second coefficient is requested. Our
estimates use local results of \cite{EMW,Beal}, the Pad\'e
and Frobenius methods of Ju \cite{Ju}, and a quartic map
of Pineda Montoya \cite{Covers}. We use the mathematical
statements of the preprints. In particular the scope note
\cite{Scope} for the accompanying Lean project excludes the
main spectral height result from its formalization.

\subsection*{How the comparisons fit together}
Section~\ref{s:1} reduces the proof to three contradictions.
Two of them establish Proposition~\ref{prop:exclude}, excluding
an invariant nonsplit Cartan structure on a non-CM curve.
The third rules out the original marking for two geometrically
nonisogenous non-CM curves. The following table gives the
height input and the final comparison in each argument.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Argument&Primes&Height bound&Comparison\\
\midrule
Normal coefficient on the diagonal&\(p\ge211\)&\Eq{largeheight}&\Eq{diag:final}\\
Reduction at CM points&\(19\le p<211\)&\Eq{finiteheight}&\Eq{det:conclusion}, \Eq{finite:integer}\\
Product of two curves&\(p\ge317\)&\Eq{2.1}&\Eq{balance:test}\\
\bottomrule
\end{tabular}
\end{center}
All three height bounds are stated in \Sec{height:goals}
and proved in \Secs{2}{5}. The first and third arguments
use the same construction of correspondences and functions
in \Secs{6}{8} and the lifting argument in \Sec{10}.

\emph{On the diagonal.}
After taking the normal coefficient in \Sec{9} we can
charge every term of the height bound to a lattice of
endomorphisms of a reduction. In \Secs{11}{diag:comparison}
this gives a necessary inequality
\[
                   0\ge A+B\big((p/211)^{1/3}-1\big).
\]
Both \(A\) and \(B\) are strictly positive, with separate
bounds according as \(j\) is integral or not. In particular
no finite verification of the structures at levels below
\(211\) is needed for the main theorem.

\emph{At the finite levels.}
The determinant of \Secs{det:module}{det:arch} gives
\(\log M<C_{\rm int}\), where \(M\) is the product of a set
of primes of coincidence with a CM point. In
\Secs{finite:units}{finite:end} we find such a point and
a set for which \(M>(51/50)\exp(C_{\rm int})\).
The CM point, the set and the bound must be matched. We
do this for all the possible reductions at the first auxiliary
prime, including those at the elliptic values.

\emph{On the product.}
Here both heights have to be eliminated. The additional
determinants, the estimates at poles and the calculation
at the torsion prime are in \Secs{surford}{16}.
Sections~\ref{s:pair:parameters}--\ref{s:19} supply the
plane estimates and the remaining local terms.
Sections~\ref{s:linked}--\ref{s:prefix} allow us to count
certain zeros of several determinants together. For each
of seven overlapping ranges in \Sec{pair:parameters}, fix
its lower endpoint \(P\) and the indicated quadratic
characters. In \Secs{balance}{balance:end} the final
inequality has a lower bound affine in \(1-\sqrt{P/p}\).
With the same weights at every place, this lower bound
is positive at both endpoints of the unit interval.
It is therefore positive throughout, contradicting
\Eq{balance:test}.
The seven ranges cover both multipliers for every prime
from \(317\) on.

\emph{Scope of the computations.}
Appendix~\ref{s:data:product} gives the rational parameters
for the product and Appendix~\ref{s:verification} describes
the verification files. At the finite levels we verify
torsion bases and exhaust the relevant reduction classes
over \(360\) auxiliary fields. The other two arguments
require finite inequalities valid on whole intervals.
For instance, the signed ranges in \Sec{pair:parameters},
together with the possibilities for the two heights, give
\(324\) comparisons, each at two endpoints. The geometric
and analytic arguments justifying the passage to these
inequalities occupy most of the paper.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{Geometric isogenies and their descent}\slabel{1}

\subsection{Markings and heights}\slabel{1.1}
We take \(p\) prime. Sections concerning descent allow \(p\ge19\).
For a marking \(\vp:E[p]\to F[p]\), define the multiplier and its sign by
\[
 e_p(\vp P,\vp Q)=e_p(P,Q)^\mu,\qquad
 \mu\in\Fp^\times,\quad \eps=\chi_\mu,\quad
 \chi_k=\legendre{k}.
\]
In bases with the same prescribed primitive pairing, \(\mu\) is
the determinant of the matrix of \(\vp\). Multiplication by
\(c\in\Fp^\times\) replaces \(\mu\) by \(c^2\mu\), and reversal
of the marking replaces \(\mu\) by \(\mu^{-1}\). These operations
preserve \(\eps\). All automorphisms of elliptic curves in the
proof preserve the origin.

For either curve write
\[
 j=a/b,\qquad t=j/1728=V/N,\qquad U=N-V,
 \qquad (a,b)=(V,N)=1,\qquad b,N>0.
\]
Set
\begin{equation}\eqn{invariants}
 \begin{aligned}
 h&=\log\max(|a|,b)=h_\infty+\log b,&
 h_\infty&=\log\max(1,|j|),\\
 H&=\log\max(|U|,|V|,N)=d+\log N,&
 d&=\log\max(1,|t|,|1-t|).
 \end{aligned}
\end{equation}
We call \(d\) the real depth. Then \(b\mid N\mid1728b\),
\(h\le H+\log1728\), and \(H\le\log b+\log1728+d\).
At \(0,1728\) we have \(d=H=0\). Subscripts distinguish the curves.
The logarithms are natural. We use \(\ell\) for a prime of evaluation,
allowing \(\ell=p\), and normalize \(\vord(\ell)=1\) in all
extensions, with \(\vord(0)=+\infty\). The order of a pole is
\((-\vord j)_+\), where \(x_+=\max(x,0)\). Brackets around a
condition denote its indicator. Decimals in parameters or bounds
are exact rational numbers.

\subsection{Inertia at the torsion prime}\slabel{1.2}
Here is a local observation used both for CM curves and for
nonsplit Cartan structures. Write \(K_0\) temporarily for the
completion of the maximal unramified extension of \(\Q_p\), and
\(K_e=K_0(p^{1/e})\). In a finite Galois quotient passage to
\(K_0\) gives the inertia image. We will sometimes use \(K_{12}\)
as a common field of good reduction. For a single curve we can
take a smaller \(e\).

\begin{lemma}\label{lem:inertia}
Let \(p\ge19\) and let an elliptic curve over \(\Q_p\) have
integral \(j\). It acquires good reduction over \(K_e\) for
some \(e\mid12\), \(e\le6\). Suppose its image on \(p\)-torsion
has order prime to \(p\). For ordinary reduction the ratio of the
two diagonal characters on \(G_{K_e}\) has order at least
\((p-1)/e\). For supersingular reduction all nonzero torsion
parameters have valuation \(1/(p^2-1)\), the projective image
on \(G_{K_e}\) has order at least \((p+1)/e\), and in any
integral parameter at zero
\begin{equation}\eqn{1.1}
 \nu_p\big([T^p][p](T)\big)\ \ge\ \frac{p}{p+1}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(d_0\) be the discriminant valuation of a minimal short
equation. Since \(p>3\), at least one of \(j,j-1728\) is a
unit. From \(c_4^3=j\Delta,\ c_6^2=(j-1728)\Delta\), the
minimum of \(3\nu_p(c_4),2\nu_p(c_6)\) is \(d_0\).
Minimality gives \(d_0<12\), so
\(d_0\in\{0,2,3,4,6,8,9,10\}\).
Put \(e=12/\gcd(12,d_0)\), and divide the coordinates by
the square and the cube of \(p^{d_0/12}\). This gives an
integral short equation of unit discriminant over \(K_e\).

We use the formal group and good reduction facts in
\cite[IV \S\S4--7, V.3.1, VII.2.2]{AEC}. In the ordinary
case the one-dimensional \'etale quotient is trivial on
\(G_{K_e}\). The determinant is cyclotomic, giving the bound
by total ramification of \(\Q_p(\zeta_p)\).

In the supersingular case all the \(p\)-torsion is in the
formal group. By Weierstrass preparation, \([p](T)/T\) is a
unit times a monic polynomial of degree \(p^2-1\) with constant
coefficient of valuation one. The nonzero parameters have positive
valuations summing to one. Those of greatest valuation, together
with zero, form a stable subspace by the formal group law.
If it is a line, let \(w\) denote this greatest valuation. All
points outside have a common valuation \(w'\), since their images
in the quotient are nonzero multiples of one another. The orbit
of a nonzero point of the line has size dividing \(p-1\). Thus
\[
 w=\frac{a_0}{e(p-1)},\qquad
 w'=\frac{e-a_0}{ep(p-1)},\qquad
 a_0\in\Z,\quad 0<a_0<e .
\]
The denominator of \(w'\) is divisible by \(p\), contradicting
the degree of the torsion field over \(K_e\). Hence all valuations
are \(1/(p^2-1)\). The degree is at least \((p^2-1)/e\), and
there are at most \(p-1\) scalars. Finally the elementary symmetric
functions of the roots of the preparation polynomial, followed by
multiplication by the integral unit, give the lower bound
\((p^2-p)/(p^2-1)\) in \Eq{1.1}.
\end{proof}

\subsection{Complex multiplication}\slabel{1.3}
The following lemma includes the primes ramified in a CM field.

\begin{lemma}\label{lem:cm}
Suppose \(E,F/\Q\) have CM and admit a marking.
If their CM fields agree, they are isogenous over \(\Q\) for
\(p\ge19\). If \(p>163\), the fields necessarily agree.
\end{lemma}

\begin{proof}
The classification of rational CM invariants
\cite[\S1.9, Table~1]{Zyw} gives fundamental discriminants
\(-d\) for
\[
 d\in\{3,4,7,8,11,19,43,67,163\}.
\]
The nonmaximal orders have \((d,\text{conductor})\) equal to
\((3,2),(4,2),(3,3),(7,2)\). All the invariants are integers.
Pullback on a rational invariant differential identifies each
rational endomorphism algebra with its CM field \(L\subset\Qbar\)
and the Galois action with the natural one on \(L\).
The order is maximal at \(p\). The algebra \(R_L=\OO_L/p\OO_L\)
acts faithfully on \(E[p]\), since a homomorphism killing
\(E[p]\) factors through \([p]\). The module is free of rank one.
This is immediate for a field, and for the split algebra both
idempotents must have nonzero image. In the ramified algebra
\(\Fp[\epsilon]/(\epsilon^2)\) take \(v\) with
\(\epsilon v\ne0\) and use \(v,\epsilon v\) as a basis.

For \(p>163\), both quadratic algebras are \'etale. A CM image
normalizes its algebra, and its order divides \(2(p-1)^2\) or
\(2(p^2-1)\). Inertia at \(p\) fixes both fields. By
Lemma~\ref{lem:inertia} its common image contains a nonscalar.
The centralizer algebra of any nonscalar two by two matrix is the
two-dimensional algebra it generates, as one sees on a cyclic
vector. Thus the two copies of \(R_L\), transported by the marking,
coincide. The inverse image in \(\GQ\) of the group centralizing
either algebra is \(G_L\), since the involution is nontrivial
modulo \(p\). The fields agree.

Now let \(p\ge19\) and suppose the field \(L\) is common.
The curves are geometrically isogenous. Indeed, after scaling,
their complex lattices are commensurable lattices in \(L\),
and the resulting isogeny is algebraic over \(\Qbar\) by taking
the quotient by its finite kernel. The group
\(\cH=\Hom_{\Qbar}(E,F)\) is a rank-two lattice, by composition
with a fixed isogeny and its dual. Differentials show that
geometric homomorphisms intertwine the actions of the two orders
on their intersection. The intersection has index prime to \(p\)
in each. Reduction modulo \(p\) is injective on \(\cH/p\cH\)
by the factorization through \([p]\) above. Both sides below
have dimension two, so
\begin{equation}\eqn{CM-lift}
               \cH/p\cH \simeq\Hom_{R_L}(E[p],F[p]).
\end{equation}
The group \(G_L\) acts by \(L\)-linear multipliers of the lattice,
thus by units of \(\OO_L\). Put \(w=|\OO_L^\times|\le6\). The
Galois image on \(\cH\) has order dividing \(2w\).

Choose a rational model \(E_0\) with CM by \(\OO_L\). By
\Eq{CM-lift} there are geometric homomorphisms \(E_0\to E,F\)
inducing \(R_L\)-linear isomorphisms on \(p\)-torsion, both fixed
by \(g^w\) for every \(g\in G_L\). We claim that \(g\) can be
chosen with \(g^w\) nonscalar on \(E_0[p]\).

For \(d=3,4\) use \(y^2=x^3+1,x^3-x\), respectively.
For the other fields take
\[
       y^2=x^3-\frac{ta}{48}x-\frac{t^2 b}{864},\qquad
       a^3-1728=tb^2 .
\]
Here \(j=a^3,\ \Delta=t^3\), with the following integers.
\[
\begin{array}{c|rrrrrrr}
d&7&8&11&19&43&67&163\\\hline
a&-15&20&-32&-96&-960&-5280&-640320\\
t&-7&2&-11&-19&-43&-67&-163\\
b&27&56&56&216&4536&46872&40133016
\end{array}
\]
If \(p\) is unramified in \(L\), this model has good reduction
at \(p\). Inertia acts in \(R_L^\times\) with order prime to \(p\).
Its image is tame cyclic and has projective order at least \(p-1\)
by Lemma~\ref{lem:inertia} with \(e=1\). A lift of a generator
works since \(p-1>w\).

In the ramified cases \(p=d=19,43,67,163\), one has \(w=2\).
The corresponding primes \(\ell=(p+1)/4=5,11,17,41\) are good
and split in \(L\) since \(-p\equiv1\bmod\ell\).
Take \(g\) to be arithmetic Frobenius there. Its characteristic
polynomial has a repeated root modulo \(p\), since it acts in
the dual number algebra. Its integral discriminant
\(a_\ell^2-4\ell\) is negative, divisible by \(p\), and of
absolute value at most \(p+1\). It equals \(-p\). A scalar
action would force \(p^2\) to divide the discriminant, by
subtracting an integral scalar and factoring through \([p]\)
on the special fibre. Thus the projective order is \(p\).

After the two identifications with \(E_0[p]\), the marking
commutes with \(g^w\). Its centralizer is \(R_L\), so the
marking lifts by \Eq{CM-lift}. Sum a lift over the finite
Galois image on \(\cH\). The sum is rational and reduces to the
marking multiplied by the order of the image, prime to \(p\).
This yields a nonzero rational homomorphism.
\end{proof}

\subsection{Reduction to a curve with a nonsplit Cartan structure}\slabel{1.4}
Identify a two-dimensional \(\Fp\)-space with \(\F_{p^2}\).
Denote the group of multiplications by \(T=\F_{p^2}^{\times}\)
and its normalizer by
\(\nC=T\rtimes\langle z\mapsto z^p\rangle\).
A \emph{nonsplit Cartan structure} is such a choice of \(T\)
up to change of basis by its normalizer. Equivalently it is a
proportionality class of anisotropic quadratic forms. Indeed every
such form is a scalar multiple of a norm in suitable coordinates.
A similitude of the norm, after division by the image of \(1\),
fixes \(1\) and acts by \(1\) or \(-1\) on its orthogonal line.
Thus the group of similitudes is \(\nC\). Its multiplier equals the
determinant up to sign. We call the structure invariant if the
image of the Galois representation lies in \(\nC\).

We shall prove the following proposition in two ranges.
\begin{proposition}\label{prop:exclude}
For every prime \(p\ge19\), a non-CM elliptic curve over \(\Q\)
has no invariant nonsplit Cartan structure on its \(p\)-torsion.
\end{proposition}

Here we give the reduction to Proposition~\ref{prop:exclude}.
We use \cite[Theorems 1.10(ii) and 1.11]{Zyw}. In our range a
non-CM image is full or contained in a conjugate of \(\nC\),
apart from the two pairs with \(p=37\) and
\[
            j=-7\cdot11^3,\qquad j=-7\cdot137^3\cdot2083^3.
\]
For those pairs the image is reducible. This includes all twists.
We shall not require a determination of the subgroup inside \(\nC\).

\begin{lemma}\label{lem:reduction}
Given Proposition~\ref{prop:exclude} at \(p\ge19\), the geometric
isogeny descent assertion in the introduction holds at \(p\).
For \(p>163\) the same proposition also rules out a marking with
exactly one endpoint CM.
\end{lemma}

\begin{proof}
An isogeny over \(\Qbar\) identifies the rational endomorphism
algebras by conjugation. Thus in the presence of CM we can apply
Lemma~\ref{lem:cm}. Suppose both curves are non-CM and geometrically
isogenous. By composition with the dual of any geometric isogeny,
\(\Hom_{\Qbar}(E,F)\) embeds in \(\End_{\Qbar}(E)=\Z\). Take a
generator \(\psi\). Write \(g\psi=\xi(g)\psi\), with \(\xi\) a
character of order at most two. If it is trivial we are done.
Otherwise the operator
\[
    J_0=\vp^{-1}\psi[p]\ne0,\qquad
    \rho_E(g)J_0\rho_E(g)^{-1}=\xi(g)J_0
\]
has trace zero. Nonvanishing follows from primitivity of \(\psi\)
by factorization through \([p]\). We make no assumption on
the rank of \(J_0\).

The character factors through the image of \(\rho_E\). For full
image, the upper and lower elementary unipotent groups have odd
order and would both commute with \(J_0\). Their common centralizer
is scalar, a contradiction. If \(p=37\) and the image is reducible,
use an upper triangular basis with diagonal characters \(\alpha,\beta\).
Under conjugation the strictly upper triangular line and the
upper triangular space give a filtration of the matrix algebra
with successive quotients
\(\alpha/\beta,\ {\bf1}^{\oplus2},\ \beta/\alpha\).
The line of \(J_0\) must have nonzero image in one of them.
Choose \(g\) for which \(\alpha(g)\beta(g)\) is a nonsquare,
using surjectivity of the cyclotomic character. Both ratios are
then nonsquares, whereas both \(1\) and \(-1\) are squares in
\(\F_{37}\). The middle quotient is trivial. This rules out all
three possibilities, even when \(\psi[p]\) has rank one.
The only remaining case is precisely the one excluded by the
proposition.

Finally a CM image for \(p>163\) normalizes an \'etale quadratic
algebra as in Lemma~\ref{lem:cm}, hence is proper. A marking with a
non-CM curve would force the latter to have an invariant nonsplit
Cartan structure by the quoted classification.
\end{proof}

\boxnote{The diagonal marking}
Suppose now that a single non-CM curve \(E\) carries an invariant
structure. Choose a nonzero trace-zero \(b\in\F_{p^2}\), and let
\(\xi\) be the character of the quotient \(\nC/T\). Then
\begin{equation}\eqn{1.2}
      J(z)=bz,\qquad
      \rho_E(g)J\rho_E(g)^{-1}=\xi(g)J,\qquad \Fp[J]=\F_{p^2}.
\end{equation}
The two planes of endomorphisms commuting and anticommuting
with \(J\) consist of \(z\mapsto az\) and \(z\mapsto az^p\),
respectively, with \(a\in\F_{p^2}\). The two determinants are the
norm and its negative. The planes are stable under conjugation by
the image, and neither contains a nonzero singular map. Complex
conjugation has eigenvalues \(1,-1\) by the Weil pairing.
It lies outside \(T\), so \(\xi\) is nontrivial.
These facts use only containment in \(\nC\).

\subsection{Local conditions at and away from the level}\slabel{1.5}
Continue with an invariant structure. At a pole of \(j\) we may
twist to a Tate curve with parameter \(q_\ell\) of valuation
\(-\vord(j)\) by inversion of \(1/j(q)=q+O(q^2)\). A quadratic
twist changes matrices only by a sign. In the basis given by
\(\zeta_p,q_\ell^{1/p}\), the representation is upper triangular
with cyclotomic and trivial diagonal characters, and its upper
entry is the exponent of \(\zeta_p\) in
\(g(q_\ell^{1/p})/q_\ell^{1/p}\)
\cite[Theorem 2.2]{Pap}, \cite[V \S\S3--5]{Adv}.
In \(T\) only scalars have an \(\Fp\)-eigenline. Matrices outside
\(T\) have trace zero and scalar square. At \(\ell=p\) the character
ratio has order \(p-1\) on inertia, which is impossible.
At \(\ell\ne p\) inertia after twisting must be trivial since
\(p\nmid|\nC|\). Hence \(p\mid\vord(j)\) and Frobenius gives
\(\ell\equiv\pm1\bmod p\). If \(\ell\equiv1\bmod p\), the entire
twisted representation is unipotent, thus trivial, and we may take
\(q_\ell^{1/p}\in\Q_\ell\). As \(p-1,p+1\) are even and exceed two,
\begin{equation}\eqn{1.3}
 j\notin\Z\quad\Longrightarrow\quad
  \log b\ge p\log(2p-1),\qquad H\ge p\log(2p-1)+d .
\end{equation}

At \(p\), ordinary reduction over \(K_e\) in Lemma~\ref{lem:inertia}
would give split character ratios of order at least
\((p-1)/6>2\). The reduction is therefore supersingular. The
inertia image is tame cyclic, of projective order at least
\((p+1)/6>2\), so it lies in \(T\) and contains a nonscalar.
In particular \(\xi\) is unramified at \(p\).

On the good equation \(Y^2=X^3+AX+B\) take \(T=X^{-1/2}\)
with \(Y=-T^{-3}\sqrt{1+AT^4+BT^6}\), an integral parameter
with the same linear term as \(-X/Y\). The formal logarithm has
derivative \((1+AT^4+BT^6)^{-1/2}\). In
\(\cL([p](T))=p\cL(T)\), comparison in positive degrees below
\(p\) gives coefficients divisible by \(p\) in \([p](T)\).
At degree \(p\) the only possible denominator \(p\) on the left
comes with \(p^p\). On the right the binomial coefficients
have index less than \(p\). This gives
\begin{equation}\eqn{1.4}
 [T^p][p](T)\equiv[T^{p-1}](1+AT^4+BT^6)^{(p-1)/2}
                  \pmod{p\OO_{K_e}} .
\end{equation}
This congruence holds over the whole ideal \(p\OO_{K_e}\), and
the argument applies over the power series ring of an integral
short Weierstrass family.

If \(\nu_p(j)=1,2\), then \(B\) is a unit and
\(\nu_p(A)=\nu_p(j)/3\). For \(p\equiv1,5\bmod6\) the lowest
power of \(A\) comes respectively from \(B^{(p-1)/6}\) or
\(AB^{(p-5)/6}\). If \(\nu_p(j-1728)=1\), then \(A\) is a unit
and \(\nu_p(B)=1/2\). For \(p\equiv1,3\bmod4\) the lowest
power of \(B\) comes from \(A^{(p-1)/4}\) or \(BA^{(p-7)/4}\).
Each term is unique with unit multinomial coefficient and has
valuation at most \(2/3\), contradicting \Eq{1.1}. Hence
\begin{equation}\eqn{1.5}
          \nu_p(j)\notin\{1,2\},\qquad \nu_p(j-1728)\ne1 .
\end{equation}

\subsection{The finite places charged to inertia}\slabel{inertia-cost}
At \(\ell\ge5,\ \ell\ne p\) with integral \(j\), inertia acts
through the automorphisms of a good special fibre. Their projective
action on \(p\)-torsion is faithful modulo signs. Indeed for an
automorphism other than a sign the trace discriminant is \(-3\)
or \(-4\). If its action were scalar, subtracting a lift of the
scalar would again give divisibility of the discriminant by \(p^2\).
The projective inertia order is therefore \(1\) away from the two
elliptic residues. It divides \(2\) at \(1728\) and \(3\) at zero.

For the low orders we need the precise order. In a minimal short
equation of discriminant valuation \(d_0\), scaling by a twelfth
root as in \Sec{1.2} gives the action of inertia on the good
fibre by the scalings with factors in the image of
\(g\mapsto g(\ell^{d_0/12})/\ell^{d_0/12}\). Its order modulo
signs is \(6/\gcd(6,d_0)\). If \(\vord(j-1728)=1\), then
\(3\mid d_0\) and \(2\mid d_0+1\), giving order two. If
\(\vord j=1,2\), then \(2\mid d_0\) and \(3\mid d_0+\vord j\),
giving order three.

For the curve with the invariant structure, let \(S_U\) sum
\(\log\ell\) over \(\ell\ge5\) with \(\vord U=1\), and
\(S_{V,i}\) over those with \(\vord V=i\). Let \(S_-\) sum
\(\log\ell\) over the places \(\ell\ge5,\ \ell\ne p\) of integral
\(j\) where \(\xi\) is ramified. Let \(S_{+,i}\) use the same
restrictions on places but require \(\xi\) unramified and the
projective inertia order \(i\), for \(i=2,3\).
Inertia of order three in the projective group lies in the
projective Cartan. Consequently \Eq{1.5} and the order calculation
give
\begin{equation}\eqn{inertia-charges}
 S:=S_U+\tfrac43 S_{V,1}+\tfrac23 S_{V,2}
             \ \le\ W_\circ:=S_-+S_{+,2}+\tfrac43 S_{+,3}.
\end{equation}
The two coefficients of \(S_{+,2}\) and \(S_{+,3}\) will be
used separately.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{Arithmetic tensor geometry and a height inequality with local terms}\slabel{2}

The two applications of correspondences in this paper need
different estimates for rational invariants. In the descent
argument the unknown support of the numerator can be charged
to nontrivial inertia, by \Eq{inertia-charges}. There is then
a lower bound on every nonzero denominator order, and at the
small levels we need only a single global height bound as input
to a determinant. For a general pair of curves we must keep
the terms for every small denominator order, distinguish the
orders one and two in the numerator, and retain the variation
of the real contribution. We derive these bounds from one
spectral comparison. We will state the numerical estimates at
their respective applications.

\subsection{The input from arithmetic tensor geometry}\slabel{2.1}
The external input is the spectral height inequality on the
projective line with \emph{independent orders}. It compares the
heights of a finite list of lines with the local cost of imposing
them successively on common inputs. The orders measure how many
successive coefficients are prescribed at a frequency. We use at
most two, with the second on only part of the support. The
independence across embeddings matters even for the first
coefficient. The fields of the flags are generally much smaller
than a field of definition of the data. The relative form of
the theorem prevents the introduction of the discriminant of
the latter field into our final bound.

We take this theorem as an external result, in the version of
\cite{SHT} specified in the references. Our use of it is through
\Eq{2.2}. The numerical checks below concern the inputs, local
bounds and consequences of that inequality. They do not verify
the underlying spectral theorem.

\subsection{Normalization of the spectral comparison}\slabel{2.2}
We use \cite[Definition 10.1, Theorem 10.2 and Lemma 10.3]{SHT},
abbreviated SHT. The simultaneous adelic comparison, in particular
the jet windows of \cite[Theorem 15.5]{SAC}, enters through this
theorem. We spell out the change of coefficient field because both
the level multiplicities and the different affect the constants.
The rules for first-order coefficients will use
\cite[Lemma 2.7]{EMW} and \cite[Lemma 4.1]{Beal}.

Fix one root \(z\) of the cover. Choose a totally imaginary finite
Galois extension \(L/\Q\) containing all rows, flags and their
conjugates, adjoining \(\ii\) if necessary. Write \(e_L=[L:\Q]\).
Our coefficient subfield \(K_0\) is one of
\(\Q,\Q(\zeta_6),\Q(\zeta_k)^+\) for \(k=7,11,17,30\),
with the plus sign denoting the maximal real subfield. Let
\(b_0=[K_0:\Q]\). Write
\(\sigma:K_0\hookrightarrow L\), \(g\in\Gal(L/\Q)\) and
\(\omega_v=[L_v:\Q_\ell]/e_L\) for \(v\mid\ell\).
Use the usual integral lattice at finite places and Hermitian metrics
of Gram determinant one at infinity, compatible with conjugation.
For a nonzero row \(y\) set
\[
 \mathfrak h([y])=\frac1{e_L}\sum_\iota\log\|\iota y\|_\iota
             -\sum_{\ell}\sum_{v\mid\ell}
               \omega_v\min_j\nu_v(y_j)\log\ell .
\]
Here \(\nu_v(\ell)=1\). Below, a sum over \(v\mid\ell\) with \(\ell\)
unspecified includes all finite places. Write \(h_0(z),h_2(z)\)
for the absolute heights of \((z,1)\) using respectively the maximum
and Euclidean norms at infinity.

Choose a flag line \(\al_v\in\PP^1(K_0)\) and a weight
\(w_v\log\ell\ge0\) at each finite place, with finite positive support.
At embedding \(\sigma\) use an integer step function
\(n_\sigma(u)\in\{0,1,2\}\) of compact support in \(0<u<\infty\).
The variable \(u\) is the frequency at which the row is prescribed.
On each active piece the evaluated line \(P_\sigma(u)\) is fixed
and may be defined over \(L\). The line for height and stability is
\[
                \Lambda_g(u)=g^{-1}P_\sigma(u),\qquad g|_{K_0}=\sigma.
\]
In particular the orders and \(g\Lambda_g\) depend only on the
restriction of \(g\), just as in SHT (10.6). Put
\[
 d\mu=\frac{du}{u^2},\qquad M=\sum_\sigma\int n_\sigma\,d\mu,\qquad
 W=\sum_{v\mid\ell}\omega_v w_v\log\ell .
\]
We assign mass \(\omega_v w_v\log\ell\) to each flag and
mass \(n_\sigma\,d\mu/e_L\) to the lines \(\Lambda_g\) for each
\(g\). The total mass is \(W+M/b_0\).
Stability requires that the mass of any one line be at most
half this total. All coincidences count, including a coincidence
of a flag with a marked line. A violating line with flag mass
\(W_1\) has mass at most \(W_1+M/b_0\). Thus instability implies
\[
                         W<2W_1+M/b_0.
\]
This implication will be used root by root.

For the archimedean form we need a partition into classes in the
sense of SHT, Definition 9.13. Refine at all endpoints and put
in one class the pieces of one polynomial row for one \(g\).
Leave unmarked pieces separate. A class uses a single automorphism
and a single line, as allowed there. Coincident lines may be in
different classes. Every product of two complex conjugations acts
trivially on \(K_0\), so the orders themselves give admissible
envelopes and the clipping correction in SHT (10.4) vanishes.

Let \(V_v\) be the integrated pivot sum over the relative ring
described below. With stable data we have
\begin{equation}\eqn{2.2}
 \sum_{v\mid\ell}\omega_v\log\ell\,
       \big(V_v-b_0w_v\mathfrak h(\al_v)\big)
 \ \le\ \frac{b_0}{e_L}\sum_g
       \int n_\sigma\,\mathfrak h(\Lambda_g)\,d\mu+\Phi .
\end{equation}
Indeed SHT uses valuations with value \(\log\ell\) at \(\ell\).
In Lemma 10.3 its local gain is the relative pivot sum less
half the scalar contact and a quarter of the different term,
all divided by \(b_0\). Multiply Theorem 10.2 by \(b_0\) and transfer
these two subtractions to the right. More explicitly, if
\(\delta_v\) is the normalized different valuation in \(L_v\),
in units \(\nu_v(\ell)=1\), then the changes in the pivot and pair sums, after dividing the
large-field sums by \([L:K_0]\), are both
\[
 \tfrac12\sum_\sigma(\delta_v-1+1/e_\ell)\int n_\sigma^2\,d\mu,
\]
where \(e_\ell\) is the local ramification index of \(K_0\).
The difference between the pivot change and half the pair change
cancels the change in the different term. Each \(\sigma\) has
\(e_L/b_0\) lifts. The following formulas specify \(\Phi\) completely.

\smallskip\noindent
\emph{Archimedean part.}
Replace an interval by its inverse-frequency interval
\([a,b]=[1/u_{\rm hi},1/u_{\rm lo}]\). Write
\(f(y)=y\log y,\ f(0)=0,\ \Gamma_0=\gamma_{\rm Euler}+\log(2\pi)\).
A piece of order \(n\) contributes
\[
 \frac{n^2}{4}\{f(b)-f(a)-f(b-a)-\Gamma_0(b-a)\}.
\]
For a second piece \([c,d']\) of order \(m\) at the same embedding
with \(b\le c\), add once per unordered pair
\[
 \frac{\epsilon nm}{4}
       \{f(d'-a)-f(c-a)-f(d'-b)+f(c-b)\},
 \qquad
 \epsilon=\begin{cases}-1&\text{same class},\\1&\text{different classes}.\end{cases}
\]
For each ordered pair \((\sigma,\bar\sigma)\) add, over all pairs
of their pieces,
\[
 \frac{nm}{8}\{f(b+d')-f(a+d')-f(b+c)+f(a+c)\}.
\]
This last sum includes self-pairs at a real embedding. In fact
\(g,cg\) for a complex conjugation \(c\) are distinct and are in
different classes even then. To see the factors, the doubled
archimedean form of SHT is multiplied by \(b_0/(4e_L)\) before
counting the lifts. The corrected diagonal coefficient is
\(1-\gamma_{\rm Euler}-\log(2\pi\e)=-\Gamma_0\).
The two double integrals have kernels \(1/|s-t|\) and \(1/(s+t)\)
in inverse frequencies, so the formulas follow from \(f''(y)=1/y\),
with the reflection counted in both directions.

\smallskip\noindent
\emph{Finite part.}
The ramification indices \(e_\ell\) of \(K_0\) are tame. Include
\[
       \sum_\ell\frac{1-1/e_\ell}{4}\log\ell\,
                         \sum_\sigma\int n_\sigma^2\,d\mu .
\]
For distinct embeddings at the same frequency on the same component
include once per unordered pair
\[
               \frac{\log\ell}{2e_\ell}
                 \int n_\sigma(u)n_\tau(u)\,d\mu .
\]
For \(q=\ell^a>1\) include for each ordered pair with upper slot
\(\sigma\) and lower slot \(\tau\) on the same component
\[
               \frac{\log\ell}{2e_\ell}
                 \int n_\sigma(u)n_\tau(u/q)\,d\mu .
\]
Here \(\sigma=\tau\) is allowed. No \(q\) larger than the ratio
of the extreme frequencies contributes. These are half the
pair contacts computed next.

\subsection{Components and successive evaluations on a common input}\slabel{2.3}
For \(v\mid\ell\) choose the embedding into \(\C_\ell\) defining \(v\).
In the notation of SHT, \S\S6 and 10, use
\[
 \mathfrak A=W(\OO_{\C_\ell^\flat}),\qquad
 \mathfrak S=\mathfrak A\otimes_{\Z}\OO_{K_0},
\]
where \(W\) here denotes Witt vectors of the valuation ring of the
tilt. Concretely, a compatible system of \(\ell\)-power roots of an
integral element specifies a multiplicative bracket in \(\mathfrak A\).
The map \(\theta\) sends this bracket to the element and evaluates a
Witt expansion by summing the resulting terms with their powers of
\(\ell\). For base frequency \(1\le x<\ell\) a slot \(i=(\sigma,j)\)
has multiplier \(q_i=\ell^j,\ j\in\Z\), frequency \(u=q_ix\) and
order \(n_\sigma(u)\). The evaluation \(\theta_i\) acts on the factors
by \(\theta\circ\Fr^j\) and \(\sigma\). On its component let
\(\eta_i\) generate its kernel. For integral \(b\) let \([b]_i\) be a
bracket shifted to satisfy \(\theta_i[b]_i=b\). Put
\[
             \nu_i(y)=q_i^{-1}\vord(y).
\]
Then \(\nu_h(\theta_h[b]_i)=\nu_i(b)\). Use multiplicatively
compatible brackets \(T_t\) of base valuation \(t\), using inverses for
negative shifts only in the thickenings after inverting \(\ell\).
Indeed the bracket evaluates to a nonzero element of \(\C_\ell\),
and the reduction kernel of the thickening is nilpotent. Initially
take shifts in the value group.

The decomposition into components separates the input coordinates.
On a fixed component all slots evaluate a single pair of integral
inputs \(Y\in\mathfrak S^2\). This common domain is essential
in the calculations below.
Take a unimodular flag basis \(B_v\) over
\(\OO_{K_0}\otimes\Z_\ell\) with first row spanning \(\al_v\) on
each local factor. Take a row on \(P_\sigma(u)\) primitive at \(v\)
and let \(\wt P_i\) be its algebraic lift to the thickening of order
\(n_\sigma(u)\). The lift uses \(\mathfrak S[1/\ell]/(\eta_i^{n_\sigma})\)
on this component by simple-root lifting. The input is integral.
The request at layer \(k=0,\ldots,n_\sigma(u)-1\) is
\[
       \theta_i\left(\eta_i^{-k}\wt P_i B_v^{-1}
               \diag(T_{xw_v/2},T_{-xw_v/2})Y\right)
\]
on the common kernel of all earlier requests. Previous layers at the
same slot permit the division. Sum the least \(\nu_i\) of a nonzero
output at each request, then integrate against \(dx/x^2\), to get
\(V_v\). For a single slot the ordinary valuation with \(du/u^2\)
gives the same weighting since \(d\mu(q_ix)=q_i^{-1}d\mu(x)\).
This prescription uses exactly the relative change of coefficients
of SHT, Lemma 10.3. In particular the flag descends to \(K_0\)
even when the marked row does not.

Components are indexed by the place of \(K_0\) and
\(\Fr^{-j}\bar\sigma\) on its residue field. For \(K_0=\Q\) there is
one. In \(\Q(\zeta_6)\) label the embeddings by \(s=1,5\).
At three there is one component, elsewhere use \(s\ell^{-j}\bmod3\).
In \(\Q(\zeta_k)^+\) use the labels \(s=1,7,11,13\) for
\(k=30\), and \(1\le s\le(k-1)/2\) for prime \(k\).
Group by
\[
        \pm s\ell^{-j}\bmod m_\ell,\qquad m_\ell=k/(k,\ell),
\]
using one component for modulus one. Indeed the prime-to-\(\ell\)
part of the root of unity detects the unramified embedding.
Changing the localization embedding permutes all labels together.
In \(\Q(\zeta_6)\) the ramified prime is three with index two.
For prime conductor \(k\) in the real case the only ramified
prime is \(k\) with index \((k-1)/2\). At conductor 30 the
ramified primes are three and five, with \(e_\ell=\ell-1\).
Conjugation moves a primitive \(m_\ell\)-th root at both, so
the full cyclotomic field is unramified over the real field
there. Also \(\zeta_{30}-\zeta_{30}^{-1}\) is a unit by
\(\Phi_{15}(1)=1\).

For distinct slots on the same component we have
\begin{equation}\eqn{2.3}
 T_{ih}:=\nu_h(\theta_h\eta_i)=\nu_i(\theta_i\eta_h)
                       =\frac1{e_\ell\max(q_i,q_h)}.
\end{equation}
In fact the relative generator is a uniformizer minus its shifted
bracket. At different frequencies its two terms under \(\theta_h\)
have ordinary valuations \(1/e_\ell,q_h/(q_i e_\ell)\). At equal
frequencies we need the difference of the two uniformizer images.
For the quadratic field at three use \(\zeta_3-1\). In the real field of prime
conductor use the uniformizer \(\zeta_k+\zeta_k^{-1}-2\).
The difference between two images is a product, up to a unit,
of two differences of distinct \(k\)-th roots, so its valuation
is \(2/(k-1)\). At \(\ell=3,5\) for
conductor \(30\), write \(\zeta_{30}=\alpha\beta\) with \(\alpha\)
of order \(m_\ell\) and \(\beta\) of order \(\ell\). A uniformizer is
\[
 \alpha\beta+(\alpha\beta)^{-1}-(\alpha+\alpha^{-1})
      =(\beta-1)(\alpha-\alpha^{-1}\beta^{-1}).
\]
Indeed the subtracted trace is unramified, and the last factor is
a unit since the reduction of \(\alpha\) has order greater than two.
Choose signs to make the prime-to-\(\ell\) parts of the two embeddings
agree. The difference of traces then factors into the difference of
two distinct primitive \(\ell\)-th roots times a unit, since
\(m_\ell>2\). This proves \Eq{2.3}. Multiplying by the product of
the orders and changing to the higher frequency gives the contact
terms in \Sec{2.2}.

\smallskip\noindent
\emph{Why the order can be changed.}
At each step the next request on the preceding kernel is linear
through its own evaluation. Its output is nonzero on some integral
input. In fact, after inverting \(\ell\), the distinct evaluation
ideals on a component are comaximal by \Eq{2.3}. A unit coordinate
in the thickening lets us prescribe a nonzero current coefficient
while setting the earlier ones to zero. We then clear denominators.

The kernel stays free. Choose a basis vector with least output
valuation and subtract multiples of it from the other vectors,
using integral lifts of the output ratios. Replace the chosen
vector by its product with \(\eta_i\). The resulting vectors
generate the kernel, since the remaining coefficient must be
in \((\eta_i)\), and are independent. We call the least output
valuation, taken in the slot's units, the pivot.

For two interchangeable adjacent requests on one component,
normalize each output row on the present basis to least valuation
zero, accounting separately for its scalar. Make the first row
\((1,0)\) by an integral basis change and write the second as
\((a,b)\). If \(b\) is a unit there is no increment in either
order. Otherwise \(a\) is a unit. Lift \(b/a\) to \(z\) under
\(\theta_h\). Reading \(i\) first gives a weighted increment
\(\min\{T_{ih},\nu_h(\theta_h z)\}\). In the reverse order substitute
\(X=-zY+\eta_h Z\), giving the same expression with \(\nu_i(\theta_i z)\).
The two truncated values agree, since
\(z-[\theta_h z]_h\in(\eta_h)\). The final kernel is identical.
This proves invariance under all permutations preserving the order
within each slot. Real shifts follow by continuity as in SHT.

\smallskip\noindent
\emph{Content of an integral row.}
For a homogeneous row evaluated in a primitive local chart,
a common factor of depth \(c\) adds \(c\) to the ordinary pivot
at \emph{each} layer without changing the successive kernels.
Indeed at the second layer the derivative of the multiplier
is multiplied by the vanishing first value. Its total weighted
contribution equals the content subtracted on the height side
of \Eq{2.2}, by permuting the places by \(g^{-1}\) in the
height of \(g^{-1}P_\sigma\). Thus we may compute with the
integral row, using on the right its degree times \(h_0\)
or \(h_2\) of the parameter and the archimedean remainder, with
no further content subtraction. The heights of the flag lines
are retained. Compare \cite[\S5.4, (5.2)]{Ju}. For the common-column method
compare also \cite[Lemma 4.7 and \S5.7]{Ju}.

\subsection{The first two layers of a single slot}\slabel{2.4}
Shift a slot back to zero and put
\(\partial_{\rm rel}y=\theta((\wt y-[y])/\eta)\).
For a row with integral coordinates \(A,B\) in the flag basis,
write \(t_0=uw_v\). The first pivot in isolation and the sum
of both isolated pivots in ordinary valuation units are
\begin{equation}\eqn{two:general}
 \begin{aligned}
 f&=\min(\vord(A)+t_0/2,\vord(B)-t_0/2),\\
 F&=\min\{2f,\vord(A\partial_{\rm rel}B-B\partial_{\rm rel}A)\}.
 \end{aligned}
\end{equation}
Pivot on a coordinate attaining \(f\). For instance if it is
the first, eliminate the other using the integral lift
\(T_{-xw_v}[B/A]_i\) in the original slot, with compatible
brackets. The pivot vector times the kernel parameter gives
second value \(f\). The eliminated vector gives the determinant
valuation in \Eq{two:general} minus \(f\), by multiplying out
the two first-order expansions. Interchange columns if needed.
The error from changing brackets has depth at least
\(\vord(A)+\vord(B)\ge2f\) in the determinant. For an identically
zero coordinate use \(F=2f\) for a row of algebraic lifts.
In particular a row \((1,y)\) with \(c=\vord(y)\ge0\) gives
\begin{equation}\eqn{2.4}
 \begin{aligned}
 f'&=\min(t_0/2,c-t_0/2),\\
 F'&=\min(t_0,2c-t_0,\vord(\partial_{\rm rel}y)).
 \end{aligned}
\end{equation}

When the second layer is read after requests at other slots,
the allowed input set has only decreased. Its contribution is
at least \(F'-f'\). In particular the amount to subtract here
is the \emph{actual} isolated first pivot, or an upper bound for it.
At weight zero we can interchange the coordinates to put a unit
first. For a one-layer row with coordinate depths at least \(a,b\)
the direct bound is \(\min(a+t_0/2,b-t_0/2)\).

Use \(\xi=\ell-[\ell]\) for the absolute kernel generator. By
\cite[Lemma 2.7, (2.2)]{EMW}, we have \(\xi=\eta Z\) with
\(\vord(\theta Z)=1-1/e_\ell\). For example let \(F_\pi\)
be the Eisenstein polynomial of a coefficient-field uniformizer
over the unramified part, with coefficients lifted to the Witt
ring on this component. Then \(F_\pi([\pi])\) is a multiple of
\(\xi\), with unit quotient by reduction modulo \(\ell\) in
the tilt. Indeed both have tilt valuation one at shift zero.
Modulo \(\eta^2\) it equals \(-F_\pi'(\pi)\eta\), and the
derivative has the indicated different valuation in our tame
extensions. Thus passage from \(\partial\)
defined using \(\xi\) and the same bracket to the relative coefficient \emph{adds}
\(1-1/e_\ell\) to its valuation. For \(s\ne0\) write
\(Ds=\partial s/s\) modulo integral elements. By the first-order
rules of \cite[Lemma 4.1]{Beal},
\[
             D(ab)\equiv Da+Db,\qquad
             D(\ell^n u)\equiv n/\ell
             \quad(u\text{ an unramified unit}).
\]
Products use compatible roots. Changing roots changes the logarithmic
derivative by an integral element. For any relation \(\sum b_i=0\)
with zero terms omitted,
\begin{equation}\eqn{2.5}
             \vord\left(\sum b_i D b_i\right)\ge\min_i\vord(b_i).
\end{equation}
Divide by a term of least valuation and apply the polynomial rule
to integral arguments. The polynomial vanishes on the algebraic
lifts and is an integral multiple of \(\xi\) on the brackets.
The derivative of the divisor cancels by the original relation.
When large terms cancel, the error in \Eq{2.5} still uses the
original minimum.

In a finite local field of ramification index \(e\),
\(\vord(Ds)\ge-1-\vord(e)\). Indeed for a uniformizer with Eisenstein
polynomial over the unramified field, the derivative of its leading
monomial has valuation \(1-1/e+\vord(e)\). The other nonzero terms in
the derivative have distinct fractional parts, all different from this
one. The derivative valuation is at most the displayed number.
The coefficients have integral first-order terms, so the polynomial
rule bounds the absolute first-order coefficient of the uniformizer
from below by \(-1+1/e-\vord(e)\) in valuation. Express an integral
unit as a polynomial in the uniformizer and use multiplication to
conclude. In particular in a tame field
\(\vord(\partial s)\ge\vord(s)-1\). Contact of depth \(c\) with an
unramified integral centre therefore gives the lower bound
\(\min(0,c-1)\) at zero weight. At positive weight use the contact
coordinate itself.

We record a change-of-coordinate detail. In an integral chart a
unimodular fractional linear change preserving zero is of the form
\(Ay/(1+By)\) with \(A\) a unit, \(B\) integral and denominator a
unit at the point. Suppose the constants have integral relative lifts,
as for constants over the relative coefficient field and its
unramified extensions. Substitute in the first-order expansion.
The term with no derivative belongs to \(T_c\mathfrak S\) on the
component. Replacing it by a bracket of the same value changes it by
an element of \(T_c\eta\mathfrak S\), since division by \(T_c\)
leaves evaluation zero. Thus any first-order lower bound at most
\(c\) is preserved. For a nonpositive lower bound one may also
change unit charts directly.

\section{Two ways of using a common kernel}\slabel{elimination}
We prove bounds for the left side of \Eq{2.2}, first by
eliminating one column at a time, then by retaining congruences
to several powers of the residue characteristic. In both arguments
the input is shared by an entire component. Choosing a new input
at each frequency would remove the gains from the other requests.
The two bounds on a given set of requests may be compared, but
their gains cannot simply be added.

\subsection{An elimination bound including second layers}\slabel{2.5}
Fix a place, base frequency and component. Use the units of
\(\nu_i\) from \Sec{2.3}, so all depths include division by
\(q_i\). Write \(c_i=1/(e_\ell q_i)\), with \(e_\ell\) the
ramification index of the coefficient field here. In each row
we may remove a common scalar, adding its valuation separately
for every layer. For the remaining row write \(A_i,B_i\)
for the shifted coordinates after evaluation and \(a_i,b_i\)
for lower bounds on their depths. Where \(n_i=2\), write the
row modulo \(\eta_i^2\) as
\[
  ([A_i]_i,[B_i]_i)+\eta_i([A_i']_i,[B_i']_i).
\]
We allow denominators in the thickening. Suppose
\begin{equation}
 \nu_i(A_i B_i'-B_i A_i')\ge d_i,\qquad d_i\le a_i+b_i-c_i .        \eqn{two:condition}
\end{equation}
We can always decrease the bound to satisfy the second condition.

\begin{lemma}\label{lem:columns}
For \(m_i,t_i\ge0\) integers with \(m_i+t_i=n_i\), set
\(U_i=m_i a_i+t_i b_i\), except that \(U_i=d_i\) for \(m_i=t_i=1\).
The pivot sum is at least
\begin{equation}\eqn{2.6}
       \min\left\{\sum_i U_i+\sum_{i<h}T_{ih}(m_i m_h+t_i t_h)\right\},
\end{equation}
the minimum being over these allocations of the layers.
\end{lemma}
\begin{proof}
Induct on the number of remaining layers. If necessary interchange
the columns and bounds. Choose \(i\) with
\(\Delta_i=\nu_i(B_i)-\nu_i(A_i)\) largest and nonnegative,
using infinity for a zero coordinate. Set
\(r=B_i/A_i,\ \alpha=\nu_i(A_i)\ge a_i\). Read the pivot
\(\alpha\), substituting
\[
                         X=\eta_i Z-[r]_iY .
\]
For another slot \(h\) the new coordinates are \(At,B-Au\), with
\(A=A_h,\ B=B_h,\ t=\theta_h\eta_i,\ u=\theta_h[r]_i\).
The maximality of \(\Delta_i\) gives
\(\nu_h(Au)\ge\nu_h(B)\), including the zero cases, so the
new lower bounds are \(a_h+T_{hi},b_h\).

If \(n_h=2\), write \(t',u'\) for the first-order terms of
\(\eta_i,[r]_i\) at \(h\). Their respective depths are at least
zero and \(\nu_i(r)\). Indeed a shifted bracket is a bracket of
its value with the transported roots. Changing brackets of the
same value introduces a first-order error of at least its depth.
On adding brackets the error is at least the minimum depth of
the summands, by first extracting a common bracket. This works
also for negative depths in the thickening. Up to errors of
depth at least \(a_h+b_h+T_{hi}\), the new determinant is
\[
     t(AB'-BA')-A(B-Au)t'-A^2tu' .
\]
The three terms have depths at least \(d_h+T_{hi},a_h+b_h\)
and \(a_h+b_h+T_{hi}\). When a value vanishes we retain its
first-order coefficient in the determinant. Since
\(T_{hi}\le c_h\), we may take \(d_h+T_{hi}\) as new bound,
still satisfying \Eq{two:condition}.

If \(i\) has a second layer, it becomes a first-layer request
with first entry of depth \(\alpha\), and second entry of depth
at least \(d_i-\alpha\). The latter follows from \(B'_i-rA'_i\),
since a change of compatible brackets adds an error of depth at
least \(b_i\). Thus choosing the first column again gives at least
\(2\alpha\ge2a_i\) for the two readings, and changing columns
gives at least \(d_i\). By induction every other slot contributes
the extra contact \(T_{hi}\) once for each of its layers assigned
to the first column. This accounts for the first reading of \(i\).
The induction counts contacts with any remaining layer of \(i\).
We obtain the minimum with the first reading of \(i\) constrained
to the first column. Removing the constraint proves \Eq{2.6}.
All these changes of order are allowed by \Sec{2.3}.
\end{proof}

We can also apply the lemma to all first layers alone and add the
isolated second-layer bounds of \Sec{2.4}. To evaluate the minimum
sort the \(q_i\) in nondecreasing order, allowing ties. Given
cumulative counts \(a,b\) in the two columns, the increment for
the choice \(m_i,t_i\) is
\[
                    U_i+(am_i+bt_i)c_i .
\]
Keep the least cost for each new count, starting at \((0,0)\)
with cost zero. For the integration, split \([1,\ell)\) at every
band endpoint divided by a power of \(\ell\) that lies in this
range. A constant on \([l,h]\) has mass \(1/l-1/h\). For costs
affine on a further subdivision the minimum is concave there,
so a lower bound is obtained by integrating the chord. For
endpoint values \(v,w\) the integral of this chord is
\begin{equation}
 v(1/l-1/h)+\frac{w-v}{h-l}\big(\log(h/l)+l/h-1\big).              \eqn{integral:chord}
\end{equation}

\smallskip\noindent
\emph{An independent computation of the minimum.}
For a check on the recurrence put
\[
 f_n(a)=\binom a2+\binom{n-a}2,\quad
 N_j=\sum_{i\le j}n_i,\qquad X_j=\sum_{i\le j}m_i .
\]
With \(c_{j+1}=0\) after the last slot, the objective is
\[
 \sum_j\big(U_j-c_j f_{n_j}(m_j)\big)
                  +\sum_j(c_j-c_{j+1})f_{N_j}(X_j).
\]
Indeed each pair in different slots first occurs in the prefix
ending at the later slot. The first sum removes pairs in the
same slot. For two layers the two successive differences of
\(U_j-c_j f_{n_j}\) as \(m_j\) increases are
\(d_j-2b_j+c_j,\ 2a_j-d_j-c_j\), in increasing order by
\Eq{two:condition}. To convolve two such convex lists, merge
their differences in increasing order. The smallest \(r\) of the
merged differences can be taken in two prefixes of total length
\(r\), keeping the original order at ties. Then add
\((c_j-c_{j+1})(2r-N_j-1)\) to the \(r\)-th difference,
\(1\le r\le N_j\), for the second sum at step \(j\).
The list stays convex. At the end take the value at zero and
add all negative differences. Keeping the origin of each difference
gives an allocation attaining the minimum. This second procedure
is used in \texttt{large/marginal.py}.

\section{Common inputs at unramified places}\slabel{common}
Let the coefficient field be unramified at \(\ell\). On one
component the input ring is \(\mathfrak A\) of \Sec{2.3}.
At fixed base frequency list the active multipliers there in
increasing order \(q_0<\cdots<q_b\). Only active slots count,
even if there are gaps. For \(\xi_j=\ell-[\ell]_j\) we have
\(\ker\theta_j=(\xi_j)\). The ring
\(\overline{\mathfrak A}=\mathfrak A/\ell\) is a valuation
domain. For its valuation \(v\), normalized by \(v(\overline{[\ell]})=1\)
at shift zero, we have
\begin{equation}
 v(\bar\xi_j)=1/q_j,\qquad
 \min(1,\vord(\theta_j z))=\min(1,q_j v(\bar z))
                                         \quad(z\in\mathfrak A).
                                                                    \eqn{tilt:cut}
\end{equation}
Indeed the first Witt digit suffices modulo \(\ell\).

\subsection{A truncated gain from the preceding slots}\slabel{2.6}
Write \(\wt L_j\) for the shifted row in its thickening, with
a representative \(L_j\in\mathfrak A^2\) for the first value,
so \(\theta_j L_j=\theta_j\wt L_j\). The representative need
not be the algebraic lift. Let \(H_0\) be a nonnegative integer,
\(h_j=\min(j,H_0)\). Assume
\begin{equation}\eqn{2.8}
       \sum_{r>i}n_r/q_r\le 1/q_i
                                      \quad(0\le i<H_0,\ i<b).
\end{equation}
The orders retained here are \(n_j=1\) or 2. We may postpone
the second layers and use the lemma with all \(n_j=1\).

\begin{lemma}\label{lem:truncated}
Suppose, with \(\delta_j\ge0\), that
\begin{equation}\eqn{2.9}
 \begin{aligned}
 L_j\wedge L_i&\in\ell^{h_{i+1}}\mathfrak A&& (i<j),\\
 \vord\left(\theta_j L_j\wedge
          \theta_j\big((\wt L_j-L_j)/\xi_j\big)\right)
                             &\ge h_j-\delta_j&& (n_j=2).
 \end{aligned}
\end{equation}
Then the pivot sum on the common input is at least
\begin{equation}\eqn{2.10}
                  \sum_{j=0}^b
                        \frac{n_jh_j-[n_j=2]\delta_j}{q_j}.
\end{equation}
\end{lemma}

\begin{proof}
We first quantify the effect of restricting an input module \(P\)
to \(P'\) when \(P/P'\) is a subquotient of a cyclic interval
\(\overline{\mathfrak A}/(\tau)\) of valuation length \(\beta\)
or less. For an interval between ideals in a valuation ring,
length means the difference of their valuation endpoints.
This gives
\begin{equation}
                   0\le V(P')-V(P)\le\beta,                         \eqn{restrict}
\end{equation}
where \(V\) here is the sum before frequency integration.
For completeness, let \(P_a\) be the original kernel just
before a reading and \(I_a,I'_a\) the images of \(P_a\) and
\(P_a\cap P'\). The quotient \(P_a/(P_a\cap P')\) maps onto
\(I_a/I'_a\), with kernel \(P_{a+1}/(P_{a+1}\cap P')\).
All are interval modules. In fact the submodules of an interval
are intervals, and the endpoint difference is intrinsic. It is
the supremum, over elements of the module, of the infimum of
valuations in the annihilator of that element. This description
also handles open endpoints. The lengths add in this exact
sequence by taking successive cuts in the same interval.
The original kernel is free and the image \(I_a\) has a generator
of least valuation. Divide by it. Since \(\ell I_a\subset I'_a\),
the quotient is read in
\(\OO_{\C_\ell}/\ell=\overline{\mathfrak A}/(\bar\xi_j)\)
via \(\theta_j\). By \Eq{tilt:cut} its length is the increase
in the ordinary pivot divided by \(q_j\), taking infima for
the restricted input if necessary. Summing proves \Eq{restrict},
without needing freeness of restricted kernels.

If \(H_0=0\) or \(b=0\), isolate each slot. Its first pivot
is nonnegative in ordinary units, and the two-layer sum is at
least \(-\delta_j\). Indeed on elimination the integral first
representative gives only integral errors, while the determinant
in \Eq{2.9} pays for the other term after division by the first
pivot coordinate. Previously imposed requests can only restrict
the inputs. This proves the starting cases.

Assume \(H_0,b>0\). The first rows modulo \(\ell\) have a common
direction by the first part of \Eq{2.9}. If some row is nonzero,
divide it by its coordinate of least valuation in the valuation
domain to obtain a primitive direction. All rows are integral
multiples of this direction. If all vanish any direction works.
Lift an invertible change of columns to \(\mathfrak A\) so each
\(L_j\) has shape \((a_j,\ell b_j)\). Apply the same change to
the actual rows. The conditions \Eq{2.9} persist, since the
change has unit determinant.

Read slot zero first. In ordinary valuation units write \(x\)
for the first pivot and \(y\) for the second if present. Then
\(x\ge0,\ y\le x,\ x+y\ge-\delta_0\) in the two-layer case.
The inequality \(y\le x\) follows by multiplying the pivot
vector by \(\xi_0\). Let \(B\) be a matrix whose columns give
the resulting kernel basis, and set \(z=x\) for a single layer,
\(z=y\) for two. Every entry \(a\) in its first row satisfies
\begin{equation}
                 v(\bar a)\ge
             (1-\min(1,z_+))/q_0 .                                  \eqn{first:row}
\end{equation}
To see this, if we pivot on \(a_0\) the first coordinate after
one layer is \(\xi_0 X-hY\) with
\(\vord(\theta_0h)\ge1-x\). At the second reading the \(X\)
coefficient has depth \(x\), so on the second kernel
\(\vord(\theta_0Y)\ge x-y\). If \(x>1\) also use integrality
of \(h\). These bounds and \Eq{tilt:cut} prove \Eq{first:row}.
If we pivot on \(\ell b_0\) then \(x\ge1\), and for a second
reading the original first coordinate is exactly the variable
\(Y\) just bounded. This proves the claim in both cases.

Put
\[
          Q=\prod_{j>0}\xi_j^{n_j},\qquad
          S=v(\bar Q)=\sum_{j>0}n_j/q_j\le1/q_0 .
\]
On the new inputs require the first coordinate of \(BY\)
to lie in \((\ell,Q)\). The image of this condition in
\(\overline{\mathfrak A}/(\bar Q)\) has length at most
\(\min(1,z_+)/q_0\) by \Eq{first:row}. For these inputs,
\[
             \diag(1,\ell)BY\in
                    \ell\mathfrak A^2+Q\mathfrak A^2 .
\]
Right multiply every later row and its representative by
\(\diag(1,1/\ell)\). The first representatives stay integral.
Both wedge conditions lose exactly one required power of
\(\ell\), as needed after deleting the first slot and replacing
\(H_0\) by \(H_0-1\). In every later thickening the term in
\(Q\) vanishes. Hence the restricted later outputs are \(\ell\)
times outputs of the new system on a common integral input,
including the vanishing of all earlier readings. Their sum of
pivots is at least that of the new system plus \(S\).
On removing the restriction use \Eq{restrict}. A single
pivot \(x\) pays its cost. In the two-layer case \(y\ge0\)
gives \(x+y\ge2y\), and for \(y<0\) the cost is zero and we
lose at most \(\delta_0/q_0\). Finally
\(\min(j,H_0)-1=\min(j-1,H_0-1)\) for \(j>0\).
The later length conditions are exactly those needed for
induction. The term \(S\) restores the one deleted predecessor
for each later layer. This proves \Eq{2.10}.
\end{proof}

\subsection{Polynomial congruences from degrees}\slabel{2.7}
Use homogeneous integral polynomial rows \(P_j\) of degrees \(a_j\),
with some unit coefficient in each pair. The coefficients are
unramified here. Suppose there are centres \(\omega\) with
distinct reductions, zero, infinity or Teichm\"uller units,
with target lines at which the respective contacts have orders
at least \(E_{j,\omega}\). Thus the wedge with a primitive
representative of the target vanishes to this order. We require
the following compatibility. For \(i<j,\ q=q_j/q_i\), transporting
the coefficients of row \(i\) by the unramified Frobenius
\(\sigma_q\) takes the target at \(\omega\) to the target of
row \(j\) at \(\omega\), with the former centre transported to
\(\omega^q\). In other words the transported low row at
\(\omega^q\) and the high row at \(\omega\) have the same
target. No condition is needed for a minimum order of zero.

Assume nonnegative test parameters \(\lambda_\omega\), common to
the rows, give throughout each open active interval
\begin{equation}\eqn{2.11}
 \sum_\omega\min\{\lambda_\omega u/2,
                    E_{j,\omega}-\lambda_\omega u/2\}>a_j .
\end{equation}
One may check nonnegative margins at the endpoints and
a positive margin at the midpoint, by concavity. The
\(\lambda_\omega\) do not prescribe the actual flag weights.
Adding the test at \(u=q_jx\) and \(q\) times that at
\(u/q\), bounding one minimum by its first argument and the
other by its second in either order, gives
\begin{equation}\eqn{2.12}
      \sum_\omega\min(E_{j,\omega},q E_{i,\omega})>a_j+q a_i .
\end{equation}

\begin{lemma}\label{lem:gaussdegree}
In either standard affine chart, for Gauss valuation \(\nu_G\)
in the variable \(T\), one has
\begin{equation}
 \nu_G(P_j'\wedge P_j)\ge j,\qquad
 P_j(T)\wedge P_i^{\sigma_q}(T^q)\in\ell^{i+1}\OO[T]\quad(i<j).
                                                                    \eqn{gauss:high}
\end{equation}
At a specified integral centre \(\omega\) the latter divisibility
also holds with \(T^q\) replaced by
\(\omega^q+(T-\omega)^q\), together with divisibility by
\((T-\omega)^{\min(E_{j,\omega},qE_{i,\omega})}\).
\end{lemma}

\begin{proof}
We use induction on \(j\), starting with integrality for
the derivative bound at \(j=0\). For \(i<j\) take a coordinate of
\(P_i^{\sigma_q}\) of Gauss valuation zero and let \(f\)
be the quotient of the other coordinate by it. The induction
hypothesis gives \(\nu_G(f')\ge i\). Expand \(f(Y+h)\) in \(h\)
at \(Y=T^q\). The denominator has Gauss-unit constant term in
this expansion. By expanding \(f'\), the coefficient of
\(h^a\) for \(a>0\) has depth at least \(i-\vord(a)\).
Consequently substituting any \(h\) of Gauss depth at least one
changes the quotient by an element of depth at least \(i+1\).
The row itself is thus unchanged modulo \(\ell^{i+1}\) up to
a Gauss unit congruent to one modulo \(\ell\). This calculation
does not require the chosen denominator to be a unit at a centre.

Increase \(v\) from 1 to \(i+1\). Suppose the wedge with the
unmodified \(T^q\) is divisible by \(\ell^{v-1}\).
At any finite centre replace \(T^q\) by
\(\omega^q+(T-\omega)^q\). The change has Gauss depth at
least one, so the wedge is unchanged modulo \(\ell^v\) by
the preceding paragraph. The new wedge has the required
power of \(T-\omega\) by target compatibility. Work at infinity
in the reciprocal chart. After division by \(\ell^{v-1}\)
the reduction of the original homogeneous wedge therefore
has all these vanishing orders. Since the centres remain distinct,
\Eq{2.12} forces it to vanish. This proves the wedge assertion,
including the translated form, in which the power of the monic
local parameter and the power of \(\ell\) can both be divided out.

Take \(i=j-1\). Both rows are nonzero on reduction over the
rational function field and proportional there. Use the same
coordinate as a Gauss-unit denominator in both. The resulting
quotients agree modulo \(\ell^j\). Differentiation preserves
Gauss integrality of rational functions, and the derivative of
the composite low quotient gains a factor \(q\) in addition to
its \(j-1\) powers. This proves the derivative assertion and
closes the induction.
\end{proof}

\subsection{From the congruences to gains}\slabel{ordinary:gains}
Choose the integral chart at a root, translating by an
unramified centre if needed. Evaluate the row polynomials at
brackets of the chart variable \(T\) in that slot to obtain
integral first representatives. In this component constants
in the unramified field lift algebraically with the appropriate
Frobenius action. With compatible roots \([T]_i=[T]_j^q\).
Thus in the wedge of high and low representatives the latter
uses coefficients transported by \(\sigma_q\), and the argument
\(T^q\), or \(\omega^q+(T-\omega)^q\) in the translated chart.
The first assertion required in \Eq{2.9} follows from
\Eq{gauss:high}. For a second layer, the difference between the
actual row and the representative to first order is the derivative
times \(\partial T\) in this chart. At weight zero, if
\(\vord(\partial T)\ge-\delta\) with \(\delta\ge0\), the
second condition holds with \(\delta_j=\delta\).

At positive flag weight \(w\log\ell\), let the local parameter
at the centre have depth at least \(c\), with first-order
coefficient of depth at least \(c-\delta\).
Write \(E_j\) for the contact order at this centre. Use a
flag basis compatible across the component. After the two
shifts remove from each row a bracket scalar of ordinary depth
\[
                   f_j=\min(u_jw/2,E_jc-u_jw/2),\qquad u_j=q_jx.
\]
The remaining first representative is integral since the
second polynomial has the local parameter to power \(E_j\)
as a factor. The shifts cancel in the wedge and
\(f_j+qf_i\le c\min(E_j,qE_i)\). The translated divisibility in
Lemma~\ref{lem:gaussdegree} therefore preserves the power of
\(\ell\) after removing the two scalars. Indeed the local
parameter power supplies a bracket of at least their combined
base depth. For \(E_j>0\) the derivative wedge has both a
factor \(\ell^j\) and the local parameter to power \(E_j-1\).
After removal of two copies of the scalar this permits
\(\delta_j=(2f_j-E_jc+\delta)_+\). We require \(E_j>0\)
for this use of a double slot.

For the full count at odd unramified primes take \(H_0=b\).
Then \Eq{2.8} follows from \(2/(\ell-1)\le1\).
Adding back the removed scalars gives the following summand
of the lower bound, in ordinary units, to be divided by \(q_j\),
\begin{equation}
   n_j j+
   \begin{cases}
       f_j&n_j=1,\\
       \min(u_jw,2E_j c-u_jw,E_j c-\delta)&n_j=2 .
   \end{cases}                                                      \eqn{ordinary:full}
\end{equation}
For zero weight take \(c=w=0\) in this formula.
Alternatively use all first layers alone. The length condition
then follows at every prime from \(1/(\ell-1)\le1\).
Even the first power of \(\ell\) in the wedge suffices for
\(H_0=1\). At a double slot where \(f_j\) is the actual first
pivot in isolation, add the isolated second pivot as in \Sec{2.4}.
This gives the isolated totals plus the indicated first-layer
gain.

For a specified set of primes let the integrated extra gain be
\begin{equation}\eqn{2.13}
    G=\sum_{\ell}\log\ell\int_1^\ell
       \sum_{\mathfrak c}\sum_{j=0}^{b(\mathfrak c)}
                 \frac{\epsilon_j}{q_j}\,\frac{\dd x}{x^2} .
\end{equation}
The middle sum is over components. We use \(\epsilon_j=n_j j\)
for \Eq{ordinary:full}, \(\epsilon_j=j\) for all preceding
first layers, or \(\epsilon_j=[j>0]\) for one preceding layer.
The band endpoints and component rules suffice to compute \(G\).
The last case can also be computed by the union of intersections
of each high band with all lower bands on that component enlarged
by the corresponding frequency ratios. Count that union only once.
In the other two cases count overlaps with multiplicity. These
are gains in the pivot sum, leaving every scalar contact cost
in \Sec{2.2} in force.

\section{Polynomial rows for six auxiliary covers}\slabel{rows}

\subsection{Integral rows with prescribed contact}\slabel{row:family}
Here and in the height estimates a row denotes a pair of homogeneous
polynomials, usually written in one variable on the standard affine
chart. Let \(s\ge2,\ i\ge0,\ r>0\) be integers with \((s,r)=1\).
Use the primitive vector \((c_j)_{0\le j\le i}\) obtained by dividing
\[
 b_j=\binom ij\prod_{n=i-j+1}^i(sn-r)\prod_{n=j+1}^i(sn+r)
\]
by the positive gcd \(g\) of its entries. Write
\[
 \begin{aligned}
 P(T)&=\sum_{j=0}^i c_jT^j,& P^*(T)&=T^iP(1/T),\\
 R(Z)&=Z^rP(Z^s),& S(Z)&=P^*(Z^s),&
 a&=si+r,& E&=2i+1 .
 \end{aligned}
\]
The first and last coefficients are nonzero, and units at
\(\ell\mid s\). We also use \((s,r,i)=(6,-1,0)\), with
\((R,S)=(1,Z),\ a=1,\ E=1\).

\begin{lemma}\label{lem:row}
The row \((R,S)\) has no base point in characteristic zero.
At each \(\omega^s=1\) it has contact of order \(E\) with
\((\omega^r,1)\). For \(r>0\) it has contact of order \(r\)
with the respective coordinate lines at zero and infinity, and
\begin{equation}\eqn{Wronskian}
 R'S-RS'=r c_0 c_i Z^{r-1}(Z^s-1)^{2i}.
\end{equation}
\end{lemma}
\begin{proof}
The exceptional linear row is immediate. Put \(h_j=2sj+r-si\).
They are nonzero with distinct squares since \(s\nmid r\).
Multiplying out gives
\[
 h_j\prod_{m\ne j}(h_j^2-h_m^2)
  =(4s)^i(-1)^{i-j} j!(i-j)!\prod_{m=0}^i(r+s(j+m-i)).
\]
In the reciprocal sequence the ratio of entry \(j+1\) to entry
\(j\) is \((i-j)(s(i-j)-r)/((j+1)(s(j+1)+r))=b_{j+1}/b_j\).
Lagrange interpolation at \(h_j^2\), taking the leading
coefficient, therefore gives \(\sum c_j h_j^{2n+1}=0\) for
\(0\le n<i\), and a nonzero sum for \(n=i\). Since
\[
 e^{-at/2}(R(e^t)-S(e^t))=2\sum_j c_j\sinh(h_jt/2),
\]
the difference has order exactly \(E\) at one. Rotation gives
the other contacts. The left side of \Eq{Wronskian} thus contains
\((Z^s-1)^{2i}\), and contains \(Z^{r-1}\) at zero. Its leading
coefficient gives the identity by degree. If \(S(1)=0\), replacing
\(R\) by \(R-S\) shows that the order there would be at least
\(E\), a contradiction. Rotation, the end coefficients and
\Eq{Wronskian} exclude all other common zeros.
\end{proof}

\subsection{Translation at a ramified prime}\slabel{row:translation}
Put \(C_j=[X^j]P(1+X)\) and similarly \(C_j^*\) for \(P^*\).
Then
\begin{equation}\eqn{translate}
 g C_j=\binom ij\prod_{n=i-j+1}^i(sn-r)\,
                 s^{i-j}\frac{(2i-j)!}{i!},
\end{equation}
and \(g C_j^*\) is given by changing \(r\) to \(-r\).
Indeed, factor out the binomial and the product displayed in
\Eq{translate} from \(\sum_b\binom{j+b}j b_{j+b}\).
For \(L=i-j\), dividing the rest by \(s^L L!\) gives
\([X^L](1+X)^{L-r/s}(1+X)^{i+r/s}=\binom{L+i}L\).
Reversing the original coefficients interchanges the two products.
For \(\ell\mid s\), writing \(v(n)=\vord(n!)\), we get
\begin{equation}\eqn{translate:val}
 \vord C_j=\vord C_j^*
      =L\vord s+v(i+L)-v(i-L)-v(L).
\end{equation}
In particular this is at least \(L\vord s\), and for even \(s\)
at least \(2L\) at two, by integrality of
\(\binom{i+L}{2L}\) and \(\nu_2((2L)!/L!)=L\).
In the last case \(C_j-C_j^*\) gains one more power of two.

\subsection{The archimedean cost of a row}\slabel{row:cost}
When \(R,S\) have disjoint supports put
\[
      B_{s,r,i}=\frac12\log\left(
        \sum_{j=0}^a\frac{([Z^j]R)^2}{\binom aj}\right).
\]
Reversal gives the same number for \(S\). Applying
Cauchy--Schwarz on the two disjoint sets of exponents and adding
gives
\begin{equation}\eqn{row:norm}
 \log\|(R(z),S(z))\|_2
       \le B_{s,r,i}+\frac a2\log(1+|z|^2).
\end{equation}
Disjointness holds in our family by the two distinct residues
modulo \(s\). The same bound holds in the reciprocal chart with
the homogeneous factor removed.
For bands of rows with multiplicity \(n=1,2\), use throughout
\begin{equation}\eqn{row:data}
 A=\int na\,\dd\mu,\qquad M=\int n\,\dd\mu,\qquad
 B=\int[n=2]\,\dd\mu,\qquad P=\int n B_{s,r,i}\,\dd\mu.
\end{equation}
Integrals include addition over all bands, with the measure
and frequency convention of \Sec{2.2}. Thus \(B\) counts
second layers. Here \(P\) includes every copy of a row.

\section{Three uses of the height inequality}\slabel{height:goals}

We state the height bounds together. Two will be used for
Proposition~\ref{prop:exclude}. The third applies to either
member of a pair without a Cartan hypothesis. In each case a
small real depth calls for the Legendre cover. At larger real
depth the main positive term comes from the numerator, through
the simple point over zero on a quartic cover. The good
coefficient of the pole order in the first method and the
small cost of the numerator in the second have to be obtained
with their respective constant terms.

\subsection{For descent}\slabel{height:descent}
Suppose \(E\) is non-CM with image in the nonsplit normalizer
and retain \Eq{invariants} and \Eq{inertia-charges}.

\begin{proposition}\label{prop:descentheight}
For \(19\le p<211\) we have
\begin{equation}\eqn{finiteheight}
                    h\le C_*+u_* S
\end{equation}
with the constants in the first two numerical columns below.
The other columns specify the change of cover, the lower bound
used on nonzero pole orders and the half-width of the second
layer in the first cover.
\[
\begin{array}{c|rr|rrr}
 p&C_*&u_*&d_*&P_0&\eta\\\hline
 19&781&12.17&28&19&.26\\
 23\le p\le31&553&12&19&19&.26\\
 37\le p\le47&500&10.2&21&32&.23\\
 53\le p\le199&530&9.02&23&32&.23
\end{array}
\]
For \(p\ge211\), let \(\iota_\ell\) be one if the projective
inertia image is trivial and Frobenius is outside the Cartan,
and zero otherwise. Put \(h^\dagger=\log b+\max(22,h_\infty)\).
Then
\begin{equation}\eqn{largeheight}
 h^\dagger\le C_0+\log1728+U_*W_\circ
               -25\iota_2\log2-17.5\iota_3\log3,
 \qquad
 (C_0,U_*)=
 \begin{cases}
   (156.31,7.144)&b=1,\\
   (119,7.78)&b>1.
 \end{cases}
\end{equation}
\end{proposition}

The special terms here have a geometric origin. By \Sec{1.5}
the invariant \(j\) is integral at two and three. If
\(\iota_\ell=1\) at either of these places, the curve has a
local quadratic twist with good reduction. Indeed its inertia
image on the \(p\)-adic Tate module is finite and consists
modulo \(p\) of scalars of determinant one. The kernel of
reduction in \(\mathrm{GL}_2(\Z_p)\) is torsion free by binomial
expansion. Thus the same signs describe inertia on the Tate
module. They extend to the decomposition group by giving
a Frobenius lift value one. Its powers split the procyclic
quotient, and the signs are conjugation invariant. Apply
N\'eron--Ogg--Shafarevich after twisting. The coset is
unchanged, so the trace of good Frobenius vanishes modulo
\(p\), hence also over \(\Z\) by the Hasse bound. The reduction
is supersingular.

For a good equation at two, \(a_1\) is then even, since otherwise
there is a nonidentity geometric point of order two. Thus
\(4\mid b_2,\ 2\mid b_4,\ 16\mid c_4=b_2^2-24b_4\).
At three, on completing the square, the Hasse invariant is
the reduction of the quadratic coefficient \(b_2/4\).
Thus \(3\mid b_2\) and
\(27\mid c_6=-b_2^3+36b_2b_4-216b_6\).
The discriminant being a unit, this proves
\begin{equation}\eqn{sign:deep}
 \iota_2=1\ \Longrightarrow\ \nu_2 j\ge12,\qquad
 \iota_3=1\ \Longrightarrow\ \nu_3 t=0,\quad\nu_3(1-t)\ge3.
\end{equation}
We will first prove the bounds with discounts for the conditions
on the right. At other primes the only reduction to the inertia
sums will be by \Sec{inertia-cost}.

\subsection{For a general pair}\slabel{height:pair}
The following notation describes one inequality on each of
four real intervals. Use the letters \(\mathrm s,\mathrm b,
\mathrm u,\mathrm d\) respectively for
\[
             [0,7/2],\quad [7/2,69/2],\quad
             [69/2,200],\quad (200,\infty).
\]
At shared endpoints either choice is valid. The degrees of the
covers in this order are \(12,24,120,120\). For each, a triple
\(u_0,v_0,j_2\) and a function \(w\) with \(w(0)=0\) specify
the charges for \(\ell\ge5\),
\begin{equation}\eqn{charges:ordinary}
 \phi_\ell=u_0[\vord U=1]+v_0[\vord V=1]+j_2[\vord V=2]
                     +w((-\vord j)_+).
\end{equation}
The terms are mutually exclusive. In particular, \(j_2\) in
this notation is a coefficient. We give the charges at full
precision by integral formulas. We will have \(v_0\ge2j_2\ge0\)
and \(w(m)\) nonnegative and nonincreasing for positive integers
\(m\), zero for \(m\ge311\).

\begin{proposition}\label{prop:pairheight}
For a rational \(j\) one has
\begin{equation}\eqn{2.1}
 H\le C(d)+\sum_{\ell\ge5}\phi_\ell\log\ell
                     -\sum_{\ell=2,3,5}c_\ell\log\ell
\end{equation}
with the charges, discounts and affine upper bounds specified
in \Sec{height:tables}.
\end{proposition}

For ease of reference we describe the arguments of the
discounts. The following rows at a fixed prime are disjoint.
All unlisted discounts are zero.
\[
\begin{array}{cc|l}
 \ell& c_\ell&\text{condition}\\\hline
 2&s_2&\nu_2 j=0\\
  &p_2&m=-\nu_2j,\quad 0<m<993\\
  &l_2&-\nu_2j\ge993\\
  &a_2&\nu_2j=6\\
  &d_2&\nu_2j\ge12\\\hline
 3&s_3&\nu_3 j=0\\
  &p_3&m=-\nu_3j>0\\
  &r_3&\nu_3t=0,\quad 1\le\nu_3(1-t)<3\\
  &d_3&\nu_3t=0,\quad \nu_3(1-t)\ge3\\\hline
 5&s_5&\nu_5 V=0
\end{array}
\]
At five both
sums of \Eq{2.1} may occur. We explain below how much of a
local loss is already included in \(\phi_5\).

We prove the propositions in the next sections. In deriving
them we can assume \(H\ge80\) in the finite range, by
\Eq{invariants}. We can suppose \(H\ge110\) for the proof of
\Eq{2.1} provided we check the direct bound with all possible
discounts when \(H<110\). This check is included in
\Sec{height:tables}. Thus the use of rational arguments
\(j=0,1728\) in this proposition requires no separability of
the special fibres.

\section{The degree-twelve cover}\slabel{3}
In this section assume \(H\ge80,\ 0\le d\le d_*\).
For \Eq{finiteheight} take \(d_*,\eta,P_0\) from
Proposition~\ref{prop:descentheight}. For \Eq{largeheight}
and \Eq{2.1} take \(d_*=7/2,\ \eta=.12\) and respectively
\(P_0=211,311\). All the degree sums, masses and slopes
in this section refer to the Legendre cover. Its four poles
will produce the leading term in \(\log N\).

\subsection{Flags, polynomial rows and their costs}\slabel{3.1}
Write \(\lambda=z^2\). The Legendre formula gives
\[
 \begin{aligned}
 t&=\frac{4(z^4-z^2+1)^3}{27z^4(1-z^2)^2},\\
 4(z^4-z^2+1)^3-27z^4(1-z^2)^2
          &=(z^2+1)^2(2z^2-1)^2(z^2-2)^2.
 \end{aligned}
\]
We work on one of the twelve roots at a time. With the standard
Euclidean metric, take the four flags \([(\omega,1)]\)
at \(\omega=0,\infty,1,-1\), using \([(1,0)]\) at infinity.
Group the two axes as type \(a\) and the two remaining flags
as type \(b\). Use the following ramification indices, flag
heights and weight parameters, in that order.
\[
 (e_a,h_a,\lambda_a)=(4,0,1.018),\qquad
 (e_b,h_b,\lambda_b)=(2,\half\log2,.983).
\]

Use \(K_0=\Q\), with \(0\le i\le8\) and the row of
\Sec{row:family} for \(s=2,\ r=E_i=2i+1\), of degree
\(4i+1\). The band is \(|u-E_i|<1/2\), with order one,
increased to two on \(|u-1|<\eta\). The main row, the only
one with a second layer, is \((z,1)\).
After removing the finite contents as in \Sec{2.3},
\Eq{row:norm} bounds the right side of \Eq{2.2} by
\(Ah_2(z)+P+\Phi\), using \Eq{row:data}. For \(L=a,b\) put
\begin{equation}\eqn{3.1}
 \begin{aligned}
 I_L(m)={}&\int_{n=1}\min(\lambda_L u/2,E_i-\lambda_L u/2)\,d\mu\\
        &+\int_{n=2}\min(\lambda_Lu,2-\lambda_Lu,1-e_L/m)\,d\mu
                                                      -\lambda_Lh_L,\\
 K_L={}&I_L(P_0),\qquad K=2(K_a+K_b),\qquad D=K-A .
 \end{aligned}
\end{equation}

Use the flag at a centre of type \(L\) with weight \(w=\lambda_L c\)
when its local parameter has depth at least \(c\).
Suppose the main first-order coefficient of that parameter
has depth at least \(c-\delta\). By Lemma~\ref{lem:row} and
\Eq{2.4} the integral on the main and other rows, less the
flag cost, is at least
\[
             cK_L-B(\delta-ce_L/P_0)_+ .
\]
For \(c=m/e_L>0,\ \delta=1\), the bound \(c I_L(m)\)
retains the exact truncation. The two bounds apply also
when the appropriate chart is reciprocal.

In the last two applications we add the full gain \(G\)
of \Eq{2.13} at all odd primes, with \(\epsilon_j=n_j j\).
The four centres have distinct reductions and the test
\Eq{2.11} with all test parameters one becomes
\[
            4\min(u/2,E_i-u/2)>4i+1,\qquad |u-E_i|<1/2.
\]
The axes and signs give the required target compatibility.
Formula \Eq{ordinary:full} gives exactly the preceding bounds
with this gain added. In the finite range put \(G=0\).

\subsection{Finite places on the Legendre cover}\slabel{3.2}
We first estimate what remains after subtracting the flag costs.
We add the common quantity \(G\) only once, after these
local estimates have been made.

\smallskip\noindent
\emph{Primes \(\ell\ge5\).}
The distinct geometric centres above \(0,1,\infty\) remain distinct,
as one checks in the two factorizations of \Sec{3.1}. The indices
are \(3\) at the four zeros, \(2\) at the six centres over \(1\),
and \(4,4,2,2\) at the poles. Their excesses add to \(22\),
accounting for the entire ramification of the separable reduction.
Each centre lifts over an unramified extension. A base parameter of
depth \(m>0\) is locally an \(e\)-th power of the centre parameter
times a unit. Extract the unit root by Hensel's lemma to get tame
branches of depth \(m/e\). The remaining fibres are unramified.

At \(U\) and \(V\) take weight zero. By \Sec{2.4} we lose at most
\(B(1-m/2)_+\) and \(B(1-m/3)_+\), respectively. If \(\vord N=m>0\)
take \(c=m/e_L\) at each pole. The first-order valuation is at least
\(c-1\), so the average of the twelve lower bounds is at least
\[
 \frac{K m}{12}
 -\frac{2m}{12}\big(K_a-I_a(m)+K_b-I_b(m)\big)_+ .
\]

The subtraction vanishes for \(m\ge P_0\).
For both descent applications this holds by \Sec{1.5}.
For \Eq{2.1} the pole charge after multiplying by \(12/D\)
is therefore
\begin{equation}\eqn{3.2}
 w_{12}(m)=\frac{2m}{D}
         \big(K_a-I_a(m)+K_b-I_b(m)\big)_+
             \qquad(m>0).
\end{equation}
Only the double intervals need to be used in this difference.

\smallskip\noindent
\emph{Ramification at two and three.}
The transformations \(\lambda\mapsto1-\lambda\) and
\(\lambda\mapsto1/\lambda\) give six distinct parameters.
Indeed, the exceptional orbits in characteristic zero lie over
\(0,1728\) or a pole, all excluded here. A Galois element fixing
one of these parameters fixes its entire orbit. Consequently
the Galois group of their splitting field acts freely, and the
local degree divides six. Adjoining a square root gives \(z\). Thus the ramification index has
2-part at most four and 3-part at most three. The general bound in
\Sec{2.4} gives first-order valuation at least \(c-3\) at two and
\(c-2\) at three for an integral contact coordinate of depth at
least \(c\).

\smallskip\noindent
\emph{At two.}
In the finite range use zero weight and lose \(3B\)
per root, and allow no positive contribution. Otherwise
proceed as follows.
Write \(m=\nu_2 N\). If \(m=0\) take weight zero and lose \(3B\).
Otherwise \(\nu_2 j=6-m\) and
\[
                 j=256\frac{(1-\lambda+\lambda^2)^3}
                                   {\lambda^2(1-\lambda)^2}.
\]
Every \(\lambda\) must be near \(0,1\) or \(\infty\), since away
from them the valuation would be at least eight. The depth is
\((m+2)/2\), with two roots per centre by the transformations above.
After square rooting there are four roots at each axis of depth
\((m+2)/4\). For each of the other four the depths of \(z-1,z+1\)
sum to \((m+2)/2\), and the difference of the parameters has depth
one. For \(m>2\) the larger depth is \(m/2\), with two roots of
each sign. For \(m=1,2\) both depths equal \((m+2)/4\ge m/2\),
and we can assign two roots to each sign. Take only \(c=m/e_L\)
throughout. The average is bounded below by \(K m/12-3B\).
For \(\nu_2(j)\le-993\) we have \(m\ge3P_0\), so the
truncation in \Eq{3.1} removes the loss \(3B\).

For the general pair there is also the following improvement.
When \(\nu_2(j)=0\) we can reduce that loss to \(2B\). Here \(m=6\).
Take \(y\) of depth four among \(\lambda,1/\lambda,1-\lambda\),
which leaves the equation unchanged. Write \(f=1-y+y^2\).
The terms \(Dj,D(256)\) are integral. By \Eq{2.5} for the units
\(f,1-y\),
\[
        \left(3\,\frac{-y+2y^2}{f}-2+\frac{2y}{1-y}\right)Dy
                                                        \equiv0 .
\]
The coefficient has valuation one, giving \(\nu_2(Dy)\ge-1\).
At an axis \(y\) is the square of our integral coordinate whose
logarithmic derivative thus has valuation at least \(-2\).
Otherwise \(z=\sigma+s,\ \sigma=\pm1,\ \nu_2(s)=3\) and
\(y=-s(2\sigma+s)\). In \(Dy\) the coefficient
\(1+s/(2\sigma+s)\) of \(Ds\) is a unit. The term
\((2\sigma/(2\sigma+s))D(2\sigma)\) has valuation at least \(-1\)
and the error from \Eq{2.5} is integral. This gives
\(\nu_2(Ds)\ge-1\), proving the saving on every branch without
any unramifiedness assumption on the roots.

For \Eq{largeheight} we use a different bound, always on the
same slots. At two extract the quantity
\(\min(uw/2,E_i c-uw/2)\) per layer, taking \(w=c=0\)
at \(m=0\). The remainder has integral coordinates, and the
main first-order determinant after removing twice that quantity
has valuation at least \(-3\) by the ramification estimate.
Apply \Eq{2.6} in every component with the ordinary bounds
\((0,0,-3)\), divided by the respective multipliers. Call
the integral \(g\). We have
\[
       -.456091115481\le g\le-.456091115480 .
\]
The extraction less flag costs is \(c I_L(\infty)\ge c K_L\).
Thus the total is at least \(Km+12g\), including at \(m=0\).
If \(\iota_2=1\), \Eq{sign:deep} gives \(m=0,\ \nu_2 V\ge6\),
so the polynomial for the roots has content at least two in
2-adic valuation. This will lower the sum of heights.

\smallskip\noindent
\emph{At three.}
Write \(m=\nu_3 N\). Take weight zero when \(m\le3\).
For \(m>3\) the depths at the three \(\lambda\)-poles are
\((m-3)/2\), hence \((m-3)/e_L\) at the four \(z\)-poles.
This gives the common average bound \(K(m-3)_+/12-2B\).
If \(\nu_3(j)=0\), then \(m=3\), and \(\lambda,1-\lambda\)
and \(1-\lambda+\lambda^2\) are all units. The last is congruent
to \((1+\lambda)^2\bmod3\). The ordinary logarithmic derivative
of the rational function of \(\lambda\) for \(j\) reduces to
\(-2/\lambda+2/(1-\lambda)\), which can vanish only at
\(\lambda\equiv-1\). This was excluded. Hensel's lemma gives
unramified \(\lambda\) and \(z\), so the entire \(2B\) loss
disappears. The gain of \Eq{2.13} still applies.

For \Eq{finiteheight} use just the loss \(2B\).
For \Eq{largeheight} we have \(m\le3\) and can use the loss
\(11B/6\). We have just treated \(m=3\). When \(m\le2\),
\(\nu_3j\ge1\), forcing both \(\lambda,1-\lambda\)
to be units and \(\nu_3(1-\lambda+\lambda^2)\ge1/3\).
Then \((1+\lambda)^2=1-\lambda+\lambda^2+3\lambda\)
shows that \(z\) is at depth at least \(1/6\) from an
unramified square root of \(-1\). Apply the ramification
bound to the difference.

\subsection{Unstable roots and the mean height}\slabel{3.3}
Fix a root. Suppose first that the comparison on this root is
unstable. For the flag mass \(W_1\) on a single line, the product
formula applied to its wedge with \((z,1)\) gives
\[
          W_1\le L(h_2(z)+\half\log2),\qquad
          L=\max(\lambda_a,\lambda_b).
\]
Indeed this wedge is nonzero. In primitive finite coordinates its
depth is at least \(c\) at the selected places and nonnegative
elsewhere. At infinity use the product of the Euclidean norms.
A line carrying no flag has \(W_1=0\).
If stability fails, \(W<2W_1+M\) for one line. The desired sum
of the individual local lower bounds, apart from \(G\), is at
most \(\kappa W\) with
\(\kappa=\max(I_a(\infty)/\lambda_a,I_b(\infty)/\lambda_b)\), since the savings
at two and three at most cancel the first-order losses.

We have \(12h_2(z)\ge H-\log31\). On the unit Euclidean sphere the
homogenization of \(\lambda^2-\lambda+1\) has absolute value
at most one by the triangle inequality, the denominator form
is bounded by \(27\), and the third coordinate by \(31\).
At finite places use integrality. 
For the finite range we may instead take
\(\kappa=\max(K_a/\lambda_a,K_b/\lambda_b)\), since we
request only \(c K_L\) at the poles and use no weights at
two and three. In every application the checks are
\[
 A>2L\kappa,\qquad
 (A-2L\kappa)\frac{80-\log31}{12}
          +P+\Phi-G-\kappa(M+L\log2)>0 .
\]
Consequently the requested comparison holds also for an
unstable root. We can now sum it over all roots.

The polynomial \(4N(z^4-z^2+1)^3-27Vz^4(1-z^2)^2\) has
3-adic content at least \(\min(\nu_3 N,3)\). Let
\(a=|\lambda|,\ b'=|1-\lambda|\) for any one complex root.
Multiplicativity of finite Gauss norms gives
\begin{equation}\eqn{3.3}
 \begin{aligned}
 12\ov{h_2(z)}&\le\log N+R-\min(\nu_3 N,3)\log3,\\
 R&=\log4+2\log\frac{(1+a)(1+b')(a+b')}{a b'} .
 \end{aligned}
\end{equation}
In fact the leading coefficient contributes \(\log(4N)\).
The two square roots give a sum \(\log(1+|\lambda|)\) at infinity,
and taking the product over the six transforms gives the square
of the displayed fraction.

Permuting and rescaling the three side lengths \(1,a,b'\) by
these transforms, we may take \(a\le1\le b'\le1+a\).
For fixed \(a\) the fraction is nondecreasing in \(b'\) and at
most \(2/a+5+2a\). If \(a\ge.07\) then \(R<8.47\).
For \(a<.07\), use \(d\ge\log|t|\) and
\(|1-\lambda+\lambda^2|\ge b'-a^2\) to obtain
\[
 R-d\le\log27+2\log((1+a)(1+b')(a+b'))-3\log(b'-a^2).
\]
The right side is nonincreasing in \(b'\). Multiplying its
derivative by \(b'\), the two positive terms total at most
\(2(1+a)/(2+a)+2(1+a)/(1+2a)\le3\), and the negative term is
at most \(-3\). Substitute \(b'=1\), then \(a=.07\), to get
\(R-d<4.97\). Since \(8.47=4.97+7/2\), \(K=A+D\),
and \(d_*\ge7/2\), both cases imply
\begin{equation}\eqn{3.4}
                  A R+Dd\le4.97A+d_* K .
\end{equation}

\subsection{Summing at small real depth}\slabel{3.4}
If \(\iota_2=1\) in \Eq{largeheight}, subtract another
\(2\log2\) on the right of \Eq{3.3} for content.
In the following formulas set
\[
                R_*=4.97A+Kd_*+12(P+\Phi-G).
\]
The coefficient of \(\log N\) is \(K\) on summing the lower
bounds and \(A\) on summing the upper bounds. The possible
loss at three of \(K\min(\nu_3N,3)\) is reduced by the
corresponding content, leaving at most \(3D\). The
losses at \(U,V\), summed over the twelve roots, have
coefficients \(6B,8B,4B\) in the order of \Eq{charges:ordinary}.
Adding \(Dd\) and applying \Eq{3.4} gives the following.

\smallskip\noindent
\emph{Finite range.}
Using \(\nu_2N\le6\) we get
\[
 h\le\log1728+3\log3+
 \frac{R_*+6K\log2+12B(3\log2+2\log3)}D+\frac{6B}D S .
\]
Outward bounds, with the intercept including \(\log1728\), are
\[
\begin{array}{c|rrr}
 p&D\text{ lower}&6B/D\text{ upper}&\text{intercept upper}\\\hline
 19&.285667&11.714&680.976\\
 23\text{--}31&.285667&11.714&550.093\\
 37\text{--}47&.323390&9.012&498.805\\
 53\text{--}199&.323390&9.012&524.285
\end{array}
\]
This proves \Eq{finiteheight} in the specified depth ranges.

\smallskip\noindent
\emph{Descent for \(p\ge211\).}
Here \(\nu_2 N\) is fully accounted for. By \Eq{inertia-charges},
\begin{equation}\eqn{leg:large}
 H\le c_{12}+\frac{6B}D W_\circ-\frac{2A}D\iota_2\log2,
 \qquad
 c_{12}=3\log3+\frac{R_*+12(-g\log2+11B\log3/6)}D .
\end{equation}
In this formula \(c_{12}<184.526,\ 6B/D<7.117,\ 2A/D>25\).
We will account for the real floor and the discount at three
in \Sec{height:transfer}.

\smallskip\noindent
\emph{A general pair.}
We obtain \Eq{2.1} with the pole charge \Eq{3.2} and
\begin{equation}\eqn{3.5}
 \begin{aligned}
 C&=3\log3+\frac{R_*+12B(3\log2+2\log3)}{D},\\
 (u_0,v_0,j_2)&=\frac BD(6,8,4),\qquad
 (s_2,l_2,s_3)=\frac{12B}D(1,3,2).
 \end{aligned}
\end{equation}
All other discounts are zero. We round the bounds together in
\Sec{height:tables}.

\section{The quartic map and its five power covers}\slabel{4}
For large real depth we use one map with two choices of
coefficient lattice. At the smaller levels the determinant
of the lattice has a nonzero valuation at one prime. This
reduces the flag height, but it also affects the first-order
coefficients at that prime.

\subsection{The cover, the metric and the rows}\slabel{4.1}
For \(k\in\{6,7,11,17,30\}\) use the cover of degree \(4k\)
\begin{equation}\eqn{4.1}
 \begin{aligned}
 a&=z^k,\qquad G_0(a)=27a^2-18a-1,\\
 1-t&=\frac{G_0(a)^2}{64a},\qquad
 t=\frac{(9a-1)^3(1-a)}{64a}.
 \end{aligned}
\end{equation}
This is the quartic of Pineda Montoya
\cite[\S3.1, p.~10, and (3.3)]{Covers}, with \(f(U)=1-t\)
and \(a=U^6\) in the notation there. We use only the map.
As with the Legendre cover, all local estimates will be made
on individual roots before we take averages. Above zero we have \(k\)
simple and \(k\) triple points, above one \(2k\) double points,
and at the two poles indices \(k,3k\). In fact
\(t'=-(9a-1)^2G_0(a)/(64a^2)\). At every \(\ell\ge5\) the quartic
has the same ramification description, with distinct centres over
an unramified field. The discriminant of \(G_0\) is \(432\) and
\(G_0(0),G_0(1),G_0(1/9)\) are units there. The power map calls for
additional analysis at primes dividing \(k\).

Here \(a\) is the coordinate on the quartic, unrelated to
the numerator of \(j\). Set \(\zeta=\zeta_k\), a primitive
\(k\)-th root of unity. For \(k=6\) take \(K_0=\Q(\zeta)\)
and \(Q=I_2\). Otherwise take
\[
 K_0=\Q(\zeta)^+,\qquad
 Q=\begin{pmatrix}1&\zeta\\\chi&\chi\zeta^{-1}\end{pmatrix},
 \qquad
 \chi=\begin{cases}
    -1&k\text{ prime},\\
     1&k=30.
 \end{cases}
\]
Write \(b_0=[K_0:\Q]\). Keep the standard finite lattice and
give the row space at each infinite embedding the norm
\[
          \|x\|_\iota=|\det\iota Q|^{1/2}\|x(\iota Q)^{-1}\|_2 .
\]
It has Gram determinant one. Conjugating the entries of \(Q\)
in the real-subfield case interchanges its rows and multiplies
both by \(\chi\). Thus the metric does not depend on the lift of
the embedding and is compatible with conjugation.

Use the \(k\) flags \(\alpha_\omega=[(\omega,1)Q]\) with
\(\omega^k=1\). They are distinct. In the real-subfield case
the line is fixed by complex conjugation since
\((\omega^{-1},1)\) with coordinates interchanged is proportional
to \((\omega,1)\). For \(k=6\) add the two axes, of height zero.
Put
\[
  L_k=\begin{cases}(\log k)/(k-1)& k\text{ prime},\\
                          0& k=6,30.\end{cases}
\]
For \(k=30\), \(\det Q\) is a unit since \(\Phi_{15}(1)=1\).
For prime \(k\), the determinant has valuation \(\tau=1/(k-1)\)
at \(k\) and zero at other primes. The two entries of each flag
row then have common depth \(\tau\) at \(k\). Indeed both vanish
modulo \(\zeta-1\) and multiplication by the adjugate bounds
the common depth by that of the determinant. By the product
formula the archimedean determinant term contributes \(L_k/2\).
Thus
\begin{equation}\eqn{quartic:flag}
             \mathfrak h(\alpha_\omega)=h_*=
                 \tfrac12(\log2-L_k).
\end{equation}

Write \(\sigma_r\) for the restriction of
\(\zeta\mapsto\zeta^r\), \(Q_r\) for its indicated action on
\(Q\). For \(i,r\) as below use at \(\sigma_r\) the row
\[
                   (R(z),S(z))Q_r ,
\]
with \((s,r,i)=(k,r,i)\) in \Sec{row:family}. Write \(E_i=2i+1\).
Lemma~\ref{lem:row} gives order \(E_i\) at \(\omega\)
with target \(\sigma_r\alpha_\omega\). For \(k=6\) use
\(r_+\) for the order at each axis, allowing zero on
\((i,r)=(0,-1)\). The row height in \Eq{2.2} uses
\(g^{-1}Q_r\) for \(g|_{K_0}=\sigma_r\). This is \(Q\) up
to a signed permutation of its rows. Consequently in the
metric we use the ordinary Euclidean norm of the polynomial
pair at the conjugate root, plus the determinant term \(L_k/2\)
in logarithmic units per layer after averaging the embeddings.
The flags themselves are fixed for the entire frequency integral
at a place.

\subsection{Bands and congruence gains}\slabel{quartic:bands}
Intervals below are open and pieces of zero length are omitted.
The order is one, increased to two on the indicated inner
intervals. Endpoints do not affect the integrals.

\smallskip\noindent
\emph{Prime \(k\), for \Eq{finiteheight}.}
In the order of the rows of Proposition~\ref{prop:descentheight}
use the following data. Each list gives the last \(i\) for
each embedding \(1\le r\le b_0=(k-1)/2\) in order, starting at
\(i=0\).
\[
\begin{array}{c|rrl}
 p& k&\epsilon&\text{last indices}\\\hline
 19&7&.030&189,111,47\\
 23\text{--}31&7&.060&45,45,45\\
 37\text{--}47&11&.085&21,15,9,5,2\\
 53\text{--}199&17&.140&57,44,32,23,15,8,4,1
\end{array}
\]
Use \(2i+2r/k<u<2i+2-2r/k\).
The second layers are only for \((i,r)=(0,1)\), within
\(\epsilon\) of \(2/3\) or \(4/3\).

\smallskip\noindent
\emph{Composite \(k\), for \Eq{largeheight} and \Eq{2.1}.}
The same bands are used in both propositions. For \(k=6\),
take \(0\le i\le32\). At even \(i\) use \(r=3i-1,3i+1\),
at odd \(i\) use \(r=3i+2,3i+4\). Take the intersection of
\[
       3|u-E_i|+(1-\theta)|3u/2-r|+\theta r<3
\]
for \(\theta=0\) and, when \(i>0\), also for \(\theta=.017\).
The second layers are centred at \(2r/3\), of half-width
\(.105\) for \((i,r)=(0,1)\) and \(.07\) for
\(1\le i\le3,\ |2r-3E_i|=1\). Use no other second layers.
For \(k=30\) use the band formula for prime \(k\), with
\[
 \begin{array}{c|rrrr}
     r&1&7&11&13\\\hline
     \text{last }i&780&322&144&52
 \end{array}
\]
starting at \(i=0\). Increase the order for \(r=1,\ i\le8\)
within the specified half-width of \(2i+2/3\) or \(2i+4/3\),
using \(.079\) at \(i=0\) and \(.055\) for \(1\le i\le8\).

The bands are disjoint at each embedding. All double intervals
are internal and use \(r>0\). These assertions may also be
checked by solving the linear inequalities above for each
listed \(i,r\) and sorting endpoints. We set
\(J=\int ni\,\dd\mu\), in addition to \(A,M,B\) in
\Eq{row:data}, using degree \(ki+|r|\).

For the gain \(G\) of \Eq{2.13}, at prime \(k\) use every
\(\ell\ne k\), including two, and take one predecessor for
each noninitial first layer. At \(k=6,30\) take all
\(\ell\nmid k\) and count all predecessors on every layer.
At all these primes the centres have distinct reductions, and
the determinant of \(Q_r\) is a unit. The flag conjugation
formula gives compatibility in \Sec{2.7}. More explicitly,
on one component the embeddings at a higher and a lower
frequency satisfy \(\sigma_j=\sigma_q\sigma_i\) on \(K_0\),
where \(q\) is the frequency ratio. The low target at
\(\omega\) transported by \(\sigma_q\) is therefore
\(\sigma_j\alpha_\omega\). This also treats the possible
interchange of the two rows of \(Q\). The test \Eq{2.11} reads
\[
 k\min(u/2,E_i-u/2)+[k=6]\,2\min(3u/4,r_+-3u/4)>ki+|r|.
\]
For \(k\ne6\) this is precisely the band condition.
For \(k=6\) it follows from the untilted condition, also
for \(r=-1\) by direct substitution. When using only the
first layers, the sole row of order two is \((z,1)Q_1\).
In the primitive chart its isolated first pivot is zero at
zero weight. For a positive weight the depth with the flag
is the actual contact depth by the unit determinant. Thus
\Sec{ordinary:gains} applies in both conventions.

\subsection{The ordinary places}\slabel{4.2}
Write \(P_0=211\) for \Eq{largeheight} and \(P_0=311\)
for \Eq{2.1}. For all five choices of \(k\) put
\begin{equation}\eqn{4.2}
 \begin{aligned}
 \mathcal V(x)={}&
  \int_{n=1}\min(u/2,E_i-u/2)\,\dd\mu\\
 &+\int_{n=2}\min(u,2E_i-u,E_i-x)\,\dd\mu-b_0h_*,\\
 K_m^\circ={}&\mathcal V(1/m),\qquad
 K^\circ=K_3^\circ,\qquad K_m=kK_m^\circ,\quad K=K_3 .
 \end{aligned}
\end{equation}
Allow \(m=\infty\), with \(1/m=0\). For \(k=6\) and
\(\lambda=3/2\) put
\begin{equation}\eqn{4.3}
 \begin{aligned}
 \mathcal N_e(m)={}&
   \int_{n=1}\min(\lambda u/2,r_+-\lambda u/2)\,\dd\mu\\
  &+\int_{n=2}\min(\lambda u,2r-\lambda u,r-e/m)\,\dd\mu,\\
 F_e={}&\mathcal N_e(P_0),\qquad F=F_6+F_{18}.
 \end{aligned}
\end{equation}
Otherwise \(F=0\). Throughout put \(D=K+F-A\). In all
cases \(D>0,\ K>K_2>K_1>0\) and at \(k=6\) both \(F_e>0\)
for \(e=6,18\), as checked below. Relative to the target
\begin{equation}\eqn{4.4}
               \frac{K\vord V+F\vord N}{4k}
\end{equation}
per root we keep the following accounts, always net of flag
costs. The predecessor gain is included only once, by using
\(\Phi-G\) on the right. First take \(\ell\ge5,\ \ell\nmid k\).
All contacts are tame, as in \Sec{3.2}.

If \(\vord V=m>0\), the simple branch over zero has
depth \(m\) at each of the \(k\) centres. Use weight \(w=m\).
The first-order coefficient has depth at least \(m-1\),
so \Eq{ordinary:full} or the first-layer version gives
at least \(mK_m^\circ\). We use only \(mK^\circ\)
for \(m\ge3\). On the remaining \(3k\) roots take zero
weight and lose at most \(B(1-m/3)_+\) per root. If
\(\vord U=m>0\), take zero weight on all roots and lose
at most \(B(1-m/2)_+\) per root. Thus summing over all roots
and dividing by \(D\) gives the coefficients
\begin{equation}\eqn{4.5}
       u'=\frac{2kB}D,\qquad v'=u'+\frac{K-K_1}D,\qquad
       j'=u'/2+\frac{2(K-K_2)}D
\end{equation}
at orders \(1\) in \(U\) and \(1,2\) in \(V\), respectively.

At a pole with \(\vord N=m>0\) the two depths in integral
axis charts are \(c=m/e,\ e=k,3k\), with multiplicities
\(k,3k\). For \(k=6\) take weight \(\lambda c\), giving at
least \(c\mathcal N_e(m)\), again by \Eq{ordinary:full}.
We keep only \(cF_e\) if \(m\ge P_0\). For other \(k\)
take zero weight and lose \(B(1-c)_+\) at most. The resulting
charge after summing and dividing by \(D\) is
\begin{equation}\eqn{4.6}
 w_{4k}(m)=
 \begin{cases}
  \dfrac mD\big(F-\mathcal N_6(m)-\mathcal N_{18}(m)\big)_+& k=6,\\
  \dfrac{u'}2\big((1-m/k)_++3(1-m/(3k))_+\big)& k\ne6.
 \end{cases}
\end{equation}
For any other ordinary fibre Hensel lifting gives no loss.
For \Eq{largeheight} all pole charges vanish by \Sec{1.5}.

\subsection{The archimedean cost of the quartic covers}\slabel{4.6}
We need a lower bound on each height to deal with instability,
and an upper bound on their average to apply the spectral height
theorem. For each root \(4k h_0(z)\ge H-\log2008\), since the sum of
absolute coefficients of \(G_0(a)^2\) is
\(729+972+270+36+1=2008\) and that of \(64a-G_0(a)^2\) is \(2000\).
Use \(2000\) only for the latter polynomial. Let \(r_0=\e^{-d}\),
so \(\e^d-1\le|t|\le\e^d\). For \(d\ge7/2\),
\(2000r_0<64(1-r_0)\). Rouch\'e's theorem on the unit circle
in \Eq{4.1}, with \(64ta\) dominant, gives one root inside and
three outside. With \(T_0=r_0/(64(1-r_0))\) iterate four times (five for prime \(k\))
starting from \(x=y=1\),
\[
 x\longleftarrow T_0(1+9x)^3(1+x),\qquad
 y\longleftarrow\big(T_0(9+y)^3(1+y)\big)^{1/3}.
\]
These bound \(|a|\) inside and \(|1/a|\) outside, by direct
substitution. Define \(|R|_{\rm abs}(v)=\sum_j|[Z^j]R|v^j\)
and use
\[
 \begin{aligned}
 P_*(v)&=\int\frac n2\log\big(|R|_{\rm abs}(v^{1/k})^2+
                                     |S|_{\rm abs}(v^{1/k})^2\big)d\mu,\\
 C_b&=(P_*(x)+3P_*(y))/4 .
 \end{aligned}
\]
Inverting the coordinate only interchanges the terms. The bound
for each root is nonnegative since at least one constant term is
a nonzero integer. When we average over all roots at each embedding,
they occur up to permutation, giving \(C_b\) for the average
archimedean excess apart from the degree and determinant terms.

Bound the Mahler measure of \(NG_0(a)^2-64Ua\) by the Euclidean
norm of its coefficient vector, by Jensen's inequality and
Parseval on the unit circle. At finite places use Gauss norm
multiplicativity and content at least \(\min(6,\nu_2 N)\) at two.
Using \(|U|\le\e^H,\ N=\e^{H-d}\) gives
\begin{equation}\eqn{4.7}
 \begin{aligned}
 H_c&=\half\log\big((729^2+972^2+270^2+1)r_0^2+(64+36r_0)^2\big),\\
 4k\ov{h_0(z)}&\le H+H_c-\min(6,\nu_2 N)\log2,\qquad
 \log|V|\ge H+\log(1-r_0).
 \end{aligned}
\end{equation}
The three functions \(H_c,C_b,-\log(1-r_0)\) are nonincreasing
and convex in \(d\). Both \(r_0,T_0\) are log convex, and positive
linear combinations, products and positive powers preserve log
convexity. Taking the logarithm gives convexity. This allows us
to evaluate only endpoints and use chords on continuous intervals.

For prime \(k\) we use a variant of \Eq{4.7}. Evaluate
\(r_0,x,y\) at \(d_*\), which gives upper bounds for all
\(d\ge d_*\). We have \(9x<1,\ y<1\). The finite height
sum is at most
\(\log(729N)-(-\nu_2t)_+\log2\), by the leading term and
the content, since \(\nu_2 N\le6\) here. The four \(a\)'s
have product \(1/729\), so the archimedean part is
\(-\log(729|a_s|)\) for the inner root \(a_s\).
By \Eq{4.1} and \(|t|\le\e^d\) we get
\begin{equation}\eqn{4.8}
 4k\ov{h_0(z)}\le H+L-(-\nu_2t)_+\log2,\qquad
 L=\log64-3\log(1-9x)-\log(1-x).
\end{equation}
The determinant term \(ML_k/2\) in the row heights is
additional in this case. The dyadic content in \Eq{4.7}
or \Eq{4.8} will be included exactly once in the local costs.

\section{The finite-level height estimate}\slabel{finite:quartic}
We finish the proof of \Eq{finiteheight}. Assume \(H\ge80,\ d\ge d_*\),
and take prime \(k\) from \Sec{quartic:bands}.
At \(2,3,k\) the invariant \(j\) is integral by \Sec{1.5}.
We measure the costs \(X_\ell\) below relative to \Eq{4.4}
\emph{summed} over the \(4k\) roots, before division by \(D\)
and before multiplication by \(\log\ell\). At \(k\) the
corresponding costs of \Eq{4.5} have already been allowed.
We use \(K_m^\circ=\mathcal V(1/m)\), \(K_m=kK_m^\circ\)
as in \Eq{4.2}. Put \(T=\Phi-G\).

\subsection{A short pole at the smallest level}\slabel{height:shortpole}
For \(p\ge23\), we have \(p\ge3k\) in each applicable row,
so \Eq{4.6} vanishes at every pole. For \(p=19,\ k=7\)
the only possible exception is an order of \(19\), by
divisibility by \(p\). The charge there is \(u'/7\). The sum of
\(\log\ell\) over these places is at most \(\log b/19\le H/19\).
It therefore suffices to add \(Dr_* H\) to the right of the
summed comparison, where
\[
                          r_*=[p=19]u'/133.
\]

\subsection{Two and three}\slabel{finite:two}
At \(\ell=2,3\) the local degree on the quartic is at most four.
Adjoining the roots of unity is unramified, and the \(k\)-th
root only adds tame ramification. Thus the \(\ell\)-parts of
the ramification indices divide four and three respectively.
By \Sec{2.4} we may allow logarithmic losses of three and two,
respectively. Write \(m=\vord t\). At a root with contact
\(c>0\) with a root of unity we may take \(w=c\). The main
row has actual first pivot \(\min(uw/2,c-uw/2)\) in isolation.
A first-order loss \(b'\) in the logarithmic derivative of
the parameter gives, after subtracting the flag cost, at least
\(c\mathcal V(b'/c)\) in addition to the common-input gain.
At zero weight an absolute loss \(b'\ge0\) costs at most \(b'B\).

At two, \(m\ge-6\). Transfer the content term in \Eq{4.8}
to this place. If \(m=-6\), dividing the defining equation by
\(2^6\) gives, up to a unit, \(a^4+a+1\) in the residue field.
The roots are unramified units and the cost is \(-6A\).
For \(m>-6\) all four \(a\)'s are units reducing to one and
\[
                   3\nu_2(9a-1)+\nu_2(a-1)=m+6.
\]
When \(-5\le m\le5\), the depths \(\nu_2(a-1)\) are all
\(R=(m+6)/4\). For \(m\ge6\) write \(a=1+8u\).
Then \(u(1+9u)^3=-2^{-6}t(1+8u)\). At \(m=6\)
the four \(u\)'s are units, and for \(m>6\) one has depth
\(m-6\) and three are near \(-1/9\). The four depths for
\(a-1\) are therefore \(m-3,3,3,3\). Taking \(k\)-th
roots preserves each depth as a contact with a root of unity.
For \(R\ge3\), \(R(K^\circ-\mathcal V(3/R))\) is nonincreasing.
Indeed the difference comes only from double intervals, with
integrand for \(a_0=\min(u,2-u)\) given by
\[
  \max\{R(\min(a_0,2/3)-a_0),\ 3+R(\min(a_0,2/3)-1)\}.
\]
Both slopes are nonpositive. Since the four depths sum to \(m+6\),
the value at \(m=6\) suffices beyond this point. We may take
\begin{equation}\eqn{small:X2}
 X_2=\max\left\{-6A,\ \max_{-5\le m\le6}
 \{K m_+-4kR\mathcal V(3/R)-A(-m)_+\}\right\},
 \quad R=(m+6)/4.
\end{equation}
At three, for \(m\le0\) use only zero weights. For \(m>0\)
the simple branch \(a=1\) lifts over \(\Q_3\), with
\(\nu_3(a-1)=m\). Its roots have contact \(m\) and are
unramified, so give at least \(m K_m^\circ\) each. On the
other three branches use zero weights. We obtain
\begin{equation}\eqn{small:X3}
           X_3=\max\{8kB,\ 6kB+\max_{1\le m\le3}m(K-K_m)\}.
\end{equation}

\subsection{The prime dividing the conductor of the flags}\slabel{finite:conductor}
Here \(\ell=k,\ \tau=1/(k-1)\), so \(1/e_\ell=2\tau\).
Work with isolated slots. In \Eq{two:general}, for integral
coordinates \(A',B'\) and first pivot \(f\), the isolated sum is
\begin{equation}\eqn{small:det}
    \min\{2f,\ \nu_k(A'\partial B'-B'\partial A')+1-2\tau\}.
\end{equation}
The different correction comes from the absolute bracket
calculation of \Sec{2.4}. The different in \(\Phi\) is retained
as well.

All four \(a\)'s are units. At zero weight use the unimodular
change of the two columns giving
\[
 A'=R-S,\qquad B'=(\zeta^r-1)R-(\zeta^{-r}-1)S .
\]
Their depths are at least zero and \(\tau\). Put \(b'=0\)
on an unramified branch of the quartic. At a double or triple
point of ramification index \(e'\) with base contact \(m'\)
put \(b'=(1-m'/e')_+\). Then \(\nu_k(\partial a)\ge-b'\),
and \(\nu_k(\partial z)\ge-1-b'\) from \(kDz\equiv Da\).
Only the main row has a second layer. In that row
\(\partial A',\partial B'\) have depths at least
\(-1-b',\tau-1-b'\), by the tame bound for \(\zeta^{\pm1}-1\)
and the product and sum rules. By \Eq{small:det} the two layers
together give at least \(-\tau-b'\). Use integrality for the
other rows. The common lower bound per root is \(Z=-\tau B\)
with an additional loss \(b'B\), the latter already paid by
\Eq{4.5}.

If \(m=\nu_k t>0\), the simple branch \(a\) near one lies in
\(\Q_k\), with \(\nu_k(a-1)=m\).
For \(m=1\) take zero weight as above. Now \(P(a),P^*(a)\)
have depth at least \(i\) by \Eq{translate:val}, adding \(J\)
to \(Z\). For \(m\ge2\) we can write
\[
 z=\omega(1+k^{m-1}v),\qquad \omega^k=1,\quad v\in\Z_k^\times .
\]
Indeed \(((1+k^{m-1}X)^k-a)/k^m\) is integral with simple
linear reduction. Use weight \(w=c=m-1\). A primitive flag
representative is obtained by dividing the row by a coordinate
of depth \(\tau\), and the resulting coordinates belong to
the real subfield. The decomposition
\[
 (R,S)Q_r=S(\omega^r,1)Q_r+
                  (R-\omega^r S)(1,0)Q_r
\]
has summands of depths at least \(i+\tau\) and \(E_i c\).
Since \(E_i c\ge i+\tau\), the two columns in the flag basis
have depths at least \(i+\tau,E_i c\). In the main row both
coordinates are in a tame extension and have depths at least
\(\tau,c\). The determinant term in \Eq{small:det} is thus
at least \(c-\tau\).
Subtract \(c\min(u/2,E_i-u/2)\) for each layer. The remainder
is bounded below by \(-\tau\) for a double slot and by
\(\min(i+\tau,c(E_i-u)_+)\) for a single slot. Thus, net of
flag cost, the contribution is at least
\begin{equation}\eqn{small:Y}
 cK_\infty^\circ+Y_{\min(c,2)},\qquad
 Y_b=Z+\int_{n=1}\min\{i+\tau,b(E_i-u)_+\}\,\dd\mu .
\end{equation}
In \Eq{4.5} the simple-branch losses \(m(K^\circ-K_m^\circ)\)
were already allowed for \(m=1,2\). For \(m\ge3\),
\(mK^\circ-(m-1)K_\infty^\circ\le3K^\circ-2K_\infty^\circ\).
Thus the remaining cost at \(k\) is bounded by
\begin{equation}\eqn{small:Xk}
 \begin{aligned}
 X_k=k\max\{&-4Z,\ K_1^\circ-4Z-J,\\
             &2K_2^\circ-K_\infty^\circ-Y_1-3Z,\
               3K^\circ-2K_\infty^\circ-Y_2-3Z\}.
 \end{aligned}
\end{equation}

\subsection{Instability and summation}\slabel{finite:sum}
Each single flag has mass at most \(h_0(z)+\log2\) by
the product formula for \(z-\omega\). We only use the actual
contact depth and \(z\ne\omega\). In the unstable case
\(W<2(h_0(z)+\log2)+M/b_0\). The sum requested on one root,
apart from \(G\), is at most \(K_\infty^\circ W+t_*\log k\),
where \(t_*=\max(0,Z+J,Y_1,Y_2)\). The content in \Eq{4.8}
enters only at summation. In each row the interval checks give
\[
 \begin{aligned}
 A&>2K_\infty^\circ,\\
 (A-2K_\infty^\circ)\frac{80-\log2008}{4k}+T
    -K_\infty^\circ(2\log2+M/b_0)
    -(t_*-M\tau/2)\log k&>26 .
 \end{aligned}
\]
Use the single-root lower bound of \Sec{4.6}. Thus the desired
bounds, with \(G\) restored, fit within
\(Ah_0(z)+ML_k/2+\Phi\) for an unstable root, even before adding
the nonnegative archimedean excess. For stable roots use \Eq{2.2}.

With \(r_0=\e^{-d_*}\), and \(L,x,y,C_b\) from \Sec{4.6},
summing and using \Eq{4.8} gives
\begin{equation}\eqn{small:sum}
 \begin{aligned}
 D(1-r_*) H\le{}&
      AL+4k(C_b+T)-K\log(1-r_0)+2kML_k\\
 &+\sum_{\ell=2,3,k}X_\ell\log\ell
           +D(u'S_U+v'S_{V,1}+j'S_{V,2}).
 \end{aligned}
\end{equation}
The second line uses the costs of \Eq{4.5} also at \(k\).
We have \(r_*<.083795\). Divide by \(D(1-r_*)\) and add
\(\log1728\) to pass to \(h\). The coefficient of \(S\)
can be taken to be \(\max(u',3v'/4,3j'/2)/(1-r_*)\).
Upper bounds are
\[
\begin{array}{c|rrrrr}
 p&u'&v'&j'&\text{coefficient of }S&\text{constant}\\\hline
19&11.144732&14.816056&7.342650&12.16402&780.063\\
23\text{--}31&11.784595&15.616651&7.664111&11.78460&435.331\\
37\text{--}47&10.129518&13.384741&6.510446&10.12952&469.080\\
53\text{--}199&8.818660&11.570038&5.502756&8.81866&528.906
\end{array}
\]
These bounds use the unrounded inputs before final rounding.
Together with \Sec{3.4} they prove \Eq{finiteheight}.
For comparison, replacing the flag height in \Eq{quartic:flag}
by \(\half\log2\), with the same rows, would give \(D<0\)
in all four cases. The term from the flag lattice is essential
to this argument.

\section{The local calculation in degrees 24 and 120}\slabel{wild}
We now take \(k=6,30\), for which the determinant of \(Q\)
is a unit. The two applications differ in the cutoff defining
\(F_e\), and in the possible poles at small primes.
We compute a signed upper bound \(b_\ell\) on the average
loss per root relative to \Eq{4.4}, net of the charges already
allowed in \Eq{4.5} and \Eq{4.6}. A negative loss is a gain. We also
include the 2-adic content of \Eq{4.7} here. In this section
\(a=z^k\), \(m=\vord t,\ h=\vord(1-t)\), and \(\ell\mid k\).

\subsection{Two-column integrals}\slabel{wild:columns}
Put \(\tau=1/e_\ell\), equal to one at two and to
\(1/(\ell-1)\) at the other primes here. Write
\(\mathcal P_\ell(a_i,b_i,d_i)\) for the following operation.
For each slot use the indicated bounds in ordinary units,
divide all three by its frequency multiplier, apply \Eq{2.6}
on each component and integrate as in \Sec{2.5}. For single
slots omit the third entry. When the bounds depend on \(u\)
we use the chords on the specified subdivisions. Indices in
this notation may refer to the band index \(i\), since each
slot has its own band. Write \(V_\ell\) for the corresponding
integral with first layers only and both bounds zero.
Use the functions
\begin{equation}\eqn{wild:Z}
 \begin{aligned}
 Z_\ell(d)&=-\max\{\mathcal P_\ell(0,0,-\max(d,\tau)),\
                                            V_\ell-Bd_+\},\\
 Z_\ell(d,c)&=-\mathcal P_\ell(0,c,\min(c-\tau,-d)),\\
 Z_\ell^0(d,c)&=-\mathcal P_\ell(0,b_i,\min(b_i-\tau,-d)),
                                     \qquad b_i=c[i=0].
 \end{aligned}
\end{equation}
The second alternative in \(Z_\ell(d)\) is used only in the
original integral chart at zero weight with no row content
removed. If the chart parameter has relative first-order
valuation at least \(-d\), both polynomial coordinates have
first-order valuations at least \(-d_+\). On reading all
first values, the integral representatives give integral
quotients by the kernel generator for the vanishing linear
combination. Hence every second value on the remaining integral
input still has valuation at least \(-d_+\) in ordinary units.
This gives \(V_\ell-Bd_+\), without subtracting a lower
bound on the first pivot. The function \(Z_\ell(d)\) is
nondecreasing and \(B\)-Lipschitz. Each allocation has at
most one such loss per double slot, and both extremum operations
preserve the bound.

\smallskip\noindent
\emph{Coordinates and determinants.}
Use an integral basis with the primitive flag as first row.
For \(k=30\) this is a basis over the local real subfield.
For computing depths we may adjoin the roots of unity, an
unramified extension relative to this field. At a root of
unity \(\omega\), put \(Z=z/\omega,\ \delta=Z-1\). Up to a
unit the second column at \(\sigma_r\) is \(R(Z)-S(Z)\)
by rotation, and the first is an integral combination of \(R,S\).
This argument computes the coordinates for the conjugates of
one flag basis on the common input. It does not require a
different column operation for each slot.

Use integral coefficients in the relative field or its
unramified extensions. Their algebraic lifts are integral on
each component. Their relative first-order valuations are
at least zero for units and at least the valuation minus \(\tau\)
in general, by uniformizer decomposition and \Sec{2.4}.
If the two polynomial columns have respective termwise depth
bounds \(a_i,b_i\), the error in computing the first-order
determinant by formal differentiation has depth at least
\(a_i+b_i-\tau\). Indeed the first-order terms of the
parameter combine by the product rule, the coefficients
lose at most \(\tau\) and the change from the sum of brackets
to a bracket has depth at least the minimum term depth.
The determinant-one shifts leave the determinant unchanged,
and removing a bracket scalar of depth \(f\) per layer
subtracts \(f,f,2f\) from the three bounds. For the derivative
term, \Eq{Wronskian} gives the lower bound
\begin{equation}\eqn{wild:derivative}
        (|r|-1)\vord Z+2i\,\vord(Z^k-1)
                   +\vord(\partial_{\rm rel} Z).
\end{equation}
For the translated chart use \(\partial_{\rm rel}\delta\) in
the last summand. At the axes use the integral chart, exchanging
coordinates in the reciprocal chart. We only need this formula
on double slots, hence with \(r>0\).

\subsection{Integral Taylor coefficients at the odd primes}\slabel{wild:taylor}
For \(\ell\) odd, at a centre with \(\vord\delta=c\ge1\),
write \(E=2i+1\) and take
\begin{equation}\eqn{wild:coeffs}
 \begin{aligned}
 H(X)&=R(1+X)-S(1+X)=\sum_{n=E}^{ki+|r|} h_n X^n,\\
 A_i^0&=\min_{0\le j\le i}
              \{2j+\min(\vord C_j,\vord C_j^*)\},\\
 B_i^0&=E\tau+\min_{0\le j\le\min(ki+|r|-E,\vord h_E)}
                                    \{\vord h_{E+j}+j\}.
 \end{aligned}
\end{equation}
Here \(C_j,C_j^*\) are as in \Eq{translate}. The notation
allows dependence on \(r\). In the exceptional linear row
take \(P=P^*=1\). The first column has termwise depth at
least \(A_i^0\), since every term of \((1+\delta)^k-1\)
has depth at least two. The second has termwise depth at
least \(B_i^0+E(c-\tau)\). Indeed \(h_E\ne0\) by
Lemma~\ref{lem:row} and for \(j>\vord h_E\) integrality
alone makes the term worse for the minimum than \(j=0\).
This is a finite integer calculation.

For clarity we give a short recurrence that avoids constructing
the entire polynomial \(H\). For \(r>0\) the consecutive
coefficient ratio in Lemma~\ref{lem:row} and its reversal give
\[
 \big[\Theta(\Theta-r)-Z^k(\Theta-ki)(\Theta-ki-r)\big](R-S)=0,
 \qquad\Theta=Z\,\dd/\dd Z .
\]
Both terms \(R,S\) satisfy this equation separately. With
\(Z=1+X\), the left side becomes
\[
 (Z^2-Z^{k+2})H''+
       ((1-r)Z+(2ki+r-1)Z^{k+1})H'-ki(ki+r)Z^k H.
\]
In the coefficient of \(X^{n-1}\), the coefficient of \(h_n\)
is \(-kn(n-E)\) and all other indices are smaller. Start with
\[
                  E h_E P(1)=r c_0c_i k^{2i}
\]
by \Eq{Wronskian}, or just use the defining binomial sum.
Thus only exact integer quotients, with the preceding \(k+1\)
coefficients, are needed. For \(r=-1\), \(H=-X\).
In \texttt{large/taylor.py} this check runs over all \(44\)
and \(1302\) rows respectively, comparing the resulting
column bounds with those used by the minimization. The largest
values of \(\vord h_E\) in degree \(120\) are 390 and 586 at
three and five. Retaining just \(h_E\) in the minimum without
checking subsequent coefficients would fail on some rows.

\subsection{Positive weights and axis weights}\slabel{wild:positive}
At two, for \(c>1\) take \(A_i^0=2i,\ B_i^0=2i+1\).
In the \(\delta=2T\) chart the expansion of \(Z^k-1\)
has all coefficients divisible by four. Thus \Eq{translate:val}
gives depth \(2i\) for the first column. For the second use
\[
     (Z^r-1)P(Z^k)+(P-P^*)(Z^k)
\]
when \(r>0\). The first summand gains a power of two from
\(Z^r-1\), and the second by equality of the valuations
in \Eq{translate:val}. The first \(E\) coefficients vanish
by contact. This gives \(B_i^0+E(c-1)\), also immediate
for the exceptional linear row.

At any of these primes let \(w=c-\tau>0\). Assume
\(\vord(\partial_{\rm rel}\delta)\ge w-\epsilon\).
Since \(\vord(Z^k-1)=1+c\), we can extract
\(f=\min(uw/2,Ew-uw/2)\) per layer, and, with
\(\theta=(u-E)w\), use
\begin{equation}\eqn{wild:Y}
 \begin{aligned}
 a_i&=A_i^0+\theta_+,\qquad b_i=B_i^0+(-\theta)_+,\\
 d_i&=\min\{a_i+b_i-\tau,\ 2i(1+\tau)+|\theta|-\epsilon\},\\
 Y_\ell(w,\epsilon)&=\mathcal P_\ell(a_i,b_i,d_i),
                       \qquad Y_\ell(w)=Y_\ell(w,0).
 \end{aligned}
\end{equation}
This follows by subtracting \(2f=Ew-|\theta|\)
in \Eq{wild:derivative}. The extracted part after flag
costs is at least \(wK^\circ\).
Cut further at \(u=E\) in each slot and use \Eq{integral:chord}.
With \(\epsilon=0\) all three bounds are nondecreasing in \(w\).
The same is true of the integral of the chords on this fixed
subdivision.

For \(k=6\), at an axis with depth \(c>0\) let \(w=\lambda c\)
and suppose the logarithmic loss is \(d\ge\tau\).
Extract \(\min(\lambda uc/2,r_+c-\lambda uc/2)\) per layer.
With \(\theta=(\lambda u-r)c\) the remaining bounds are
\(\theta_+,(-\theta)_+,|\theta|-d\).
Indeed at \(r>0\) the unshifted depths are at least \(0,rc\)
and the determinant depth at least \(rc-d\). When \(r=-1\),
the unshifted depths are \(c,0\), giving \(\theta,0\)
after extraction, on just one layer. Put
\begin{equation}\eqn{wild:X}
 X_\ell(c,d)=-\mathcal P_\ell(\theta_+,(-\theta)_+,|\theta|-d)
\end{equation}
with cuts at \(\lambda u=r\). This function is nonincreasing
in \(c\). We can request \(cF_e-X_\ell(c,d)\) since the
extracted part is at least \(cF_e\). In using a lower bound
for \(c\) inside \(X_\ell\) we keep the actual depth in
\(cF_e\).

\section{Roots and costs at the primes dividing the exponent}\slabel{wild:roots}
We retain the conventions of \Sec{wild}. In the computations
of first-order valuations \(D\) before an argument denotes a
logarithmic derivative, as in \Sec{2.4}. All estimates use the
same weights for the spectral and stability comparisons.

\subsection{Dyadic roots and first-order coefficients}\slabel{4.3}
Write \(m=\nu_2 t,\ h=\nu_2(1-t)\). If \(y=a\) or \(1/a\) is
an integral coordinate with \(\nu_2(Dy)\ge-L_0\), passage to
\(z\) or \(1/z\) costs at most \(L_0+1\) in the logarithmic
derivative since \(\nu_2 k=1\) and \(K_0\) is unramified here.
At weight zero we can subtract the depth of the coordinate and
take the positive part for the first-order loss.

\smallskip\noindent
\emph{The polar branches, \(m\le-6\).}
For \(m<-6\) put \(n=-6-m\). The Newton polygon of
\(G_0(a)^2-64(1-t)a\) has one root of depth \(n\) and three of
depth \(-n/3\). On rescaling the two sides the equations for the
nonzero residues are linear and separable cubic, respectively,
so all these roots are tame. Use \(L_0=1\). If \(m=-6\) the
reduction is \(a^4+a+1\) and the roots are unramified units, so
take \(L_0=0\).

\smallskip\noindent
\emph{The range \(-6<m<6\).}
Every \(a\) is a unit reducing to one.
Set \(\epsilon=a-1,\ y=8+9\epsilon\). By
\(t=-\epsilon y^3/(64a)\) we have
\[
                    \nu_2(\epsilon)=\nu_2(y)=R=(6+m)/4<3 .
\]
Take a nearest \(k\)-th root of unity \(\omega\) and write
\(Z=z/\omega=1+\delta\). The two roots of unity in that residue
class are negatives of one another, with mutual depth one.
Their two depths at \(z\) sum to \(R\). The larger one is
\[
                      c=\nu_2\delta=\max(R/2,R-1).
\]
In a tie choose one flag throughout. For both \(k\) we have
\(\nu_2\binom{k}{j}+jc\ge R\) for \(1\le j\le k\), using
\(1+c\ge R\) for \(j=1\) and \(2c\ge R\) otherwise.

First suppose \(m\ne0\). The sums for \(y,a\) have no cancellation
at their least depth. Using \Eq{2.5} gives
\[
       \frac{G_0(a)}{ay}D\epsilon
       \equiv Dt+D(64)-3\left(\frac8y D(8)+
                                   \frac{9\epsilon}y D(9)\right).
\]
The coefficient on the left has valuation \(3+h/2-R\) and the
right side valuation at least \(E=\min(-[m\text{ odd}],2-R)\).
Thus \(\nu_2(\epsilon D\epsilon)\ge2R+E-3-h/2\).
Apply \Eq{2.5} to
\(\epsilon=\sum_{j\ge1}\binom{k}{j}\delta^j\). The logarithmic
derivatives of rational coefficients have valuation at least \(-1\),
giving
\[
        \nu_2(k\delta Z^{k-1}D\delta)
                       \ge\min(2R+E-3-h/2,R-1).
\]
Use \(ZDZ\equiv\delta D\delta\), and take the better of this bound
and the one from \(\nu_2(Da)\ge\min(0,2R-4-h/2)\).

For \(m=0\) we have \(h\ge1\), which can be arbitrarily large.
Introduce
\[
     u=(3a-1)/2,\qquad v=G_0(a)/8,\qquad
        3u^2-1=2v,\qquad v^2=a(1-t).
\]
Here \(u\) is a unit and \(\nu_2v=h/2\). Put \(b=\nu_2(Du)\).
For \(b\ge-1\) we have \(Da\) integral. Otherwise
\(a=(2u+1)/3\) gives \(\nu_2(Da)\ge1+b\), and the equation
for \(v^2\) gives \(\nu_2(Dv)\ge\min(b,-2)\). By \Eq{2.5}
on \(3u^2-1=2v\),
\[
                1+b\ge\min(0,1+h/2+\min(b,-2)).
\]
If \(b<-2\) the right side is strictly larger than \(1+b\).
We deduce \(b\ge-2\), then \(b\ge-3/2\) by substitution, and
\(\nu_2(Da)\ge-1/2\). This completes the following bounds on
the loss \(d_m\) of the first-order coefficient of \(Z\) or \(\delta\).
\[
 \begin{array}{c|rrrrrrrrrrr}
 m&-5&-4&-3&-2&-1&0&1&2&3&4&5\\ \hline
 d_m&2&3/2&2&1&2&3/2&3/2&0&1/2&0&0
 \end{array}
\]

\smallskip\noindent
\emph{The range \(m\ge6\).}
Put \(a=1+8u\). Then
\[
                u(1+9u)^3+2^{-6}t(1+8u)=0 .
\]
For \(m=6\) the reduced roots avoid one and the derivative
is \((1+u)^2\), so all are unramified units. For \(m>6\) one
root has depth \(m-6\). The other three are units with
\(\nu_2(1+9u)=(m-6)/3\). Rescaling gives a separable cubic at
its nonzero residues, hence all roots are tame. The integral
polynomial \(((1+4S)^k-1)/8\) reduces to \(S\) at two. Equating
it to \(u\) gives a solution in the same field with
\(\nu_2 S=\nu_2 u\). All the \(z\)'s thus have the form
\(\omega(1+4S)\) with contact \(c=2+\nu_2 S\) and first-order
valuation at least \(c-1\). One \(a\) gives \(c=m-4\) and the
other three \(c=2\), including at \(m=6\).

\subsection{The roots at three}\slabel{4.4}
Write \(m=\nu_3 t,\ h=\nu_3(1-t),\ b=1/a,\ H_0=b^2+18b-27\).
Then
\[
                          H_0^2=64b^3(1-t).
\]
The coefficient valuations of this quartic, in ascending order,
are \(6,5,3,\nu_3(36-64(1-t)),0\). The relative different has
valuation \(1/2\) in both tables. After taking \(k\)-th roots,
the net increase in the logarithmic loss for \(a\) or \(b\)
is \(1/2\). We give the losses before taking roots.

\smallskip\noindent
\emph{Poles.}
For \(m=-n<0\) one root has \(\nu_3(a)=n\), on a linear side,
and lies in \(\Q_3\). The other three have \(\nu_3 b=2+n/3\).
Put \(b=9\beta,\ J_0=3\beta^2+6\beta-1\). Thus
\(J_0^2=64\beta^3(1-t)\) with \(J_0\) a unit. Apply \Eq{2.5}
in the sum for \(J_0\), then eliminate \(DJ_0\). The coefficient
of \(D\beta\) is
\[
              2\beta(6\beta+6)/J_0-3=3(\beta-1)^2/J_0 .
\]
It has depth one, and the right side has valuation at least \(-1\).
The logarithmic losses are at most \(1,2\) on the inner and outer
roots. If \(3\mid n\), \(Da\) on the inner root and \(D(1-t)\)
are integral. The terms in \(D(3),D(6)\) have factors
\(3\beta^2,6\beta\), so the right side is integral as well.
We can use losses \(0,1\), in particular for \(\nu_3j=0\), i.e.,
\(n=3\).

\smallskip\noindent
\emph{Unit fibres.}
For \(m=h=0\) one root is a local rational unit and the other three
have \(\nu_3 b=2\). Their \(\beta\)'s are units, with
\(\beta\not\equiv1\) since otherwise \(t\) would vanish on
reduction. The preceding elimination gives losses at most \(0,2\).

For \(m=0,\ h=1\), the four values of \(r=\nu_3 b\) are one
\(1\) and three \(5/3\). For \(h\ge2\) they all equal \(3/2\).
Put \(s=\nu_3 H_0=(h+3r)/2\). In using \Eq{2.5} retain the
error valuation \(\min(2r,3)-s\). After eliminating \(DH_0\) the
coefficient of \(Db\) is \((b-9)^2/H_0\), of valuation \(2r-s\).
Now \(D(27)\) is integral, whereas \(D(18),D(1-t)\) have
valuations at least \(-1\). Hence
\[
 \nu_3(Db)\ge
      \min\{0,\min(\min(2r,3)-s,1+r-s,-1)-(2r-s)\}.
\]
For \(h=1\) this gives \(-1,-4/3\) on the two types.
For \(h=2\) it gives \(-3/4\), and for \(h\ge3\) it gives
\(-1/2\).

\smallskip\noindent
\emph{Zeros.}
For \(m>0\) one \(a\) is a local rational unit with
\(\nu_3(a-1)=m\). The remaining three have \(\nu_3 b=2\).
For \(b=9\beta\),
\[
                   t=\frac{(1-\beta)^3(9\beta-1)}{64\beta^3}.
\]
Thus \(\epsilon=\beta-1\) has valuation \(m/3\). The coefficient
of \(D\epsilon\) is \(3/\beta+9\epsilon/(9\beta-1)\), of depth one.
Equation \Eq{2.5} gives \(\nu_3(D\epsilon)\ge-2\), so
\(\nu_3(Db)\ge\min(-1,m/3-2)\).

\subsection{The simple branches at three and five}\slabel{4.5}
Suppose \(\ell=3,5,\ \ell\mid k\), and \(m=\vord(t)>0\).
The unique root near \(a=1\) lies in \(\Q_\ell\) with
\(\vord(a-1)=m\). For \(m=1\), the nearest root of unity has
depth \(1/\ell\) at \(z\). Indeed the \(\ell\) roots in the same
residue class have mutual depth \(1/(\ell-1)\). If even one
contact attained this value the sum would exceed one.
Since \(Da\) is integral, the relative first-order loss is at
most \(1/(\ell-1)\). For \(m\ge2\) subtract one on both sides
of \((1+\ell^{m-1}S)^k=a\) and divide by \(\ell^m\).
The reduction is linear of nonzero slope. We get a unit \(S\)
over \(\Q_\ell\) and the other roots by multiplying by \(\omega\).
The contact is \(c=m-1\), with relative first-order valuation
at least \(c-1/(\ell-1)\) for the contact coordinate. For \(k=30\)
the change of coordinates involving \(\omega,Q\) requires at most
an unramified extension relative to \(K_0\). The observation at the
end of \Sec{2.4} allows us to verify depths there while still
evaluating in the original relative ring and flag basis.

\subsection{Costs at two}\slabel{wild:two}
Put \(T_2=6(F-A)/(4k)\). The estimates below include
the 2-adic content term. We distinguish rows of an upper
bound on the loss per root to extract the discounts. For
\(m=-6\) use \(T_2+Z_2(1)\). At a pole
\(n=-\nu_2 j>0\), thus \(m=-6-n\), use
\begin{equation}\eqn{wild:dyadicpole}
 T_2+
 \begin{cases}
 (X_2(1/6,2)+3X_2(1/18,2))/4&k=6,\\
 Z_2(2)&k=30.
 \end{cases}
\end{equation}
In degree 24 the two actual weighted axis contributions before
the \(X_2\) losses average to \(n F/24\). In degree 120 the
weight is zero. For \(n\ge993\) use instead \(T_2-V_2\).
For \(k=30\) even the lesser depth \(n/90\) is at least two,
so we can read all first layers and lose nothing on the second.
For \(k=6\), at an axis of index \(e=6,18\) the depth is
\(c=n/e\), and \(ce/P_0\ge2\). In an integral chart the two
end coefficients are units at two, so for \(r>0\) the isolated
first pivot is exactly the extracted quantity in \Sec{wild:positive}.
By \Eq{wild:derivative} the isolated two-layer sum is at
least \(\min(\lambda uc,2rc-\lambda uc,rc-2)\).
Read the first layers on the common input with zero residual
bounds, then use the isolated second pivot. This gives \(V_2\)
in addition to the average axis terms. These polar rows
are needed only for \Eq{2.1}.

For \(-5\le m\le5\) retain \(R,c,d_m\) of \Sec{4.3} and
write \(s=\min(2,R)\). At \(k=6\) use zero weight and extract
\(is\) from each layer by \Eq{translate:val}. The second
column after extraction has termwise depth at least
\(b_i=E_i c-is\ge c\) by the contact factor. By
\Eq{wild:derivative}, we can use the loss
\begin{equation}\eqn{wild:2six}
  \frac{Km_++(F-A)(-m)_+}{24}-Js-
    \mathcal P_2\big(0,b_i,\min(b_i-1,2i(R-s)-d_m)\big).
\end{equation}
At \(k=30,\ -5\le m\le2\), use \(s=R\), so \(c=R/2\le1\).
After extraction the second column has depth at least \(c\)
termwise. Indeed in the expansion in \(Z^k-1\) the difference
of the translated coefficients gains one power of two, and the
factor \(Z^r-1\) has depth at least \(c\) termwise. Thus use
\begin{equation}\eqn{wild:2thirty}
                  \frac{K m_+-A(-m)_+}{120}-JR+Z_2(d_m,c).
\end{equation}
For \(3\le m\le5\) in both degrees take \(w=R-2,\ \epsilon=w+d_m\).
Since \(m/4-w=1/2\) the loss is at most
\[
                        K^\circ/2-Y_2(w,\epsilon).
\]
At \(k=6\) take the better of this bound and \Eq{wild:2six}.
When \(m\ge6\) use \(w=c-1\ge1\). The average of these
weights is \((m-2)/4\), and the loss is at most
\(K^\circ/2-Y_2(1)\).

Let \(b_2\) bound the largest of the applicable losses.
At \(\nu_2 j=0\) the relevant row is \(m=-6\), at
\(\nu_2 j=6\) it is \(m=0\) and at \(\nu_2 j\ge12\)
it is the last row. We retain these three distinctions,
as well as the two polar rows in the application to a pair.

\subsection{Simple zeros and the cost at three}\slabel{wild:three}
We first give the simple-zero calculation also used at five.
For \(m=1\) in \Sec{4.5} take zero weight. In the coordinate
\(\delta\), all terms of \(Z^k-1\) have depth at least one,
so by \Eq{translate:val} we can extract \(i\) per layer.
For \(i=0\) retain depth \(1/\ell\) in the second column.
The determinant bound after extraction is at least \(-\tau\)
by \Eq{wild:derivative}. Relative to \(K^\circ\) the resulting
loss is
\[
                       K^\circ-J+Z_\ell^0(\tau,1/\ell).
\]
For \(m\ge2\), \Sec{4.5} permits weight \(w=m-1-\tau\)
and \(\epsilon=0\). The loss relative to \(mK^\circ\)
is at most \((1+\tau)K^\circ-Y_\ell(w)\).
We can replace \(w\) inside \(Y_\ell\) by any known positive
lower bound.

Now take \(\ell=3\). For \(k=6\), each axis root is given
weight \(\lambda c\) at its actual depth \(c\). For \(m=-n<0\)
the depths are \(n/6,(n+6)/18\), respectively, giving
\[
 \frac14\left(\frac n6 F_6+
          3\frac{n+6}{18} F_{18}\right)=\frac{nF}{24}+\frac{F_{18}}4 .
\]
If \(m\ge0\), the sum of the depths of \(b=1/a\) on the
outer branches is six before taking sixth roots. In particular
for \(m=0<h\) \emph{all four} are outer branches. This gives
the same extra \(F_{18}/4\). For \(k=30\) there is no axis
weight. The ordinary first-order loss for an integral
coordinate is bounded by the logarithmic loss less its
depth, truncated below at zero.

The table gives the two averages, with \(F_{18}/4\) still
to be subtracted in degree 24. Use \(Z=Z_3,\ X=X_3,\ Y=Y_3\),
\(q=1/30,\ L_1=K^\circ-J+Z_3^0(1/2,1/3)\) and
\(L_2=3K^\circ/2-Y(1/2)\). The entries follow by applying
\Sec{4.4} to the integral chart of each root, including the
net logarithmic loss \(1/2\) in taking roots.
\begin{equation}\eqn{wild:table3}
\begin{array}{c|cc}
 &k=6& k=30\\\hline
 m<0&
 \frac14(X(1/6,3/2)+3X(7/18,5/2))&
 \frac14(Z(3/2-q)+3Z(5/2-7q/3))\\
 m=h=0&
 \frac14(Z(1/2)+3X(1/3,5/2))&
 \frac14(Z(1/2)+3Z(5/2-2q))\\
 h=1&
 \frac14(X(1/6,3/2)+3X(5/18,11/6))&
 \frac14(Z(3/2-q)+3Z(11/6-1/18))\\
 h=2&X(1/4,5/4)&Z(5/4-1/20)\\
 h\ge3&X(1/4,1)&Z(1-1/20)\\
 m=1&\frac14(L_1+3X(1/3,13/6))&
       \frac14(L_1+3Z(13/6-2q))\\
 m\ge2&\frac14(L_2+3X(1/3,11/6))&
       \frac14(L_2+3Z(11/6-2q))
\end{array}
\end{equation}
The first row used \(n\ge1\) only for the remaining cost
functions. At \(\nu_3j=0\), \(n=3\), so by the improvement
in \Sec{4.4} we may replace the first row, for the two
columns respectively, by
\begin{equation}\eqn{wild:3unit}
       \tfrac14(X(1/2,1/2)+3X(1/2,3/2)),\qquad
       \tfrac14(Z(2/5)+3Z(7/5)).
\end{equation}
For descent use the maximum in \Eq{wild:table3}, and for a
pair also compare \Eq{wild:3unit}. Subtract the common
\(F_{18}/4\) at \(k=6\) to obtain \(b_3\). For \(r_3\) use
the largest row at \(h\ge1\), and for \(d_3\) the row at
\(h\ge3\).

\subsection{Five in degree 120}\slabel{wild:five}
For \(k=6\) five has already been treated and \(b_5=0\).
Let \(k=30,\ \tau=1/4,\ b_*=Z_5(\tau)\). An unramified unit
on the quartic has integral first-order coefficient. On a
branch at tame depth \(v\) from an unramified unit centre
the loss is at most \((1-v)_+\). Taking thirtieth roots adds
one to the logarithmic loss and passage to the relative ring
recovers \(3/4\). Thus by the Lipschitz bound in \Eq{wild:Z}
the cost is at most \(b_*+B(1-v)_+\). For the double branches
take \(v=\nu_5 U/2\), and for the triple branch \(v=\nu_5 V/3\)
when the respective orders are positive. The parts proportional
to \(B\) are covered by \Eq{4.5}. At a pole of order \(n>0\)
the tame quartic roots have logarithmic loss at most one.
The integral chart at depth \(c=n/30,n/90\) has cost at
most \(b_*+B(1-c)_+\), the excess now covered by \Eq{4.6}.

For the simple branch at \(m=1,2\), \Eq{4.5} has allowed
\(m(K^\circ-K_m^\circ)\) per root. Use the calculation of
\Sec{wild:three}, with weight at least \(3/4\) at \(m=2\)
and \(7/4\) at \(m\ge3\). The following four entries cover
\(m\le0,\ m=1,\ m=2,\ m\ge3\), respectively,
\begin{equation}\eqn{wild:5}
\begin{aligned}
 b_5=\max\{&b_*,\ \tfrac14(K_1^\circ-J+Z_5^0(1/4,1/5)+3b_*),\\
           &\tfrac14(5K^\circ/4-2(K^\circ-K_2^\circ)-Y_5(3/4)+3b_*),\\
           &\tfrac14(5K^\circ/4-Y_5(7/4)+3b_*)\}.
\end{aligned}
\end{equation}
When \(\nu_5 V=0\) the first entry suffices, including at a
pole. This proves the claimed separation of the ordinary
charges at five from the discount \(s_5\).

\section{Summation and the height bounds}\slabel{5}

\subsection{Checking instability for the two composite powers}\slabel{5.1}
Write \(\lambda_0=3/2,1\) for \(k=6,30\), respectively.
Use \(\kappa=K^\circ\), increased for \(k=6\) to the
maximum of this and \(\mathcal N_0(\infty)/\lambda_0\).
The product formula for \(z-\omega\), or the coordinate at
an axis, bounds the weight on any one flag by
\(\lambda_0(h_0(z)+\log2)\). Indeed the weight parameter
is at most \(\lambda_0\) times the actual depth, and the
wedge of \((z,1)Q\) with the flag is nonzero. If stability
fails then
\[
                   W<2\lambda_0(h_0(z)+\log2)+M/b_0 .
\]

Here is a bound on the amount requested from one root,
before averaging. Define
\[
 L_\ell'=\int_1^\ell\sum_{\mathfrak c}
             \sum_{i<j\text{ on }\mathfrak c}
                        n_i n_j T_{ij}\,\frac{\dd x}{x^2},
 \qquad
 \mathcal C=\sum_{\ell\mid k}
       \max\{(1+[\ell=2])J+L_\ell',\ \max Y_\ell\}\log\ell .
\]
The last maximum uses only the fixed values of \(Y_\ell\)
requested in \Sec{wild:roots}. At zero weight or an axis after
extraction, at least one residual column bound at each slot is
zero. Assign all layers of that slot to such a column in
\Eq{2.6}. The resulting value is at most the corresponding
sum in \(L_\ell'\), also for a first-layer estimate, or after
taking the prescribed chords. Content extracted on rows at
zero weight adds at most \(2J\) at two and \(J\) at the other
primes. For the positive weights at roots of unity we request
just \(wK^\circ\) and a fixed \(Y_\ell\). At ordinary primes
we have truncated the positive terms to \(wK^\circ\) and
\(cF_e\) at most. Thus on any single root the lower bounds
we use have sum at most
\[
                       \kappa W+G+\mathcal C .
\]
This bound excludes the later credit for content in the
equation defining the roots. The check for \(H\ge H_0\) is
\begin{equation}\eqn{5.1}
 \begin{aligned}
    A&>2\lambda_0\kappa,\\
 \mathcal S:=(A-2\lambda_0\kappa)\frac{H_0-\log2008}{4k}
    +\Phi-G-\kappa(M/b_0+2\lambda_0\log2)-\mathcal C&>0 .
 \end{aligned}
\end{equation}
It implies the requested comparison by the single-root lower
bound of \Sec{4.6} and nonnegativity of the archimedean excess.
For stable roots we use \Eq{2.2}.

\subsection{Adding the inequalities}\slabel{5.2}
Let \(\phi_\ell\) use \Eq{4.5} and \Eq{4.6}. Let \(b_\ell\)
be common upper bounds on the average costs of
\Sec{wild:roots}, and \(b_\ell'\le b_\ell\) the available
row upper bounds at the actual local type. Use any discount
\(0\le c_\ell\le4k(b_\ell-b_\ell')/D\).
The upper bounds with the content from \Eq{4.7} transferred
to \(b_2'\) give
\[
 \begin{aligned}
 K\log|V|+F\log N
 &\le A(H+H_c)+4k\left(C_b+\Phi-G+
                              \sum_{\ell\mid k}b_\ell\log\ell\right)\\
 &\quad+D\left(\sum_{\ell\ge5}\phi_\ell\log\ell
                             -\sum_{\ell\mid k}c_\ell\log\ell\right).
 \end{aligned}
\]
Here the left side is the sum of \Eq{4.4}. Use
\(\log N=H-d\) and \(\log|V|\ge H+\log(1-\e^{-d})\).
The coefficient of \(H\) on moving the term \(AH\) to the
left is \(D\). This yields an inequality of the form
\Eq{2.1} with intercept
\begin{equation}\eqn{5.2}
 c_{4k}(d)=
 \frac{A H_c-K\log(1-\e^{-d})+Fd+
     4k\big(C_b+\Phi-G+\sum_{\ell\mid k} b_\ell\log\ell\big)}D .
\end{equation}
It is convex, and nonincreasing for \(k=30\).
All the estimates in deriving this formula have been made
before any choice of the local types of a second curve.

\subsection{Transfer to the height used for descent}\slabel{height:transfer}
For \Eq{largeheight} take \(P_0=211\), and \(H_0=80,110\)
respectively. In \Sec{wild:two} omit the polar rows, and at
three use \Eq{wild:table3}. The following are outward bounds.
The last two columns use the last row at two and the row
\(h\ge3\) at three by \Eq{sign:deep}.
\[
\begin{array}{c|rrr|rrr|rr}
 k&D>&\mathcal S>&u'<&b_2\le&b_3\le&b_5\le&c_2\ge&c_3\ge\\\hline
 6&.85661&12.97&7.091&-1.800408&-.151219&0&25.78&17.62\\
 30&4.16768&65.32&7.14305&-10.224515&-.303128&-1.054386&25.83&17.61
\end{array}
\]
Here and below the expression for \(c_{4k}(d)\) uses the
computed bounds before display rounding. Both tables have
\(\max(v',j')\le4u'/3\).
The pole terms vanish. A place with \(\vord V=1,2\) has
projective inertia of order three by \Sec{inertia-cost}, and
a place with \(\vord U=1\) has order two. Hence the ordinary
charges are at most \(u' W_\circ\). We obtain
\begin{equation}\eqn{5.3}
 H\le c_{4k}(d)+u'W_\circ-25\iota_2\log2-17.5\iota_3\log3 .
\end{equation}

Put \(L=\log1728,\ z(d)=(22-L-d)_+\). By \(b\mid N\) and
\(|j|\le1728\e^d\),
\(h^\dagger\le H+L+z(d)\).
If \(b=1,\ H\le118\), then
\(h^\dagger\le118+L\) and \(118+25\log2+17.5\log3<154.555\).
If \(b=1,\ H>118\), then \(N\mid1728\) and \(d>110\).
Use \(k=30\), since \(c_{120}(110)<156.303927\) and
\(c_{120}\) is nonincreasing. This proves the integral case.

If \(b>1\), \Eq{1.3} gives \(H\ge T+d\) with
\(T=211\log421\). Put \(\beta=34.115\).
On \([0,7/2],[7/2,\beta],[\beta,\infty)\) use
\Eq{leg:large}, then \Eq{5.3} with \(k=6,30\), in that
order. Write \(c(d),u\) for the respective intercept and
coefficient of \(W_\circ\). Dropping discounts gives
\(uW_\circ\ge T+d-c(d)\). Returning to the discounted
inequality, \(7.78>u\), so it suffices to have
\begin{equation}\eqn{5.4}
 119-c(d)-z(d)-[\,\text{degree }12\,]17.5\log3
                   +(7.78/u-1)(T+d-c(d))\ge0 .
\end{equation}
The expression is concave on each interval and nondecreasing
on the last. At \(\beta\) use upper chords from 34 to 35.
For reproducibility the intercepts at \(7/2,34,35\) in
degree 24 are below \(144.511,221.049,226.855\), respectively,
and at \(34,35\) in degree 120 below \(213.859,212.279\).
With the unrounded bounds the five endpoint lower bounds for
\Eq{5.4}, in order, are
\[
                      2.35354,\quad6.17980,\quad73.69530,\quad
                        3.00492,\quad3.00489 .
\]
This proves \Eq{largeheight} and completes the proof of
Proposition~\ref{prop:descentheight}.

\subsection{The tables for a general pair}\slabel{height:tables}
For \Eq{2.1} take \(P_0=311\) and use \(H_0=110\) for
the quartic covers. Include all the polar rows and the improved
unit row at three. Use the following rational costs, displaying
the entry at three \emph{before} subtracting \(F_{18}/4\)
at \(k=6\). They are upper bounds for the rows of
\Sec{wild:roots}.
\[
\begin{array}{c|rrr|rr}
 k&b_2& b_3+[k=6]F_{18}/4& b_5 &D>&\mathcal S>\\\hline
 6&-1.8001161741&.4863427576&0&.863638&24.77\\
30&-10.2245159380&-.3031280984&-1.0543864612&4.167683&65.32
\end{array}
\]
Here put \(F_{18}=0\) when \(k=30\). In degree 12 use \Eq{3.5}.
The following numbers are the actual parameters in \Eq{2.1}.
\begingroup\small\setlength{\arraycolsep}{3.5pt}
\[
\begin{array}{r|rrr|rrrrr}
  \text{degree}&u_0&v_0&j_2&s_2&p_2&l_2&a_2&d_2\\\hline
12 &7.099656&9.466208&4.733104&14.19&0&42.59&0&0\\
24 &7.032921&9.266512&4.467184&15.11&1.14&27.28&6.82&25.58\\
120&7.143043&9.447996&4.609907&15.98&1.69&23.66&6.80&25.83
\end{array}
\quad
\begin{array}{r|rrrr}
 &s_3&r_3&d_3&s_5\\\hline
12&28.39&0&0&0\\
24&14.25&6.93&17.48&0\\
120&14.40&6.90&17.61&3.97
\end{array}
\]
\endgroup
Take \(p_3=0\) throughout. The positive-order pole charges
in degrees 12 and 24 are \Eq{3.2} and \Eq{4.6} rounded up
to multiples of \(10^{-6}\) below 311 and zero thereafter.
In degree 120 take \Eq{4.6} with \(u_0\) in place of \(u'\).
They are nonincreasing for positive integer arguments, either
directly in the last formula or by the 310 comparisons in
each of the first two formulas. For example the charges at
order one are \(13.905425,13.966825,59u_0/30\), respectively.

Use the following affine upper bounds, joining the stated
endpoint values by straight lines on the two bounded middle
intervals.
\begin{equation}\eqn{5.5}
\begin{array}{c|c|rr|r}
 &\text{interval}&C(\text{left})&C(\text{right})
                  &\text{upper bound for direct comparison}\\\hline
 \mathrm s&[0,7/2]&198&198&170.711\\
 \mathrm b&[7/2,69/2]&149&223&148.113\\
 \mathrm u&[69/2,200]&214&144&153.641\\
 \mathrm d&(200,\infty)&144&144&\text{unused}
\end{array}
\end{equation}
Indeed \Eq{3.5} gives \(C<197.795\).
The two endpoints of \Eq{5.2} at degree 24 are below
\(143.321,222.366\) and those at degree 120 below
\(213.062,143.623\). Use convexity and, past 200, monotonicity.
The last column bounds \(110+\sum_{\ell=2,3,5}
(\max c_\ell)\log\ell\) using the indicated discounts.
When \(H<110\) we have \(d<110\), and the line in the
third row is still above this direct bound at 110.
This proves Proposition~\ref{prop:pairheight}.

\subsection{Checking the numerical bounds}\slabel{height:verification}
All the height tables have been specified by the rows, bands
and formulas above. Here are additional details of the finite
calculations. A line \(a+bu\) integrated with \(\dd\mu\)
over \((l,h)\) gives \(a(1/l-1/h)+b\log(h/l)\).
Cut a minimum of lines at their intersections. To evaluate
\(\Phi\) and \(G\), only primes up to the ratio of the largest
upper to the smallest lower endpoint can have distinct
frequencies in a component. Equal-frequency terms occur
only at ramified primes. For the full predecessor gain one
may count each ordered pair of lower and higher slots once
with the multiplicity of the higher slot. Equivalently, for
fixed ratio \(q=\ell^a>1\) use the intersection of the higher
interval with the dilation by \(q\) of the lower interval,
for the embeddings satisfying \Sec{2.3}. For just one
predecessor use the union on each higher slot.
In both cases integrate in the higher frequency. No tail
estimate over primes is required.

The verification files use rational arithmetic with outward
rounding or real balls for logarithms and the other real
functions. In the companion files, \texttt{descent/code/costs.py}
checks the finite profiles, with a second recombination in
\texttt{height\_round.py}. The three bands for the large
levels and the general pair use the same spectral terms
computed in \texttt{descent/large/kernel.py}. For reference
the values of \(\Phi-G\) in order of increasing degree lie in
\[
 (-.565019,-.565018),\quad(-1.439312,-1.439311),\quad
 (-14.348716,-14.348715).
\]
At the dividing primes \texttt{large/blocks.py} minimizes
the physical column costs by counts, checked also by the
successive differences in \texttt{large/marginal.py}.
The two applications are assembled in \texttt{large/bound.py}
and \texttt{product/height.py}. A lower endpoint for
\(\Phi-G\) enters the instability check, an upper endpoint
the intercept. These opposite directions matter in verifying
the two comparisons.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{A positive relation for isogeny correspondences}\slabel{6}

We now turn from an upper bound on the height to a source of
lower bounds at finite places. The construction is common to
the two alternatives left in \Sec{1}. We work on a product of
full-level modular curves and prescribe the zero divisor by
specifying which isogenies are to count, and with what
multiplicities. A divisor obtained this way need not be principal
even after its two degrees have been removed. The first step is
to make its action on first cohomology vanish.

The choice of multiplicities has two stages. Poisson summation
gives a relation with exponentially decreasing weights.
Extraction of coefficients in a generating function gives
positive radial weights adapted to the two applications. Finally
we approximate the resulting relation by finite rational relations
with exact cancellation. Only these finite relations will be used
to construct functions.

\subsection{Markings and degrees}\slabel{6.1}
Fix \(\zeta_p\) and the compact full-level modular curve
\(C_p=X(p)\) with this pairing. A symplectic basis is considered
up to simultaneous sign. Over \(\C\) the open curve is
\(\Gamma(p)\backslash\HH\) and we adjoin the cusps. Choose
the pairing convention for the basis \((1/p,-z/p)\). Put
\[
        G=\PSL_2(\Fp),\qquad d_p=|G|=p(p^2-1)/2
                         =\deg(j:C_p\longrightarrow\PP^1).
\]
We take the image of \(\Gamma(p)\) in the projective group.
See \cite[\S2]{Runge} and \cite[\S2]{BP} for the full-level
description. Algebraically one may take the two \(p\)-torsion
points on a Weierstrass equation with the specified pairing.
An automorphism fixing the basis is trivial. Over \(j=0,1728\)
orders of evaluation will always use local coordinates on
the full-level curve.

For the adjugate \(X^\#\) set
\[
       \mathfrak B(X,Y)=\tr(XY^\#)=\det(X+Y)-\det X-\det Y .
\]
We now use \(V\) for a subspace of \(M_2(\Fp)\), of dimension
\(\delta\), and \(V^\perp\) for its orthogonal complement under
\(\mathfrak B\). Off the diagonal the bases give a matrix
\(\psi\) for \(\vp:E[p]\to F[p]\). On the diagonal both copies
of \(E[p]\) have the same basis and we use the operator \(J\)
of \Eq{1.2}. The two choices are
\[
 \begin{array}{c|c|c|c}
 &V&V^\perp&\delta\\ \hline
 \text{off diagonal}&S=\Fp\psi&
           Z=\{X:\tr(X\psi^\#)=0\}&1\\
 \text{diagonal}&\mathfrak T=\{X:XJ=-JX\}&
            \mathfrak C=\{X:XJ=JX\}&2
 \end{array}
\]
Here \(\mathfrak C\) consists of the multiplications by
\(\F_{p^2}\). The elements of \(\mathfrak T\) are multiplications
composed with the nontrivial field involution, since \(J\) has
trace zero. Both spaces have invertible nonzero elements only.
The former is closed under adjugates,
\(\mathfrak T\mathfrak C\subset\mathfrak T\), and \(\mathfrak T\)
is traceless. This proves orthogonality. On changing the two
bases, transport both spaces by the same left and right actions,
which scale the pairing by a common nonzero scalar. Neither a
nonzero rescaling of \(\psi\) nor changing \(J\) to \(-J\)
changes the spaces.

For \(U=V,V^\perp\) and \(k>0\) an integer, let \(D(k,U)\) be
the sum on \(C_p^2\) of the closures of the following graphs,
modulo sign and the two actions of \(\Gamma(p)\),
\[
 X=\begin{pmatrix}i&b\\c&h\end{pmatrix}\in M_2(\Z),\qquad
     \det X=k,\quad X\bmod p\in U,\qquad
                       w=Xz=\frac{iz+b}{cz+h}.
\]
For generic \(z\) sum over left cosets. Indeed equality on an open
set forces the matrices to differ by a left basis change and a
rational scalar, hence at fixed degree only by sign after that
change. The complex multiplier \(i-cw\) sends \((1,-z)\) to
\((i-cw,b-hw)\), giving the matrix \(X\) in our convention.
Reversal uses \(X^\#\).

The content of the matrix is the gcd of the four entries. The
isogeny factors as multiplication by this content followed by
a cyclic isogeny. Content, kernel and level marking define the
graphs over \(\Q(\zeta_p)\), including \(p\mid k\) and even
\(p\mid X\). In the interior one can use a finite cover with
level \(kp\) to list all kernels and target bases and take the
reduced image of the branches satisfying the congruence. Galois
preserving the pairing preserves this condition. Both projections
are finite, and cusps correspond only to cusps.

\smallskip\noindent
\emph{Counting the two fibres.}
The two degrees agree and are bounded by \(d_p\sigma_1(k)\),
where \(\sigma_1(k)=\sum_{h\mid k}h\). Level-one left cosets
have triangular representatives \(i,h>0,\ ih=k,\ 0\le b<h\),
each with \(d_p\) full-level left cosets. The fraction admitted
on changing the target basis depends only on \(k\) and the rank
modulo \(p\), and is the same on changing the source basis.
Here are the counts.

For an invertible residue, the determinant fibre has \(p(p^2-1)\)
members before quotient by sign. Of these \(1+\chi_{\mu k}\)
belong to \(S\), and \(p(p+\chi_{-\mu k})\) to \(Z\).
For the second count take a traceless matrix times \(\psi\)
and count \(x^2+yz=-k/\mu\). For each \(x\) one gets \(p-1\)
solutions unless \(x^2=-k/\mu\), when one gets \(2p-1\).
For \(\mathfrak C,\mathfrak T\) there are \(p+1\) each by
the norm map.

At rank one only \(Z\) is possible. With \(X=uv^{\mathsf t}\)
the test \(v^{\mathsf t}\psi^\#u=0\) admits a fraction \(1/(p+1)\)
on varying either end. Rank zero is admitted throughout and
corresponds on either side to dividing by \(p\) and taking degree
\(k/p^2\).

\subsection{An auxiliary finite transform}\slabel{6.aux}
We use a second modulus \(m\) prime to \(p\). For the off-diagonal
spaces we need the following two choices of real functions
\(a_+,a_-\) on \(M_2(\Z/m)\), the same on both sides,
\[
       m=1,\ a_\pm=1,\qquad
       m=2,\ a_\pm(X)=\tfrac12(-1)^{\det X}.
\]
For the diagonal spaces take \(m=2\) or \(12\) and
\begin{equation}
 a_\pm(X)=\sum_{\substack{h\mid m\\h\mid X}}\frac1{m/h}
          [\det(X/h)\equiv\pm1\bmod (m/h)] .                       \eqn{filter}
\end{equation}
Divisibility of a matrix means divisibility of all entries.
All these functions are invariant under the two special linear
actions, adjugation and multiplication by a unit modulo \(m\).
For the last assertion use \(u^2=1\) for every such unit.
In all cases, with \(e(t)=\exp(2\pi\ii t)\),
\begin{equation}
 \sum_{X\bmod m}a_+(X)e(-\mathfrak B(X,Y)/m)=m^2a_-(Y).              \eqn{fintrans}
\end{equation}
For the parity sign this follows twice from
\(\sum_{r,s\bmod2}(-1)^{rs+rv+su}=2(-1)^{uv}\).
For \Eq{filter} set \(d=m/h,\ X=hZ\). By additive characters
the part of the left side belonging to \(h\) is
\[
 \frac1{d^2}\sum_{b\bmod d}e(-b/d)
             \sum_{Z\bmod d}e((b\det Z-\mathfrak B(Z,Y))/d).
\]
Write \(t=(b,d),\ c=d/t\). Translating by \(c\) times a matrix
forces \(t\mid Y\). There are then \(t^4\) lifts from modulus
\(c\), where completing the determinant by translation by
\((b/t)^{-1}Y/t\) leaves two bilinear sums of product \(c^2\).
Thus the term is \(t^2 e(-(b/t)(1+\det(Y/t))/c)\), using that
\(b/t\) is its own inverse modulo \(c\), with trivial character
when \(c=1\). For fixed \(t\mid(m,Y)\), the reduced fractions
with denominator \(c\mid m/t\) run once through all characters
modulo \(m/t\). Their total with the factor \(t^2\) is
\(mt[\det(Y/t)\equiv-1\bmod m/t]\). This is \Eq{fintrans}.

Put \(M=mp\), and write
\[
 b_+(X)=a_+(X)[X\bmod p\in V],\qquad
 b_-(X)=a_-(X)[X\bmod p\in V^\perp],\qquad
 \rho=m^{-2}p^{\delta-4}.
\]
The Chinese remainder theorem, unit invariance and orthogonality
of characters modulo \(p\) now give, for Schwartz \(f\),
\begin{equation}
 \sum_{X\in M_2(\Z)} b_+(X)f(X)=
       \rho\sum_{Y\in M_2(\Z)}b_-(Y)\wh f(Y/M),                     \eqn{transfer}
\end{equation}
where the Fourier transform uses the pairing \(\mathfrak B\)
and Lebesgue measure on the four entries.

\subsection{Cancellation on the mixed cohomology}\slabel{6.2}
Fix \(A>0,\ B=p^2/A,\ q=A^2p^{\delta-4}\). At this stage
\(q\) is a real coefficient. Let \(L_\pm(s)\) be the sum of the
graphs in \Sec{6.1} with weights \(b_\pm(X)\exp(-2\pi s\det X)\)
for positive determinant, counted up to sign. They act on first
cohomology by pullback along the target and trace along the source.
On the normalization, pullback scales the Hodge norm by the square
root of the projection degree and trace is its adjoint. Thus these
series converge absolutely for \(s>0\).

\begin{lemma}\label{lem:cancel}
On \(H^1(C_p,\C)\) we have
\begin{equation}\eqn{6.1}
                    L_+(1/(mA))+q L_-(1/(mB))=0 .
\end{equation}
\end{lemma}
\begin{proof}
We compute the Fourier transform with respect to the determinant
pairing and then identify its two sides by integration against
holomorphic differentials.

\smallskip\noindent
\emph{The Fourier transform.}
For a real matrix \(X\) as in \Sec{6.1} and \(v=\Im z,\ y=\Im w\)
define
\[
 D_X=\frac{|iz+b-(cz+h)w|^2}{vy},\qquad
 R_X=D_X+2\det X,\qquad P_X=\frac{(iz+b-(cz+h)\bar w)^2}{4vy}.
\]
Here \(i\) is the top left entry, with \(\ii\) reserved for the
imaginary unit. Take \(g_z=\twoby{\sqrt v}{\Re z/\sqrt v}0{1/\sqrt v}\)
and similarly \(g_w\). The transformation \(LX=g_w^{-1}Xg_z\)
preserves volume, determinant and \(\mathfrak B\).
Since \(g_z(\ii,1)^{\mathsf t}=(z,1)^{\mathsf t}/\sqrt v\), we have
\[
             R_X=\|LX\|^2,\qquad P_X=(l^{\mathsf t}LX)^2/4,\qquad
                       l=(\ii,1,-1,\ii)^{\mathsf t}
\]
on vectorizing in order \((i,b,c,h)\). Thus \(R_X\ge2|\det X|\).

In \(\mathfrak B(X,Y)=X\cdot(Y^\#)^{\mathsf t}\) the Euclidean
dual uses the \emph{transpose} of the adjugate. This orthogonal
involution fixes \(l\) and \(l^{\mathsf t}l=0\).
After changing to \(LX\) the Euclidean dual variable is
\(((LY)^\#)^{\mathsf t}\). With Fourier kernel
\(\e^{-2\pi\ii\mathfrak B(X,Y)}\) the Gaussian transforms to
\(s^{-2}\e^{-\pi R_Y/s}\). Multiplication by \(P_X\) acts there
as \(-(l^{\mathsf t}\nabla)^2/(16\pi^2)\). The constant term
cancels and we get \(-s^{-4}P_Y\e^{-\pi R_Y/s}\).
Put
\[
 \Theta_\pm(s)=\sum_{X\in M_2(\Z)}b_\pm(X)P_X\e^{-\pi sR_X},
                                    \qquad s'=1/(M^2s).
\]
Both signs of a matrix occur. By \Eq{transfer} and homogeneity,
\begin{equation}\eqn{6.2}
             \Theta_+(s)=-\rho M^{-2}s^{-4}\Theta_-(s').
\end{equation}

\smallskip\noindent
\emph{The integral.}
Let \(f,g\) be weight-two cusp forms for \(\Gamma(p)\).
Use hyperbolic area \(d\mu\) on each copy of the upper half-plane
and integrate on the product of the two modular curves against
\(v f(z)y\ov{g(w)}\,d\mu(z)d\mu(w)\).
Under basis changes \(\alpha,\beta\) the matrix becomes
\(\beta X\alpha^{-1}\) and \(P_X\) acquires the phase
\[
        \frac{\ov{j_\alpha(z)}j_\beta(w)}
                    {j_\alpha(z)\ov{j_\beta(w)}},\qquad
                     j_\alpha(z)=c_\alpha z+h_\alpha .
\]
This cancels the remaining phases. The unfolding is absolutely
convergent. On translating to level-one fundamental regions use
the full integral lattice for an absolute majorant. We have
\(|P_X|\le R_X/2,\ \|L^{-1}\|\ll\sqrt{vy}\), so a Gaussian
sum is bounded by a polynomial in \(v,y\). The finitely many
translated cusp forms decay exponentially at the cusps.

\smallskip\noindent
\emph{Unfolding by rank and sign.}
Fix \(z\) and unfold in \(w\). For \(k=\det X\ne0\) the left
action is free and we integrate over \(\HH\). Write \(w_0=Xz\)
if \(k>0\), \(w_0=X\bar z\) if \(k<0\), \(y_0=\Im w_0\). Then
\[
                  R_X=2|k|+|k|\frac{|w-w_0|^2}{yy_0}.
\]
In the disc \(\xi=(w-w_0)/(w-\bar w_0)\) the factor
\(P_Xy\ov{g(w)}\) is antiholomorphic. Its circle mean is zero
for \(k<0\), while for \(k>0\) the mean is
\[
 -\frac{(cz+h)^2y_0^2}{v}\ov{g(w_0)}
       =-kv\,\ov{(g|_2 X)(z)},\qquad
                  (g|_2 X)(z)=\frac{k\,g(w_0)}{(cz+h)^2}.
\]
The radial integral is
\[
   8\pi\int_0^1\e^{-\pi sk(2+4u^2/(1-u^2))}
                        \frac{u\,du}{(1-u^2)^2}
                         =\frac{\e^{-2\pi sk}}{sk}.
\]
For rank one move the image cusp to infinity. The new bottom
row is zero and the stabilizer gives a strip of width \(p\).
The factors \(P_X,R_X\) are independent of the horizontal
coordinate, so vanishing of the transformed cusp form's constant
term kills the integral. The zero matrix has \(P_X=0\).

The integral is therefore
\(-2s^{-1}\langle f,L_\pm(s)g\rangle\), with the factor two because
the graphs count one sign. In \Eq{6.2} the coefficient becomes
\(\rho M^{-2}s^{-3}/s'=\rho s^{-2}\). At \(s=1/(mA)\) this is
\(q\), giving \Eq{6.1}. Complex conjugation gives the other Hodge
summand.
\end{proof}

\subsection{Producing positive coefficients}\slabel{6.3}
Write
\[
 P_j(y)=\e^{-y}L_j^{(1)}(2y),\qquad
 P_c(y)=\sum_j c_j P_j(y),\qquad c_j^*=(-1)^jc_j .
\]
The subscript distinguishes a single index from a coefficient
vector. For a finite vector \(c\) apply
\[
       \cD_c f(A)=\sum_j c_j [u^j]\frac{f(A(1-u)/(1+u))}{(1-u)^2}.
\]
Both \(B\) and \(q\) vary with \(A\). By the Laguerre generating
function this replaces \(\e^{-y/A}\) by \(P_c(y/A)\), and
\(q\e^{-y/B}\) by \(qP_{c^*}(y/B)\), the latter by changing
\(u\) to \(-u\). In a complex neighborhood of any given \(A>0\)
the real parts of the two inverse scales have a positive lower
bound, so coefficient extraction in \Eq{6.1} is justified.
We apply these operations only to identities.

\boxnote{Diagonal coefficients}
Use \(A=pr,\ B=p/r,\ q=r^2\), and put
\[
   d^\circ=(1.06105,0,-.0249,0,.00273),\qquad W=P_{d^\circ}.
\]
Then \(\cD_{d^\circ}1=1,\ \cD_{d^\circ}q=q,\ 
\cD_{d^\circ}A=\eta A\), where \(\eta=1.03888=\int_0^\infty W(x)\,\dd x\).
We have
\begin{equation}
           W(x)=\e^{-x}P(x),\qquad
 P(x)=1+.0948x+.0048x^2-.0182x^3+.00182x^4.                        \eqn{6.3}
\end{equation}
We have \(P>0\) on \([0,\infty)\), \(P\ge1\) on \([0,2]\),
and \(W\) is decreasing and convex on \([0,7]\).
For an exact check, the polynomials
\[
                     P,\quad(P-1)/x,\quad P'-P,\quad P''-2P'+P
\]
have zero real roots on the respective intervals by Sturm division.
At zero their signs are \(+,+,-,+\).
Dropping the negative term and using
\(x^j\e^{-x/2}\le(2j)^j\) for \(j\ge1\) gives
\(W(x)\le10\e^{-x/2}\) for \(x\ge0\). Our uses of monotonicity
will be restricted to its verified range.

Apply \(\cD_{d^\circ}\) with \Eq{filter}, and in the term with
\(h\mid X\) replace \(X\) by \(hX'\). This preserves the mod \(p\)
conditions, gives a bijection of the relevant left cosets and does
not change the map on periods or its derivative. With \(d=m/h\)
and \(k=\det X'\), the resulting weights on the original graph
labels are
\begin{equation}
 \begin{aligned}
 c_{k,\mT}&=\sum_{d\mid m}d^{-1}[k\equiv1\bmod d]\,
                                  W(2\pi mk/(d^2 A)),\\
 c_{k,\mC}&=q\sum_{d\mid m}d^{-1}[k\equiv-1\bmod d]\,
                                  W(2\pi mk/(d^2 B)).
 \end{aligned}                                                     \eqn{diagonal:weights}
\end{equation}
The summand at \(d=1\) is always present.

\boxnote{Off-diagonal coefficients}
Use \(A=\kappa p\sqrt p,\ B=\sqrt p/\kappa,\ q=\kappa^2\).
Here we need two kernels, each indexed by the parity \(\nu\)
of the degree. In each pair write
\begin{equation}
 W_\nu(y)=P_c(y)+4P_{b^*}(2y)+P_b(y/2)+(-1)^\nu P_d(y/2)/2.         \eqn{offkernel}
\end{equation}
The first pair has the following coefficients, all multiplied
by \(10^{15}\) in the table. Indices start at zero.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
 \(j\)&\(10^{15}c_j\)&\(10^{15}b_j\)&\(10^{15}d_j\)\\
\midrule
0 & \(2999999999999995\) & \(1362664659613766\) & \(-98258964507988\) \\
1 & \(0\) & \(-1734765136434620\) & \(0\) \\
2 & \(-3000000000000000\) & \(-2364598145897933\) & \(2805286938411\) \\
3 & \(0\) & \(58789238176730\) & \(0\) \\
4 & \(3000000000000000\) & \(342979033822053\) & \(-405095909043\) \\
5 & \(0\) & \(141031873774796\) & \(0\) \\
6 & \(518861211654167\) & \(32984935131846\) & \(60153083254\) \\
7 & \(0\) & \(4787637411313\) & \(0\) \\
8 & \(30515614860940\) & \(359514741904\) & \(-14676071244\) \\
\bottomrule
\end{tabular}
\end{center}
For the second pair replace the three vectors by
\[
      \frac89c,\qquad \frac89b+\frac1{36}d^\circ,\qquad
                    \frac89d-\frac1{18}d^\circ,
\]
padding \(d^\circ\) with zeros. In either case \(c,d\) have only
even indices. The weights are
\begin{equation}
        c_{k,S}=W_{k\bmod2}(2\pi k/A),\qquad
        c_{k,Z}=qW_{k\bmod2}(2\pi k/B).                             \eqn{off:weights}
\end{equation}
To get the first three terms in \Eq{offkernel}, use \(m=1\)
in \Eq{6.1} at widths \(A,A/2,2A\), with the respective
operators \(\cD_c,4\cD_{b^*},\cD_b\). The rescaling of \(q\)
interchanges the latter two terms on the dual side. For the last
term use \(m=2\) with the parity sign and \(\cD_d\) at \(A\).
Thus the entire relation holds before any inequality is applied.
The checks in \Sec{planes:parity} give \(W_1\ge W_0>0,\ W_0(0)=1\).
In particular neither intermediate signed terms nor their
derivatives have been used as effective divisors.

\subsection{Finite relations and the order of limits}\slabel{6.4}
Fix \(p\), the marking and the width. In a rational basis of
\(H^1(C_p,\Q)\) vectorize the correspondence operators as rational
columns \(T_i,\ i=(k,U)\). Choose a finite subset \(I\) of columns
forming a basis of their span, possibly empty. Exhaust the indices
by nested finite sets \(I_n\supset I\). On \(I_n\setminus I\)
choose positive rational \(c_{i,n}\) with relative error at most
\(1/n\) from \(c_i\). Solve exactly on \(I\)
\[
              \sum_{i\in I} c_{i,n}T_i
                       =-\sum_{i\in I_n\setminus I}c_{i,n}T_i.
\]
Absolute convergence of \(\sum c_i\|T_i\|\) and the relation
just obtained show that the coefficients on the fixed basis
converge to \(c_i\). Discarding finitely many \(n\), all chosen
weights are positive, with maximum relative error tending to zero.
Zero columns retain their divisor weights as well.

Choose a common denominator \(M_n\), let \(w_{i,n}=M_nc_{i,n}\)
and put \(w_{i,n}=0\) off \(I_n\). Define
\[
 \mathcal H_n=\sum_i w_{i,n}D(i),\qquad
 D_n=\deg_1\mathcal H_n=\deg_2\mathcal H_n,\qquad N_n=d_p M_n/24 .
\]
We may multiply all integer weights and \(M_n\) by a further common
positive integer to kill torsion, arrange descent, clear powers
below and make \(N_n\) integers tending to infinity. In particular
\(D_n/N_n\) has a limit. We will compute in \Sec{8} that it is
\begin{equation}\eqn{6.4}
                       \alpha=1+q-\frac{6A}{\pi p^2}
          \begin{cases}
              E_0,&\delta=1,\\
              \eta/m,&\delta=2,
          \end{cases}
   \qquad E_0=\int_0^\infty W_0(y)\,\dd y .
\end{equation}
Degrees, degrees multiplied by \(\log k\), scalar multiplicities
and orders at fixed cusps are dominated by a polynomial times
the exponential decay of the weights.

\smallskip\noindent
\emph{Order of limits.}
At each \(n\) we use a single nonzero algebraic value
for the finite relation, with compatible markings at all places
and averaging over all conjugates. We apply the product formula
and divide by \(N_n\) before taking lower limits at finitely many
specified places for the fixed curves. At all other finite places
the contribution after allowing for poles is nonnegative.
For nonnegative local contributions we can retain a finite
subset of factors first and then exhaust them. If several scalar
multiples of the isomorphism are used, each is fixed globally,
and the resulting product formulas are combined with nonnegative
weights. This order also applies to the leading coefficient on
the diagonal. No algebraic value is assigned to an infinite sum
of real-weighted divisors.

\section{Positivity on lines and planes}\slabel{planes:parity}

We give the Fourier estimates used to count specializations of
the graphs. The variables for a Euclidean space and its dual
are \(y=\pi|x|^2\) and \(v=\pi|\xi|^2\), respectively. The Fourier
kernel is \(e(-x\cdot\xi)\). First, on \(\R^4\) the diagonal
function \(W\) is its own Fourier transform. Indeed the transform of
\[
 (1-u)^{-2}\exp\big(-y(1+u)/(1-u)\big)
\]
replaces \(u\) by \(-u\) and \(y\) by \(v\), and \(d^\circ\)
uses only even coefficients. Its restrictions to linear subspaces
thus have nonnegative transforms, by integration in the orthogonal
complement. The integrals of \(W\) in dimensions one through four
are \(J_1,\eta,J_1,1\) with \(J_1=823055/800000\). In fact, using
\(\int_{\R}(\pi x^2)^j\e^{-\pi x^2}\,\dd x=(2j)!/(4^jj!)\), we have
\begin{equation}
\begin{split}
 \Phi(y)&=\int_\R W(y+\pi x^2)\,\dd x\\
 &=\frac{\e^{-y}}{800000}
    (823055+57840y-11448y^2-11648y^3+1456y^4).
\end{split}                                                        \eqn{diag:phi}
\end{equation}
Thus \(\Phi>0\), and \(\Phi\) decreases and is convex on \([0,6]\).
Moreover \(W(y)\le 2\e^{-3y/4}\) for \(y\ge0\). For the derivative
tests use Sturm division after removing the exponential as in
\Sec{6.3}. For the last test \(2\sum_{j=0}^{10}(y/4)^j/j!-P(y)\)
starts positive and has no root in \([0,\infty)\).

\subsection{The two parity classes}\slabel{planes:transforms}
For either pair in \Eq{offkernel} write \(F_\nu(v)\) for the
two-dimensional transform of \(W_\nu(y)\). The ordinary Laguerre
generating function and the Gaussian transform give
\[
 P_j(y/t)\ \longmapsto\
       t\e^{-tv}\sum_{k=0}^j(-1)^k L^{(0)}_k(2tv),
\]
since \(L_j^{(1)}=\sum_{k=0}^j L^{(0)}_k\). Write
\(D=W_1-W_0,\ D^*(v)=F_0(v/4)-F_1(v/4)\). Then
\begin{equation}
 W_0,\quad D,\quad F_0,\quad F_1+D^*/4,\quad
 F_0+F_1,\quad F_0+F_1+D^* \quad\text{are positive on }[0,\infty).
                                                                    \eqn{planes:signs}
\end{equation}
The functions \(W_0,W_1\) decrease and are convex on \([0,6]\)
and \([0,12]\), respectively. Both satisfy
\(W_\nu(y)\le .4\e^{-y/4}\) for \(y\ge76\).

Here are details of a finite check of these assertions, also
implemented in \texttt{radial.py}. Write each function under test,
including the negative first derivatives and the second derivatives,
as \(\sum_{t=1/2,1,2}\e^{-y/t}P_t(y)\) with \(\deg P_t\le8\).
For \(D^*\) only \(t=2\) remains. Multiply by \(\e^{y/2}\).
On \([l,l+1]\), put \(y=l+z,\ h_t=1/2-1/t\). The polynomial
\[
 U(z)=\sum_t\e^{l h_t}P_t(l+z)
                     \sum_{j=0}^{30}(h_t z)^j/j!
\]
has uniform absolute error at most
\[
 \epsilon_l=\sum_t \e^{l h_t}\frac{|h_t|^{31}}{31!}
                   \sum_{j=0}^8\big|[z^j]P_t(l+z)\big|.
\]
Check positivity of the Bernstein coefficients of degree 38,
\[
     \sum_{j=0}^i\frac{\binom ij}{\binom{38}j}[z^j]U(z)-\epsilon_l,
                         \qquad 0\le i\le38.
\]
If necessary bisect using the two edges of the triangle of
successive adjacent averages, with the right edge in reverse
order. The procedure gives positive coefficients on every unit
interval from zero to 110 for \Eq{planes:signs}, and up to the
stated endpoints for the derivatives. Only the first \(W_0\)
needs bisection, to depth at most two. Beyond 110, every
coefficient of \(P_2(110+z)\) exceeds the sum of the absolute
values of the corresponding coefficients for \(t=1/2,1\)
times \(\e^{110h_t}\). Finally bound \(W_\nu(y)\e^{y/4}\)
term by term for \(y\ge76\), using the absolute coefficient
of degree \(j\) times the value of \(y^j\e^{-y(1/t-1/4)}\)
at \(\max(76,j/(1/t-1/4))\). The larger bound for the first
pair is below .398032 and for the second pair below .353807.

Direct substitution gives \(W_0(0)=1\). Define
\[
 E_i=F_i(0),\quad S_3=\tfrac14(E_0+3E_1),\quad
 S_4=\tfrac12(E_0+E_1),\quad
 J_0=\frac1{\sqrt\pi}\int_0^\infty W_0(y)y^{-1/2}\,\dd y .
\]
In particular \(E_0\) agrees with \Eq{6.4}. The following entries
are rounded down with error less than \(10^{-7}\). We use the
formulas themselves for the comparisons.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Pair&\(E_0\)&\(S_3\)&\(S_4\)&\(J_0\)\\
\midrule
1&.9511235&1.0948434&1.0469368&.9793186\\
2&.9031586&1.1174830&1.0460416&.9513370\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Lattice estimates}\slabel{planes:lattice}
For any \(L\subset\C\) of rank two and covolume \(V_L\) the
sum of \(W_0(2\pi|f|^2/X)\) over \(f\in L\) is at least
\(XE_0/(2V_L)\) by Poisson summation. Where norms are integral,
we may replace \(W_0\) by \(W_{|f|^2\bmod2}\). We may also replace
\(E_0\) by \(S_3\) or \(S_4\), respectively, in the following cases.

\smallskip\noindent
\emph{Eisenstein integers.}
If \(L\) has odd index in \(\Z[\zeta_3]\), the even norms in
\(L\) occur on \(2L\), since the reduction of the ring modulo
two is a field. Add \(W_1\) on \(L\) and \(W_0-W_1\) on \(2L\).
On \(L^*\) the resulting transform after removal of the common
factor \(X/(2V_L)\) is
\(F_1(v)+D^*(v)/4,\ v=\pi X|\xi|^2/2\). Its value at zero is
\(S_3\), and \Eq{planes:signs} applies.

\smallskip\noindent
\emph{Gaussian integers.}
If \(L\) has odd index in \(\Z[\ii]\), parity of the norm
is a nonzero linear form on \(L/2L\). The dual of its kernel
in \(L\) is \(L^*\) together with a coset of half frequencies
\(\xi/2\), where \(\xi\) runs through a nonzero class modulo
\(2L^*\). Thus on \(L^*\) we have \((F_0+F_1)/2\), and the
term at each \(\xi/2\) contributes \(D^*(v)/2\). Pair this
term with the term at \(\xi\), leaving zero untouched.
Again \Eq{planes:signs} applies and the value at zero is \(S_4\).

For sums over nonzero vectors up to sign, subtract one and
divide by two. On a line we can always retain \(W_0\), whose
transform is the integral of \(F_0\) in the other dimension.
Thus for integral \(d>0\) we have
\begin{equation}
 24\sum_{j\ge1}W_{dj^2\bmod2}(2\pi d j^2/A)
 \ \ge\ 12\big(J_0\sqrt{A/(2d)}-1\big)_+ .                         \eqn{planes:line}
\end{equation}
All these estimates use the weight at the origin before any
subtraction. In portions of a lattice with a prescribed tangent
direction, we use the stronger parity estimates only if the
corresponding index condition holds.

\section{Functions with prescribed zeros and integral cusp expansions}\slabel{7}

For each finite relation we construct a function \(R\), determine
its constant up to a root of unity, and find the power of \(p\)
needed to make its cusp expansions integral. The resulting function
\(\wt R\) has two properties which will be used separately.
Equation \Eq{7.6} controls its value at every finite place, even
when only one invariant has a pole. Equation \Eq{7.7} lists
simultaneously the factors available at a pair of poles.

\subsection{From cohomology to a principal divisor}\slabel{7.1}
For one finite relation of \Sec{6.4} omit \(n\), writing
\(\cH,D,M,N_0\) for \(\cH_n,D_n,M_n,N_n\). Let \(I_j=j^*(\infty)\), with multiplicity
\(p\) at every full-level cusp. Consider
\[
            \cL=d_p\cH-D(\operatorname{pr}_1^*I_j+
                                      \operatorname{pr}_2^*I_j).
\]
Both degrees are zero, as is the action on mixed cohomology.
Restriction of the line bundle to the second curve defines a
map from the first into \(\Pic^0(C_p)\). After subtraction of the
value at a base point it factors through a homomorphism of
Jacobians. The induced map on first cohomology is computed by
pullback and trace along the graphs, with zero contribution from
the fibre classes. Indeed one can track the intersection points
with the graphs along a closed loop of the first curve. The sum of
their paths in the second curve gives exactly the corresponding
period. Thus the homomorphism vanishes and the restriction class
is constant. The same holds with the factors reversed.

Choose a cusp on each side as base point. After subtracting the
pullbacks of the two restrictions the bundle is trivial by the
seesaw principle. Explicitly, a bundle trivial on every second
fibre pushes forward to a line bundle on the first curve by base
change, since the fibre section dimension is one. Evaluation is
an isomorphism on each fibre and the other restriction trivializes
this line bundle.

The remaining degree-zero classes are supported at cusps. Indeed
graphs meet a cusp fibre only at cusps and a fibre's own pullback
restricts trivially there. For level \(p\) the principal divisors
of the Siegel units span a group of rank the number of cusps minus
one \cite[Propositions 4.2 and 4.3]{BP}. Both classes are therefore
torsion. Absorbing a common multiple into \(M\) gives
\begin{equation}\eqn{7.1}
             (R)=d_p\cH-D(\operatorname{pr}_1^*I_j+
                                             \operatorname{pr}_2^*I_j)
\end{equation}
over \(\Qbar\). Indeed the divisor is algebraic and formation of
the section space commutes with extension of scalars to \(\C\).
This argument for both markings uses only cuspidal torsion and
the cancellation in \Sec{6}.

\subsection{Normalization by the norm in the target variable}\slabel{7.2}
Let \(\cA_{k,c}\) consist of the triples
\(i,h>0,\ ih=k,\ 0\le b<h,\ \gcd(i,b,h)=c\).
We normalize \(R\) by
\begin{equation}\eqn{7.2}
 \begin{aligned}
 \prod_{g\in G}R(P,gQ)
   &=\prod_{k,c}\left(\prod_{(i,b,h)\in\cA_{k,c}}
          \big[j(P)-j((iz_Q+b)/h)\big]\right)^{m_{k,c}},\\
             \sum_{k,c}m_{k,c}|\cA_{k,c}|&=d_p D .
 \end{aligned}
\end{equation}
Here \(z_Q\) represents \(Q\) on \(\HH\). We verify the asserted
normalization, including the nonnegative integer exponents.

For \(c^2\mid k\), choose any matrix \(X\) of content \(c\) and
determinant \(k\), and set
\[
 n_{k,c,U}=\#\{g\in G:\wt g X\bmod p\in U\},\qquad
          m_{k,c}=d_p\sum_U w_{k,U} n_{k,c,U}
\]
with \(\wt g\) any determinant-one lift. Either sign gives the
same condition. In rank two \(n_{k,c,U}\) is half the count of
admitted elements in \Sec{6.1}. In rank one it is \(d_p/(p+1)\)
for \(U=Z\) and zero otherwise. In rank zero it is \(d_p\)
for every space. Thus these counts are determined by degree and
content, since rank zero means \(p\mid c\).

It follows that the divisor of the left side of \Eq{7.2} is
invariant under \(G^2\). So is the function, since its transformation
constants give a character of \(G^2\), and \(G\) has no nontrivial
characters. Indeed the elementary upper and lower unipotents
generate and are commutators with diagonal elements. The function
descends to level one, regular in the interior, so is a polynomial
in the two \(j\)'s.

\smallskip\noindent
\emph{The equations at level one.}
By Smith normal form each content group is one double coset,
so the corresponding level-one zero curve is irreducible. The
reverse correspondence has the same content by adjugation. The
generic roots are distinct. Thus the inner product on the right
is its equation monic in \(j(P)\), of degree \(|\cA_{k,c}|\)
in either variable. The coefficients belong to \(\Z[j(Q)]\).
In the expansions of \(j\) the coefficients are integral.
Cyclotomic conjugation permutes each content group and translation
leaves only integral exponents. Successively removing negative
powers by subtracting powers of \(j(Q)\) proves the assertion.
Groups giving the same curve may be recorded separately. The
scalar term at \(k=c^2\) is \(j(P)-j(Q)\).

At a generic point of this curve the level maps are unramified.
For a fixed full-level lift and content \(c\), only one isogeny
up to sign gives this generic branch. It occurs \(n_{k,c,U}\)
times in the norm, each with multiplicity \(d_p w_{k,U}\)
in \Eq{7.1}. This proves the exponent formula. The identity at
special points follows on the whole surface as an identity of
rational functions, with all intersection and tangency orders
preserved. Comparing poles in the first variable gives the degree
sum in \Eq{7.2}, and at fixed \(k\) gives \(d_p\) times the
corresponding contribution to \(D\).

\smallskip\noindent
\emph{The field of definition.}
The normalization exists by scaling over \(\Qbar\), leaving
ambiguity by a \(d_p\)-th root of unity. An automorphism fixing
\(\Q(\zeta_p)\) preserves both \Eq{7.1} and \Eq{7.2}. Taking the
\(d_p\)-th power and scaling \(M\) accordingly gives a function
over the pairing field. For the other conjugates use basis changes
of equal determinant on the two sides to return to the original
pairing component. Transport the marking by the same left and
right actions. Contents, multiplicities and the monic normalization
on the right remain unchanged. The conjugate markings are exactly
those of \(\vp\) or \(\pm J\) by equivariance and \Eq{1.2}.
The sign does not affect the two planes. We shall bound the complex
values for all these transported markings.

\subsection{The first coefficient at a cusp}\slabel{7.3}
At each cusp choose the basis change giving coordinates
\(Q_i=\exp(2\pi\ii z_i/p)\). Write \(A_0=pD\), fix the first
cusp and put \(U=(Q_1^{A_0}R)|_{Q_1=0}\). By \Eq{7.1} it is
a nonzero modular unit on the second curve, and \Eq{7.2} gives
\begin{equation}\eqn{7.3}
                            \prod_{g\in G}U(gQ)=1 .
\end{equation}
Represent a second cusp by a nonzero column \(v\bmod p\) up to
sign, the first column of a change of basis. Write \(o(v)\)
for \(\ord_v U\), \(\bar o(v)\) for its average on the nonzero
multiples of \(v\), and \(l(v)\) for its leading coefficient. Then
at every finite valuation
\begin{equation}\eqn{7.4}
              \vord(l(v))=[\ell=p]\,\frac{12\bar o(v)}{p^2-1}.
\end{equation}

Indeed use the Siegel units \(u_b=g_{b/p}^{12p}\) for nonzero
rows \(b\bmod p\) and their product expansions \cite[\S4]{BP}.
The order is \(6p^2 B_2(\{bv/p\})\), with
\(B_2(X)=X^2-X+1/6\). If \(bv\ne0\bmod p\) its average along
the line is \(-p\), by summing over the nonzero residues, and
the leading coefficient is a root of unity. For \(bv=0\bmod p\)
the order is \(p^2\) and the leading coefficient is a root of
unity times \((1-\zeta_p^i)^{12p}\), \(i\ne0\bmod p\).
The average-order difference is \(p^2+p\), and the valuation
difference is \(12p/(p-1)\) at \(p\) and zero elsewhere.
By the rank assertion, a positive power of \(U\) is a product
of integral powers of these units times a constant. Thus the
difference between the two sides of \Eq{7.4} is independent of
\(v\). Both averages over all cusps are zero by \Eq{7.3}, proving
equality. Changes of parameter by roots of unity preserve valuations.

\subsection{Gauss valuations and the bound at an arbitrary point}\slabel{7.4}
Let \(f=(Q_1Q_2)^{A_0}R\). To pass from one coefficient to the
minimum over the double series we first need bounded denominators.
We verify this at any pair of cusps. Take
\(K=\Q(\zeta_p)\) and
\[
          \mathfrak R=\Z[\zeta_p][[Q]]\otimes_{\Z[\zeta_p]}K.
\]
Use the Tate morphism \(\Spec\mathfrak R\to C_p\)
of \cite[\S3.1, (3.1)]{Runge}. After inverting \(Q\) its
\(j\)-value is \(j(Q^p)\in\mathfrak R[1/Q]\), since the maps to
\(\PP^1\) agree at the generic point. Thus after this inversion
the morphism lands in the affine curve off the cusps, and regular
functions there have bounded denominators in the expansion.
All cusps are obtained by changes of basis. On the product of
the two affine opens \(R\) is regular, hence is a finite sum of
products of functions in separate variables by the tensor product
description of the coordinate ring. By \Eq{7.1} the indicated
powers remove all negative exponents.

Over a fixed number field the Gauss valuation of a bounded-denominator
series is its minimum coefficient valuation. It is additive on
products, since after extracting the minimum the power series ring
over the residue field is a domain. Multiply \Eq{7.2} by
\((Q_1Q_2)^{d_p A_0}\). The right side is integral and has
successive leading coefficient one on reading \(Q_1\) first and
\(Q_2\) second. On the left each factor has Gauss valuation at
most the valuation of its corresponding \(l(v)\), and the latter
valuations sum to zero. Equality follows term by term, giving
\begin{equation}\eqn{7.5}
    \nu_\ell^{\rm Gauss}(f)=[\ell=p]\frac{12\bar o(v)}{p^2-1}
                        \ge-[\ell=p]\frac{12pD}{p^2-1},
\end{equation}
since \(o(v)\ge-A_0\). Put
\[
 e=\max\left(0,\max_{\text{cusp pairs}}-\frac{12\bar o(v)}{p^2-1}\right),
                       \qquad \wt R=p^e R .
\]
Scale all the weights to make \(e\) integral.

\smallskip\noindent
\emph{Evaluation away from the cusps.}
Take the monic orbit polynomial over all \(G^2\)-translates of
\(\wt R\). Its \(s\)-th elementary symmetric coefficient is a
polynomial in the two \(j\)'s of individual degrees at most \(sD\),
with algebraic integer coefficients. Indeed regularity in the
interior gives polynomiality. The cusp expansions give the degree
bounds, then integrality by successive elimination of the highest
negative powers in each variable. Applying this monic equation at
any interior point gives
\begin{equation}\eqn{7.6}
                  \vord(\wt R)\ge
         -D\big(\max(0,-\vord(j_1))+\max(0,-\vord(j_2))\big).
\end{equation}
We call the excess over this bound divided by \(N_0\) the
finite-place gain of the positive relation.

\subsection{Simultaneous cusp factors}\slabel{7.5}
In the selected coordinates use the transported spaces and put
\[
 w(i,b,h)=\sum_{U=V,V^\perp}w_{ih,U}
        \left[\begin{pmatrix}i&b\\0&h\end{pmatrix}\bmod p\in U\right].
\]
Writing \(\ov{\Z}\) for the algebraic integers, we have
\begin{equation}\eqn{7.7}
 \begin{aligned}
 (Q_1Q_2)^{A_0}\wt R&=
       \prod_{\substack{i,h>0\\ b\bmod p}}
             (Q_2^h-\zeta_p^b Q_1^i)^{d_p w(i,b,h)}\,\mathcal U(Q_1,Q_2),\\
 \mathcal U&\in\ov{\Z}[[Q_1,Q_2]],\qquad \mathcal U(0,0)\ne0.
 \end{aligned}
\end{equation}
The valuation of \(\mathcal U(0,0)\) equals the middle expression of
\Eq{7.5} plus \([\ell=p]e\).

To verify the multiplicities at fixed degree, if the bottom left
entry \(c\ne0\), then \(\Im Xz\le k/\Im z\), so both heights
cannot tend to infinity in the selected coordinates. We are left
with triangular representatives of positive diagonal entries.
For fixed \(i,h\) the target cusp has width \(p\) and \(b\) is
taken modulo \(ph\). The \(h\) branches at a given \(b\bmod p\)
give exactly the roots of the displayed binomial, possibly permuted
on going around the first cusp. Their product is the local analytic
equation. For a generic first variable they are distinct at fixed
degree. Coincidence across degrees adds multiplicities as in
\Eq{7.1}. There are no other zero divisors here and no residual
fibre components. Thus the analytic quotient has nonzero constant
term.

The explicit product is monic in \(Q_2\) and all lower terms
contain \(Q_1\). Dividing successively in \(Q_1\) requires at
each step only division by a fixed power of \(Q_2\).
Analytic divisibility forces the remainders to vanish, giving
integral coefficients. The product has Gauss valuation zero
and successive leading coefficient one. In particular division
remains possible after extracting any common coefficient factor
from the left side locally. This proves the valuation assertion.
At a pair of poles the \(Q_i\) are \(p\)-th roots of the Tate
parameters with roots of unity chosen according to the given
level bases. We can therefore count \emph{all} the binomials in
the same function, including at \(\ell=p\).

\section{An archimedean bound for each marking}\slabel{8}

\subsection{Statement of the bound}\slabel{8.1}
Write \(L=\log p,\ \alpha_n=D_n/N_n\). To give the constants
a common form expand the kernel for a matrix with zero determinant
in terms \(P_{v_t}(y/t)\), where \(y\) uses the unmodified widths
\(A,B\). The vectors and their indices are
\[
 \begin{array}{c|l}
 \delta=2 & v_{1/m}=d^\circ\\
 \delta=1 & v_{1/2}=4b^*,\quad v_1=c,\quad v_2=b+d/2 .
 \end{array}
\]
In the first line we have divided the matrix by \(m\), as justified
in \Sec{8.3} below. In each case put
\begin{equation}
 \begin{aligned}
 H'_j&=2\sum_{\substack{1\le i\le j\\ i\ {\rm odd}}}(j+1-i)/i,
 &H_*&=\sum_{t,j}v_{t,j}\big(H'_j-(j+1)\log t\big),\\
 K_W&=6(\log B+q\log A)+(1.5+6H_*)(1+q).
 \end{aligned}                                                     \eqn{cost:green}
\end{equation}
On the diagonal \(H_*=\log m-.07412\), and for the two pairs
off the diagonal \(H_*\) lies in \((.03733078,.03733079)\)
and \((.10196371,.10196372)\), respectively.
For the actual marking and each of its conjugates, take level-one
fundamental representatives \(z,w\), of heights
\(v=\Im z,\ y=\Im w\), transporting the marking with the bases.

\begin{proposition}\label{prop:real}
For fixed \(p\) and width, as \(n\to\infty\), \Eq{6.4} holds and
uniformly in these representatives and markings
\begin{equation}\eqn{8.1}
 \begin{aligned}
 \frac{\log|\wt R_n(z,w)|}{N_n}
 &\le2\pi\alpha_n\big((v-1)_++(y-1)_+\big)+K_W\\
 &\hspace{3em}+[\delta=2]\,\frac{12p(1+q)}{p^2-1}L+o(1).
 \end{aligned}
\end{equation}
\end{proposition}
The norm in \Eq{7.2} gives an average over the target orbit.
Here the bound must hold for the particular marking prescribed by
the Galois isomorphism, or by \(J\). We construct a Green function
with the limiting zeros and cusp poles of \(\log|R_n|/N_n\).
This determines the limit as a distribution up to a constant.
The orbit average will determine that constant. Subharmonicity
then gives the upper bound for the individual marking, after
including the factor \(p^{e_n}\).

\subsection{Cancellation of the smooth terms}\slabel{8.2}
Begin with a single exponential identity in \Sec{6.2}. Let
\((a,s,b)\) run through
\((1,1/(mA),b_+),(q,1/(mB),b_-)\). For
\(\mathcal E(t)=\int_t^\infty\e^{-u}\,\dd u/u\) define
\begin{equation}\eqn{8.2}
 T(z,w)=-6\sum_{a,s,b} a
      \sum_{0\ne X\in M_2(\Z)}
        b(X)\e^{-2\pi sk}\mathcal E(\pi sD_X),\qquad k=\det X .
\end{equation}
This includes nonzero matrices zero modulo \(p\), both signs, and
nonpositive determinants. Keep \(D_X,R_X\) from \Sec{6.2}.
Write \(r,c\) for the rows of \(X\) and \(Q_z(i,j)=|iz+j|^2/v\).
Then
\[
             R_X=Q_z(r-(\Re w)c)/y+yQ_z(c).
\]
For \(D_X\ge1\) the product in the inner sum is bounded by
\(\e^{-\pi sR_X}/(\pi sD_X)\). Otherwise it is at most
\(C_s\e^{-\pi sR_X}(1+\log^+(1/D_X))\). For \(c\ne0\),
\(D_X=Q_z(c)|w-Xz|^2/y\), and for \(c=0\) it equals \(Q_z(r)/y\).
This gives absolute local \(L^1\) convergence in \(w\), uniformly
for \(z\) in compacta, by local integrability of the logarithm
and Gaussian decay. A point may lie on one or more graphs.

\smallskip\noindent
\emph{The point masses.}
For the positive Laplacian
\(\cL=-y^2(\partial_{\Re w}^2+\partial_y^2)\) we have
\(\cL D_X=-2R_X\), with hyperbolic gradient square
\(D_X(D_X+4k)\). Differentiating, including the point mass of
\(\log|w-Xz|\) for \(k>0\), gives in distributions for
hyperbolic area
\[
 \begin{aligned}
 \cL[-\half\e^{-2\pi sk} \mathcal E(\pi sD_X)]
     &=-\half f_s(X)-2\pi\e^{-2\pi sk}[k>0]\,\delta_{Xz},\\
 f_s(X)&=(1-\pi s(R_X+2k))\e^{-\pi s R_X}.
 \end{aligned}
\]
For the pairing of \Sec{6.2},
\(\wh f_s(Y)=-s^{-2}f_{1/s}(Y)\).
Indeed in the normalized real variables multiplying by \(R\)
gives the factor \(2/(\pi s)-R/s^2\) after transformation of
the Gaussian. The determinant is harmonic quadratic and gives
\(-\det/s^2\), since the dual adjugate transpose preserves the
determinant. By \Eq{transfer} the coefficient of the dual sum
at \(s=1/(mA)\) is \(-\rho s^{-2}=-q\), and
\(f_{1/s}(Y/M)=f_{1/(M^2s)}(Y)\).
Thus the smooth sums including zero cancel. Removing the origins
leaves the constant \(6(b_+(0)+qb_-(0))\).

\smallskip\noindent
\emph{Passage to the radial weights.}
Use the integral
\[
 \e^{-2\pi sk}\mathcal E(\pi sD_X)
             =\int_1^\infty\e^{-\pi s(2k+uD_X)}\,\dd u/u .
\]
Apply the same operations as in \Sec{6.3}, including all changes
of width and the parity sign in the off-diagonal case. On the
diagonal this replaces the exponential under the integral by
\(W(\pi s(2k+uD_X))\), preserving the nonnegative filters \(b\).
Off the diagonal it gives
\[
 -6\sum_{(U,X_0,a)}a\!\!\sum_{\substack{X\ne0\\X\bmod p\in U}}
    \int_1^\infty W_{k\bmod2}\big(\pi(2k+uD_X)/X_0\big)\,\dd u/u,
 \quad (U,X_0,a)=(S,A,1),(Z,B,q).
\]
This formula is valid for every determinant sign. Since
\(2k+uD_X\ge R_X\), the resulting \(T_W\) is nonpositive.
The smooth remainder in either case is \(6(1+q)\), by the weights
at zero. The distribution identities admit coefficient extraction
by absolute domination on a small complex circle using a slightly
wider Gaussian.
Write
\[
        \Del(w)=y^6|\Delta(w)|,\qquad
        \Delta(w)=\e^{2\pi\ii w}
                    \prod_{m\ge1}(1-\e^{2\pi\ii mw})^{24}.
\]
Since \(\cL\log\Del=6\), we get
\begin{equation}\eqn{8.3}
 U_W(z,w)=T_W(z,w)-(1+q)\log\Del(w),\qquad
                              \cL U_W=-2\pi\mu_z .
\end{equation}
The positive measure \(\mu_z\) puts mass \(24c_{k,U}\)
at the point of each positive-determinant left coset up to sign,
with \(c_{k,U}\) from \Eq{diagonal:weights} or \Eq{off:weights}.
The factor is 12 from \Eq{8.2} and two from sign.
There are no stabilizers in \(\HH\) at full level, so each local
branch is an ordinary graph. Even at special \(j\), at CM points
and on coincidences across degrees all the left cosets count.
The total mass is finite by the degree bound.

\subsection{Compactification and the total degree}\slabel{8.3}
Move a cusp to infinity and take \(\Re w\) in a fixed interval
of length \(p\). The horizontal integral of the absolute
contributions with \(c\ne0\) is \(O_{p,A,z}(\e^{-\epsilon y})\)
for some \(\epsilon>0\). In fact when \(y\ge1\)
\[
 \begin{aligned}
 R_X&\gg_{p,z} y|c|^2+|r|^2/y,\\
 \log^+(1/D_X)&\le C_z'+\log y+2\log^+(1/|w-Xz|).
 \end{aligned}
\]
The horizontal integral of the last term is uniformly bounded,
and the remaining Gaussian summations lose only polynomial factors.
The same estimates apply after coefficient extraction by taking
a wider Gaussian.

When the lower row is zero, on the diagonal only \(h=m\)
in \Eq{filter} occurs and the top row must be in \(mp\Z^2\).
Divide by \(m\), taking account of this scaling by \(v_{1/m}\).
Off the diagonal the kernel is \(W_0\). We thus have two
lattices \(\Lambda\) of allowed top rows, of indices \(d=p^2\)
and \(d=p^\delta\) in \(\Z^2\). Both of index \(p^2\) are
\(p\Z^2\), and one of index \(p\) is a line modulo \(p\).
Set
\[
 \begin{aligned}
 \theta_\Lambda(u)&=\sum_{r\in\Lambda}\e^{-\pi uQ_z(r)/d},\\
 C_\Lambda&=-1+\int_1^\infty(\theta_\Lambda(u)-1)(1+1/u)\,\dd u .
 \end{aligned}
\]
The normalized lattice has area one and its Euclidean dual is a
right-angle rotation of it. Thus
\(\theta_\Lambda(u)=u^{-1}\theta_\Lambda(1/u)\).
Split at one to obtain, as \(t\downarrow0\),
\[
 \sum_{0\ne r\in\Lambda}\mathcal E(\pi tQ_z(r)/d)
   =\int_t^\infty(\theta_\Lambda(u)-1)\,du/u
   =t^{-1}+\log t+C_\Lambda+o(1).
\]
The error is the negative of the dual tail integral from \(1/t\)
to infinity. It stays exponentially small after any fixed number
of logarithmic derivatives. For \((U,X_0,a)\) on the two sides
use \(t'=d/(X_0y)\) as the small argument \(t\) in this expansion.
For the term \(P_j(\cdot/t)\) extract \([u^j]\) after replacing
\(t'\) by \(t'(1+u)/(t(1-u))\) and multiplying by
\((1-u)^{-2}\). Thus the linear term acquires
\(t[u^j](1-u^2)^{-1}\), the constant and logarithmic terms
acquire \(j+1\), and the extra constant is
\(H'_j-(j+1)\log t\). Put
\[
 \mathcal I=\sum_t t\sum_{j\ {\rm even}} v_{t,j}
      =\begin{cases}\eta/m&\delta=2,\\ E_0&\delta=1.\end{cases}
\]
The equality follows by integrating the same generating
function in the radial variable. Also
\(\sum_{t,j}(j+1)v_{t,j}=1\). In both terms \(aX_0/d=A/p^2\).
Combining the rank-one contributions with \(\log\Del\)
in \Eq{8.3} cancels the \(\log y\) terms. We obtain along
horizontal lines at the cusp in question
\begin{equation}\eqn{8.4}
 \begin{aligned}
 U_W(z,w)&=2\pi\alpha y-
 6\sum_{(U,X_0,a)}a\left(\log(d/X_0)+C_\Lambda+H_*\right)
                                                       +o_{L^1}(1),\\
 \alpha&=1+q-\frac{6\mathcal I A}{\pi p^2}.
 \end{aligned}
\end{equation}
Here and below the diagonal triples are
\((\mT,A,1),(\mC,B,q)\).

\smallskip\noindent
\emph{Extension as a distribution.}
Compactify using \(Q=\exp(2\pi\ii w/p)\). Write \(\mathfrak D\)
for the distributional Euclidean Laplacian times area divided by
\(2\pi\), with \(\mathfrak D\log|Q|=\delta_0\).
On the compact curve we have
\begin{equation}\eqn{8.5}
           \mathfrak D U_W=\mu_z-p\alpha
                            \sum_{\mathfrak c}\delta_{\mathfrak c}
\end{equation}
where the sum is over cusps. To verify this, separate the linear
term \(-p\alpha\log|Q|\). The remainder has bounded horizontal
\(L^1\) norm and is locally integrable in the compact coordinate.
Apply a smooth cutoff to a test function in \(R<y<2R\).
The first and second cutoff derivatives cost \(O(R^{-1})\)
and \(O(R^{-2})\). Positive-order derivatives of the compact
smooth test decay exponentially there. Multiplying by the
horizontal bound and integrating in height makes all boundary
errors tend to zero. The measure tail tends to zero by finite
mass. This also excludes boundary distributions involving
derivatives of point masses.

There are \(d_p/p\) cusps, so testing by one gives
\(\mu_z(C_p)=d_p\alpha\). On the other hand
\[
 \mu_z(C_p)=24\sum_{k,U}c_{k,U}\deg_1 D(k,U)
           =\lim_n\frac{24D_n}{M_n}=d_p\lim_n\alpha_n .
\]
We have used the full-level mass throughout. The approximation
of \Sec{6.4} and degree domination now prove \Eq{6.4}.
Before taking coefficients, the same calculation off the
diagonal applies to \(m=1,2\) separately. For \(m=1\) it gives
\(1+q-6A/(\pi p^2)\), and for \(m=2\) it gives
\((1+q)/2-6A/(\pi p^2)\), since the rank-one kernel then is
\(\e^{-y/2}/2\) in the radial variable. In the latter calculation
the measures are signed with bounded total variation.

\subsection{Determining the additive constant by the finite norms}\slabel{8.4}
Write \(C_z\) for \(C_{\Z^2}\).
On averaging over the target markings, \(p\Z^2\) gives \(C_z\)
after normalization. For \(\delta=1\) the second lattice runs
uniformly over all \(p+1\) row lines modulo \(p\). Indeed changes
of target basis vary the column direction of a rank-one matrix
uniformly, and \(\psi^\#\) is invertible. Since every nonzero
residue row belongs to one line, the mean theta series is
\[
             \frac{\theta_{\Z^2}(u/p)+p\theta_{\Z^2}(pu)}{p+1}.
\]
Using the expansion in \Sec{8.3} at \(t/p,pt\) gives the mean
\(C_z+(p-1)L/(p+1)\) for \(C_\Lambda\).
Thus the target orbit average in \Eq{8.4} after removal of the
linear term tends in horizontal \(L^1\) to \(-c_W(z)\), where
\begin{equation}\eqn{8.6}
 c_W(z)=6\left\{(1+q)(C_z+H_*)+\log B+q\log A
                              -[\delta=1]\frac{2q}{p+1}L\right\}.
\end{equation}
Indeed \(\log(p^2/A)=\log B\), and
\(\log(p/B)+(p-1)L/(p+1)=\log A-2L/(p+1)\).
\smallskip\noindent
\emph{Convergence on tests of mass zero.}
Set \(u_n(z,w)=N_n^{-1}\log|R_n(z,w)|\), before rescaling by
\(p^{e_n}\). We claim for \(z_n\to z\) in \(\HH\) that
\begin{equation}\eqn{8.7}
            u_n(z_n,\cdot)\longrightarrow U_W(z,\cdot)+c_W(z)
\end{equation}
as distributions on the compact Riemann surface \(C_p\) in the second variable.

First compare their images under \(\mathfrak D\) using \Eq{7.1}.
For each fixed correspondence its fibre measure is a sum of
continuously moving local branches, retaining multiplicities
at coincidences. The degree bound controls the tail. Thus
\(\mathfrak D u_n\) converges weakly to \Eq{8.5} with bounded
total variation.

On a compact connected Riemann surface every smooth density of
mass zero is \(\mathfrak D\) of a smooth function, with a continuous
choice of inverse. To recall the argument, choose a smooth conformal
metric, divide by area and solve the Laplace equation on functions
of mean zero. Connectedness and Rellich compactness give Poincar\'e's
inequality. Otherwise a sequence of mean zero and norm one with
gradient tending to zero would have a subsequence converging in
\(L^2\) to a constant. Hence the gradient inner product gives a
unique mean-zero weak solution. Interior regularity on finitely
many conformal discs gives smoothness and continuous dependence
in all orders. Explicitly one may convolve the cutoff right side
in a disc with the plane fundamental solution, leaving a harmonic
remainder whose derivatives on smaller discs are controlled by its
\(L^2\) norm. This proves convergence of \(u_n-U_W\) to zero
on all tests of mass zero, also for such tests converging in the
smooth topology. We use solvability only on each fixed surface.

\smallskip\noindent
\emph{A test of mass one.}
To recover the constant, take a smooth density of mass one supported on
\(R<y<R+1\), \(R>2\), with uniform horizontal probability measure
of width \(p\) and a fixed translated vertical profile. Average
it over the target \(G\)-orbit. By \Eq{7.2} we can test \(u_n\)
by integrating for each content group the functions
\[
              \log|j(z_n)-j((iw+b)/h)|,\qquad
                               (i,b,h)\in\cA_{k,c}.
\]
For fixed \(i,h\), the allowed \(b\)'s are closed under
\(b\mapsto b+i\bmod h\). Each cycle makes the horizontal
average the full period mean at height \(iy/h\), with \(i\)
a positive integer. As a function of \(x=\e^{2\pi\ii w'}\),
\(x(j(w')-j(z_n))\) is holomorphic on the unit disc with constant
term one. By Jensen's formula the period mean minus \(2\pi iy/h\)
is nonnegative. This difference is \(O_z(1+k)\) uniformly for
\(y\ge2\). For sufficiently large \(iy/h\) it vanishes, uniformly
for \(z_n\) in a compact set. Otherwise the imaginary part after
reduction of \(w'\) is at most \(\max(iy/h,h/(iy))\), and the
cusp expansion of \(j\) gives the bound.

In each content group the sum of the linear coefficients \(i/h\)
is the size of the group. Over all contents this follows from
\(\sum_{ih=k}h(i/h)=\sigma_1(k)\). For individual groups divide
by the gcd and induct from lower degrees, subtracting the
nonprimitive groups to get the primitive one. By \Eq{7.2}
the subtracted term is therefore exactly \(2\pi\alpha_n y\).

At fixed \(k\) the difference vanishes once \(R\) is large enough.
The other terms are controlled uniformly by the exponential degree
tail with the factor \(1+k\). Thus for these tests of
\(u_n-2\pi\alpha_n y\), taking first the upper or lower limit
as \(n\to\infty\) and then \(R\to\infty\) gives zero.
From any mass-one test subtract the test just constructed for \(R\).
Use the mass-zero convergence on the difference and then let
\(R\to\infty\) in \Eq{8.4} and \Eq{8.6}. This proves \Eq{8.7}.

\subsection{The scaling cost and the order at matching cusps}\slabel{8.5}
Restore the subscript \(n\). On the diagonal we will use only \Eq{7.5}, giving
\(\limsup e_n/N_n\le12p(1+q)/(p^2-1)\) by \Eq{6.4}.
Off the diagonal a more precise calculation is needed.
Write \(v_1,v_2\) for the two cusp columns. When
\(v_2\not\parallel\psi v_1\), in these coordinates
\(\psi_{21}\ne0\). At fixed \(i,h\) there is exactly one admissible
\(b\bmod p\) in \(Z\), and in \(S\) there is one precisely when
\(p\mid i,h\). Thus reading the order in \(Q_2\) at \(Q_1=0\)
in \Eq{7.7} gives the same \(o(v_2)\) at all such cusps.

To evaluate the common order let
\(F(t)=\sum_{k\ge1}\sigma_1(k)\e^{-2\pi k/t}\). We also need
\[
 F_\epsilon(t)=\tfrac12\sum_{k\ge1}(-1)^k\sigma_1(k)\e^{-\pi k/t}
                  =3F(t)-2F(t/2)-F(2t)/2 .
\]
Here \(\sigma_1(2n)=3\sigma_1(n)-2[2\mid n]\sigma_1(n/2)\).
Logarithmically differentiating
\(\Delta(\ii/t)=t^{12}\Delta(\ii t)\) and using the product
for \(\Delta\) gives
\[
 \begin{aligned}
  24(F(t)+t^2 F(1/t))&=1+t^2-6t/\pi,\\
  24(F_\epsilon(t)+t^2 F_\epsilon(1/t))&=(1+t^2)/2-6t/\pi,
 \end{aligned}
\]
the second by the displayed linear combination.
A binomial contributes \(h\) to the order at issue. With
\(p\mid i,h\) on the first side, division of both by \(p\)
preserves parity of \(ih\). Let \(t=A/p^2=1/B\), so \(pt^2=q\).
For the ordinary exponential, the limiting order after division
by the normalizing scale is
\[
   24p(F(t)+t^2 F(1/t))-p(1+q-6t/\pi)=-q(p-1).
\]
The subtraction is the order of the clearing power, using
\Sec{8.3}. For the parity exponential the same calculation with
\(F_\epsilon\) and \((1+q)/2\) gives \(-q(p-1)/2\).
All sums here converge with exponentially decreasing tails.
Under the operations of \Sec{6.3} the multiplier of \(-q(p-1)\)
in the combined expression is exactly the value at zero of the
second-side kernel without \(q\), namely \(W_0(0)=1\).
Consequently \(o_n(v_2)/N_n\to-q(p-1)\) in the nonparallel case.
By \Eq{7.3} the mean on the parallel line is \(-p\) times the
common mean on the other \(p\) lines. Hence
\begin{equation}\eqn{8.8}
 \lim_n\frac{e_n}{N_n}=\frac{12q}{p+1},\qquad
 \lim_n\frac{e_n+12\bar o_n(v_2)/(p^2-1)}{N_n}=12q
                   \quad(v_2\parallel\psi v_1).
\end{equation}
The first limit measures the cost at infinity of multiplication
by \(p^{e_n}\). The second gives the common \(p\)-order of the
integral series at matching cusps. Its use at the points under
consideration requires the comparison with an integral model
in \Sec{15}.

\subsection{Bounds from the modular discriminant}\slabel{8.6}
For a reduced point of imaginary part \(y\), put \(u=\e^{-2\pi y},\ e(u)=240u(1+4u+u^2)/(1-u)^5\),
\(b(u)=24u/(1-u)^2\). The series for \(E_4\) gives
\[
 |E_4-1|\le240\sum_{n\ge1}\frac{n^3u^n}{1-u^n}\le e(u),\qquad
               \big|\log|\Delta|+2\pi y\big|\le b(u)
\]
by the product formula for \(\Delta\) in the second estimate.
These estimates will also be used for the normal coefficient in
\Sec{9} and the theta determinant in \Sec{13}.

\subsection{Subharmonicity and extension to the cusps}\slabel{8.7}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:real}]
First take both reduced heights at most one. For \(z_n\to z\),
\(w_n\to w\), use a smooth nonnegative radial probability kernel
of fixed small radius around \(w_n\) in a coordinate disc.
The function \(u_n\) is subharmonic in the interior, so its value
is at most the mean. Apply \Eq{8.7} with the moving test and
use \(T_W\le0\). Letting the radius tend to zero gives
\[
       \limsup_n u_n(z_n,w_n)\le c_W(z)-(1+q)\log\Del(w).
\]
This uses the original marking. Compactness and the finite
number of markings make the bound uniform. Orbit averaging was
used only to determine the constant.

For reduced \(v\le1\), \(Q_z\) has minimum at least one off zero.
One-dimensional Poisson summation in the second coordinate bounds
a translated Gaussian sum by the sum at zero. Consequently
\[
 \begin{aligned}
 \theta_{\Z^2}(1)-1&\le
 (1+2r_0/(1-r_0^3))(1+2t_0/(1-t_0^3))-1<.233,\\
 r_0&=.066>\e^{-\pi\sqrt3/2},\qquad t_0=.0433>\e^{-\pi}.
 \end{aligned}
\]
Here \(n^2\ge1+3(n-1)\) for integers \(n\ge1\). For \(u\ge1\)
we can multiply the bound by \(\e^{-\pi(u-1)}\), giving
\(C_z\le-1+.466/\pi<-.84\). Since \(\sqrt3/2\le y\le1\),
the discriminant product gives
\[
 -\log\Del(w)\le
 2\pi y-6\log y+24\e^{-2\pi y}/(1-\e^{-2\pi y})^2<6.5 ,
\]
as is seen by convexity and the two endpoints. Now
\(6.5-6\cdot.84<1.5\). Off the diagonal \Eq{8.8} makes the
rescaling cost cancel the last term of \Eq{8.6}. On the diagonal
apply \Eq{7.5}. This proves \Eq{8.1} in the compact range.

If \(y>1\) fix the first point and apply the maximum principle to
\(Q_2^{pD_n}\wt R_n\). By translation the boundary \(y=1\)
is covered by the reduced region with the transported markings.
This adds \(2\pi\alpha_n(y-1)\). Repeat in the first variable
to complete the proof.
\end{proof}

\subsection{The product formula off the diagonal}\slabel{8.8}
For geometrically nonisogenous curves \(\wt R_n(P,Q)\ne0\)
because every interior zero lies on an isogeny graph. Let \(K_n\)
be a number field containing the value, the bases and all
coordinates needed. For \(w\mid\ell\) normalize \(\nu_w(\ell)=1\).
The average of the gain from \Sec{7.4} is
\[
 G_{\ell,n}=
 \sum_{w\mid\ell}\frac{[(K_n)_w:\Q_\ell]}{[K_n:\Q]}\,
              \frac{\nu_w(\wt R_n(P,Q))}{N_n}
    +\alpha_n\big(\nu_\ell(b_E)+\nu_\ell(b_F)\big)\ge0 .
\]
Define
\[
 R_{\infty,n}=\frac1{[K_n:\Q]N_n}
        \sum_{\iota:K_n\hookrightarrow\C}\log|\iota(\wt R_n(P,Q))| .
\]
Both conjugate embeddings are counted. The product formula for
this finite algebraic value gives
\[
             \sum_\ell G_{\ell,n}\log\ell
                =R_{\infty,n}+\alpha_n(\log b_E+\log b_F).
\]
The terms on the left are nonnegative. Given
\(0\le G_\ell\le\liminf_nG_{\ell,n}\), take the lower limit on
each fixed finite subsum, then the supremum of all such sums.
We obtain
\begin{equation}\eqn{8.9}
             \sum_\ell G_\ell\log\ell
           \le\limsup_n R_{\infty,n}+\alpha(\log b_E+\log b_F).
\end{equation}
This retains both reduced denominators. In \Sec{15} we will
extract a common vertical order from \(G_p\), and in \Sec{19}
use the individual marking estimate on the right. The diagonal
requires removing the scalar graphs before taking a product
formula.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{The first nonzero coefficient on the diagonal}\slabel{9}

Suppose that \(E\) carries the diagonal marking of \Sec{1.4}.
The value of a correspondence function at \((E,E)\) is of
no use when its divisor contains the diagonal. We remove all
scalar graphs, then restrict to the diagonal. The resulting
coefficient is nonzero because \(E\) has no complex multiplication.
To compare its size at all places we need both the total removed
multiplicity and the change it makes in the pole orders.
These enter with different signs in \Eq{9.3}.

We first treat the range \(p\ge P=211\). For each of two
choices of \(m,R\) use \Eq{diagonal:weights}, taking
\[
 \begin{aligned}
 &s=(p/P)^{1/3},\qquad r=R/s,\qquad q=r^2,\\
 &A=rp=A_0s^2,\qquad B=p/r=B_0s^4,\qquad A_0=RP,\quad B_0=P/R .
 \end{aligned}
\]
In particular \(u=q\sqrt{B/2}=R^2\sqrt{B_0/2}\) is independent
of \(s\). Each row in the table specifies a separate use of the
product formula for the same marking. We shall combine the two
bounds in each case using the last column.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Case& \(m\)&\(R\)&Weight\\
\midrule
\(j\in\Z\)& 2&.08&.35\\
          &12&.22&.65\\
\(j\notin\Z\)&2&.16&.15\\
          &12&.25&.85\\
\bottomrule
\end{tabular}
\end{center}
We keep the subscript on the functions \(R_n\), use \(P_W\) for
the polynomial in \Eq{6.3}, and write \(j=a_0/b_0\) in lowest
terms with \(b_0>0\).

\subsection{Removing all scalar multiplicities}\slabel{9.1}
Use the same full-level basis on both sides in the functions
\(\wt R_n\) of \Sec{7}. The multiplicity along the diagonal is
\[
           m_n=d_p\sum_{b\ge1}\big(w_{b^2,\mathfrak C,n}
                          +[p\mid b]w_{b^2,\mathfrak T,n}\big).
\]
Indeed \(\mathfrak C\) contains all scalars and \(\mathfrak T\)
only the zero scalar. At any characteristic-zero non-CM point,
with the curve and basis the same on both sides, only integer
endomorphisms occur. Each scalar up to sign gives one branch
and its contributions over degrees and spaces add by \Eq{7.1}.
When \(p\mid b\) we must remove the multiplicity in \emph{both}
spaces. At a CM point we may first divide out the entire diagonal
in the two-variable local ring. Additional nonscalar graphs then
give zeros on restriction to the diagonal.

Define
\begin{equation}\eqn{9.1}
 B_n(z)=\left(\frac p{2\pi\ii}\right)^{m_n}
       [\xi^{m_n}]\wt R_n(z,z+\xi),\qquad
 \rho_n(z)=B_n(z)^6/\Delta(z)^{m_n}.
\end{equation}
Under simultaneous changes on the diagonal \(B_n\) transforms with
weight \(2m_n\). Thus \(\rho_n\) has weight zero and is holomorphic
in the interior. It is nonzero at the non-CM point in question.
For a local parameter \(u\) at the point, with
\(j'(0)=dj/du|_0\ne0\), put
\(b_n=[u^{m_n}]\wt R_n(P_0,P_u)\). Then
\begin{equation}\eqn{9.2}
       \rho_n(P_0)=b_n^6p^{6m_n}
              \left(\frac{j^4(j-1728)^3}{j'(0)^6}\right)^{m_n}.
\end{equation}
This follows by changing through the parameter \(j_2-j_1\) and using
\[
                \frac{((2\pi\ii)^{-1}dj/dz)^6}{\Delta}
                                            =j^4(j-1728)^3 .
\]
Indeed \(j=E_4^3/\Delta,\ E_4^3-E_6^2=1728\Delta\) in the usual
normalization with Eisenstein series of constant term one, and
\((2\pi\ii)^{-1}dj/dz=-j E_6/E_4\).
For the latter identity \(E_4(dj/dz)/(2\pi\ii j)\) is a holomorphic
weight-six form with constant term \(-1\), hence is \(-E_6\).
Consequently \Eq{9.2} is an identity of characteristic-zero
algebraic local rings, compatible with conjugation of pairings
and usable at every finite place. At special interior points
\Eq{9.1} gives the regular extension.

At the same cusp set \(Q_1=Q,\ Q_2=Q(1+u)\). The coefficient
of \(u^{m_n}\) in \(\wt R_n\) is exactly \(B_n\), since
\(\xi=p\log(1+u)/(2\pi\ii)\). For each positive scalar \(b\)
in \(\mathfrak C\), \Eq{7.7} supplies the factor
\[
                       Q_2^b-Q_1^b=Q^b((1+u)^b-1).
\]
The first coefficient retains \(Q^b\). We remove all the
diagonal multiplicities in \(\mathfrak T\) as well, claiming
this saving in \(Q\)-order only for \(\mathfrak C\).
The remaining factors, the integral series and
\((1+u)^{-pD_n}\) preserve integrality. As \(\Delta\) has
\(Q\)-order \(p\), \(\rho_n\) has integral expansion coefficients
and pole order at every cusp divided by \(6pN_n\) at most
\begin{equation}\eqn{9.3}
       \lambda_n=2\alpha_n+\frac{m_n}{6N_n}
          -\frac{d_p}{pN_n}\sum_{b\ge1} b\,w_{b^2,\mathfrak C,n}.
\end{equation}
The bound holds for all simultaneous translates of the marking.
In particular \(\lambda_n\ge0\), since otherwise a nonzero
function on the compact curve would be holomorphic with zeros.
The monic orbit argument of \Sec{7.4} therefore gives
\[
               \vord(\rho_n)/(6N_n)
                         \ge-\lambda_n\max(0,-\vord(j)).
\]
At nonpoles the divisibility of the leading coefficients of the
scalar graphs will give a further gain, proved together with the
nonscalar gains in \Sec{10.2}.

\subsection{Total multiplicity along the scalar line}\slabel{9.2}
We first estimate a shifted sum, to be used also on parallel
lines in the local estimates. For \(T^2\ge B/(2m)\), real
\(\tau\) and \(y\ge0\), \(\Phi\) of \Eq{diag:phi} satisfies
\begin{equation}\eqn{9.4}
 \left|T^{-1}\sum_{b\in\Z+\tau}W(y+\pi b^2/T^2)-\Phi(y)\right|
             \le10^3\e^{-\pi T^2/2-y/2}.
\end{equation}
By shifted Poisson summation, completing the square and translating
the Gaussian contour, each nonzero frequency \(n\) has modulus
\[
 \e^{-y-v}\left|\int_\R P_W(y+(x-\ii\sqrt v)^2)
                                    \e^{-x^2}\,\dd x/\sqrt\pi\right|,
                            \qquad v=\pi n^2T^2 .
\]
Odd powers of \(x\) integrate to zero. In degree \(j\) take
\(a+b+h=j\). After removing \(\e^{-(y+v)/2}\), use
\(y^a\e^{-y/2}\le(2a)^a\), likewise for \(v^b\), with \(0^0=1\).
The remaining bound is
\[
 \sum_{j=0}^4 |[x^j]P_W(x)|
  \sum_{a+b+h=j}\binom ja\binom{2(j-a)}{2h}
          (2a)^a(2b)^b\frac{(2h)!}{4^hh!}
                             =41693623/800000<53 .
\]
As \(\e^{-\pi B/(4m)}<1/2\), the sum of the Gaussian bounds over
both frequency signs is at most four times the first one.
This proves \Eq{9.4}, retaining the dependence on \(y\).

For \(W_X(b)=W(2\pi b^2/X)\), the commuting scalar sums are
\[
 \begin{aligned}
 \sum_{b\ge1}c_{b^2,\mC}
    &=\frac q2\sum_{b\ge1}\big(W_{B/m}(b)+W_{4B/m}(b)\big),\\
 \sum_{b\ge1} b c_{b^2,\mC}
    &=\frac q2\sum_{b\ge1}b W_{4B/m}(b).
 \end{aligned}
\]
Indeed \(-1\) is a nonsquare modulo 3 and modulo 4. Only \(d=1\)
and, for odd \(b\), \(d=2\) occur in \Eq{diagonal:weights}.
Remove the even terms from the latter progression.
In the first sum take \(\tau=0,\ y=0\) in \Eq{9.4} and subtract
the origins. For each \(d\mid m\) the term in \(c_{p^2b^2,\mT}\)
is bounded by \(2\e^{-3\pi B b^2/(2m)}\) by \Sec{planes:parity}.
Thus
\begin{equation}\eqn{9.5}
 \begin{aligned}
 J_C&=\frac{3J_1}{2\sqrt m},\qquad M=12uJ_C+.001,\\
 \mu_0&=\lim_n m_n/N_n
      =24\sum_{b\ge1}\big(c_{b^2,\mC}+c_{p^2b^2,\mT}\big)
                       \le M-12q .
 \end{aligned}
\end{equation}
Indeed with \(\tau(m)\) the number of divisors, the total error
is at most
\[
       48\cdot10^9 u\,\e^{-\pi B/(4m)}
                   +96\tau(m)\e^{-3\pi B/(2m)}<.001 .
\]
It suffices to check \(B=B_0\) for the four rows. Here \(M\) is
an upper bound, independent of the denominators \(M_n\).

\subsection{The slope at the cusps}\slabel{9.3}
Put \(g(x)=xW(2\pi x^2)\), \(D=P_W'-P_W,\ D_2=D'-D\).
For \(y=2\pi x^2\),
\[
 \int_0^\infty g(x)\,\dd x=\eta/(4\pi),\quad
 g'=\e^{-y}(P_W+2yD),\quad g''=4\pi x\e^{-y}(3D+2yD_2).
\]
The three positive zeros of \(3D+2yD_2\) are isolated in
\(10^{-6}[i,i+1]\) for the indices \(1657554,\ 7912414\)
and \(11455395\).
For an elementary check, the signs at the ends are opposite.
Partition at \(0,1/4,\ldots,32,\infty\). The total number of sign
changes of the coefficients on the resulting intervals is three,
using \((1+t)^d f((a+bt)/(1+t))\) for the polynomial \(f\)
of degree \(d\) on \([a,b]\), and \(f(32+t)\) on the last one.
No cut is a zero. Evaluation on the three smaller intervals
gives a sum of \(|g'|\) at the extrema below .492. Its endpoint
values are one and zero, so \(\int_0^\infty|g''|<2\).
For step size \(h=(4B/m)^{-1/2}\) the trapezoid error kernel
on each interval \([a,a+h]\) is bounded by \(h^2/8\).
Using \(g(0)=0\) and the first moment above gives
\[
          \frac{24}p\sum_{b\ge1}b c_{b^2,\mC}
                    \ge\frac{12\eta R}{m\pi s}-\frac{3q}p.
\]
Take
\[
 Z=2.0012+2uJ_C,\qquad K=\frac{12\eta R}{m\pi},
                \qquad\lambda(s)=Z-K/s .
\]
By \Eq{6.4}, \Eq{9.3}, \Eq{9.5} and
\(3R^2/P+.001/6<.0012\), for all our rows
\begin{equation}\eqn{9.6}
  2\alpha+\mu_0/6\le Z,\qquad
      \lim_n\lambda_n\le\lambda(s),\qquad 0<K<Z<4 .
\end{equation}
The second inequality uses the gain in the actual pole order.

\subsection{A common boundary for both real ranges}\slabel{9.4}
We impose a floor of \(22\) on the real part of the height.
The finite contribution is unchanged. Write
\[
 h^\dagger=\log b_0+\max(h_\infty,22)
                   =\log\max(|a_0|,\e^{22}b_0).
\]
Set
\[
 K_0=K_W\big|_{s=1},\qquad
 \sigma(p)=\frac{12p(1+q)}{p^2-1}\log p,\qquad L=\log p .
\]
Then \(K_W\le K_0+24\log s\). Indeed
\(s^{-2}\log(A_0s^2)\) decreases since \(\log A_0>1\),
and \(1.5+6H_*>0\). Also \(\sigma(p)\) decreases. At \(P\),
\begin{equation}\eqn{9.7}
       4\pi\left(1-\frac{6\eta R}{\pi mP}\right)-\sigma(P)
                                                  >12+.02(1+R^2).
\end{equation}
The numerical checks up to here are in \texttt{graph/radial.py}.

For each marking, on the line \(v=\Im z=7/2\) consider
\(\xi\mapsto\wt R_n(z-\xi,z+\xi)\).
On \(|\xi|\le5/2\) both imaginary parts are at least one and their
sum is seven. The local diagonal factor \((w-z')^{m_n}\)
shows that the coefficient of \(\xi^{m_n}\) is \(2^{m_n}\)
times the leading coefficient with fixed first point.
Take the subharmonic mean on this circle after removing
\(\xi^{m_n}\) and apply \Eq{8.1}. Uniformly along the boundary,
\[
 \begin{aligned}
 \frac{\log|\rho_n(z)|}{6N_n}
 &\le\alpha_n(14\pi-4\pi)+K_W+\sigma(p)\\
 &\hspace{1em}+\frac{m_n}{N_n}
       \left(L-\log(10\pi)-\tfrac16\log|\Delta(z)|\right)+o(1).
 \end{aligned}
\]
The factor \(10\pi\) is the product of \(2\pi\), the relative
speed two and the radius \(5/2\).

For \(v\ge7/2\) use \(u=\e^{-2\pi v}\le\e^{-7\pi}<10^{-9}\).
The estimates of \Sec{8.6}, with
\[
         e(u)=240u(1+4u+u^2)/(1-u)^5,\qquad b(u)=24u/(1-u)^2,
\]
give \(-3\log(1-e(u))+b(u)<.001\). In particular for the
corresponding \(j\),
\[
        \big|\log|\Delta(z)|+2\pi v\big|<.001,\qquad
                           |h_\infty-2\pi v|<.001 .
\]
As \(\log(10\pi)-.001/6>3.44\) and \(L>3.44\), the upper limit
on the boundary is at most
\begin{equation}\eqn{9.8}
               7\pi Z+K_W+\sigma(p)-4\pi\alpha+M(L-3.44).
\end{equation}

\smallskip\noindent
\emph{The two sides of the boundary.}
For each \(n\) remove the cusp regions \(v>7/2\). This leaves
a compact bordered surface on which \(\rho_n\) is holomorphic.
The maximum principle uses the same boundary bound throughout
the remaining surface. In each cusp region first multiply by
\[
                   Q^{\lceil6pN_n\max(\lambda_n,\lambda(s))\rceil}
\]
and apply the maximum principle again. Equations \Eq{9.3}
and \Eq{9.6} remove the poles, with normalized slope tending to
\(\lambda(s)\). To pass from \Eq{9.8} to any fixed interior point
we thus add at most \(\lambda(s)(2\pi v-7\pi)_+\).
Since \(7\pi<22\) and \(0<\lambda(s)\le Z<4\),
\[
 7\pi Z+\lambda(s)(2\pi v-7\pi)_+
       \le22K+\lambda(s)\max(22,h_\infty)+.004 .
\]
When \(v\le7/2\) this only uses \(7\pi Z=7\pi(\lambda(s)+K/s)\).
Thus \Eq{9.7} absorbs the error, giving for every marking
\begin{equation}\eqn{9.9}
 \limsup_n\frac{\log|\rho_n|}{6N_n}
 \le\lambda(s)\max(22,h_\infty)+K_0+24\log s-12+M(L-3.44)+22K .
\end{equation}

\subsection{The diagonal product formula}\slabel{9.5}
Let \(G_\ell^{\rm diag}\) be any nonnegative lower bound for
the lower limit of the conjugate average of
\[
 \frac{\nu_\ell(\rho_n)}{6N_n}+\lambda_n\nu_\ell(b_0),
\]
with the valuation extended to each conjugate as in \Sec{8.8}.
This expression is nonnegative by the bound following
\Eq{9.3}. Take the product formula
at each \(n\) for the same nonzero \(\rho_n\). Only then apply
\Eq{9.6} and \Eq{9.9} and pass to lower limits on finite subsums.
We obtain
\begin{equation}\eqn{9.10}
 \sum_\ell G_\ell^{\rm diag}\log\ell
      \le\lambda(s)h^\dagger+K_0+24\log s-12+M(L-3.44)+22K .
\end{equation}
Here \(L=\log P+3\log s\).
In particular the upper bound contains \(\lambda(s)\log b_0\)
even if \(|j|<1\). In \Sec{12.1} we use the size of the denominator
in the nonintegral case to absorb the increase
\(h^\dagger-h=(22-h_\infty)_+\) in the height comparison.

\section{Horizontal orders at integral invariants away from \texorpdfstring{\(p\)}{p}}\slabel{10}

Here \(\ell\ne p\) and the two invariants are integral at \(\ell\).
Write \(O=W(\ov{\F}_\ell)\) and let \(A_1,A_2\) be the geometric
special fibres after obtaining good reduction. Both level bases
are transported through the same embedding. We want to count the
isogenies \(A_1\to A_2\) satisfying the congruences of \Sec{6.1}
with their prescribed multiplicities.

We use a separate deformation parameter on each side, even on
the diagonal. This lets us extract the horizontal factors in
\(O[[S,T]]\) before evaluating at the given curves. The common
estimate is \Eq{10.3}. Off the diagonal we also keep track of the
elementary divisors of the kernel. We end by describing the
inertia action and the normalization of the lattice sums that
will be used with this estimate.

\subsection{Coordinates on the two deformation spaces}\slabel{10.1}
For \(\ell\ge5\) use \(y^2=x^3+a_4x+a_6\). Normalize one unit
coefficient by a fourth or sixth root. Use for the parameter
the other coefficient minus a fixed unramified lift of its residue.
At reduced \(j=0\) take \(a_6=1\), at \(1728\) take \(a_4=1\),
and in the general case we can take \(a_6=1\).
After fixing the special-fibre identification the change near
the identity is unique by Hensel's lemma. From
\(j=1728\cdot4a_4^3/(4a_4^3+27a_6^2)\) we obtain
\begin{equation}\eqn{10.1}
                  \frac{j^4(j-1728)^3}{(dj/dS)^6}
                           \quad\text{is a unit on the slice}.
\end{equation}
At simultaneous zeros cancel the common powers as rational functions.

\smallskip\noindent
\emph{The long equation at two and three.}
For \(\ell=2,3\) start with the good long equation
\[
               y^2+a xy+c y=x^3+b x^2+d x+e
\]
and define
\[
 \begin{aligned}
 B&=a^2+4b,\qquad C=ac+2d,\qquad D=c^2+4e,\\
 u&=B^2-24C,\qquad v=-B^3+36BC-216D,\qquad
                                  \Delta=(u^3-v^2)/1728 .
 \end{aligned}
\]
Write \(z_0,\ldots,z_4=a,b,c,d,e\). The derivative matrix of
the new coefficients under
\(x=U^2x'+r,\ y=U^3y'+sU^2x'+t\) with respect to
\((U,r,s,t)\) at the identity is
\[
 M=\begin{pmatrix}
 -a&0&2&0\\
 -2b&3&-a&0\\
 -3c&a&0&2\\
 -4d&2b&-c&-a\\
 -6e&d&0&-c
 \end{pmatrix}.
\]
Writing \(M_{\wh i}\) for deletion of row \(i\), direct expansion
and \(j=u^3/\Delta,\ j-1728=v^2/\Delta\) give
\begin{equation}\eqn{10.2}
 \begin{aligned}
 F_{z_i}&=(2u\partial_{z_i}v-3v\partial_{z_i}u)/1728
                                      =-(-1)^i\det M_{\wh i},\\
 \partial_z j&=u^2v F_z/\Delta^2,\qquad
 \frac{j^4(j-1728)^3}{(\partial_z j)^6}=\Delta^5/F_z^6 .
 \end{aligned}
\end{equation}
For nonzero reduced \(j\) use \(z=e\), so \(F_e=-u\) is a unit.
For reduced \(j=0\) use the following centres. Equal \(j\) over
the algebraically closed residue field gives isomorphic curves.
\begin{center}
\begin{tabular}{cccc}
\toprule
\(\ell\)&Centre&Varying coefficient&\(F_z\) at the centre\\ \midrule
2&\(y^2+y=x^3\)&\(a\)&\(-9\)\\
3&\(y^2=x^3-x\)&\(b\)&\(-16\)\\
\bottomrule
\end{tabular}
\end{center}
Fix unramified lifts of the other four coefficients. Let \(S\)
be the difference of the varying coefficient from the centre.
Given a residue identification, first lift the change of variables
integrally. The invertible four-row minor gives a unique
normalization to the slice by multivariate Hensel lifting.
Use \(T\) similarly on the second curve. This proves \Eq{10.1}
also at these primes. The specified bases lift uniquely from
the closed points since the \(p\)-torsion is finite \'etale.

\smallskip\noindent
\emph{Good models and the choice of identification.}
The same slices give potential good reduction when \(\vord(j)\ge0\). Choose a smooth
special-fibre equation for the prescribed residue of \(j\).
For a short slice \(j(S)\) is nonconstant on reduction. In the
ordinary small-characteristic slice \(u\) is independent of \(e\),
and \(\partial_e\Delta=v\equiv-B^3\) is a unit on reduction.
In the two special slices \(u\) reduces to \(a^4,b^2\), respectively.
Thus \(j(S)-j\) vanishes at the closed point and is nonzero modulo
\(\ell\) as a series. Weierstrass preparation gives a root of
positive valuation over a finite extension. The coefficients can
first be chosen over a finite unramified extension. Curves with
the same characteristic-zero \(j\) become isomorphic over a
finite extension, giving the good model.

Any generic isomorphism of good models extends integrally.
The discriminants show that the scaling is a unit.
Take two torsion points of sufficiently large prime order away
from \(\ell\), with distinct reduced \(x\)-coordinates.
Neither they nor their images reduce to the origin by finite
\'etaleness. The change of coordinates first gives \(r\) integral,
then \(s,t\) integral from the distinct \(x\)'s. The same holds
for the inverse. In particular the residue identifications and
inertia descent do not depend on the good equations chosen.

\subsection{Simultaneous horizontal factors}\slabel{10.2}
Pull \(\wt R_n\) back to the product of the slices. Independence
of the parameters and nonconstancy of the \(j\)'s give a pullback
on the characteristic-zero function field. By the monic polynomial
of \Sec{7.4} and normality the resulting function \(\cR\) lies
in \(O[[S,T]]\). The pairing field is unramified here.
On the diagonal take the same slice and the same basis.
The construction below allows \(\ell\) to divide an isogeny
degree. Write \(R=O[[S,T]],\ \mathfrak m=(\ell,S,T)\),
\(k_0=\ov{\F}_\ell\).

\begin{lemma}\label{lem:equation}
For each nonzero \(f:A_1\to A_2\) over \(k_0\), lifting \(f\)
between the two families is given by one equation
\(H_f\in\mathfrak m\) on complete local bases with specified
special fibre. The lifting, when it exists, is unique. We have
\(\ell\nmid H_f\), and \(H_f\) is squarefree. At fixed degree
distinct \(f\)'s up to sign have no common prime factor.
\end{lemma}
\begin{proof}
Set \(k=\deg f\). To represent the lift, choose a finite locally
free subgroup of rank \(k\) in the \(k\)-torsion of the source
and an isomorphism of its quotient with the target. We use
\cite[Propositions 1.1, 1.3 and 1.5]{Conrad} for isogenies,
kernels and compatibility of quotients with base change.
The kernel lies in the \(k\)-torsion by duality. To choose it,
take locally free quotients of rank \(k\) of the coordinate
algebra of that torsion group. The ideal and Hopf algebra
conditions on the quotient are closed conditions on the
Grassmannian, by vanishing of the relevant maps on the kernel.
The isomorphism is given locally by the four Weierstrass parameters
with invertible scale. We can use integral Weierstrass equations
over local bases by choosing bases of functions with poles at the
origin of orders at most one, two and three. Completing the resulting
scheme of finite type at the specified point gives a complete
local algebra \(B\) with an actual universal homomorphism.

Lifts are unique over a small extension with square-zero kernel
\(J\) killed by the maximal ideal. Their difference, after
translation to the origin of the target, gives a global function
on the special source with values in \(\operatorname{Lie}(A_2)
\otimes J\), hence a constant, zero by evaluation at the origin.
Induction and completeness give uniqueness. In particular the
relative tangent space vanishes. By Nakayama's lemma
\(\mathfrak m_B=\mathfrak m B\). Since the residue field is
unchanged, approximation to every order and completeness give
\(B=R/I\).

For a small extension the obstruction to lifting a homomorphism
lies in
\begin{equation}
 H^1(A_1,\OO_{A_1})\otimes_{k_0}\operatorname{Lie}(A_2)
                                      \otimes_{k_0}J .              \eqn{obstruction}
\end{equation}
Indeed smoothness of the target gives local lifts as maps
on affine opens of the source \cite[Tag 02H6]{Stacks}.
The differences on overlaps give the indicated \v Cech class
by translation invariance of the tangent bundle. If it vanishes,
adjust and glue, then translate to take the origin to the origin.
The difference for the group law gives a constant on the product
of two copies of the special source, hence vanishes again.
The construction is additive in the map and natural for base
change, in particular for Frobenius. It works also over a local
Noetherian base with kernel killed by the maximal ideal, since
the differences are supported on the special fibre.

Apply this to \(R/\mathfrak m I\to R/I\). The first two factors
in \Eq{obstruction} have tensor product of dimension one. If
\(\dim I/\mathfrak m I>1\), choose a one-dimensional quotient
killing the obstruction vector. Over the corresponding intermediate
complete ring the universal homomorphism lifts. This gives a
local \(R\)-map from \(B\) to that ring, impossible since \(I\)
still has nonzero image. Thus \(I\) is generated by one element.

If \(I\subseteq(\ell)\), there is such an isogeny over
\(k_0[[S,T]]\). For a fixed source over an algebraically closed
field, its subgroups of degree \(k\) acquire no new possibilities
under algebraically closed extension. The support lies in the
finite \(k\)-torsion, and the lengths at the points specify the
subscheme on a smooth curve. Taking the quotient would make
\(j(T)\) algebraic over \(k_0((S))\), contradicting nonconstancy
modulo \(\ell\) and independence of the variables. Hence
\(I=(H_f)\), \(H_f\ne0,\ \ell\nmid H_f\).

For a height-one prime \(\mathfrak q\) of \(H_f\) the fraction
field \(K\) of \(R/\mathfrak q\) has characteristic zero.
Both \(j\)'s are transcendental over \(\operatorname{Frac}O\).
If one were algebraic then both would be, since there is an
isogeny. Each nonzero relation in the corresponding variable
can be cleared of denominators and \(\ell\)-content. Weierstrass
preparation gives monic relations in \(S\) and \(T\), making
\(R/\mathfrak q\) finite over \(O\), whereas it has dimension two.
Likewise \(\partial_T j(T)\) cannot vanish in \(K\), since
preparation would then make \(T\) and \(j(T)\) algebraic.

If \(\mathfrak q^2\mid H_f\), reduction to \(K\) plus
\(\epsilon\partial_T\) defines a map to
\(K[\epsilon]/(\epsilon^2)\) still killing \(H_f\).
Base change of the universal homomorphism keeps the source
constant. The kernel is finite \'etale in characteristic zero
and lifts uniquely inside the constant torsion. Its quotient
cannot have changing \(j\), a contradiction. Thus \(H_f\)
is squarefree. At fixed degree two maps at this generic point
differ by sign, since a curve of transcendental \(j\) has no CM.
Equality up to sign extends over \(R/\mathfrak q\) by flatness
of the source and separatedness of the target, proving the last
assertion on specialization.
\end{proof}

Since \(p\)-torsion is finite \'etale, the matrix of a lift
on it equals \(f[p]\) in the lifted bases. Every prime factor of
\(H_f\), after inverting \(\ell\), thus maps into \(D(k,U)\)
if \(f[p]\in U\). A local equation of this effective Cartier
divisor has at least one order in the corresponding discrete
valuation ring. Using \Eq{7.1}, Lemma~\ref{lem:equation} and
unique factorization in \(R\), we obtain
\begin{equation}
 \prod_{f/\pm}\prod_{U:\ f[p]\in U}
             H_f^{\,d_p w_{\deg f,U,n}}\quad\mid\quad\cR.            \eqn{allH}
\end{equation}
The product is finite for each \(n\). Across different degrees or
markings common factors occur with added multiplicities already
in the divisor. At a fixed degree and marking they are separated
by the lemma.

\smallskip\noindent
\emph{Scalar factors.}
On the diagonal \(T-S\) divides \(H_{[b]}\) for each positive
integer \(b\), since this map lifts throughout the diagonal.
Its multiplicity is one and no nonscalar \(H_f\) is divisible
by \(T-S\), by the generic point argument. Write
\(H_{[b]}=(T-S)P_b\). We have the additional divisibility
\begin{equation}
                          P_b(S,S)\in bO[[S]].                      \eqn{P-b}
\end{equation}
To see this put \(T=S+\epsilon\) over
\(O[[S]][\epsilon]/(\epsilon^2,b\epsilon)\). Lift the identity
modulo \(\epsilon\) locally as maps, and compose on the target
with \([b]\). The differences on overlaps are killed by \(b\),
so we can glue and translate to preserve the origin. The group
law holds since the kernel of the extension is a copy of
\(O[[S]]/(b)\) and global functions on the product of the curves
over this quotient come from the base. Thus \([b]\) lifts,
giving \(\epsilon P_b(S,S)=0\), which proves \Eq{P-b}.

Write \(\cU=\cR/(T-S)^{m_n}\) on the diagonal and \(\cU=\cR\)
otherwise. The total exponent removed is exactly the one in
\Sec{9.1}. For actual parameters \(S_0,T_0\) put
\[
             \delta_\ell=\min(1,\vord(S_0),\vord(T_0)).
\]
Every \(H_f\) has valuation at least \(\delta_\ell\) there.
More generally take \(I_v\) to be the ideal of elements of
valuation at least \(v\) over a sufficiently large finite extension,
with \(v\) in the value group. If \(f\) lifts modulo \(I_v\)
then \(H_f\) has valuation at least \(v\). On the diagonal take
\(T_0=S_0\) only after extracting the factors. By \Eq{9.2},
\Eq{10.1}--\Eq{10.2} and \(\ell\ne p\),
\(\vord(\rho_n)/6=\vord(\cU(S_0,S_0))\). Hence in both cases
\begin{equation}\eqn{10.3}
 \frac{\vord(\cU(S_0,T_0))}{N_n}
 \ \ge\ \frac{d_p}{N_n}\sum_{f/\pm}\sum_{U:\ f[p]\in U}
                     w_{\deg f,U,n}\,v(f).
\end{equation}
On the diagonal take \(v([b])=\vord(b)\) using \Eq{P-b}.
For all other terms in the respective applications take
\(v(f)=\delta_\ell\) or any larger proved depth for \(H_f\).
In the limit \(d_p w_{k,U,n}/N_n\to24c_{k,U}\). We can first
retain any finite subsum. In particular, for the diagonal
case every prime factor of \(2\le b<P\) is away from \(p\)
and a nonpole by \Sec{1.5}. Thus the scalar terms alone give
\begin{equation}
 \sum_{\ell<P}G_\ell^{\rm scal}\log\ell\ \ge\
           24\sum_{2\le b<P}c_{b^2,\mC}\log b.                       \eqn{gain:scalar}
\end{equation}
These terms can be added to the nonscalar terms of the same
inequality.

\subsection{Elementary divisor types of one special isogeny}\slabel{10.3}
Let \(k=\deg f\). Off the diagonal we use another estimate for \(H_f\).
We describe prime factors of different kernel types inside
the single equation.

\smallskip\noindent
\emph{Lifting the kernel.}
Start with the source over \(O[[S]]\). Adjoin all its \(k\)-torsion
over the fraction field, and take the integral closure \(B'\)
in that finite splitting field. It is finite by excellence of
complete Noetherian local rings, and a complete local domain with
the same residue field by Henselianity and integrality.
Each generic \(k\)-torsion point extends to a section, by finiteness
and normality of the base. These sections reduce onto all geometric
points in the special fibre. Indeed their finite closed union
contains the dense generic fibre of the finite flat torsion group.

The prime-to-\(\ell\) part of the desired kernel lifts uniquely
by finite \'etaleness. Write \(\ell^a\Vert k\). We can arrange
for the generic \(\ell\)-part to be cyclic. In the supersingular
case take any cyclic subgroup of order \(\ell^a\), all of whose
points specialize to zero. In the ordinary case reduction gives
a surjection \((\Z/\ell^a)^2\to\Z/\ell^a\), which we make the
second projection. If the special kernel has \(\ell^b\) geometric
points in its \(\ell\)-part, take the cyclic group generated by
\((1,\ell^{a-b})\). It gives length \(\ell^{a-b}\) at each of
those points on specialization. For \(a=0\) use the trivial group.
A finite subscheme of a smooth curve is specified by its support
and these lengths, so the resulting specialization is precisely
\(\ker f\).

\smallskip\noindent
\emph{The quotient and its horizontal prime.}
Add the chosen sections as relative effective Cartier divisors.
The resulting subscheme is finite locally free. Its support is
quasi-finite and the curve proper, and on adding one section
the kernel in the exact sequence of structure sheaves is an
invertible sheaf on that section. The group conditions hold on
the generic fibre and extend by flatness of the subscheme and
its square. Use \cite[Proposition 1.5]{Conrad} to take the quotient
by this finite locally free subgroup, compatibly with base change.
Identify the special quotient with \(A_2\) using \(f\) and normalize
as in \Sec{10.1} over \(B'\), obtaining \(T_f\in\fm_{B'}\).
The target basis lifts from the prescribed special one and the
matrix on \(p\)-torsion is \(f[p]\). An integral Weierstrass
equation over this local base can be written by successively
choosing bases of the spaces of functions with poles at the
origin of orders at most one, two and three.

The map \(O[[S,T]]\to B'\) with \(T\mapsto T_f\) has image
finite over \(O[[S]]\), being a submodule of \(B'\) containing
\(O[[S]]\). Its image has dimension two, so its kernel is a
height-one prime avoiding \(\ell\). The lifted isogeny
shows that the prime divides \(H_f\). Several conjugate solutions
need not give several primes.
If
\(f=[\ell^j]f_j\), put \(d=\vord(k)-2j\). Lift \(f_j\) with
cyclic \(\ell\)-part as above and compose with \([\ell^j]\).
The generic kernel at \(\ell\) has elementary divisors
\((\ell^j,\ell^{j+d})\), by multiplying both Smith axes by
\(\ell^j\). Distinct \(j\)'s yield distinct horizontal primes.
Otherwise the same-degree isogenies at the common generic point
would agree up to sign and have the same kernel type.
Each type retains \(f[p]\), so we may count \(\delta_\ell\)
once for each available \(j\). The prime-to-\(\ell\) kernel is
unchanged.

If both curves are supersingular and \(d\ge1\), each such type
permits replacing \(\delta_\ell\) by \(\min(1,2\delta_\ell)\).
Indeed take two different cyclic subgroups in the full generic
\(\ell^d\)-torsion of the source. Both specialize to the prescribed
\(\ell\)-part and give different \(T\)-solutions in the maximal
ideal of a common finite complete extension ring. Equal solutions
would give isogenies agreeing up to sign generically and hence
equal kernels. Starting from the target with \(\wh f_j\) and then
dualizing likewise produces at least two distinct \(S\)-solutions
with the original special isogeny and kernel type.

Let \(H_j\) be the product of all distinct horizontal prime factors
from the two constructions, each taken once. If the coefficient
of \(T\) were a unit, the formal implicit function theorem would
give a unique solution near the origin, also over the extension
ring just used. The same holds for the coefficient of \(S\).
Consequently \(H_j\in(\ell,S^2,ST,T^2)\), giving the asserted
depth. The estimate is capped at one and counts no factor twice
on account of the number of roots.

\subsection{Depth from inertia and the Frobenius action}\slabel{10.4}
Take good models and residue identifications over a finite Galois
extension. Inertia acts on \(p\)-torsion through automorphisms of
the geometric special fibre by finite \'etaleness. If a degree-one
automorphism \(u\) acts by a scalar on \(p\)-torsion, then
\(u=\pm1\). Indeed for an integer lift \(c\), \(u-[c]\) factors
through \([p]\), so \(p^2\mid(\Tr u)^2-4\) by taking the
discriminant of this translated endomorphism. The degree form
gives \(|\Tr u|\le2\), with equality only for \(\pm1\).
In characteristic two \([-1]\) is still a nonidentity morphism.
The action of automorphisms on \(p\)-torsion is faithful.

Write \(H_\ell\) for the projective inertia image and
\(e_\ell=|H_\ell|\), using this notation henceforth for inertia
of the marked curves. For an inertia element acting by the minus
sign on the special fibre compose with \([-1]\) on the good model.
The resulting isomorphism preserves the special identification.
Uniqueness of the slice normalization shows that the projective
inertia kernel fixes the parameter. Thus each positive parameter
valuation is at least \(1/e_\ell\), by the value group after
passing to the maximal unramified base. This argument for the
parameter does not require the sign to preserve a basis. The
basis is uniquely lifted from the closed fibre separately.
The projective inertia kernels of the two curves agree. Hence
\begin{equation}\eqn{10.4}
                              \delta_\ell\ge1/e_\ell .
\end{equation}

Choose a common lift of arithmetic Frobenius. On each special
fibre \(A\) it is represented by relative \(\ell\)-Frobenius
followed by an isomorphism \(A^{(\ell)}\to A\). Denote the
result by \(\pi_A\), of degree \(\ell\) and zero differential.
Its matrix on \(p\)-torsion is that of the lift. The original
isomorphism intertwines the two such actions.
If \(e_\ell=1\), inertia acts by the same sign character on
both sides. We can twist simultaneously to kill it if needed.
Indeed this inertia character is invariant under local Galois,
and a lift of arithmetic Frobenius gives a continuous section
of the quotient onto \(\wh\Z\), so the character extends to a
local quadratic character. The common twist preserves \(j\), the
isomorphism and the geometric full-level moduli points.

For \(\ell\ge5\) the short equation gives, beyond the signs,
only automorphisms of order four at reduced \(j=1728\) and order
three or six at reduced \(j=0\). Thus \(e_\ell=1,2,3\).
At finite positive orders the nontrivial cases are
\[
 \begin{array}{c|c|l}
 e_\ell&\text{centre}&\text{condition}\\\hline
 2&1728&0<\vord(j-1728)<\infty,\quad 2\nmid\vord(j-1728)\\
 3&0&0<\vord(j)<\infty,\quad 3\nmid\vord(j).
 \end{array}
\]
Indeed after fourth- or sixth-root normalization the varying
coefficient has depth the displayed order divided by two or
three. Inertia on it acts by powers of the scaling root and
detects the projective automorphism exactly. At the exact
characteristic-zero centre the parameter is zero. Use the root of
the remaining nonzero coefficient to determine the twisting there.
We call a potentially good place \(\ell\ge5,\ \ell\ne p\) with
\(e_\ell>1\) a \emph{genuinely additive place}. In this range
positive numerator charges for nonspecial invariants can occur
only at such places. The exact special points carry no such charge.

\subsection{Automorphisms in characteristics two and three}\slabel{10.5}
In this subsection \(\ell=2\) or \(3\), and we put \(e=e_\ell\).
At an ordinary centre \(j\) is a unit, the only automorphisms
are the signs and \(e=1\). In these two characteristics the
supersingular centre is characterized by reduced \(j=0\).
For the long equation of \Sec{10.1}, at two we have
\(c_4\bmod2=a^4\) and a nonzero geometric two-torsion point
requires \(ax+c=0\). If \(a=0\), smoothness forces \(c\ne0\).
At three complete the square. The coefficient of \(x^2\) gives
the Hasse invariant and \(c_4\) reduces to its square up to a
unit. The ordinary automorphisms can be read off from the same
changes of variables. At two normalize \(a=1,\ c=d=0\).
They then have \(U=1,\ r=t=0,\ s^2+s=0\). At three normalize
the quadratic coefficient to one after completing the square
and eliminate the linear term. Only the signs remain.

On the supersingular centres of \Sec{10.1} substitution gives
the complete lists
\[
 \begin{array}{c|ll}
 \ell& (x,y)\ \text{maps to}&\text{conditions}\\\hline
 2 &(u^2x+r_0,\ y+u^2r_0^2x+t_0)
       &u^3=1,\ r_0^4=r_0,\ t_0^2+t_0=r_0^3\\
 3 &(u^2x+r_0,\ u^3y)
       &u^4=1,\ r_0\in\F_3 .
 \end{array}
\]
At two the eight elements with \(u=1\) form \(Q_8\), the six with
\(r_0\ne0\) squaring to \([-1]\). A diagonal element of order
three cycles the three noncentral axes. At three the group is
\(C_3\rtimes C_4\), with a generator of order four inverting the
translations of order three. Modulo signs these groups are
\(A_4,S_3\), respectively. Thus at two \(e\in\{1,2,3,4,12\}\)
and at three \(e\in\{1,2,3,6\}\).
We call the images of inertia on the geometric special fibres,
with the signs adjoined, the lifted groups. When \(\vp\)
identifies two residual representations, it also identifies
these groups by the faithfulness in \Sec{10.4}.

\subsection{Lifting through higher powers}\slabel{10.6}
In the diagonal case put
\begin{equation}
 v_{-1}=0,\qquad v_0=1/e_\ell,\qquad
 v_{i+1}=\min(1+v_i,\ell v_i),\qquad h_i=v_i-v_{i-1}.               \eqn{depths}
\end{equation}
Modulo \(I_{v_0}\) both models are obtained from the special
one by base change, so all \(f\)'s lift. If a map lifts modulo
\(I_v\), use smoothness to lift locally modulo
\(I_w,\ w=\min(1+v,\ell v)\). The differences on overlaps are
in the formal group with parameter in \(I_v\). An invariant
differential \(g(X)\,\dd X\) gives
\(g([\ell](X))[\ell]'(X)=\ell g(X)\). Thus the coefficients of
degrees one through \(\ell-1\) of \([\ell](X)\) are divisible
by \(\ell\). After multiplication by \(\ell\) the differences
vanish modulo \(I_w\). Glue, translate to preserve the origin
and apply the group law argument successively along the nilpotent
extension. It follows that any integer multiple of \([\ell^i]f\)
plus any scalar lifts to depth \(v_i\).
When we count such sets on several layers we add only lengths
\(h_i\). Even if one map occurs on several layers the sum of the
lengths counted for it is at most the greatest depth attained.
In this use of \Eq{10.3} we always omit scalar maps, already
accounted for in \Eq{gain:scalar}.

For later use off the diagonal define, for any lattice
\(\Lambda\) of maps with integral squared lengths given by degree,
\[
 \mS(\Lambda,X)=24\sum_{f\in(\Lambda\setminus\{0\})/\pm}
                      W_{\deg f\bmod 2}(2\pi\deg f/X).
\]
By \Sec{planes:lattice}, in rank two we have
\begin{equation}\eqn{10.5}
 \mS(\Lambda,X)\ge 12\left(\frac{S X}{2\area\Lambda}-1\right)_+ ,
\end{equation}
with \(S=E_0\), or \(S_3,S_4\) under the respective hypotheses
there. Use \(X=A\) in the first space and \(X=B\) with an
extra factor \(q\) in the second. If \(f[p]=0\), both weights
occur. Each must be multiplied by its available depth.

\section{Endomorphisms contributing to the diagonal product formula}\slabel{11}

Return to the non-CM curve \(E\) and the marking \(J\) of
\Eq{1.2}. Its Galois image lies in the normalizer of a nonsplit
Cartan subgroup. Throughout this section and the next we use the
parameters of \Sec{9}, in particular \(q=r^2,\ t_B=\sqrt{B/2}\)
and \(qt_B=R^2\sqrt{P/(2R)}\).

We seek a lower bound for the left side of \Eq{9.10}. At \(p\)
the level structure requires a separate analytic calculation.
Away from \(p\) we use \Eq{10.3} at all primes below \(P\) and
at every genuinely additive place. Where these sets meet we must
allow for the contribution already retained at the small prime.
In \Sec{diag:comparison} we will combine the estimates.
\subsection{The geometric endomorphism lattice}\slabel{11.1}
For a supersingular special fibre in characteristic \(\ell\)
write \(\OO_\ell\) for its geometric endomorphism ring.
By Deuring's theorem \cite{Deuring}, in the form of
\cite[Proposition 42.1.7 and Theorem 42.1.9]{Voight}, this is
a maximal order in the quaternion algebra ramified exactly at
\(\ell,\infty\). We use the rank-four case over the algebraic
closure, characterized by the absence of nonzero geometric
\(\ell\)-torsion. One may enlarge the finite field first to
define all the generators. The reduced discriminant of the maximal
order is \(\ell\) by \cite[Theorem 23.2.9]{Voight}, so the absolute
determinant of the trace pairing is \(\ell^2\).
Duality is quaternion conjugation and degree is the norm.
With Euclidean inner product \(\langle x,y\rangle=\Tr(x\bar y)/2\),
\begin{equation}\eqn{11.1}
                              \vol\OO_\ell=\ell/4 .
\end{equation}

For \(m\) prime to \(\ell\), the action on \(m\)-torsion
identifies \(\OO_\ell/m\OO_\ell\) with \(M_2(\Z/m)\). Indeed a
map killing that torsion factors through \([m]\), so the action
is injective on this quotient, and both orders are \(m^4\).
The Weil pairing identifies norm with determinant modulo \(m\),
and hence also the two polarizations of these quadratic forms.

\subsection{Lifting nonscalar endomorphisms on a disc at \texorpdfstring{\(p\)}{p}}\slabel{11.2}
By \Sec{1.5} the curve has potentially good reduction at \(p\),
supersingular after acquiring good reduction, and \Eq{1.5} holds.
Fix one unit coefficient of its good short equation and vary
the other by \(u\), with the actual point at \(u=0\).
We may arrange that the actual equation agrees coefficientwise
\emph{modulo \(p\)} with an unramified equation. If \(j\) or
\(j-1728\) reduces to zero, fix \(a_6=1\) or \(a_4=1\),
respectively. The other coefficient has valuation at least one
by \Eq{1.5}. If both are units use
\[
               a_4=-3j/(j-1728),\qquad a_6=-2j/(j-1728)
\]
and fix \(a_6\). The identifications can be made over a base
\(K\) of ramification index at most six as in \Sec{1.2}.
Indeed the changes between good short equations here use only
roots of units, and we work over a strictly Henselian base.
Write \(\nu=\nu_p\).
\smallskip\noindent
\emph{Analytic sections of the level structure.}
Use \(T=-x/y\) and write
\([p]_u(T)=pT+\sum_{i\ge2}c_i(u)T^i\).
For \(2\le i<p\) the coefficients are divisible by \(p\)
by the formal logarithm argument of \Sec{1.5}.
For \(p\le i<p^2\) we have \(c_i(0)\in p\OO_K\), and
\(c_{p^2}(0)\) is a unit, by comparison modulo \(p\) with
the unramified supersingular model. Take
\(\eta_0^{p^2-1}=-p/c_{p^2}(0)\).
On each strictly interior closed disc of
\begin{equation}\eqn{11.2}
                              \nu(u)>p/(p+1)
\end{equation}
the function \([p]_u(\eta_0 Z)/(p\eta_0)\) is integral and
convergent on the closed unit disc in \(Z\), with reduction
\(Z-Z^{p^2}\). The critical estimate is
\(\nu(u)-1+(p-1)/(p^2-1)>0\), and the other coefficients
satisfy the required bounds above.

Lift each reduced root by Hensel's lemma. Explicitly, over a
complete algebraically closed field scale the closed parameter
disc linearly to the unit disc. In the Gauss norm of the
convergent power series iterate Newton's method from a fixed
lift of each residue root. The initial error is strictly less
than one and the derivative a unit, giving uniform convergence
on that disc. Uniqueness makes the solutions agree on overlaps.
Thus the \(p\)-torsion on the entire open disc is labeled by
\(\F_{p^2}\), linearly over \(\Fp\) by the leading term in
the formal group law. The pairing of two sections is a root of \(X^p-1\) in
the analytic function ring. This is a domain, as is seen by
taking series at the centre. After adjoining the constant
roots we see that the pairing is constant.

\smallskip\noindent
\emph{Identification of the commuting plane.}
At \(u=0\) inertia over the good base acts on these labels by
multiplication by \(\ov{\sigma(\eta_0)/\eta_0}\), since the
residue labels themselves are unramified. This image has order
at least \((p^2-1)/6\), by the valuation \(1/(p^2-1)\)
and the base ramification bound. It lies in the given Cartan
by \Sec{1.5}. A nonscalar multiplication in the image therefore
commutes with \(J\), so its centralizer, the full multiplication
algebra of \(\F_{p^2}\), is exactly \(\mC\).
\smallskip\noindent
\emph{Location of the zeros.}
Take a nonscalar \(f\in\OO_p\) with \(p\nmid\deg f\).
Lift its kernel by finite \'etaleness and take the quotient with
the prescribed special identification. The target in our slice
has parameter \(u_f\) with \(\nu(u_f)\ge1\).
To verify the precision, take the corresponding quotient also
on the unramified model congruent to the source modulo \(p\).
The two finite \'etale subgroups are identified modulo \(p\) by
uniqueness of lifting from the closed fibre. The quotients with
identification agree modulo \(p\) by base change. The unramified
quotient and unramified source already agree with the indicated
identification modulo \(p\). Choose integral short equations and
lift the prescribed scaling by the fourth or sixth root fixing
the unit coefficient. Hensel uniqueness preserves the congruence
of the other two coefficients modulo \(p\).

On the disc labels the lift acts by multiplication by the
differential of \(f\), since after division by \(\eta_0\)
all higher terms reduce to zero. This nonzero differential is
in \(\F_{p^2}\), since it takes the label 1 to a label.
Thus we get a graph in \(\mC\) with the prescribed
basis. We have \(u_f\ne0\), since otherwise the non-CM source
would have an endomorphism reducing to the nonscalar \(f\).
At a fixed degree two coincident \(u_f\)'s must arise from the
same sign class. Across degrees the original divisor multiplicities
still add.

\subsection{The normal coefficient and the sum at \texorpdfstring{\(p\)}{p}}\slabel{11.3}
Pull \(\wt R_n\) with fixed first point back to this disc, writing
\(H_n(u)=b_nu^{m_n}+\cdots\). The order is exactly \(m_n\)
by \Eq{9.1} and \(j'(0)\ne0\). The invariant is integral on
the disc, so the monic polynomial gives \(|H_n|_p\le1\).
The pullback is analytic on the closed subdiscs since the level
bases are analytic there and the function is regular in the interior.
The bound on values bounds the Gauss norm as well. After division
by a coefficient of largest absolute value, the reduction on the
rescaled unit disc is a nonzero polynomial over an infinite field.
On \(\nu(u)\ge r_0,\ p/(p+1)<r_0<1\), remove \(u^{m_n}\)
and any finite list of the nonscalar zeros just obtained.
The Gauss valuation of \(u-u_f\) on this closed disc
is \(r_0\). Factoring out the listed linear terms, using
multiplicativity of the Gauss norm and evaluating the residual
factor at zero gives
\[
          \nu(b_n)\ge-r_0m_n+
                  (1-r_0)\sum_{f/\pm}d_p w_{\deg f,\mC,n}.
\]
The short-equation identity \Eq{10.1} is valid algebraically
at \(p\ge5\) as well, and gives a unit in parentheses in
\Eq{9.2}. Including \(p^{6m_n}\) there and letting
\(r_0\downarrow p/(p+1)\) gives
\begin{equation}\eqn{11.3}
 \frac{\nu(\rho_n)}{6N_n}\ge
 \frac{1}{p+1}\left\{\frac{m_n}{N_n}
             +\sum_{f/\pm}\frac{d_pw_{\deg f,\mC,n}}{N_n}\right\}.
\end{equation}
The positive term from the normal coordinate normalization
covers the \(\mC\)-weights of all nonzero integer scalars.
Using only degrees prime to \(p\) and taking limits therefore gives
\[
       G_p^{\rm diag}\ge\frac{12}{p+1}
             \sum_{\substack{f\in\OO_p\\p\nmid\deg f}}c_{\deg f,\mC}.
\]
Here the sum is on the full lattice after restoring both signs.

\smallskip\noindent
\emph{The entire lattice and the subgroup to remove.}
Write \(N(f)=\deg f\), extending the formula for the commuting
weights to zero. Substitution \(X=(m/d)f\) gives
\[
 q^{-1}\sum_{f\in\OO_p}c_{N(f),\mC}
              =\sum_{X\in\OO_p}a_-(X)W(2\pi N(X)/(mB))
\]
with \(a_-\) of \Eq{filter} under the matrix identification
modulo \(m\). The pairing modulo \(m\) is perfect, so
\Eq{fintrans}, also with signs reversed by Fourier inversion,
makes every finite Fourier coefficient nonnegative. The mean
is \(1/m^2\) since \(a_+(0)=1\).
Sum by Poisson on the cosets of \(m\OO_p\). The continuous
transform is nonnegative by \Sec{planes:parity}. The frequency
zero alone gives at least
\[
         \frac1{m^2}\frac{(mB/2)^2}{p/4}=\frac{B^2}p .
\]

The excluded \(f\)'s, including zero, have zero differential.
Indeed the fibre is supersingular, so a separable isogeny
has degree prime to \(p\), while an inseparable isogeny has
zero differential and degree divisible by \(p\). The excluded
set is an additive subgroup. Dividing it by \(\sqrt p\) gives
points at mutual distance at least one. For each such point
\(x\), the integral of \(\e^{-\sigma|y|^2}\) on its open ball
of radius \(1/2\) is at least
\(\e^{-\sigma|x|^2-\sigma/4}\pi^2/32\), by averaging opposite
displacements. The balls are disjoint and the integral on
the whole space is \((\pi/\sigma)^2\).
For \(d\mid m\) ignore the degree congruence, bound
\(W(y)\le2\e^{-3y/4}\) and take \(\sigma=3\pi mr/(2d^2)\).
Including \(q/d\), the sum of excluded weights is at most
\[
 D_m=\frac{256}{9\pi^2}\sum_{d\mid m}\frac{d^3}{m^2}
                                    \exp(3\pi mR/(8d^2)),
\]
using \(q=r^2,\ r\le R\). As \(qB^2/p=p\), we have proved
\begin{equation}\eqn{11.4}
            G_p^{\rm diag}\ge\frac{12(p-D_m)}{p+1}
                      \ge\frac{12(P-D_m)}{P+1}=:\mu .
\end{equation}
Here \(\mu\) is a local gain, independent of any choice of Weil
multiplier. The cost of the rescaling by \(p^{e_n}\) has already
been included in \Eq{9.10}.

\subsection{Anticommuting lines away from \texorpdfstring{\(p\)}{p}}\slabel{11.4}
Let \(f\) be a nonscalar endomorphism of the special fibre of
degree \(h\) with \(f[p]\in\mT\). Use the positive multiples to
account for sign. For each \(d\mid m\), \(hn^2\equiv1\bmod d\)
is equivalent to \(h\equiv1\bmod d,\ (n,d)=1\), by the particular
choice of \(m\). Put \(g=(m,h-1)\). M\"obius inversion gives
\[
 \sum_{n\ge1}c_{hn^2,\mT}=
        \sum_{b\mid g}\frac{\varphi(g/b)}g
                      \sum_{n\ge1}W(2\pi mhn^2/(Ab^2)).
\]
Indeed the coefficient of the sum indexed by \(b\) is
\(\sum_{e\mid g/b}\mu_{\rm M\ddot ob}(e)/(be)=\varphi(g/b)/g\).
These coefficients are nonnegative and sum to one. By the
one-dimensional Poisson inequality from \Sec{planes:parity}
and removal of the origin,
\begin{equation}\eqn{11.5}
 24\sum_{n\ge1}c_{hn^2,\mT}\ge\gamma(h)s-12,\qquad
 \gamma(h)=12J_1\sqrt{RP/(2mh)}\sum_{d\mid g}\frac{\varphi(d)}d .
\end{equation}
Define \(Y(h)\) by taking the left side with \(n\le30\), at
\(s=1\), including in \Eq{diagonal:weights} only summands
whose argument is at most seven there. This gives a lower
bound at all \(s\ge1\) by \Sec{6.3}. With \(e=e_\ell\) and
the lengths of \Eq{depths}, another available bound, now
including depths, is
\begin{equation}
                      Y_\ell(e,h)=\sum_{i=0}^5 h_i Y(h\ell^{2i}).
                                                                    \eqn{line:finite}
\end{equation}
This uses only the corresponding multiples. We do not add
the estimate for the entire original line a second time.

\subsection{Commuting planes away from \texorpdfstring{\(p\)}{p}}\slabel{diag:planes}
Suppose \(f\) is nonscalar with \(f[p]\in\mC\), degree \(h\),
trace \(t\), and put \(n=\sqrt{h-t^2/4}\ge\sqrt3/2\).
Indeed \(4h-t^2>0\) is zero or three modulo four. The nonscalar
sign classes of \(\Z+\Z f\) are obtained once each from
\(af+b,\ a>0,\ b\in\Z\). Write
\[
 Q_a(b)=a^2h+atb+b^2=a^2n^2+(b+at/2)^2,\qquad
 g_d(a)=\frac1d\#\{b\bmod d:Q_a(b)\equiv-1\bmod d\}.
\]
Put \(F(y)=\Phi(y)\) for \(0\le y\le6\), zero for \(y>6\).
For each allowed class of \(b\) the parameter in \Eq{9.4} is
\(T=t_B/\sqrt m\). Thus the entire column with given \(a\)
contributes at least
\begin{equation}
 \frac{24u}{\sqrt m}\sum_{d\mid m}g_d(a)
 \left(F\left(\frac{2\pi m a^2 n^2}{B d^2}\right)-10^{-8}\right)
                                                                    \eqn{diag:column}
\end{equation}
before applying the depth. Here \(10^3\e^{-\pi B/(4m)}<10^{-8}\)
for all four rows. Take \(B=B_0\) inside \(F\) by monotonicity.
For \(a=j\ell^i,\ 1\le j\le160\), retain only terms at which
\(g_d(a)>0\) and the argument at \(B_0\) is at most six,
and allow subtraction of the full \(10^{-8}\) in place of
\(10^{-8}g_d(a)\). Take the positive part of the sum for
each \(i\), multiply by \(h_i\), then add over \(0\le i\le5\).
Call this \(X_\ell(e,h,t)\), or \(X_\infty(e,h,t)\) if we retain
only \(i=0\). The sign of \(t\) does not matter by reversal
of \(b\). The cutoffs omit only nonnegative original terms.

\smallskip\noindent
\emph{A growing bound for odd degree.}
When \(h\) is odd we can instead use just \(d=1,2\) but all
columns. Start with all signs, scalars and zero, omitting the
factor \(q\). For \(d=1\), plane Poisson gives \(\eta T^2/n\).
For \(d=2\) select one class of \(b\bmod2\) with \(Q_a(b)\)
odd for each integer \(a\). Such a class always exists. For
\(at\) even the two values have opposite parity, while for
\(at\) odd both are odd. Use \Eq{9.4} for the chosen class.
The main term is
\[
       \frac T2\sum_{a\in\Z}\Phi\left(\frac{\pi a^2 n^2}{4T^2}\right)
                                         \ge \frac{\eta T^2}n .
\]
Indeed \(\Phi(\pi x^2)\) has nonnegative one-dimensional transform
by restriction and integration from the four-dimensional
self-dual kernel, and its integral is \(\eta\). Only at this
stage do we retain the zero frequency in the \(a\) direction.
The shift of the \(b\)-class could depend on \(a\). The sum of
absolute errors for those shifts is at most
\[
 500T\e^{-\pi T^2/2}\sum_{a\in\Z}\e^{-\pi a^2n^2/(8T^2)}
            \le500T(1+\sqrt8\,T/n)\e^{-\pi T^2/2}.
\]
After division by \(t_B\) this is bounded by
\(8\cdot10^{10}(1+3\sqrt{B/m})\e^{-\pi B/(4m)}<10^{-8}\),
decreasing for \(B\ge B_0\). The scalar line including zero
contributes at most \(t_B(J_C+10^{-8})\) by the two scales of
\Sec{9.2} and \Eq{9.4}. Removing it and multiplying by
\(12q/e\), we obtain
\begin{equation}
 a_*s^2+b_*,\qquad
 a_*=\frac{24u\eta\sqrt{B_0/2}}{men},\qquad
 b_*=-\frac{12u(J_C+10^{-6})}{e}.                                   \eqn{diag:growing}
\end{equation}
This uses only depth \(1/e\) and permits any upper bound for \(n\)
in \(a_*\).

\section{The extra plane for anticommuting Frobenius}\slabel{projection}
Take \(\ell<P\) and \(e_\ell=1\), and suppose that Frobenius
anticommutes with \(J\). By \Sec{1.5} the invariant is integral
at \(\ell\). After the twist of \Sec{10.4} take a good model
over \(\Z_\ell\). Indeed inertia acts by signs on the good
special fibre and hence on all prime-to-\(\ell\) torsion, so
the twist has good reduction by the N\'eron--Ogg--Shafarevich
criterion \cite[VII \S7]{AEC}. The twist transports both bases
by the same geometric isomorphism and leaves the full-level
point unchanged. Write \(\pi_\ell\) for Frobenius on the
special fibre. Its trace is zero modulo \(p\) and
\(2\sqrt\ell<p\), so the trace is zero and
\(\pi_\ell^2=[-\ell]\). In particular the reduction is
supersingular, since the square of Frobenius is bijective on
geometric points. We already have the line of \(\pi_\ell\)
in \(\mT\). We now find maps in \(\mC\) and count them by
projecting off the scalars.

\subsection{An obstruction of rank at most one}\slabel{projection:depth}
Write \(\OO=\OO_\ell\) and \(V=\OO\cap\pi_\ell^\perp\), with
the inner product of \Sec{11.1}. Put
\[
 L^{(1)}=\{x\in V:x[p]\in\mC\}
\]
and let \(L^{(j)}\subset L^{(1)}\) consist of the maps lifting
on the good model modulo \(\ell^j\) over \(O\). All these
groups contain the integer scalars. For \(j\ge1\),
\begin{equation}
                     [L^{(j)}:L^{(j+1)}]\le\ell .                   \eqn{index:one}
\end{equation}
Indeed \(z=x-\Tr(x)/2\) anticommutes with \(\pi_\ell\) since
these two trace-zero quaternions are orthogonal. Thus arithmetic
Frobenius acts on \(V\) by
\[
     \sigma x=\pi_\ell x\pi_\ell^{-1}=\Tr(x)-x .
\]
This follows from naturality of relative Frobenius, and the
last expression is integral also at two. The previous lift is
unique, and the obstruction \Eq{obstruction} to the next lift
is additive, compatible with Frobenius and zero on the scalars.
The obstruction line has a basis over \(\F_\ell\), including
the factor \(\ell^j/\ell^{j+1}\). In this basis its values
satisfy \(w^\ell=-w\). There are just \(\ell\) solutions, proving
\Eq{index:one}.

\subsection{Covolumes and integral translates}\slabel{projection:translate}
For any \(x\in\OO\), both \(\pi_\ell\bar x\) and its conjugate
\(x\bar\pi_\ell=-x\pi_\ell\) have zero differential. Thus
\(\ell\mid\Tr(\pi_\ell\bar x)\), even at two. The projection
of \(\OO\) to the unit vector \(\pi_\ell/\sqrt\ell\) has spacing
at least \(\sqrt\ell/2\). By \Eq{11.1},
\(\vol_3 V\le\sqrt\ell/2\). Projecting \(V\) to its trace-zero
plane preserves this volume as area, since the kernel has
primitive generator 1 of length one.

The image \(z[p]\) is defined by using \(2z\) and dividing by
two in \(\Fp\). The matrix of \(\pi_\ell\) has discriminant
\(-4\ell\ne0\bmod p\), so its anticommuting space has dimension
two and contains \(J\). Imposing \(z[p]\in\Fp J\) adds at most
one linear condition, exactly the condition \(x[p]\in\mC\).
Let \(L_i\) be the projection of \(L^{(i+1)}\). The index
in the original projection divides \(p\ell^i\), and
\begin{equation}
           \area L_i\le H_i=p\ell^i\sqrt\ell/2 .                    \eqn{proj:area}
\end{equation}
For \(0\ne z\in L_i\), choose any lift \(x\). Its fibre is
\(x+\Z\), with degrees
\[
                    \|z\|^2+(b+\Tr(x)/2)^2,\qquad b\in\Z .
\]
Take one sign of \(z\). We may use \Eq{diag:column}, replacing
\(a^2n^2\) by \(\|z\|^2\) and \(g_d\) by the corresponding
fraction of integer translates of norm \(-1\bmod d\).
An odd trace requires the displayed half shift. The entire
scalar line \(z=0\) is omitted. We use \(i=0\) at all \(\ell<P\)
in this case, and also \(i=1,2,3\) at two and three. Each layer
has length one by the definition of \(L^{(i+1)}\).

\smallskip\noindent
\emph{Determining the fractions in an arbitrary integral basis.}
We need \(g_1=1,\ g_2,g_3,g_4\), then \(g_6=g_2g_3\) and
\(g_{12}=g_4g_3\). At primes away from \(p\ell\) neither of
the two indices just bounded changes the local lattice. The
kernel of \(\Tr(\pi_\ell x)=0\) in the order and its quotient
by the primitive scalar axis commute with completion. The
matrix identification in \Sec{11.1} applies at every power of
such a prime, compatibly by using bases on the Tate module.
The following lists therefore suffice. In each list \((a,b)\)
are free local coordinates in the quotient, and we count
\(c\bmod d\) giving determinant \(-1\) after adding \(cI\).
We include all invertible basis changes modulo three and four.

\begin{itemize}
\item If \(\ell\ne3\), Frobenius over \(\Z_3\) can be put in
companion form \(\twoby{0}{-\ell}{1}{0}\), since its reduction
has unit discriminant. One can lift a vector and its image
forming a basis modulo three. The trace-zero representatives
are \(\twoby{a}{\ell b}{b}{-a}\). If \(\ell=3\) use \(g_3\ge0\).
\item At \(\ell=2\), even norm means zero differential. Two
consecutive scalar shifts have different differentials, so
use \(g_2\ge1/2,\ g_4\ge0\).
\item For odd \(\ell\) and nonscalar Frobenius modulo two, again
use companion form, by taking a vector outside the eigenline
and its image. The relation is \(x_{12}=\ell x_{21}\).
Subtracting \(x_{22}I\) gives representatives
\(\twoby{a}{\ell b}{b}{0}\), with translated norm
\(c^2+ac-\ell b^2\).
\item For odd \(\ell\) and scalar Frobenius modulo two, it must
be the identity there. Then \(\pi'=(\pi_\ell-1)/2\) is integral,
of trace \(-1\) and norm \(k=(\ell+1)/4\), forcing
\(\ell\equiv3\bmod4\). Its odd trace ensures a nonscalar
reduction. Use companion matrix \(\twoby0{-k}1{-1}\). The
equation for \(\pi_\ell=1+2\pi'\) is
\(x_{11}-x_{22}=2(kx_{21}-x_{12})\). There are trace-zero
representatives \(\twoby{a}{kb-a}{b}{-a}\), with translated
norm \(c^2-a^2+ab-kb^2\).
\end{itemize}
These computations retain integral coordinates even when division
by two is unavailable. Pair every admissible dyadic list with
every ternary list, which can only weaken the lower bound.
For \(\ell\ge5\) the lists depend only on \(\ell\bmod48\).

\subsection{Covering the continuous shapes}\slabel{projection:boxes}
Take a reduced basis \(e_1,e_2\) of \(L_i\), with \(e_1\)
shortest, choosing signs so the projection of \(e_2\) onto
the first axis is \(-z e_1,\ 0\le z\le1/2\). Let
\(x=\|e_1\|^2/H_i\). We have \(0<x\le2/\sqrt3<7/6\)
by \Eq{proj:area}. The transverse length is the actual area
divided by \(\|e_1\|\). Hence
\begin{equation}
 \frac{2\pi\|a e_1+b e_2\|^2}{B}
    \le\pi R\ell^i\sqrt\ell\big((a-bz)^2x+b^2/x\big).                \eqn{projection:height}
\end{equation}
Here \(p/B=r\le R\). Both choices in each case of \Sec{9}
have the same \(H_i\), shape coordinates and residue classes
of the basis. We can combine the two weighted sums before
minimizing. Each prime \(p\) may have an entirely different shape.

Take \(0\le b\le5,\ |a|\le5\) with \(a>0\) for \(b=0\), giving
60 sign classes. Subdivide \([0,7/6]\times[0,1/2]\) equally
into \(64\times8\) rectangles. The parenthesis in
\Eq{projection:height} is convex separately, so use the
maximum at the four corners. At \(x=0\) take infinity for
\(b>0\), the limit for \(b=0\). Cap the parenthesis at 1000.
This does not change the resulting lower bound at larger
values, since the prefactor exceeds \(1/4\), \(m/d^2\ge1/12\)
and \(F\) vanishes above six.

Round both factors in \Eq{projection:height} and their product
up to multiples of \(10^{-6}\), then multiply by \(m/d^2\)
and round up to a multiple of \(10^{-5}\). Evaluate \(F\)
rounding down to a multiple of \(10^{-7}\). For kernel weight
\(w\) in \Sec{9}, round \(24wu/\sqrt m\) down to a multiple
of \(10^{-6}\) in the nonnegative main term. Deduct the error
of \Eq{diag:column} with the unrounded coefficient and fraction
one, for all 60 columns and every \(d\mid m\). Add the two
kernel contributions and minimize over the rectangles and
paired lists. Take the positive part for each layer, then sum
over the indicated layers. Denote this result by \(\Pi_\ell\).

The procedure in \texttt{graph/projection.py} uses \(6g_d\)
as integers, checking integrality by enumeration. It checks the
upper bound for every nonnegative matrix sum before taking
products in signed 64-bit arithmetic. For the 600001 arguments
\(j/10^5\) it encloses the exponential by successive directed
multiplications by \(\e^{-1/10^5}\). After multiplication by
the exact polynomial, both ends give the same floor at the
specified precision. This estimate is for the commuting label.
It can be added to the anticommuting Frobenius line even if
an individual action vanishes on \(p\)-torsion.

\section{Comparison on the diagonal for all primes from 211}\slabel{diag:comparison}

\subsection{The two weighted inequalities}\slabel{12.1}
We now prove Proposition~\ref{prop:exclude} for \(p\ge P=211\).
We write \(\langle X\rangle\) for the weighted sum over the two
rows for the appropriate case of \Sec{9}. Put
\[
 L_0=\langle Z-K\rangle,\quad K_*=\langle K\rangle,\qquad
 L_0\le\Lambda(s)=\langle\lambda(s)\rangle
                              \le L_0+K_*(s-1).
\]
The curve, basis, marking \(J\) and local identifications are
common to both rows. More precisely at each \(n\) we can put the
two values in the same field. Combine their two product formulas,
taking the weighted sum for each embedding before lower bounding
the local gains. The bounds \Eq{9.10} still hold in weighted sum
by taking lower limits of finite subsums of these nonnegative
terms. In particular the minimizations in \Sec{projection:boxes}
are allowed after weighting.

Recall the height bound \Eq{largeheight}, with
\[
 \begin{array}{c|rr}
        & C_0&U_*\\\hline
 j\in\Z &156.31&7.144\\
 j\notin\Z &119&7.78
 \end{array}
 \qquad D=C_0+\log1728.
\]
It gives
\[
 h^\dagger\le D+U_*(S_-+S_{+,2}+\tfrac43 S_{+,3})
                         -25\iota_2\log2-17.5\iota_3\log3.
\]
The nonintegral case uses the size of the denominator to allow for
the real floor of 22. After multiplication by \(\Lambda(s)\),
subtract the resulting coefficient of each \(\log\ell\) from the
local gain on the left of \Eq{9.10}. Thus at \(\ell\ge5\) the costs
are \(U_*\Lambda(s)\) for negative inertia and for positive
inertia of projective order two, and \(4U_*\Lambda(s)/3\)
for positive inertia of order three. Here the sign is given by
\(\xi\) on inertia, with the positive cases referring to nontrivial
projective inertia inside the Cartan. There is no cost at \(p\).
At two and three add \(L_0c_\ell\), with \(c_2=25,\ c_3=17.5\),
only for trivial projective inertia and anticommuting Frobenius.

We take the weighted sum of \Eq{gain:scalar} at \(s=1\), including
in the weights just the terms with kernel argument at most seven
there. Denote it by \(S_{\rm sc}\). For all \(s\ge1\) this
contributes at least \(S_{\rm sc}/s^2\), since \(B=B_0s^4\)
and \(q=R^2/s^2\). The following local estimates omit scalars.

\subsection{Which special endomorphisms are available?}\slabel{diag:types}
At a nonpole \(\ell\ne p\) let \(d_0\) denote the order of
the intersection of projective inertia with the projective
Cartan, and \(e=e_\ell\). This intersection is cyclic, and
any nontrivial element lifts to a special automorphism with
trace \(0\) or \(\pm1\), hence has projective order two or three.
Consequently \(d_0\in\{1,2,3\}\) and \(e=d_0\) or \(2d_0\).
For \(d_0>1\) we have a nonscalar commuting unit of trace
\(d_0-2\) up to sign. If \(e=2d_0\), the other coset gives
\(d_0\) anticommuting units up to sign. Their positive multiples
are disjoint since proportional degree-one maps agree up to sign.

When \(d_0=1,\ e=2\) let \(V\) represent the anticommuting unit.
For a choice of Frobenius lift as in \Sec{10.4}, exactly one of
\(\pi_\ell,V\pi_\ell\) commutes with \(J\) on \(p\)-torsion.
Its degree \(\ell\) makes it nonscalar. We can use this plane
and the line of \(V\). If \(e=1\), commuting Frobenius gives
the plane spanned by itself and 1. Anticommuting Frobenius gives
its own line and the additional plane of \Sec{projection}
when \(\ell<P\). In each addition the lines and planes have
different labels. Recall that \(\ell<P\) is always a nonpole,
and \(4\ell<p^2\).

We need a sharper condition when \(5\le\ell<P\) and inertia
has negative sign. Then \(e=2\), the special invariant is \(1728\),
and \(V\) has order four with \(V^2=-1\). Use ordinary
\(\ell\)-power Frobenius \(\pi_0\) on \(y^2=x^3+x\).
The chosen \(\pi_\ell\) differs from it by a power of \(V\),
so exactly one of \(\pi_0,V\pi_0\) supplies a commuting map \(f\).
If \(\ell\equiv1\bmod4\), \(V\) is defined over \(\F_\ell\)
and commutes with \(f\). An element of \(\mC\) commuting
with \(V[p]\) is scalar. Subtracting an integer lift and
factoring through \([p]\) gives \(p^2\mid(\Tr f)^2-4\ell\),
impossible since \(0<4\ell-(\Tr f)^2<p^2\).
If \(\ell\equiv3\bmod4\), \(\pi_0 V=-V\pi_0\) and the same
holds with \(f\) in place of \(\pi_0\). Hence \(f\) has trace
zero. We need only this residue class and this trace in the
specified range. No such restriction will be used for \(\ell\ge P\).

\subsection{Uniform growth and the local minima}\slabel{diag:minima}
In what follows \(X_\ell,Y_\ell,X_\infty\) denote the weighted
values of \Secs{11.4}{diag:planes}. Put
\[
 \begin{aligned}
 C_\ell(e)&=\min_{0\le t\le\lfloor2\sqrt\ell\rfloor}
                                     X_\ell(e,\ell,t),\\
 g_\ell&=[\ell\in\{5,7\}]\langle\gamma(\ell)\rangle,\qquad
 G=\langle\gamma(1)\rangle/2-6,\\
 N_-&=G-U_* L_0,\qquad N'_-=G+6-U_* K_* .
 \end{aligned}
\]
The traces \(t\) in the minimum are integers by the characteristic
equation, in that range up to sign by positivity of degree.
For \(\ell<P\) seek a lower bound \(b_\ell+g_\ell(s-1)\)
for the net local contribution in units of \(\log\ell\).
We may use a common downward rounding of \(g_\ell\) throughout.
Take \(b_\ell\) to be the minimum of the following applicable
constants. All comparisons of constants stated below are checked
for both cases of \(j\).

\begin{enumerate}
\item If \(e=1\) and Frobenius anticommutes, take
\[
 \Pi_\ell+
 \begin{cases}
 g_\ell-12&\ell=5,7,\\
 Y_\ell(1,\ell)&\text{otherwise}
 \end{cases}
 \quad+\ [\ell=2,3]\,L_0c_\ell,
\]
where the last summand is included only at two and three.
The growth at five and seven comes from \Eq{11.5}.
\item If \(e=1\) and Frobenius commutes, use \(C_\ell(1)\)
except at five and seven. At these two primes, take the weighted
coefficients \(a,b\) of \Eq{diag:growing} with \(e=1\)
and \(n\) bounded by \(\sqrt\ell\). We have \(2a>g_\ell\),
so take \(a+b\).
\item At two and three compare also with the following five
possibilities, even if some cannot occur,
\[
 \begin{gathered}
          C_\ell(2)+Y_\ell(2,1),\\
 X_\ell(j_0,1,j_0-2),\qquad
 X_\ell(2j_0,1,j_0-2)+j_0Y_\ell(2j_0,1)
                            \qquad (j_0=2,3).
 \end{gathered}
\]
Only case 1 includes a gain from the height estimate.
\item For negative inertia at \(\ell\ge5\), the anticommuting
unit with depth \(1/2\) gives, after costs,
\(N_-+N'_-(s-1)\) by \Eq{11.5}. Both coefficients are positive
and \(N'_->\max g_\ell\). At \(\ell<P\) include the constant
\(N_-+X_\ell(2,\ell,0)\) only when \(\ell\equiv3\bmod4\).
For \(\ell\ge P,\ \ell\ne p\) the unit alone covers the cost.
\item For positive nontrivial inertia at \(\ell\ge5\), take
\(e=2,3,\ t=e-2\), and respectively \(c=U_*,4U_*/3\).
Use \(X=X_\ell(e,1,t)\) for \(1\le s\le3/2\). For \(s\ge3/2\)
use the weighted \Eq{diag:growing} with \(n^2=1-t^2/4\),
with coefficients \(a,b\). Since \(3a>g_\ell+cK_*\), we can
take
\[
           \min(X,9a/4+b)-c(L_0+K_*/2)-g_\ell/2.
\]
Indeed for the first interval we deduct the largest required
amount. On the second the difference
\(as^2+b-c(L_0+K_*(s-1))-g_\ell(s-1)\) is nondecreasing.
For \(\ell\ge P,\ \ell\ne p\) use the same test with \(X_\infty\)
and \(g_\ell=0\). The two bounds are again positive.
\end{enumerate}
There is no requirement at a pole or at any other \(\ell\ge P\)
away from \(p\). At \(p\) we retain \Eq{11.4}.

\subsection{A finite comparison for the whole half-line}\slabel{diag:table}
The following are lower bounds for \(b_\ell\). The columns
I and N denote integral and nonintegral \(j\), respectively.
The computation uses \texttt{graph/ledger.py} with the directions
of rounding in \Sec{projection:boxes} and in \texttt{code/rounding.py}.
There are 46 auxiliary primes. The table does not partition the
prime \(p\) in the assertion.
\begin{center}\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
\(\ell\)& I& N&\(\ell\)& I& N\\ \midrule
2&59.169686&69.533232 & 89&0.903612&0.452540\\
3&57.183892&64.545637 & 97&2.311516&2.379044\\
5&12.611680&14.323522 & 101&0.784283&0.356174\\
7&13.465558&16.294438 & 103&1.062620&0.728710\\
11&5.142812&4.629921 & 107&0.456905&0.187062\\
13&13.337180&15.435628 & 109&2.032644&2.077440\\
17&5.098379&5.282049 & 113&0.689256&0.284276\\
19&6.763428&7.419428 & 127&0.810366&0.479361\\
23&2.729286&2.040708 & 131&0.323077&0.118546\\
29&2.951364&2.698326 & 137&0.549060&0.186250\\
31&4.297522&4.481055 & 139&0.719156&0.396401\\
37&5.799300&6.155178 & 149&0.493313&0.152879\\
41&2.034295&1.620524 & 151&0.642692&0.332639\\
43&3.072011&3.042122 & 157&1.302431&1.301031\\
47&1.374473&0.750057 & 163&0.578223&0.281508\\
53&1.560295&1.080097 & 167&0.201210&0.062282\\
59&1.059229&0.532323 & 173&0.406067&0.104400\\
61&3.697545&3.857178 & 179&0.173578&0.050784\\
67&1.830033&1.580174 & 181&1.069947&1.067148\\
71&0.835575&0.401448 & 191&0.149791&0.041774\\
73&3.105264&3.229956 & 193&0.974901&0.972847\\
79&1.489760&1.192521 & 197&0.338990&0.073182\\
83&0.673318&0.309137 & 199&0.430808&0.175717\\
\bottomrule
\end{tabular}
\end{center}

Set
\[
 \begin{aligned}
 \mathcal B&=\sum_{\ell<P} b_\ell\log\ell,&
 \beta&=\sum_{\ell<P}g_\ell\log\ell,\\
 \mathcal E&=\langle K_0-12+M(\log P-3.44)+22K-\mu\log P\rangle,&
 \kappa&=\langle24+3M-3\mu\rangle .
 \end{aligned}
\]
The sums are over primes. Since \(\log p=\log P+3\log s\),
\Eq{9.10} and the local estimates require
\[
 \mathcal B+\beta(s-1)+S_{\rm sc}/s^2
                   \le\Lambda(s)D+\mathcal E+\kappa\log s .
\]
We check \(\kappa>0\) only after weighting. In fact the first
row for integral \(j\) has negative logarithmic coefficient.
Now use \(\log s\le s-1,\ s^{-2}\ge1-2(s-1)\) to obtain
\begin{equation}
 0\ge\mathcal B+S_{\rm sc}-L_0D-\mathcal E+
                (\beta-2S_{\rm sc}-K_*D-\kappa)(s-1).               \eqn{diag:final}
\end{equation}
Here are sufficient endpoints with arrows for the rounding.
The lower bounds on \(\mathcal B,\beta\) use the displayed
lower bounds on \(b_\ell,g_\ell\), then round down again.
\begin{center}\small
\begin{tabular}{@{}lrr@{\quad}lrr@{}}
\toprule
 &I&N&&I&N\\\midrule
\(g_5\downarrow\)&15.936753&17.524222&\(L_0\uparrow\)&2.689711&3.070866\\
\(g_7\downarrow\)&15.578135&17.750795&\(K_*\uparrow\)&.102844&.117890\\
\(G\downarrow\)&19.258110&23.964458&\(\mathcal E\uparrow\)&1.454653&9.278580\\
\(\mathcal B\downarrow\)&454.262797&445.366367&\(\kappa\uparrow\)&7.592874&16.042175\\
\(\beta\downarrow\)&55.962865&62.745599&\(S_{\rm sc}\downarrow\)&4.939239&6.328272\\
\(\max g_\ell\uparrow\)&15.936754&17.750796&\(S_{\rm sc}\uparrow\)&4.939240&6.328273\\
\bottomrule
\end{tabular}
\end{center}
The lower bounds outside the table of primes for the positive
cases \(e=2,3\) are respectively \(33.014110,14.145683\)
in case I and \(42.198337,16.190333\) in case N. The remaining
lower bounds are
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 &\(N_-\)&\(N'_-\)& Constant in \Eq{diag:final}&Coefficient of \(s-1\)\\
\midrule
I&.042814&24.523392&17.267614&21.649292\\
N&.073120&29.047273&54.090558&19.139131\\
\bottomrule
\end{tabular}
\end{center}
This contradicts \Eq{diag:final} for every \(s\ge1\), proving
Proposition~\ref{prop:exclude} in this range.

The local terms in the spectral height argument matter even to
the sign of this comparison. With the same parameters, setting
\(\iota_2=\iota_3=0\) in the bound and recomputing the two
minima decreases the constant in \Eq{diag:final} by more than
74.74198 and 97.15198, respectively, before the final six-place
rounding. The resulting constants are both negative.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{A determinant on the nonsplit modular curve}\slabel{det:module}
We return to Proposition~\ref{prop:exclude}, this time for
\(19\le p<211\). We will bound a sum of logarithms of primes
at which a putative non-CM point has the same reduction as
a rational CM point. A separate finite calculation will
force a larger sum. In this argument the unknown height of
the non-CM point is eliminated by \Eq{finiteheight}.
The use of several centres in the determinant is important.
It supplies, in addition to the comparison with the particular
CM point, a contribution from \emph{every} prime charged in
that height estimate.

\subsection{The curve and its unramified elliptic fibres}\slabel{det:curve}
Write \(Y=X_{\rm ns}^+(p)\), with its finite map \(j\) to the
line. We use the usual model over \(\Q\) with full determinant
\cite[\S2.3, in particular (2.1)]{RSZ}. Away from the cusps
a geometric point specifies an elliptic curve with the
structure in \Sec{1.4}, up to isomorphism. By the determinant
surjection on the normalizer, over \(\C\) we can use just
one component of full level with fixed Weil pairing. The
normalizer has image of order \(p+1\) in
\(\mathrm{PSL}_2(\Fp)\) after intersection with determinant
one. Consequently the degree is
\[
                              D=p(p-1)/2 .
\]
All cusp widths are \(p\), since a group of order \(p+1\)
has trivial intersection with cusp inertia of order \(p\).
There are \((p-1)/2\) cusps. At other points ramification
can occur only at the elliptic values.

Let \(\mathcal R_2,\mathcal R_3\) denote the sets of points
over \(1728,0\) respectively at which the map to the \(j\)-line
is unramified. These are the structures fixed by the projective
automorphism group at that value. In fact locally one takes
the quotient of the marked disc by the stabilizer, and on
the base by the full group of order two or three. Their
cardinalities are
\begin{equation}\eqn{det:counts}
 m_2=(p-\chi_{-1})/2+[\chi_{-1}=-1],\qquad
 m_3=[\chi_{-3}=-1].
\end{equation}
Here is a calculation that will also be used for Frobenius.
For a nonscalar determinant-one operator \(\pi\) of trace \(t\)
use a cyclic basis \(v,\pi v\). Thus
\(\pi(x,y)=(-y,x+ty)\). An anisotropic form can be normalized
to have first coefficient one. Comparing the three coefficients
of \(Q\circ\pi=\pm Q\) gives exactly
\begin{equation}\eqn{det:forms}
 \begin{array}{ccl}
    +& Q=x^2+txy+y^2 & \chi_{t^2-4}=-1,\\
    -& Q=x^2+bxy-y^2 & t=0,\quad \chi_{b^2+4}=-1 .
 \end{array}
\end{equation}
Apply this for \(t=0,-1\), choosing automorphisms of order
four and three. In the minus row \(\sum_b\chi_{b^2+4}=-1\)
by factoring a difference of squares, and there are
\(1+\chi_{-1}\) zeros of \(b^2+4\). This proves \Eq{det:counts}.
Both sets are Galois stable.

Let \(P\in Y(\Q)\) be the point from the supposed non-CM
curve. In particular \(j(P)\ne0,1728\). Let \(R_0\in Y(\Q)\)
be one of the CM points specified in \Sec{finite:cm}, with
integer \(j_0\), \(\log^+|j_0|\le41\). It is unramified
over the \(j\)-line. Let \(\mathcal T\) be a set of primes
\(q\ge5,\ q\ne p\) such that the following hold.
\begin{itemize}
 \item The two points have the same geometric reduction
 as elliptic curves with the structure, allowing an isomorphism
 on the special fibre. In particular \(\nu_q(j(P)-j_0)\ge1\).
 \item If \(j_0\ne0,1728\), then \(q\nmid j_0(j_0-1728)\).
\end{itemize}
We only need a finite set of these primes. Put
\(W=\sum_{q\in\mathcal T}\log q\).

\begin{proposition}[Bound for marked coincidences]\label{prop:upper}
Let \(19\le p<211\) be prime. For \(P,R_0\) and any such
\(\mathcal T\) we have
\[
                         W<C_{\rm int}(p,j_0),
\]
where \Sec{det:table} gives the integer according to the
interval containing \(p\) and the type of \(j_0\).
\end{proposition}
The proof occupies the rest of this section and \Sec{det:arch}.
We shall count the zeros contributed by \(\mathcal T\) in
addition to those coming from the elliptic fibres.

\subsection{Rows of coefficients and a fixed basis}\slabel{det:rows}
Let \(x,y\ge0\) be rational, \(v=4/3\), and let the positive
integer \(L\) tend to infinity. Use consecutive Taylor coefficient
rows, starting at zero, in the parameter \(j-j(R)\) at
each centre \(R\). Take
\[
  L\ \text{at }P,\quad
  \lfloor xL\rfloor\ \text{at each }R\in\mathcal R_2,\quad
  \lfloor vxL\rfloor\ \text{at each }R\in\mathcal R_3,
  \qquad\lfloor yL\rfloor\ \text{extra at }R_0 .
\]
When \(R_0\) is one of the elliptic centres extend the existing
block by the indicated number of rows. Write \(a_R\) for the
resulting length at \(R\), and put
\begin{equation}\eqn{det:dimension}
 r=m_2+vm_3,\qquad d=\frac{1+rx+y}{D},\qquad
 n=\lceil dL\rceil+c_p .
\end{equation}
The variable \(d\) here is local to the determinant argument.
Let \(A\) be the polar divisor of \(j\). With constants \(c,c_p\)
independent of \(L\), the rows on the following columns have
full rank,
\begin{equation}\eqn{det:columns}
               B_i j^a,\qquad 1\le i\le D,\quad0\le a\le n-c .
\end{equation}

Indeed the coordinate ring off the cusps is finite torsion free
over \(\Q[j]\). Choose a basis over this polynomial ring,
multiplying each \(B_i\) by a fixed nonzero integer so it
satisfies a monic equation over \(\Z[j]\). Let \(c\ge1\)
bound the degrees in \(j\) of all coefficients in these equations.
The poles of \(B_i\) are bounded by \(cA\). Write \(B_i^*\)
for the trace-dual basis in the function field and choose
\(c'\) bounding their poles at the cusps by \(c'A\).
For \(f\in H^0(Y,\mathcal O(sA))\), its coefficients
\(\operatorname{Tr}(fB_i^*)\) are polynomials in \(j\).
Their degrees are at most \(s+c'\) by the bound on the
conjugates at infinity. This remains true over a number
field containing the centres. Hence \Eq{det:columns} spans
a space containing all such sections for \(s=n-c-c'\).
Take \(c_p\) sufficiently large that \(sD-\sum_R a_R>2g(Y)-2\).
Riemann--Roch before and after imposing the initial blocks gives
the full rank assertion. Fix a nonzero full-row minor
\(\mathcal D\) for each \(L\).

At every finite place the monic equations give, pointwise,
\[
                         |B_i|\le\max(1,|j|)^c .
\]
Otherwise the leading term strictly dominates. On an analytic
disc with the structure lifted and \(|j|\le1\), all coefficients
of all columns have absolute value at most one, by Gauss norms
on radii tending to one. On a Tate disc \(q_{\rm T}=Q^p\)
with \(0<|Q|<1\), the functions \(Q^{pn}B_i j^a\) have
the same bound, including removability at zero. In particular
no denominator varying with the centre has been introduced.

\subsection{A normalization common to the local coordinates}\slabel{det:normal}
Write \(j_*=j(R)\), and use \(e=2,3\) at \(1728,0\)
respectively and \(e=1\) elsewhere. Put
\[
 C_1=j_*^4(j_*-1728)^3,\qquad
 C_2=(1728^4/2^6)^2,\qquad C_3=((-1728)^3/3^6)^3 .
\]
Apply the product formula, with logs divided by six, to
\begin{equation}\eqn{det:normalize}
                     \mathcal D^6\prod_R C_{e(R)}^{\binom{a_R}2}.
\end{equation}
For \(e=1\) use the value specific to the centre. If a local
arc satisfies
\[
    (\dd j/\dd\sigma)^6=j^4(j-1728)^3\Lambda,\qquad
                              \Lambda(0)\ne0 ,
\]
then \(j-j_*=c_0\sigma^e+\cdots\) with
\(c_0^6=C_e\Lambda(0)^e\), by equating orders and then
coefficients. We use nonconstant arcs. Replace the row of
order \(k\) in \(j-j_*\) by the coefficient of order \(ek\)
in \(\sigma\). The triangular change has diagonal \(c_0^k\).
Its net cost after the normalization in \Eq{det:normalize} is
\begin{equation}\eqn{det:arc}
                           |\Lambda(0)|^{-ek/6}
\end{equation}
per row. The elementary calculation of \Sec{10.1} gives a
unit \(\Lambda\) in a good integral slice, including the long
equations at two and three. In a Tate or complex parameter use
\[
  \Lambda=\Delta(q_{\rm T})
      \left(\frac{\dd\log q_{\rm T}}{\dd\sigma}\right)^6 ,
  \qquad \Delta(q_{\rm T})=q_{\rm T}
                           \prod_{m\ge1}(1-q_{\rm T}^m)^{24}.
\]
This follows from \(q_{\rm T}\,\dd j/\dd q_{\rm T}=-jE_6/E_4\),
\(j=E_4^3/\Delta\) and \(j-1728=E_6^2/\Delta\).
Only the diagonal of the triangular change is used, also
for high coefficients.

\subsection{Single blocks at finite places}\slabel{det:places}
Use the absolute values with \(|\ell|=\ell^{-1}\), weighting
by local degrees divided by the field degree. At a centre
of integral \(j\) pass to a good model and a slice as in
\Sec{10.1}. Its construction by varying one coefficient with
unit normalized differential works in every residue characteristic.
At \(\ell\ne p\) the level structure extends over the open
unit disc by the finite \'etale property, working over a
strictly Henselian base. Thus the logarithmic cost is at most
zero by \Eq{det:arc} and the monic equations.

\smallskip\noindent
\emph{The torsion prime.}
Here all centres have integral \(j\), including \(P\) by
\Sec{1.5}. Choose a rational number \(\epsilon>1/(p-1)\),
\(\nu_p(\beta)=\epsilon\), and scale the parameter of the
good slice to \(p\beta T\). We justify analytic extension
of the marking on \(|T|<1\) at this scale.

Work over \(\mathcal O[[T]]\) for a sufficiently large finite
extension with ring of integers \(\mathcal O\), containing
the good model, the centre torsion points and \(\beta\).
The deformation is constant modulo \(p\beta T\).
Lift each torsion point to a section with the specified
reduction modulo this ideal by smoothness, or by lifting in
a smooth local chart. Its error under multiplication by \(p\)
is a section of the formal group with parameter in
\(p\beta T\mathcal O[[T]]\). In the formal group
\[
              [p](Z)=pZ+\sum_{i\ge2}a_i(T)Z^i,\qquad
                   p\mid a_i(T)\quad(2\le i<p),
\]
since in characteristic \(p\) multiplication by \(p\) factors
through relative Frobenius. Substitute \(Z=\beta Z'\) and
divide by \(p\beta\). The linear term is \(Z'\) and the remaining
coefficients have valuations at least
\(\min(\epsilon,(p-1)\epsilon-1)>0\), tending to infinity.
Hence we can correct the error uniquely with
\(Z'\in T\mathcal O[[T]]\), by iteration.
After inverting \(p\) the torsion is finite \'etale. The
equality locus of two sections is open and closed, and the
base is connected. All group laws, distinctness and the
Weil pairing are therefore determined at \(T=0\). This gives
the desired full level on the disc, so the monic bounds
apply there. By \Eq{det:arc} each row costs at most
\(ek(1+\epsilon)\log p\). We will take \(L\) to infinity
for fixed \(\epsilon\), then take the infimum in \(\epsilon\).
This gives the coefficient \(eB_p\) per unit of order, with
\begin{equation}\eqn{det:Bp}
                         B_p=\frac p{p-1}\log p .
\end{equation}

\smallskip\noindent
\emph{Poles of \(j(P)\).}
Use \(Q^p=q_{\rm T}\) and the marked Tate curve with basis
from \(\mu_p,Q\). Expand the columns after multiplication by
\(Q^{pn}\) at \(Q_P\). Their coefficients are integral.
This multiplication acts triangularly on the block with
diagonal \(Q_P^{pn}\). Undoing it costs \(|Q_P|^{-pn}\)
per row. For \(\sigma=Q-Q_P\) the other factor
\Eq{det:arc} is \(|Q_P/p|^k|\Delta(q_{\rm T})|^{-k/6}\).
As \(\ell\ne p\) and
\(|\Delta(q_{\rm T})|=|q_{\rm T}|=|j|^{-1}\), the total
logarithmic cost in this row is at most
\begin{equation}\eqn{det:pole}
           (n+fk)\vord b\log\ell,\qquad f=1/6-1/p .
\end{equation}

\subsection{The gains from coincident reductions}\slabel{det:coincide}
We justify first why each prime in \(S\) supplies a centre
with the right parameter. Work at \(\ell\ge5,\ \ell\ne p\).
At \(j_*=1728,0\), respectively, use the slices
\[
                  y^2=x^3-x+s,\qquad y^2=x^3+sx+1
\]
over a strictly Henselian local base. Then \(j-j_*\) is
\(s^e\) times a unit in the power series ring in \(s^e\),
for \(e=2,3\) respectively. Extend a marking uniquely from
the special fibre. Modulo the common signs, the centre
automorphisms act by rotations of \(s\) by the \(e\)-th
roots of unity and by their action on the discrete marking.
This follows directly from the short equations, since the
unit changes by fourth and sixth roots lift. For a fixed
structure the coarse marked disc has integral parameter
\(j-j_*\), by taking invariants. Otherwise there is a full
orbit of length \(e\), with parameter \(s\) on a chosen
marked branch.

In the cases charged in \(S\), \(w=\vord(j(P)-j_*)\)
is prime to \(e\). Thus \(s(P)\) has valuation \(w/e\).
Over the maximal unramified field the \(e\) conjugate values
are all realized by inertia. Indeed \(s(P)^e\) is determined
by inversion of the unit-linear series and has valuation \(w\).
Before identification of the slices, inertia fixes the
reduced marking. As \(P\) is rational, the rotation identifying
the conjugate slice with the original one must fix that structure.
It follows that the disc contains a centre in \(\mathcal R_e\)
and \(j-j_*\) is its integral parameter. This works at every
embedding, even if the chosen centre varies. The extra rows at
\(R_0\) present no difficulty since \(R_0\) is rational.

At \(q\in\mathcal T\) with \(j_0=0,1728\), the same description
applies because the projective automorphism group fixes the
structure at \(R_0\). Otherwise both elliptic values are
avoided on reduction and \(j-j_0\) is again an integral
parameter, by \Sec{10.1}. In either situation we are comparing
on a single disc. The columns have integral expansions in
this parameter. In the elliptic case one may also see this
by taking invariant series in \(s\) and reverting the
unit-linear series in \(s^e\).

Let \(R\) be the centre thus obtained, \(u=j-j(R)\) and
\(z=j(P)-j(R)\). From the \(P\)-rows subtract the Taylor
coefficients at \(z\) of the truncation through degree
\(a_R-1\) at \(R\). These are row operations. In every column
the remainder is \(u^{a_R}\) times an integral series.
On Taylor coefficients at \(z\) the multiplication has
diagonal \(z^{a_R}\), giving an extra valuation at least
\(L a_R\vord(z)\) in the determinant. We can still use the
single-block bounds on all the other rows.

At places of \(S\) the normalization of the \(P\)-block
in \Eq{det:normalize} supplies a further valuation
\(\binom L2(1-1/e)w\) after division by six, since we
have used the integral \(j\)-parameter itself. The factor
\(C_e\) of the other centre is a unit. Dividing by \(L^2\)
and taking the limit gives the respective gains
\[
                 x+\tfrac14,\qquad vx+\tfrac13,\qquad
                                      2vx+\tfrac23 .
\]
They dominate \((x+1/4)(1,4/3,2/3)\) term by term.
Each \(q\in\mathcal T\) gives at least \(y\) from the extra
rows. If the same place occurs in both contributions then the
rows used are disjoint parts of one block and the normalization
of \(P\) is used just once. Thus the total gain in logarithmic
units after division by \(L^2\) is at least, in the limit,
\begin{equation}\eqn{det:gain}
                         (x+1/4) S+y W .
\end{equation}

\section{The cost per centre and elimination of the height}\slabel{det:arch}

\subsection{The moving centre}\slabel{det:moving}
Use fundamental domain representatives \(\tau_*\) and
\(q_*=\exp(2\pi\ii\tau_*)\), so
\(|q_*|\le\e^{-\pi\sqrt3}<.00434\). A useful elementary bound,
for \(0<|q|\le X<1\), is
\begin{equation}\eqn{det:Lambert}
       |j(q)-q^{-1}|
       \le\frac{(1+240X(1+4X+X^2)/(1-X)^5)^3
                              \exp(24X/(1-X)^2)-1}{X}.
\end{equation}
Indeed expand \(qj(q)=E_4^3\prod_{m\ge1}(1-q^m)^{-24}\)
with nonnegative coefficients. In the Lambert sum for \(E_4\)
bound each denominator below by \(1-X\), and use the
logarithmic series for the product. At \(X=.00434,.005425\)
the bounds in \Eq{det:Lambert} are less than \(2100,2650\),
respectively. Thus at the moving point \(P\),
\[
 \begin{aligned}
 |q_P|^{-1}&\le2101\e^{h_\infty},\qquad
 -\log|\Delta(q_P)|\le h_\infty+8.4,\\
 \max_{|T|\le1/4}|j(q_P(1+T))|&\le\e^{h_\infty+9}.
 \end{aligned}
\]
The marking lifts analytically on this disc and each fixed
\(B_i\) is bounded there.

If \(h_\infty\le22\), use Cauchy's estimate and \Eq{det:arc}
with parameter \(T\). The cost of the row of order \(k\)
is at most
\[
             n(h_\infty+9)+k(\log4+(h_\infty+8.4)/6)+O_P(1).
\]
The parenthesis is at most \(3+21/p+fh_\infty\), since
\(\log4+8.4/6+1/19<3\).

If \(h_\infty>22\), \Eq{det:Lambert} gives
\(h_\infty-1<-\log|q_P|<h_\infty+1\).
Work in \(Q^p=q\) on the disc about \(Q_P\) of radius
\(\e^{-20/p}/(2p)\). It lies in \(|Q|\le\e^{-20/p}\)
because \(1-\e^{-1/p}>1/(2p)\).
Clear poles as at the finite places.
Here \(|Q^pj|\le1+2100\e^{-20}<\e^{.0001}\), and
\(Q^{pc}B_i\) is bounded on this compact disc, using the
cusp width \(p\). For each column \(F\) it follows that
\(|Q^{pn}F|\le\exp(.0001n+O_P(1))\).
Cauchy's estimate, the triangular multiplication and
\Eq{det:arc} give the cost per unit of order
\[
  \log 2+20/p+\frac{\log|q_P|}p-\frac{\log|\Delta(q_P)|}{6}
      \le\log 2+21/p+8.4/6+fh_\infty .
\]
The term \((\log|q_P|)/p\) comes from \(|Q_P|/p\).
The remaining cost is at most \(n(h_\infty+9)+O_P(1)\).

Combining both cases with \Eq{det:Bp} and \Eq{det:pole},
the total per row before the gains of \Eq{det:gain} is at most
\begin{equation}\eqn{det:pmain}
               n(h+9)+k(fh+g)+O_P(1),\qquad g=3+B_p+21/p .
\end{equation}
As in \Sec{det:places} a coefficient written using \(B_p\)
is understood with the final infimum.

\subsection{The other centres}\slabel{det:fixed}
For \(z=\Im\tau_*\), use the parameter
\[
                  w=\frac{\tau-\tau_*}{\tau-\bar\tau_*},
                  \qquad |w|\le R<1 .
\]
We can lift the marking on the upper half-plane, and
\(|\dd\log q/\dd w|=4\pi z\) at the centre.
Multiply all columns by \(\Delta(\tau)^n/(1-w)^{12n}\).
At an elliptic centre the rotation of order \(e\) fixes the
structure, so the original columns involve only powers \(w^{ek}\).
Reading the coefficients of these powers after multiplication
is therefore still triangular with diagonal \(\Delta(\tau_*)^n\).
This works also at \(e=1\).

For \(i=4,6\) the lattice sum of \(E_i\) gives
\[
 \frac{|E_i(\tau)|}{|1-w|^i}
 \le\frac{(1-R)^{-i}}{2\zeta(i)}
        \sum_{(a,b)\ne(0,0)}|a\tau_*+b|^{-i}
 <10(1-R)^{-i}.
\]
Indeed \((a\tau+b)(1-w)=a\tau_*+b-w(a\bar\tau_*+b)\).
For \(a>0\) bound the sum over \(b\) by the peak plus
the integral, by counting integers on each superlevel interval.
This gives \((az)^{-i}+(\pi/2)(az)^{1-i}\).
Use \(z\ge\sqrt3/2\) and \(\zeta(s)\le s/(s-1)\).
By \(j\Delta=E_4^3,\ 1728\Delta=E_4^3-E_6^2\), the modified
columns are bounded by a fixed multiple of
\([1000/(1-R)^{12}]^n\).
Write \(\Lambda_*=-\log|\Delta(\tau_*)|\).
Cauchy's estimate, \Eq{det:arc} and \Eq{det:Bp} give the
total cost per row
\begin{equation}\eqn{det:rowfix}
 n(\Lambda_*-12\log(1-R)+3\log10)
         +ek(B_p-\log(4\pi z R)+\Lambda_*/6)+O_P(1).
\end{equation}

We have \(\Lambda_*\le2\pi z+24\e^{-2\pi z}/(1-\e^{-2\pi z})^2
\le2\pi z+.106\).
At the elliptic points substitute \(z=1,\sqrt3/2\) in the
first bound to obtain \(6.34,5.55\) as strict upper bounds.
At the other possible \(R_0\), \Eq{det:Lambert} and
\(\log^+|j_0|\le41\) give
\(\pi\sqrt3\le 2\pi z\le41.001\).
The convex function \((t+.106)/6-\log(2t)\) is less than
\(2.45\) at both ends of this interval.

\subsection{The comparison with spectral height}\slabel{det:final}
Introduce the following constants for use in \Eq{det:rowfix},
\[
 \begin{aligned}
 H_1&=6.34-12\log(1-R)+3\log10,&
 H_0&=H_1-6.34+41.107,\\
 b_2&=2(B_p-\log(4\pi R)+6.34/6),&
 b_3&=3(B_p-\log(2\pi\sqrt3 R)+5.55/6),\\
 b_0&=B_p+2.45-\log R,&
 B&=m_2 b_2+v^2 m_3 b_3.
 \end{aligned}
\]
For \(j_0\) outside the elliptic values, equal to \(1728\),
or equal to zero, respectively, take
\[
      (H_c,b_c,\gamma)=(H_0,b_0,0),\quad
                    (H_1,b_2,b_2),\quad(H_1,b_3,vb_3).
\]
Apply the product formula in \Eq{det:normalize}. Sum
\Eq{det:pmain} and \Eq{det:rowfix} from order zero in each
block. At infinity the number of determinant terms costs
only \(O_P(L\log L)\). Extending the block at an elliptic
centre produces the cross term \(\gamma xy\) after division
by \(L^2\). Let \(L\) tend to infinity for fixed \(P\),
then \(\epsilon\) decrease to \(1/(p-1)\).
By \Eq{det:gain},
\[
 (x+1/4)S+yW\le d(h+9+H_1rx+H_cy)+
                      \tfrac12(fh+g+B x^2+b_c y^2)+\gamma xy .
\]
Write \(u=u_*,\ C=C_*\) from \Eq{finiteheight}. Rearrangement
now gives
\begin{equation}\eqn{det:W}
 \begin{aligned}
 \left(\frac{x+1/4}u-d-\frac f2\right)h+yW
 &\le d(9+H_1rx+H_c y)+\frac{g+B x^2+b_c y^2}{2}\\
 &\quad+\gamma xy+\frac{C(x+1/4)}u .
 \end{aligned}
\end{equation}
Without the spectral comparison, dropping \(S\) would give
the negative coefficient \(-d-f/2\) of \(h\), leaving the
sum \(W\) uncontrolled.

\subsection{Ten intervals for the upper bound}\slabel{det:table}
In the costs take the upper bounds
\(m_2=(p+3)/2,\ m_3=1\), except that \(m_3=0\) at 19
by \Eq{det:counts}. This only increases the right side of
\Eq{det:W} and decreases the left side, since the \(b_i\)
are positive. At 19 the third type of centre does not occur.
Since \(t-1>\log t\) for \(t>1\), we may use \(B_b\)
in place of \(B_p\) throughout an interval \([a,b]\).
For each value of \(y\) take
\begin{equation}\eqn{det:x}
 X=\frac{1/12-1/(2a)-1/(4u)+(1+y)/D(a)}
                {1/u-r(a)/D(a)},\qquad
 x=10^{-4}\big(1+\lfloor10^4 X\rfloor\big).
\end{equation}
Here \(D(t)=t(t-1)/2,\ r(t)=t/2+r_0\), with \(r_0\)
constant on the interval. All denominators are positive
and \(x>1/2\). The coefficient of \(h\) is positive at
\(a\) and remains so since
\[
       d+f/2=\frac1{12}+\frac{x-1/2}{t-1}
                    +\frac{2(1+y+r_0x)+1/2}{t(t-1)}
\]
is decreasing. On the right of \Eq{det:W} the term
\(d(9+H_1rx+H_c y)\) is convex as a nonnegative combination
of \(t/(t-1),1/(t-1),1/(t(t-1))\). The other terms are
affine apart from \(21/(2t)\), also convex. Thus the larger
of the two endpoint bounds suffices on the entire interval.

The three entries in each column are in the order
\(j_0\notin\{0,1728\},\ j_0=1728,\ j_0=0\).
An entry in the last column is denoted by \(C_{\rm int}\).
\begin{center}
\small
\begin{tabular}{ccccc}
\toprule
 Interval&\(R\)&\(y\)&\(10^4x\)&\(C_{\rm int}\)\\
\midrule
19 & .50 & \(6,6\) & \(43388,43388\) & \(223,227\)\\
23--28 & .61 & \(6,6,6\) & \(25649,25649,25649\) & \(129,134,155\)\\
29--32 & .63 & \(6,6,6\) & \(15379,15379,15379\) & \(68,69,85\)\\
33--42 & .71 & \(5,27/5,24/5\) & \(8961,9084,8899\) & \(46,46,58\)\\
43--50 & .76 & \(5,27/5,24/5\) & \(7574,7636,7543\) & \(42,42,53\)\\
51--64 & .79 & \(5,27/5,22/5\) & \(5700,5735,5647\) & \(38,38,49\)\\
65--90 & .84 & \(5,27/5,43/10\) & \(5413,5433,5377\) & \(40,41,53\)\\
91--130 & .89 & \(11/2,11/2,9/2\) & \(5220,5220,5196\) & \(44,46,59\)\\
131--165 & .93 & \(29/5,6,24/5\) & \(5115,5117,5104\) & \(47,50,65\)\\
166--199 & .94 & \(6,6,5\) & \(5079,5079,5072\) & \(51,55,70\)\\
\bottomrule
\end{tabular}
\end{center}
For completeness, the following are upper bounds multiplied
by \(10^6\), rounded up, obtained from the right side of
\Eq{det:W} divided by \(y\), in the same order.
\[
\begin{array}{c|rrr@{\qquad}c|rrr}
19&222148842&226420486&-&51\text{--}64&37195859&37779132&48330999\\
23\text{--}28&122285847&126023587&146383854&65\text{--}90&39406109&40843742&52398297\\
29\text{--}32&67476763&68768531&84538705&91\text{--}130&43345068&45838316&58809172\\
33\text{--}42&45296870&45675076&57592843&131\text{--}165&46815325&49916517&64039190\\
43\text{--}50&41065677&41446046&52946143&166\text{--}199&50505753&54320571&69512297
\end{array}
\]
The least coefficient of \(h\) is greater than
\(0.00000028156\). The endpoint calculations use rational
bounds in \texttt{descent/code/envelopes.py}.
In particular the non-CM point satisfies
\begin{equation}\eqn{det:conclusion}
                                 W<C_{\rm int}.
\end{equation}
This proves Proposition~\ref{prop:upper}.

\section{Simultaneous reduction of a nonsplit marking}\slabel{finite:units}
We now establish a lower bound for \(W\). For background on
comparing modular units at several primes see
\cite{Jaswal,Zheng}. We use a two-division function, and
make the necessary condition on all the reductions explicit.
We require no determination of rational points on another
modular curve. The passage from equal reductions to the
equality of rational points will use the determinant and the
spectral height estimate.

\subsection{Special values}
Fix \(19\le p<211\) prime. Write \(L=\Q(\zeta_p)^+\),
\(I=\Fp^\times/\{\pm1\}\), represented by \(1,\ldots,m\),
\(m=(p-1)/2\). On a rational elliptic curve with invariant
nonsplit marking choose an ordered basis with pairing
\(\zeta_p\) in which the marking is represented by
\(Q(X,Y)=X^2-\nu Y^2\), for a fixed nonsquare \(\nu\).
Such a basis exists. Indeed the similitudes of the norm on
\(\F_{p^2}\) are multiplications and multiplications followed
by conjugation, as one sees by first fixing \(1\) and then
its orthogonal complement. Their determinants exhaust
\(\Fp^\times\), and their multipliers equal their determinants
up to sign.

For integers \(e_i\) of sum zero put, in a short model,
\[
 V_e=\prod_{i\in I}
 \left(\prod_{\substack{[w]\in(\Fp^2-\{0\})/\{\pm1\}\\ [Q(w)]=i}}
             4y(P_w)^2\right)^{e_i},
\]
where \(P_w\) has coordinates \(w\) in the basis. Each inner
product has \(p+1\) factors. Its factors are nonzero, and
a change of model cancels in the outer product. The allowable
changes of basis with fixed pairing preserve every set of
factors. Galois action with determinant \(d\) replaces \(e_i\)
by \(e_{[i/d]}\), so \(V_e\in L^\times\).

For a positive even \(k\) with \(2k<p-1\), lift
\(e_i\equiv i^k\bmod p\) with sum zero, possible by the
power sum identity. The class \([V_k]\) of \(V_e\) in
\(L^\times/L^{\times p}\) is independent of the lift and
has character \(d^{-k}\). We first show that all its valuations
vanish modulo \(p\). If \(j\) is integral at \(\ell\ne p\),
pass to good reduction \cite[VII, Proposition 5.5]{AEC}.
On a general model use the square of \(2y+a_1x+a_3\).
No nonzero \(p\)-torsion point specializes to the origin
or a point of order two. Thus each factor is a unit in
the good model, also at two and three.

At a pole away from \(p\), pass by quadratic twist to the
Tate curve, with parameter \(q_E=t^p\). The argument immediately
preceding \Eq{1.3} in \Sec{1.5} shows that \(p\) divides the
order of \(j\), so \(\nu_\ell t\) is integral. In the multiplicative coordinate
\(u=t^a\zeta_p^b\), \(0\le a<p\), the two-division function
is, up to a constant,
\[
 u\frac{\theta(u^2)}{\theta(u)^4},\qquad
 \theta(u)=(1-u)\prod_{n\ge1}
 \frac{(1-q_E^nu)(1-q_E^n/u)}{(1-q_E^n)^2}.
\]
Indeed \(\theta(q_Eu)=-u^{-1}\theta(u)\), and the displayed
function is periodic with the required divisor, a triple
pole at the origin and simple zeros at the other points of
order two. The quotient by the two-division function is
constant by its periodic Laurent expansion. Multiplication
over opposite points gives the desired square up to sign,
which cancels. For \(0<2a<p\) the leading term is
\(t^a\zeta_p^b\), and for \(p<2a<2p\) it is
\(-t^{p-a}\zeta_p^{-b}\). At \(a=0,\ b\ne0\) it is a unit.
In the Tate basis the transported form \(Q'\) satisfies
\[
                   \sum_{b\in\Fp}Q'(a,b)^k=0\quad\text{in }\Fp
\]
for every \(a\), by the degree restriction. This proves the
valuation assertion at poles. Finally the prime over \(p\)
is unique, so its valuation vanishes modulo \(p\) by the
nontrivial character.

\subsection{An index calculation}\slabel{finite:index}
Write
\[
 \eta_b=(1-\zeta_p^b)(1-\zeta_p^{-b}),\qquad
 U_l=\prod_{b\in I}\eta_b^{b^l}\qquad(l=2,4,\ldots,p-3).
\]
The class of \(U_l\) has character \(d^{-l}\) and is generated
by the classes of the units \(\eta_b/\eta_1\), since
\(\sum b^l\equiv0\bmod p\). For each \(l\) the class is
nonzero. Here are complete instructions for this small test.
Use the first two primes \(q\) of \Sec{finite:places}, take
the least integer \(w>1\) with \(w^p=1\bmod q\), and calculate
\[
 A_l(q)=\prod_{b=1}^{p-1}
       \left((1-w^b)^{(q-1)/p}\right)^{[b^l]_p}\bmod q,
\]
where \([\,\cdot\,]_p\) denotes least nonnegative residue.
Pairing \(b,-b\) gives the image of \(U_l\). Of the \(2026\)
pairs \((p,l)\) the ones giving \(1\) at the first prime are
exactly
\[
\begin{gathered}
 (29,26),(43,16),(53,18),(53,42),(97,70),(101,90),(109,22),(109,94),\\
 (131,114),(137,58),(157,62),(163,120),(167,44),(179,40),\\
 (181,16),(181,66),(193,20),(193,84),(197,134).
\end{gathered}
\]
None of these gives \(1\) at the second prime
(\texttt{descent/code/units.py}). Changing \(w\) raises each
image to a nonzero power modulo \(p\).

We explain why this suffices to check the class group
condition as well. The \(m-1\) classes are independent since
their characters are distinct. A unit which is a \(p\)-th
power in \(L\) has a unit root. Dirichlet's unit theorem now
shows that the ratios \(\eta_b/\eta_1\) generate a subgroup
of index prime to \(p\) in the units. Put
\(u_a=\zeta_p^{(1-a)/2}(1-\zeta_p^a)/(1-\zeta_p)\), with
half exponents modulo \(p\), so \(u_a^2=\eta_a/\eta_1\).
The index of the subgroup generated by the \(u_a\) and
\(-1\) is the class number \(h_L\), as can be seen directly.
For \(g(a)=\log|1-\zeta_p^a|\) the absolute determinant of
\((g(ab))_{a,b\in I}\) is the product of the absolute Fourier
sums \(\left|\sum_a\chi(a)g(a)\right|\), by inverting the
column index. Subtract the first column from each other
column and replace the first row by the sum of all rows.
The only entry in that row is \(\frac12\log p\) in the
first column, and the remaining minor is the regulator of
the \(u_a\) up to sign. Thus only nontrivial characters enter
this regulator. Expanding \(\log|1-r\zeta_p^a|\) and letting
\(r\uparrow1\) gives by the Gauss sum identity
\[
       \Big|\sum_{a\in I}\chi(a)g(a)\Big|
                =\frac{\sqrt p}{2}|L(1,\bar\chi)|\quad(\chi\ne1).
\]
The discriminant is \(p^{m-1}\) by total tame ramification.
The analytic class number formula, with
\(\zeta_L(s)=\zeta(s)\prod_{\chi\ne1}L(s,\chi)\), gives
\(h_L R_L\) for the product, proving the index assertion.
Consequently \(p\nmid h_L\).

The fractional ideal whose \(p\)-th power is \((V_e)\)
is therefore principal. Removing a \(p\)-th power leaves a
unit, and the character space in the units is one-dimensional.
We have proved
\begin{equation}\eqn{finite:unit}
                  [V_k]=[U_k]^{i_k}\qquad(i_k\in\Fp).
\end{equation}
It matters that \(i_k\) is independent of the place. No
class number conjecture is involved.

\subsection{The local images}\slabel{finite:images}
Use primes \(q\equiv1\bmod p\) and fix the local image \(w\)
of \(\zeta_p\). For \(v\in\Q_q^\times\) reduce
\(vq^{-\nu_q v}\) and take the \((q-1)/p\)-th power. This
kills \(p\)-th powers. For integral \(j\) one can reduce the
products on a good model over an extension. The product
with exponents \(e_i\) is already a unit in \(\Q_q\), since
the scale cancels. Write \(X_k\) for its image. If we forget
the pairing and use an arbitrary basis and representative
of the form, the possible change of all coordinates is
\begin{equation}\eqn{finite:scale}
                (X_k)_k\longmapsto(X_k^{c^k})_k,\qquad c\in I .
\end{equation}

At a pole the local image after twisting to the Tate curve is
unipotent because \(q\equiv1\bmod p\). It is trivial because
the normalizer has order prime to \(p\), so we can take
\(t\in\Q_q\). Its total exponent in the leading terms is
divisible by \(p\). For \(a\ne0\) the root of unity factors
also disappear, by summing \(bQ'(a,b)^k\) in \(b\), since
\(2k+1<p-1\). Signs are \(p\)-th powers. For \(a=0\) one
has \(Q'(0,b)=cb^2\) and the opposite terms contribute
\(\eta_{2b}/\eta_b^4\). It follows by reindexing that all
poles lie in the single orbit under \Eq{finite:scale} of
\begin{equation}\eqn{finite:cusp}
                         (A_{2k}(q)^{\,2^{-2k}-4})_k .
\end{equation}
These records will only be used as a necessary condition
at cusps. In particular we never infer uniqueness of a
marked point from uniqueness of a cusp record.

\section{Exhaustion of the possible reductions}\slabel{finite:fields}
\subsection{Choice of places and coordinates}\slabel{finite:places}
In increasing order take the first \(n\) primes \(q\equiv1\bmod p\)
with \(n\) as in \Sec{finite:census}. For \(p\ge23\) impose
also, before taking the first \(n\),
\begin{equation}\eqn{finite:hasse}
       [q+1-2\sqrt q,q+1+2\sqrt q]\cap p^2\Z=\varnothing .
\end{equation}
Use the first nine positive even \(k\) satisfying \(2k<p-1\)
and \(2^{2k+2}\ne1\bmod p\), taking all if there are fewer.
The second condition avoids the vanishing exponent in
\Eq{finite:cusp}. At \(19\) only \(2,4,6\) remain. Here
we retain the Weil pairing for the local comparison. This
uses a basis on just one curve and puts no restriction on
the multiplier in the descent theorem. We also admit primes
at which the scalar test requires more than the Hasse bound.

For each place we make a list of triples consisting of a
residual \(j\), a weight, and a vector of local images. At
a cusp record the symbol \(\infty\), weight one, and
\Eq{finite:cusp}, with all scalings \Eq{finite:scale} listed
separately at \(19\). For the finite part we give the full
algorithm next. It works with a short model
\(y^2=x^3+ax+b\) over \(\F_q\), and with the \(q\)-power
Frobenius \(\pi\), of trace \(t\) and determinant one
modulo \(p\).

\subsection{Counting coarse points}\slabel{finite:coarse}
Away from \(0,1728\) take one model per \(j\). A quadratic
twist multiplies Frobenius by a sign and preserves the
geometric data used here. To find a model, solve
\[
                   b^2=\frac{4a^3(1728-j)}{27j}
\]
with \(a=1\) or a fixed nonsquare. Exactly one works, and
either sign of \(b\) suffices. Count each invariant marking
with weight one. At \(0,1728\) use respectively all nonzero
\(b\) modulo sixth powers with \(a=0\), or all nonzero \(a\)
modulo fourth powers with \(b=0\). Count every invariant
marking on each of these models with weight
\(1/\gcd(e,q-1)\) for \(e=6,4\), respectively.

Here is why the weights count the required points, even for
a curve attaining good reduction only after extension. Its
reduction over \(\overline{\F}_q\) gives a geometric curve
of rational \(j\) and a marking up to geometric isomorphism.
By the Galois invariance before reduction, Frobenius preserves
the orbit of the marking under the geometric automorphism group
\(A\) of order \(e\). On each stable orbit \(\mathcal O\),
\[
             \sum_{\alpha\in A}\#\operatorname{Fix}_{\mathcal O}
                       (\alpha\pi)=e
\]
by the orbit-stabilizer formula. The operators for \(\alpha\)
in a coset of \((\pi-1)A\) are conjugate by automorphisms.
The cosets correspond to the twists above, since twisting
amounts to choosing a scale up to the \(e\)-th roots of unity.
Hence the sum of the weights on this orbit is one. Conversely
a form fixed by any of these operators gives a stable orbit.
The full orbit of images under \Eq{finite:scale}, or the
pairing-corrected image at \(19\) below, is invariant under
geometric isomorphisms. Thus the same count applies to any
subset selected by those data. This is where it is essential
to use the twists even if only a single coarse point is sought.

For efficiency the traces for a fixed \(a\) are obtained by
cyclically convolving the counts of \(-x^3-ax\) and of \(y^2\).
At \(b\) this gives \(q-t\). Pack each array as the digits of
an integer in a common base exceeding \(2q\), multiply, and
fold the coefficients of indices \(\ge q\) back by \(q\).
There is no carry since the first counts sum to \(q\) and
each second count is at most two. Direct counting can be
used throughout.

\subsection{Frobenius and repeated roots}\slabel{finite:scalar}
If \(t^2\ne4\bmod p\), use precisely \Eq{det:forms} in a
cyclic basis. In the repeated-root case a nonscalar operator
has projective order \(p\), hence fixes no marking. A scalar
is \(sI\) for \(s=\pm1\), so \(p^2\mid q+1-st\) by taking
the curve or its quadratic twist. This is impossible under
\Eq{finite:hasse}. For \(p=19\), of the \(54\) places used,
\(35\) have a multiple of \(p^2\) in the Hasse interval.
At most one sign can satisfy the divisibility since
\(2(q+1)\equiv4\bmod p\).

When such a sign exists we compute
\[
                  d_x=\deg\gcd(\psi_{19},X^q-X)
\]
with the division polynomial of the model
\cite[Lecture 5, Theorem 5.21 and Lemma 5.24]{Suth25}.
We check degree \(180\), squarefreeness, and coprimality
with the cubic, using the recursion for \(\psi_i\) at odd
indices and \(\psi_i/(2y)\) at even indices. A rational
abscissa means that the point is sent to itself or its
negative. Only the repeated eigenvalue can occur. Thus the
one-dimensional eigenspace gives \(d_x=9\), and the scalar
case gives \(d_x=180\). In particular this criterion applies
unchanged when \(p^3\mid q+1-st\). There are \(1113\) tests
giving \(9\), and \(82\) giving \(180\). In the latter case
use all \(171\) forms
\[
                  X^2+b'XY+c'Y^2,\qquad\chi_{b'^2-4c'}=-1.
\]
This procedure specifies the exact number of required entries
on every model before the point data are read.

\subsection{Checking the point data}\slabel{finite:witness}
It suffices to supply, for each model requiring entries,
a monic polynomial \(f\) of degree \(d\) and the abscissa
\(x\) of a point \(P_*\) in \(K=\F_q[X]/f\), with the extra
coordinates specified below in the scalar case. The check of
\(X^{q^d}=X\bmod f\) and
\(\gcd(X^{q^i}-X,f)=1\) for \(1\le i\le d/2\) proves that
\(K\) is a field. Put \(R=x^3+ax+b\ne0\), and take a formal
square root \(y\) of \(R\). Write \((v,u)\) for \((v,yu)\).
In this notation,
\[
           P_*=(x,1),\qquad \pi P_*=(x^q,R^{(q-1)/2}).
\]
The slope divided by \(y\) is \(s=(u_2-u_1)/(v_2-v_1)\)
for distinct abscissas and \(s=(3v_1^2+a)/(2Ru_1)\)
for doubling. The new coordinates are
\(v'=Rs^2-v_1-v_2,\ u'=s(v_1-v')-u_1\).
Vertical lines give the origin.

Normally set \(Q_*=\pi P_*\). For both points check by addition
that the multiple by \((p+1)/2\) is the negative of that by
\((p-1)/2\). Check that the abscissa of \(Q_*\) differs from
all those of nonzero multiples of \(P_*\), and that
\(\pi Q_*+P_*=[t]Q_*\). This proves the basis and matrix
assertions. In the scalar case use instead \(d=1\) with the
supplied \(x(Q_*)\) and \(y(Q_*)/y(P_*)\). Check the equation,
orders and independence as before, and verify Frobenius on
each point separately against the scalar.

Partition the nonzero vectors modulo sign into Frobenius orbits.
The verifier walks through all the vectors using the inverse
matrix and checks that each orbit has length \(d\), and for
each form each set \([Q(w)]=i\) consists of \((p+1)/d\)
orbits. These checks justify using just the norm
\[
       N_{K/\F_q}(4Ru^2)=\operatorname{Res}(f,4R)
                                 \operatorname{Res}(f,u)^2
\]
for a representative \((v,u)\) of each orbit. This works
even when the ordinate is outside \(K\). Multiply within each
set, take the \((q-1)/p\)-th power, and multiply the results
to powers \(i^k\bmod p\). The sum-zero adjustment disappears
in these powers. Each model is checked against the list
obtained by counting, with its trace (up to sign for a
quadratic twist), its required number of forms and its twist
class. No listed model can be repeated or missing.

These data need no prescribed point search. For example
one can determine \(d\) first from the matrix, obtain the
\(p\)-torsion over extensions by the division polynomial,
and take a point off the eigenlines. To see the degree rule
directly, in the nonsplit semisimple case Frobenius acts by
a field multiplication whose order modulo sign is independent
of the vector. In the remaining distinct-root case with a
marking, Frobenius has trace zero and square \(-I\), and
neither eigenvalue is \(\pm1\). Thus the order modulo sign
is two on every vector. In the scalar case it is one.
A generator supplied with the verification material can
also recreate the witnesses without using the lists of
images or of surviving reductions.

\subsection{The pairing at nineteen}\slabel{finite:pairing}
Use the least positive nonsquare \(\nu\). For each normalized
form \(X^2+b'XY+c'Y^2\) choose
\[
 \delta^2(b'^2/4-c')=\nu,\qquad
 M=\begin{pmatrix}1&-b'\delta/2\\0&\delta\end{pmatrix}.
\]
This changes the basis to one with standard norm and pairing
\(h=e_p(P_*,Q_*)^\delta\). The old coordinates \(i,j\) become
\(i+b'j/2,j/\delta\), whose standard norm is the old form
value. Changing the sign of \(\delta\) inverts \(h\) and does
not change the real embedding.

To use one root \(w\) throughout a place, write \(A_k(h)\)
for the image of \(U_k\) calculated at \(h\), and similarly
for \(w\). If \(h=w^\alpha\), reindexing gives
\(A_k(h)=A_k(w)^{\alpha^{-k}}\). Convert an image \(v\) taken
at \(h\) by using the pairs
\[
                \{(A_k(h)^i,A_k(w)^i):0\le i<p\}.
\]
They give a bijection if the two unit images are nontrivial.
If they are trivial require \(v=1\). The direction can be
checked by making an arbitrary change of basis \(B\) from
standard norm, with first column \((a_0,c_0)\). Normalizing
the resulting form divides its values by
\(\lambda=a_0^2-\nu c_0^2\). Its discriminant becomes
\(4\nu(\det B/\lambda)^2\), so \(\det B\cdot\delta=\pm\lambda\).
Thus the products are raised to \(\lambda^{-k}\) and the
pairing to \(\pm\lambda\). The unit images transform by
exactly the same power \(\lambda^{-k}\) as the products.
This proves invariance after conversion, including the
test when both unit images are trivial. As a check,
\texttt{orientation.py} tests all \(123120\) basis changes
and all \(1539\) combinations of a form and a scale modulo
sign. For the \(54\) places it verifies \(53352\) conversions
and treats \(108\) trivial coordinates separately.

For clarity, the pairing is calculated using the convention
\[
 e_p(P_*,Q_*)=(-1)^p\, f_{p,P_*}(Q_*)/f_{p,Q_*}(P_*),
 \qquad \operatorname{div}(f_{n,P})=n[P]-[nP]-(n-1)[O].
\]
Inverting the convention of \cite[Lecture 23, Theorem 23.30]{Suth25}
does not affect our real embedding. For \(m+n\) multiply
the two earlier functions and the line through \(mP,nP\)
divided by the vertical through \((m+n)P\). For the last
addition use just the vertical through \(mP,-mP\).
The divisor formula follows by addition. Take the coefficient
of \(y\) in the ordinary line and that of \(x\) in the
vertical to be one, so the leading constants at the origin
cancel between the two evaluations. Independence ensures
that the required values are finite and nonzero. Splitting
each index into two as equal as possible, each tree extracts
the same \(17\) formal factors \(y\) from the nonvertical
lines. The resulting signed quotient is checked to be a
constant in \(\F_q\) of order \(19\).

\section{The forced coincidences and descent}\slabel{finite:end}
\subsection{The rational centres}\slabel{finite:cm}
In this section \(D\) indexes a negative discriminant \(-D\).
Use the following integers.
\[
\begin{array}{r|r@{\qquad}r|r@{\qquad}r|r}
D&j_D&D&j_D&D&j_D\\ \hline
3&0&4&1728&7&-3375\\
8&8000&11&-32768&12&54000\\
16&287496&19&-884736&27&-12288000\\
28&16581375&43&-884736000&67&-147197952000\\
163&-262537412640768000&&&&
\end{array}
\]
Only existence with the specified endomorphism ring is
needed. For each discriminant list all primitive reduced
forms \((a,b,c)\) with \(|b|\le a\le c\), taking \(b\ge0\)
at equality in either inequality. The bound \(3a^2\le D\)
suffices. In each case there is just one form, with \(a=1\).
By the ideal class description of CM lattices and integrality
of the ring class polynomial \cite[Theorem 20.12]{Suth22},
\(j((-b+\sqrt{-D})/2)\) is an integer.

Here are bounds to identify it. Set \(z=(-1)^b\exp(-\pi\sqrt D)\),
\(u=1/200\), so \(|z|<u\). In
\[
 z^{-1}\left(1+240\sum_{n\ge1}\frac{n^3 z^n}{1-z^n}\right)^3
             \prod_{n\ge1}(1-z^n)^{-24}
\]
truncate both expressions at \(N=20\). The omitted part
of the parenthesis is bounded in absolute value by
\(240(N+1)^3u^{N+1}/((1-u)(1-8u))\).
The remaining factor in the product lies between \(1-h\)
and \((1-h)^{-1}\), with \(h=24u^{N+1}/(1-u)^2\), by the
logarithm series. For \(\exp(\pi\sqrt D)\) sum the positive
series through degree \(191\) and add at most the next term
times \(193/(193-41)\). Each resulting interval contains
just the displayed integer (\texttt{centres.py}).

Take all \(D\) in the table with \(\chi_{-D}=-1\).
On a rational model with \(j=j_D\) the order modulo \(p\)
is a quadratic field acting faithfully on \(p\)-torsion.
Its multiplicative group is normalized by Galois. This gives
a rational point \(P_D\) with the required structure, unramified
over \(j\) since even at \(0,1728\) every geometric automorphism
belongs to the group. These are the possible choices of \(R_0\)
used in \Sec{det:curve}. A prime dividing the discriminant is
never used for this construction.

\subsection{The comparison algorithm}\slabel{finite:compare}
We now give the converse estimate for a CM point and set of
primes selected using the reductions of the putative point.

\begin{proposition}[Forced marked coincidences]\label{prop:lower}
Suppose a non-CM curve over \(\Q\) gives a point \(P\) as
in \Sec{det:curve}, with \(19\le p<211\).
There is a discriminant \(-D\) from \Sec{finite:cm} with
\(\chi_{-D}=-1\) and a set \(\mathcal T_D\) of auxiliary
primes satisfying the conditions of \Sec{det:curve} for
\(R_0=P_D\), such that
\[
       \log\prod_{q\in\mathcal T_D}q>
                     C_{\rm int}(p,j_D)+\log(51/50).
\]
\end{proposition}

We give the finite proof in this subsection and \Sec{finite:census}.
For each \(p\) write \(q_0,\ldots,q_{n-1}\) for the chosen
primes. Use the images of \Sec{finite:fields}, taking the
reference root to be the \((q-1)/p\)-th power of the least
positive generator at the place. The following tests use
only integers and rational weights.
\begin{enumerate}
\item At every place discard a record if \(A_k(q)=1\)
and \(X_k\ne1\) for some chosen \(k\). Start with all
remaining indices at \(q_0\).
\item For each later \(q\), keep the coordinates for which
both unit images are nontrivial. For each current initial
index transport its values along the bijections with graphs
\[
        \{(A_k(q_0)^i,A_k(q)^i):0\le i<p\}.
\]
At \(p\ge23\) apply all common scalings \Eq{finite:scale}
to the transported vector. At \(19\) use the vector itself.
Record the set of all remaining indices at \(q\) matching
at least one such vector on those coordinates, with no
multiplicity for multiple matches. Delete the initial
index if this set is empty.
\item Call the reading at \(q\) forced if the set has total
weight one and just one \(j\), which is finite. In that case
retain this \(j\). Otherwise leave the reading blank.
\item For each surviving index require a finite initial
\(j\), and match that \(j\) and every forced reading to
\(j_D\) modulo the corresponding primes, with \(D\) from
\Sec{finite:cm} satisfying \(\chi_{-D}=-1\). Check exactly
one match per index, and group the indices by \(D\).
\item Check that each such \(D\) occurs, that the initial
indices in its group have total weight one, and that at
each later place they all give exactly the same set of
matching indices. Take \(\mathcal T_D\) to consist of \(q_0\)
and the places with forced readings for this group. When
\(j_D\ne0,1728\), check \(q\nmid j_D(j_D-1728)\) at every
one of these places.
\end{enumerate}

To justify the inference, any rational candidate under
consideration gives an initial record and passes every test
up to step three by \Eq{finite:unit}. Indeed the transport
maps are homomorphisms, so for \(p\ge23\) a change of scale
at either end can be absorbed by the common scale at the
target. At \(19\) the pairing has already been taken into
account, with all cusp possibilities retained. Pairwise
testing against \(q_0\) can enlarge the surviving set, which
is harmless. In particular \(P_D\) survives and must be
assigned to its own group. By \Sec{finite:coarse}, the checks
in steps four and five force every candidate in that group
to have the same \emph{marked} reduction as \(P_D\) at
all \(q\in\mathcal T_D\), including \(q_0\). Merely knowing
the residual \(j\)-invariant would not justify this conclusion.

\subsection{Results of the finite calculation}\slabel{finite:census}
The table specifies the prefix length \(n\). For checks on
reproduction it includes the last prime, the number \(B\)
of models requiring points, the number \(r\) of surviving
initial indices before weighting, and the number \(g\) of
groups. The final column is the lower bound for
\(\min_D(\log M_D-C_{\rm int})\), rounded down to six places,
where \(M_D=\prod_{q\in\mathcal T_D}q\) and the integer
bound is taken from \Sec{det:table} with centre \(P_D\).
The logarithms in this column are for information. We give
an integer check of the inequality below.

\begingroup\small
\begin{longtable}{rrrrrrr}
\toprule
\(p\)&\(n\)&\(q_{n-1}\)&\(B\)&\(r\)&\(g\)&Lower bound\\
\midrule
\endfirsthead
\toprule
\(p\)&\(n\)&\(q_{n-1}\)&\(B\)&\(r\)&\(g\)&Lower bound\\
\midrule
\endhead
\bottomrule
\endfoot
19 & 54 & 8627 & 102579 & 8 & 7 & 1.196419\\
23 & 24 & 4463 & 21573 & 9 & 7 & 0.690258\\
29 & 13 & 3191 & 8749 & 9 & 8 & 3.524778\\
31 & 10 & 2543 & 6205 & 9 & 8 & 0.939977\\
37 & 7 & 1999 & 3750 & 4 & 4 & 0.317942\\
41 & 9 & 2789 & 7543 & 9 & 8 & 5.619537\\
43 & 7 & 1721 & 3419 & 7 & 4 & 4.972119\\
47 & 8 & 2069 & 4784 & 14 & 8 & 2.678634\\
53 & 7 & 3181 & 6319 & 7 & 6 & 0.502950\\
59 & 7 & 2833 & 5346 & 17 & 9 & 1.533091\\
61 & 6 & 2441 & 4039 & 6 & 6 & 4.143438\\
67 & 6 & 3217 & 5725 & 7 & 4 & 3.231759\\
71 & 8 & 2699 & 6990 & 12 & 8 & 5.908220\\
73 & 6 & 3067 & 3985 & 5 & 5 & 1.420842\\
79 & 6 & 3319 & 6020 & 10 & 7 & 3.496195\\
83 & 8 & 4649 & 8111 & 10 & 8 & 4.628913\\
89 & 8 & 4451 & 11417 & 9 & 8 & 7.979841\\
97 & 6 & 3881 & 5840 & 4 & 4 & 0.020727\\
101 & 8 & 6263 & 13633 & 14 & 9 & 3.667525\\
103 & 7 & 4327 & 7673 & 8 & 7 & 6.617381\\
107 & 8 & 6421 & 13064 & 14 & 8 & 3.472125\\
109 & 6 & 5669 & 10256 & 5 & 5 & 3.945800\\
113 & 8 & 5651 & 12827 & 7 & 6 & 3.157308\\
127 & 6 & 5843 & 10484 & 9 & 6 & 1.372948\\
131 & 9 & 8123 & 15961 & 11 & 9 & 4.880399\\
137 & 9 & 7673 & 18530 & 11 & 6 & 7.706384\\
139 & 7 & 7507 & 15989 & 10 & 7 & 6.855377\\
149 & 8 & 10133 & 21560 & 8 & 7 & 1.481060\\
151 & 7 & 5437 & 9857 & 7 & 6 & 4.888298\\
157 & 6 & 9421 & 15832 & 5 & 5 & 3.700928\\
163 & 7 & 9781 & 20668 & 6 & 3 & 9.002091\\
167 & 8 & 18371 & 42850 & 12 & 10 & 2.836193\\
173 & 9 & 12457 & 24591 & 9 & 8 & 3.557137\\
179 & 9 & 13963 & 29621 & 10 & 8 & 5.604555\\
181 & 7 & 8689 & 15171 & 5 & 5 & 6.159407\\
191 & 9 & 17573 & 39303 & 11 & 9 & 7.560005\\
193 & 7 & 10037 & 18167 & 3 & 3 & 6.765324\\
197 & 8 & 13003 & 35165 & 11 & 6 & 1.941936\\
199 & 7 & 16319 & 26869 & 9 & 6 & 4.898819\\
\end{longtable}
\endgroup
Over the \(360\) pairs \((p,q)\) the enumeration examines
\(1309572\) values \(j\ne0,1728\)
and \(2460\) models at the elliptic values. The \(640465\)
models requiring witnesses give \(1446294\) noncuspidal
records of total weight \(1424089\). There are \(341\)
surviving initial indices in \(258\) groups. The verifier
\texttt{descent/code/finite.py} reconstructs the records
from the point data, checks each of the five steps and
returns the prime sets. In particular the sets used next
are outputs of the comparison, with no prescribed choice of
which readings must be forced.

Encode \(\mathcal T_D\) by \(\sum_{q_i\in\mathcal T_D}2^i\).
For \(p\ge29\) in the table all \(244\) codes are \(2^n-1\).
The remaining codes, in hexadecimal, are
\begin{center}
\begin{tabular}{rrl@{\qquad\qquad}rrl}
\toprule
\(p\)&\(D\)&Code&\(p\)&\(D\)&Code\\
\midrule
19&4&\texttt{1480f717d4ab7f}&23&3&\texttt{f5ffff}\\
19&7&\texttt{1539dafdbdeffd}&23&4&\texttt{f6ffff}\\
19&11&\texttt{300961a9f7cbd7}&23&8&\texttt{bf6fff}\\
19&16&\texttt{1c900cbccfcfff}&23&12&\texttt{bfffff}\\
19&28&\texttt{26101bebffbdf}&23&16&\texttt{8fffdf}\\
19&43&\texttt{1c047bbbf6ff7f}&23&27&\texttt{feffff}\\
19&163&\texttt{a5c83fb67763f}&23&163&\texttt{efffbf}\\
\bottomrule
\end{tabular}
\end{center}
There are \(2296\) triples \((p,D,q)\) in the resulting
sets. With \(C=C_{\rm int}\), in every group we have
\begin{equation}\eqn{finite:integer}
                        50M_D\,10000^C>51\cdot27183^C .
\end{equation}
This last check only involves multiplying the primes
specified by the two tables (\texttt{integer\_test.py}).
The minimum of \(M_D(10000/27183)^C\), rounded down, is
\(1.020643807058\). It is attained at \(p=97\) and
\(D=7,19,28,67\), where \(C=44\) and
\[
 M_D=389\cdot971\cdot1553\cdot1747\cdot3299\cdot3881
                            =13120764792091627751 .
\]
Since
\(\e<\sum_{i=0}^8 1/i!+10/(9\cdot9!)<27183/10000\),
\Eq{finite:integer} implies
\(\log M_D>C+\log(51/50)\).
A non-CM point in the group would be distinct from \(P_D\)
and would satisfy the conditions of \Sec{det:curve} with
\(R_0=P_D\) and \(\mathcal T=\mathcal T_D\). This proves
Proposition~\ref{prop:lower}. Applying Proposition~\ref{prop:upper}
to this very pair and set gives \(W=\log M_D<C_{\rm int}(p,j_D)\),
a contradiction.

\subsection{Descent and its consequence for a single curve}\slabel{descent}
This proves Proposition~\ref{prop:exclude} for the \(39\)
primes in the table. There is no prime between \(199\) and
\(211\). Together with \Sec{diag:comparison} this proves the
proposition for every prime \(p\ge19\).

\begin{theorem}[Geometric isogeny descent]\label{thm:descent}
For \(p\ge19\) prime, let \(E,F/\Q\) be elliptic curves
which are isogenous over \(\Qbar\). If \(E[p]\simeq F[p]\)
as \(\Fp[\GQ]\)-modules, then \(E,F\) are isogenous over \(\Q\).
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:reduction}. This includes the CM case
of Lemma~\ref{lem:cm} and the possibly rank-one map at
\(37\). Neither square class of Weil multiplier has been
excluded.
\end{proof}

\begin{corollary}[Strong Serre uniformity over \(\Q\)]\label{cor:serre}
For every non-CM elliptic curve \(E/\Q\) and every prime
\(p>37\), the representation on \(E[p]\) has image
\(\GL_2(\Fp)\).
\end{corollary}
\begin{proof}
Otherwise the image classification of \Sec{1.4} gives
a nonsplit Cartan structure. Use the nontrivial quadratic
character \(\xi\) and \(J\) of \Eq{1.2}. The isomorphism
\(\iota:E\to E^\xi\) to the quadratic twist over \(\Qbar\)
satisfies \(g\iota=\xi(g)\iota\). Hence \(\iota[p]J\)
is a Galois-equivariant isomorphism. By
Theorem~\ref{thm:descent} there is a rational isogeny to
the twist. This is impossible since
\(\Hom_{\Qbar}(E,E^\xi)=\Z\iota\) has no nonzero invariants.
\end{proof}

For the Frey--Mazur question there remains the possibility
that no isogeny exists even over \(\Qbar\). We now assume
\(p\ge317\). By Lemmas~\ref{lem:cm} and~\ref{lem:reduction}
and Proposition~\ref{prop:exclude}, a marked pair in this
case consists of two non-CM curves. We must exclude such
pairs without requiring that the marking be symplectic.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{Orders of a theta determinant on a product}\slabel{surford}

We need the multiplicities of some correspondences including those
arising from noncyclic isogenies. An auxiliary level allows us to change
the relative contribution of two pole orders. It also changes the
multiplicities, even after dividing by the weight of the determinant.
We compute them by varying the product in the space of principally
polarized abelian surfaces. One Fourier--Jacobi coefficient suffices,
provided we first bound the divisors on which the determinant can vanish.

\subsection{Statement on the open surface}\slabel{ord:statement}
Let \(p\) be an odd prime and fix positive integers with
\begin{equation}
 (K,D)=(a,b)=1,\qquad ab\ \text{odd},\qquad Da^2+Kb^2<p,
 \qquad N=pab.                                                     \eqn{rect}
\end{equation}
On a pair of complex elliptic curves with marked \(p\)-torsion, let
\(\psi:E[p]\to F[p]\) have determinant \(\lambda=(b/a)^2K/D\)
in the indicated symplectic bases. Thus \(1+\lambda\ne0\). Write
\[
 A=E\times F,\qquad
 \Gamma=\operatorname{graph}(\psi)+(E[b]\times F[a])\subset A[N].
\]
Write \(L\) for the product principal polarization. Evaluate sections
of a bundle of class \(NL\) on \(z+\Gamma\), with \(z\) general.
Both spaces have dimension \(N^2\). Locally in the base, choose
bases and trivializations. We compute the divisor of this evaluation
determinant divided by \(N\), i.e., after discarding the moving
divisor in \(z\). Denote this divisor on the base by \(D_R\).
The construction below will justify the normalization and give a
holomorphic equation for it.

\begin{proposition}\label{prop:surford}
For \(h>0\) let \(\mathcal D_h\) count the graphs of isogenies of
degree \(h\) whose restriction to \(E[p]\) is a nonzero scalar
multiple of \(\psi\). Count up to simultaneous sign on a marked
period domain. Put
\begin{equation}
 \begin{gathered}
 j\ge0,\quad n,m>0,\quad Dn\equiv Km\pmod p,\qquad
 s=(2j+1)N-b^2n-a^2m>0,\\
 h=nm-j(j+1)p^2>0.
 \end{gathered}                                                    \eqn{rectord}
\end{equation}
Then, summing over these integer triples,
\[
                 D_R=\sum_{j,n,m}s\,\mathcal D_h .
\]
Every term has \(4h<p^2,\ p\nmid nm,\ 4j<N\). In particular
evaluation at a general translate is invertible on every pair
which is geometrically nonisogenous.
\end{proposition}

\subsection{Evaluation in dimension two}\slabel{ord:eval}
Temporarily take any odd \(N\ge3\), a principally polarized complex
abelian surface \((A,L)\) and a free rank-two summand
\(\Gamma\subset A[N]\) with perfect restricted pairing. In the
product case perfection follows at \(p\) from \(1+\lambda\ne0\)
and at the other prime powers from the full pair on one factor.
Choose an integral symplectic basis such that \(\Gamma\) is the
first symplectic pair divided by \(N\). Indeed one completes bases
locally modulo prime powers, then uses the Chinese remainder theorem.
To see the lifting assertion, work over a local factor. Elementary
changes within pairs and between pairs, with inverse transposes on
the dual coordinates, put the upper half of a primitive vector into
the form \((1,0)^t\). One first moves a unit into the upper half.
A symmetric lower shear kills the lower half. The paired vector
now has lower half \((1,u)^t\), which the inverse transpose of
\(\twoby{1}{u}{0}{1}\) takes to \((1,0)^t\) while the first vector is
fixed. An upper symmetric shear kills the remaining upper half.
Finish in the second pair by elementary \(\SLg_2\) operations.
Signed interchanges and unit scalings in a pair are products of
elementary shears. Each shear lifts integrally with trivial reduction
in all other local factors.

Use the lattice \(\Z^2+\Omega\Z^2\) and write
\(\Omega=\twoby{\tau}{Nx}{Nx}{\sigma}\in\HH_2\),
\(z=(z_1,z_2)^t\), \(e(t)=\exp(2\pi\ii t)\).
Arrange the level \(N\) theta basis in a square matrix
\[
 M_{ij}=\sum_{\substack{r\equiv i,\ u\equiv j\ (N)}}
 e\left(\frac{r^2\tau+u^2\sigma}{2N}+rux+rz_1+uz_2\right)
       \qquad(i,j\bmod N).
\]
The translations by \(e_i/N\) and \(\Omega e_i/N\) give characters
and shifts on the corresponding index, up to the usual exponential
factor independent of the index. Since \(N\) is odd, their permutation
and character determinants are one. As a function of \(Nz\) the
determinant satisfies both principal theta equations. Comparing Fourier
coefficients gives
\begin{equation}
 \det M=R_N(\Omega)\,\theta(\Omega,Nz),\qquad
 \theta(\Omega,w)=\sum_{v\in\Z^2}e(v^t\Omega v/2+v^tw).            \eqn{surfacefactor}
\end{equation}
Here \(R_N\) is the constant Fourier coefficient and is holomorphic.
The \(N^2\) shifts and characters for \(\Gamma\) span the endomorphisms
of the first index. Replacing them by matrix units shows that the
evaluation determinant is \((\det M)^N\) times a unit. This proves
independence of \(D_R=\operatorname{div}R_N\) from the symplectic
basis preserving \(\Gamma\). A change of line bundle in the given
class amounts locally to a holomorphic translation. Choose the
translate away from the two moving theta divisors. Changes of basis,
ordering and trivializations multiply the evaluation determinant
by units.

Increasing any of \(\tau,\sigma,x\) by one multiplies \(R_N\) by
a constant. For \(x\) this follows term by term. For \(\tau\),
write \(e(r^2/(2N))=(-1)^r e((N+1)r^2/(2N))\). The second factor
depends only on the row, and the first is absorbed by adding \(1/2\)
to \(z_1\), since \(N/2\equiv1/2\bmod1\). The other period is the same.

\subsection{A bound on the support}\slabel{ord:support}
Put \(\pi:A\to S=A/\Gamma\), let \(\widehat\pi\pi=[N]\), and set
\[
 L_S=\widehat\pi^*L,\qquad H=L_S/N,\qquad \pi^*H=NL,\quad H^2=2.
\]
The lattice of \(S\) divides the first symplectic pair by \(N\),
so \(L_S\) is primitive of type \((1,N^2)\). Let \(I\) be the ideal
of the origin of \(S\). If \(R_N\) vanishes, for a general twist
in \(\Pic^0(A)\) there is a nonzero section of class \(NL\)
vanishing on \(\Gamma\). Pull back by \(\widehat\pi\) and use
surjectivity on \(\Pic^0\). This gives
\[
 h^0_{I,L_S}(1/N)
 =N^{-4}h^0(S,[N]^*I\otimes L_S^{\otimes N}\otimes\alpha)>0
                    \quad(\alpha\in\Pic^0(S)\text{ general}).
\]
We use the cohomological rank formula of \cite[\S2.2,
Proposition~2.3]{Rojas}, based on \cite[Theorem D and
\S6.2]{LR}. The formula at a
rational parameter applies to a polarized abelian surface of
arbitrary Picard number. We give the details of its use since the
polarization here is seldom principal.

Tilt coherent sheaves at slope \(\beta=-1/N\), with slope normalized
by \(L_S^2\). Thus degree-zero cohomology is torsion or has torsion-free
part with minimum slope \(>\beta\), and degree-minus-one cohomology
is torsion-free with maximum slope \(\le\beta\). In this heart put
\[
 d(T)=Hc_1(T)+2r,\qquad e(T)=\chi(T)+Hc_1(T)+r,\qquad r=\ch_0(T).
\]
At the boundary parameter the imaginary part is \(Nd\) and the
negative real part is \(e\). In particular \(d\ge0\), and if \(d=0\)
then \(e\ge0\). Indeed in this case the degree-zero sheaf has finite
length and the degree-minus-one sheaf is zero or slope semistable
of slope \(\beta\), so the assertion follows by Bogomolov's inequality
and the Hodge index theorem. For \(I\) we have \((d,e)=(2,0)\).
Here \(I\) is in the heart since it has ordinary slope zero.
The cited formula adds \(e\) on the factors of nonnegative tilt slope
in the Harder--Narasimhan filtration of \(I\). These factors form
an initial segment, with slope \(+\infty\) assigned at \(d=0\).
Every nonzero subobject of \(I\) is a torsion-free sheaf of positive
rank, by the ordinary cohomology sequence (its ordinary kernel is
the degree-minus-one sheaf of the quotient). Its \(d\) is positive.
Thus positivity of the sum gives a subobject with \(e>0\) and
\(0<d<2\), since a quotient of \(d=0\) would have \(e\ge0\).
Now take a factor of its \emph{ordinary} slope filtration with
\(e>0\). All the ordinary factors have \(d>0\), so this factor
still has \(d<2\). With \(r>0\) its rank and \(C\) its first Chern class,
\[
 0<r e\le (C+rH)^2/2,\qquad
 0\le (HC)^2-2C^2=d^2-2(C+rH)^2<4.
\]
Equality on the left in the second inequality forces \(C\) proportional
to \(H\), whence \(HC\in2N\Z\) by primitivity, impossible for \(0<d<2\).

Let \(X_i,Y_i\) be dual to the real and period blocks on \(A\).
The pullback of \(C\) as an alternating form is
\[
 N^2uX_1Y_1+vX_2Y_2+
 N(-lX_1Y_2+mX_2Y_1+rX_1X_2+sY_1Y_2),
\]
with exterior products understood. Here \(r\) is a new integer.
We have \(NHC=N^2u+v\), \(C^2/2=uv+lm-rs\).
Writing \(d=N^2u-v\), evaluation on the two columns
\((-\Omega e_i,e_i)\) gives the Hodge condition and its discriminant
\begin{equation}
 \begin{aligned}
  r(\tau\sigma-N^2x^2)+l\tau+dx+m\sigma+s&=0,\\
  0<\Delta=d^2-4N^2(lm-rs)&=N^2((HC)^2-2C^2)<4N^2 .
 \end{aligned}                                                     \eqn{wall}
\end{equation}
For a fixed quintuple the freedom in \(u,v\) is addition of an
integral multiple of \(L_S\). These hypersurfaces, taken with
primitive integer coefficients up to sign, contain all zeros.
In particular the determinant factor is not identically zero.
By Baire's theorem on the smooth locus of each irreducible component,
each divisor component is contained in one of these hypersurfaces.

\subsection{Reduction of the equation}\slabel{ord:smith}
The subgroup preserving \(\Gamma\) contains the product of the two
integral \(\SLg_2\)'s acting separately in the pairs. They fix \(d\)
and give determinant-one row and column operations on
\(\twoby{r}{-l}{-m}{s}\). If the four entries are not relatively
prime, first put \(r=s=0\) by Smith reduction. Then replace \(x\)
by \(x+1\), an allowed integral period change. The new constant
is \(d\), so the entries are relatively prime by primitivity of the
quintuple. This also works if the original matrix is zero. Smith
reduction with signed interchanges now gives \(r=s=0,\ m=1\).
Thus every primitive equation has a representative
\begin{equation}
           l\tau+dx+\sigma=0,\qquad l=(d^2-\Delta)/(4N^2).          \eqn{wallrep}
\end{equation}
The intersection of this plane with the period domain is convex
and nonempty for \(\Delta>0\). In particular the hypersurfaces are
irreducible. Denote the order of \(R_N\) there by \(M(l,d)\),
zero if it is not a divisor component. The reduction above preserves
the integer \(d\) itself.

\subsection{One Fourier--Jacobi coefficient}\slabel{ord:fj}
Write \(N=2k+1,\ q=e(\tau),\ Y=e(x),\ Q=e(\sigma)\). Use the
odd theta function \(\vartheta(\tau,x)\) with leading term
\(q^{1/8}(Y^{1/2}-Y^{-1/2})\), and set
\[
 \phi_N(\tau,x)=
 \frac{\vartheta(\tau,(N-1)x)\vartheta(\tau,(N+1)x)}
      {\vartheta(\tau,x)^2}
       =\sum_{l,d}c(l,d)q^lY^d .
\]
All apparent poles in \(x\) are removable. We claim
\begin{equation}
 R_N=Q^{(N^2-1)/24} R_0(\tau,x)
             \big(1-Q\phi_N(\tau,x)+O(Q^{3/2})\big),\quad R_0\not\equiv0.
                                                                    \eqn{fj}
\end{equation}
To prove it let \(F_i(t)=\sum_{r\equiv i\ (N)}q^{r^2/(2N)}e(rt)\).
For \(N\) variables \(t_j\) use
\[
 \det(F_i(t_j))=
 C(\tau)\theta\big(\tau,\textstyle\sum_j t_j\big)
              \prod_{j<j'}\vartheta(\tau,t_{j'}-t_j),
\]
where the one-dimensional \(\theta\) uses the same convention as
\Eq{surfacefactor}. Indeed the determinant vanishes on each diagonal
modulo periods. After removing their simple factors the quotient
in each variable has the two period equations of the indicated
degree-one theta function. Translation by one acts trivially since
\(N-1\) is even. For translation by \(\tau\) the determinant and the
product have factors \(e(-N\tau/2-Nt_j)\) and
\(e(-(N-1)\tau/2-Nt_j+\sum_i t_i)\), respectively. The remaining
constant is nonzero for every \(\tau\) by linear independence of
the \(F_i\), whose Fourier supports are disjoint.

At \(z=0\) a term of column \(j\) in \(M\) is \(Q^{u^2/(2N)}F_i(ux)\)
with \(u\equiv j\bmod N\). The least choice uses \(-k,\ldots,k\)
and has total exponent \((N^2-1)/24\). Below an increment of \(3/2\)
the only changes are replacing \(-k\) by \(k+1\) or \(k\) by
\(-k-1\), or both. Each single change preserves the sign after
sorting, keeps the differences and changes the sum to \(\pm Nx\).
The resulting terms of relative order \(Q^{1/2}\) agree with those
of \(\theta(\Omega,0)\) after scaling the constant terms. Changing
both interchanges the ends with negative sign, restores zero sum,
changes their distance from \(N-1\) to \(N+1\) and each list of
distances to the interior from \(1,\ldots,N-2\) to \(2,\ldots,N-1\).
The ratio of the products is \(\phi_N\). Since the denominator has
no term of degree one in \(Q\), division gives \Eq{fj}, uniformly
on compact subsets where the leading coefficient is nonzero.

\subsection{Recovering the multiplicities}\slabel{ord:contour}
We show, for \(\Delta=d^2-4N^2l>0\), that
\begin{equation}
 c(l,d)=\sum_{m\ge1}\mu(m)M(m^2l,md),\qquad
 M(l,d)=\sum_{m\ge1}c(m^2l,md).                                   \eqn{mobiuswall}
\end{equation}
Choose \(c_0\) irrational with \(N^2 c_0^2<dc_0-l\) and
\[
 N^2c_0^2<B_-<dc_0-l<B_+,\qquad B_+-N^2c_0^2>1,
\]
so \(1,c_0,B_\pm\) are separately rationally independent.
On the three real periods with imaginary parts
\((t,-c_0t,Bt)\), \(t\) large, put
\[
 J(B)=\int_{[0,1]^3}
 e(-l\tau-dx-\sigma)\frac{\partial_\sigma R_N}{2\pi\ii R_N}
                      \,\dd\Re\tau\,\dd\Re x\,\dd\Re\sigma.
\]
The integrand is periodic. For \(B\ge B_-\) no component with
\(r\ne0\) can occur. In fact, with primes denoting the coefficients
of a possible component, completing the square gives
\[
 (\tau+m/r)(\sigma+l'/r)-N^2(x-d'/(2rN^2))^2
                            =-\Delta'/(4N^2r^2).
\]
The modulus on the left is at least \((B-N^2c_0^2)t^2\) by
normalizing the imaginary part to the identity and orthogonally
diagonalizing the real part. The right side has modulus \(<1\).
When \(r=0\), crossing requires \(l'-d'c_0+mB=0\), so
\[
 0<\Delta'=(d'-2N^2mc_0)^2+4N^2m^2(B-N^2c_0^2)<4N^2.
\]
Irrationality excludes \(m=0\). Orient by \(m>0\). There are only
finitely many \(m,d',l'\), none for \(B\ge B_+\), and both end
contours are free of zeros.

At \(B_+\) move the \(\sigma\)-contour to infinity at fixed \(t\).
The leading coefficient in \Eq{fj} is nonzero on the remaining
contours, since \(\vartheta(\tau,rx)\) cannot vanish there for a
nonzero integer \(r\). Extracting the coefficient of \(Q\) in the
logarithmic derivative gives \(J(B_+)=-c(l,d)\), using holomorphy
of \(\phi_N\) to translate the other contours.
At \(B_-\) let \(t\to\infty\). In the absolutely convergent series
for \(\det M(\Omega,0)\) group equal frequencies. They are rational
positive semidefinite forms with bounded denominators, with only
finitely many terms of bounded length on the chosen positive
definite ray. By rational independence the least nonzero term is
unique, with modulus independent of the real parts. The remaining
terms and their derivatives are exponentially smaller, uniformly.
As \(\theta(\Omega,0)\) starts with one, the logarithmic derivative
is bounded. The exponential in the integral has modulus
\(\exp(2\pi t(l-dc_0+B_-))\to0\), giving \(J(B_-)\to0\).

The lower integral minus the upper integral equals the sum of the
residues with the \(2\pi\ii\) normalization removed. For given
\(l',d',m\), group all intercepts \(s\bmod m\) with
\((l',d',m,s)=1\). Their common multiplicity is \(M(l'm,d')\) by
\Sec{ord:smith}. The exponential factor on a residue is
\[
 e\big((l'/m-l)\tau+(d'/m-d)x+s/m\big).
\]
Unless \(m\) divides both \(l'\) and \(d'\), the allowed set of
intercepts is invariant under addition of \((l',d',m)<m\),
and the sum vanishes. Otherwise the first two real integrals
vanish except for \(l'=ml,\ d'=md\). This crossing is at \(dc_0-l\)
and the remaining sum is \(\sum_{(s,m)=1}e(s/m)=\mu(m)\).
One can shift the starting point of the \(\sigma\)-period to
avoid endpoints. At coincidences logarithmic orders add.
This proves the first identity of \Eq{mobiuswall}. The second is
finite M\"obius inversion since the discriminant scales by \(m^2\)
and the support is bounded. In particular it is essential here to
include nonintegral intercepts after division by \(m\).

\subsection{The polar coefficients}\slabel{ord:polar}
The function \(\phi_N\) is even, and translation of \(x\) by
\(\tau\) multiplies it by \(q^{-N^2}Y^{-2N^2}\). Thus \(c(l,d)\)
depends only on \(\Delta\) and \(\pm d\bmod 2N^2\). For
\(0\le d\le N^2,\ \Delta>0\) we have
\begin{equation}
 c(l,d)=
 \begin{cases}
   (2j+1)N-d,& l=j(j+1),\ j\ge0,\ d<(2j+1)N,\\
   0,&\text{otherwise}.
 \end{cases}                                                       \eqn{polar}
\end{equation}
Indeed expand for \(1<|Y|<|q|^{-1}\). If the numerator indices
are \(\alpha,\beta\in\Z+1/2\), then \(h_0=\alpha+\beta\) and
\(d_0=\beta-\alpha\) are integers of opposite parity. In
\(q^{1/4}/\vartheta(\tau,x)^2\) the largest exponent of \(Y\)
at \(q^\nu\) is at most \(\nu-1\), and at \(\nu=0\) the coefficient
is \(\sum_{s\ge1}sY^{-s}\). For the bound, after factoring out
the leading term of \(\vartheta\), the Laurent coefficient at
\(q^{i(i+1)/2}\) has highest degree \(i\), so the bound by the
\(q\)-degree persists under inverse squaring. Hence
\[
 4l=h_0^2+d_0^2-1+4\nu,\qquad d\le Nh_0+d_0-1+\nu .
\]
If \(d_0^2-1+4\nu\ge0\) then \(d>N|h_0|\) and
\[
 N^2(d_0^2-1+4\nu)<(d-N|h_0|)(d+N|h_0|)
                     \le 2N^2(d_0-1+\nu),
\]
forcing \((d_0-1)^2+2\nu<0\). Thus \(d_0=\nu=0\),
\(h_0=2j+1>0\) and the numerator signs cancel. This proves
\Eq{polar}. The boundary values \(d=0,N^2\) do not contribute,
using \(l\ge0\) and, at \(d=N^2\), \(4j(j+1)<N^2\).

Equivalently, for each positive multiple of a primitive equation
choose its sign and add a multiple of \(L_S\) to the class \(C\).
There is a contribution precisely when
\begin{equation}
 0<t=NHC<N^2,\qquad C^2/2=j(j+1),\qquad s=(2j+1)N-t>0             \eqn{classrep}
\end{equation}
for an integer \(j\ge0\), and that contribution is \(s\).
Indeed \(t\equiv-d\bmod 2N^2\), addition of \(L_S\) increases
\(t\) by \(2N^2\), and in the interior its representative up to
sign is unique. Also \(C^2/2=(t^2-\Delta)/(4N^2)\).
Multiplication acts on \((\Delta,d)\) by \((m^2\Delta,md)\).
This proves the assertion from \Eq{mobiuswall} and \Eq{polar}
and expresses it independently of the chosen basis.

\subsection{Restriction to a pair of elliptic curves}\slabel{ord:restrict}
Factor \(\pi=\pi_0\circ([b],[a])\). Then \(\ker\pi_0\) is the
graph of \(\psi'=(a/b)\psi\), of multiplier \(K/D\), and
\(\pi_0^*H=p(a/b,b/a)\) in the two product degrees. Use the
product polarization to write the integral symmetric homomorphism
of a class in \Eq{classrep} as
\[
 \pi_0^*C=\begin{pmatrix}n&-f^\vee\\-f&m\end{pmatrix},
 \qquad f:E\to F.
\]
It is positive semidefinite by \(HC>0,\ C^2\ge0\).
Intersections and annihilation of the kernel give
\begin{equation}
 t=b^2n+a^2m,\quad nm-\deg f=j(j+1)p^2,\quad
 f[p]=m\psi',\quad Dn\equiv Km\pmod p,                             \eqn{pushrect}
\end{equation}
where we set \(\deg0=0\). For the last relation compose
the dual of \(m\psi'\) with \(\psi'\), without dividing by \(m\).

Write \(X=b^2n-jN,\ Z=a^2m-jN\). Then
\[
 X+Z=N-s,\qquad XZ=a^2b^2\deg f+jNs .
\]
If \(j>0\), then \(t\ge2N\sqrt{j(j+1)}>2jN\), so \(X,Z>0\).
If \(j=0\) they are nonnegative, with at least one positive.
Suppose \(f=0\). Write \(n=pn_0,\ m=pm_0\), as required by
\Eq{pushrect}. Integrality on the enlarged lattice of the graph
requires \(Dn_0+Km_0\equiv0\bmod p\). Indeed pairing two graph
vectors divided by \(p\) gives the product alternating form with
coefficient \((n_0+(K/D)m_0)/p\) modulo \(\Z\).
Now \(p\mid s\) and \(4jNs\le(N-s)^2<N^2\), so \(j<ab/4\),
and \(X,Z<N\) gives
\[
 0<Dn_0+Km_0 < (j+1)(Da/b+Kb/a)\le Da^2+Kb^2<p,
\]
since \(j+1\le ab\), a contradiction. Thus no contributing
hypersurface contains the whole product domain, and \(f\ne0\).
In particular \(4a^2b^2\deg f\le(N-s)^2<N^2\), and \(p\nmid nm\).

Conversely, given \Eq{rectord}, the same identities with \(h\) in
place of \(\deg f\) give \(t>2jN,\ 0<s<N,\ 4h<p^2,\ p\nmid nm\).
Also \(4jNs<(N-s)^2\) gives \(4j<N\), hence \(2j+1<N\)
and \(t<N^2\). On the specified graph there is a unique choice
of sign giving \(f[p]=m\psi'\), since \(h\equiv m^2K/D\bmod p\).
The displayed matrix descends integrally. To check this, its product
alternating form must pair a lattice vector with a graph lift into
\(p\Z\), and two graph lifts into \(p^2\Z\). The first condition is
annihilation of the graph. For the second, lift modulo \(p^2\)
as \((z,m^{-1}fz)\). The image under the matrix has coordinates
\(((n-h/m)z,0)\) modulo \(p^2\), both zero. Thus we have an integral
form of type \((1,1)\), giving a line bundle class on \(S\).
It has \(\Delta>0\), as \(f\ne0\) prevents proportionality to \(H\),
and satisfies \Eq{classrep}.

Finally, in marked coordinates \(f(1)=u+v\tau'\),
\(f(\tau)=w+y\tau'\), the restricted Hodge equation is
\[
                   (u+v\tau')\tau-w-y\tau'=0 .
\]
Indeed the two diagonal area terms vanish on the two antiholomorphic
vectors, leaving the pairing of \(f(-\tau,1)\) with \((-\tau',1)\)
up to a nonzero constant. Since \(u+v\tau'\ne0\), the restriction
has order one at a general point of the graph. Different multiples
were already counted in \Eq{mobiuswall}. Different hypersurfaces
restricting to the same graph contribute additively, and on a general
point of the graph the homomorphism group has rank one, so a given
degree specifies the map up to sign. This proves
Proposition~\ref{prop:surford}.

For later enumeration an exact change of variables is useful.
Put \(x=bn-jpa,\ y=am-jpb\), so \(X=bx,\ Z=ay\). The conditions are
\begin{equation}
 \begin{gathered}
 0<x<pa,\quad 0<y<pb,\quad p\nmid xy,\quad aDx\equiv bKy\pmod p,\\
 s=N-bx-ay>0,\quad b\mid x+jpa,\quad a\mid y+jpb,\qquad
 j\ge0,\quad h=(xy-jps)/(ab)>0 .
 \end{gathered}                                                     \eqn{xyrect}
\end{equation}
Indeed substituting \(n=(x+jpa)/b,\ m=(y+jpb)/a\) reverses all the
equations. The bound on \(j\) or the last strict inequality suffices
for a finite enumeration.

\section{The marked theta function and its normalization}\slabel{13}

Return to a pair \(E,F\) with \(\Hom_{\Qbar}(E,F)=0\) and a
\(\GQ\)-isomorphism \(\vp:E[p]\longrightarrow F[p]\).
In the rest of the proof \(p\ge317\).
Put \(\chi(\cdot)=(\cdot/p)\) and \(\eps=\chi(\det\vp)\).
For any \(z_0=(K,D;a,b)\) as in \Eq{rect} with \(\chi(KD)=\eps\),
fix \(\psi=c_0\vp\) of determinant \((b/a)^2K/D\).
There are two choices up to equality and only one up to sign.
The marking used at all places is the same. Replacing the marking
by its negative amounts to applying \([-1]\) on the second factor.

\subsection{An equation on the product}\slabel{13.2}
For the theta calculation take bases \((1/p,\tau/p)\) and
\((1/p,\tau'/p)\). If the bases have negative second vector, conjugate
the matrix on both sides by \(\diag(1,-1)\). This preserves the two
diagonal entries, the determinant and upper triangularity.
Write \(q=e(\tau)\) with \(e(t)=\exp(2\pi\ii t)\), and use
\[
 f_i(\tau,z)=\sum_{r\equiv i\ (N)}q^{r^2/(2N)}e(rz),
 \qquad \theta(\tau,z)=\sum_{r\in\Z}q^{r^2/2}e(rz).
\]
The functions \(f_i\) are periodic under translation by one, have
multiplier \(q^{-N/2}e(-Nz)\) under translation by \(\tau\), and
have disjoint Fourier supports. They form a basis in degree \(N\).
On a translation by \((s+t\tau)/p\), apart from a common scalar
the vector transforms in the mod \(p\) factor by
\begin{equation}
 (T_c(s,t)w)_i=\xi^{cs(i+ct/2)}w_{i+ct},\qquad
  c=ab,\quad \xi=\zeta_p^{1/c},\quad\zeta_p=e(1/p).                 \eqn{13.2}
\end{equation}
Here exponents of \(\zeta_p\) are in \(\Fp\). This follows by shifting
the summation index by \(ct\). We view an index modulo \(N\) as
three indices modulo \(p,b,a\), respectively.

First take a diagonal marking \(D_0=\diag(u,v)\) and rearrange the
tensor \(f_i(\tau,z)f_j(\tau',z')\) as a matrix \(M_\psi\) of order
\(N\), with row and column
\begin{equation}
 \begin{array}{c|ccc}
     &p& b &a\\ \hline
  \text{row} &i+uj&i&j\\
  \text{column} &vi-j&j&i .
 \end{array}                                                       \eqn{13.3}
\end{equation}
This is a bijection by \(1+uv\ne0\). Translations by \(E[b]\)
and \(F[a]\) give the full shifts and characters on the last
two row factors. A graph translation \((s,t),(us,vt)\) has phase
\(\zeta_p^{s(i+uj+c(1+uv)t/2)}\) and adds \(c(1+uv)t\) to the
first row factor, keeping the column fixed. These operations span
the full left matrix algebra.

For a general \(\psi\) take \(D_0\) of the same determinant,
put \(g=D_0\psi^{-1}\) and use \(f,W_g f'\) before rearranging
as in \Eq{13.3}. The unitary operator \(W_g\) acts only on the
second vector's mod \(p\) index and conjugates \(T_c(s,t)\) to
\(T_c(g(s,t)^t)\), the two output coordinates being the arguments.
Indeed direct substitution gives the generators
\begin{equation}
 \begin{array}{c|c}
 g &(W_g w)_j\\ \hline
 \twoby1t01&\xi^{-t j^2/2} w_j\\
 \diag(d,d^{-1})&w_{dj}\\
 \twoby0{-1}10&p^{-1/2}\sum_k\xi^{jk} w_k .
 \end{array}                                                       \eqn{13.4}
\end{equation}
At most one Fourier transform is needed, by factoring a matrix
outside the upper triangular group as an upper triangular matrix,
the last generator, and another upper triangular matrix. Two choices
differ by a scalar since the commutant of all shifts and characters
on this factor consists of scalars. That scalar is a root of unity,
since each generator has determinant a root of unity, the last
one by its fourth power. Thus in general the graph and auxiliary
translations still span the left algebra.

A translation by \(1/N\) or \(\tau/N\) on either curve acts up to
the common exponential by shifts and characters of the two matrix
indices. Indeed the full shifts and characters factor over the three
indices. In the mod \(p\) component use the symmetric phases
in \Eq{13.2} before conjugation. Any residual root of unity has
order dividing \(N\), and all the separate shift and character
determinants are one since \(N\) is odd. In the second translation
the common exponential is \(q^{-1/(2N)}e(-z)\). The two determinant
multipliers are therefore \(1\) and \(q^{-1/2}e(-Nz)\).
Comparing Fourier coefficients as in \Eq{surfacefactor} gives
\begin{equation}
 \det M_\psi(z,z')=R_\psi^\theta(\tau,\tau')\,
                              \theta(\tau,Nz)\theta(\tau',Nz').     \eqn{13.5}
\end{equation}
The evaluation determinant of \Sec{ord:statement} is
\((\det M_\psi)^N\) times a unit by the matrix-unit calculation.
Consequently \(R_\psi^\theta\) has precisely the divisor of
Proposition~\ref{prop:surford} in the interior and is nonzero at
the given pair. We can now set \(z=z'=0\), as the theta constants
do not vanish by the Jacobi product.

\subsection{Algebraicity and denominators}\slabel{13.3}
For \(g_1,g_2\in\SLg_2(\Fp)\) put \(\psi_1=g_2\psi g_1^{-1}\).
Applying \(W_{g_1},W_{g_2}\) and rearranging with marking \(\psi_1\)
carries the full left algebra to the new full left algebra.
This is a unitary transformation for the Frobenius inner product
and has the form \(M\mapsto UMV\) with \(U,V\) unitary. Indeed
the images of the left matrix units give a unitary basis change
implementing the induced star automorphism, and after removing
it the operator lies in the commutant. The full determinant is
a root of unity by \Eq{13.4} and the index permutations. Thus
\((\det U\det V)^N\), and hence \(\det U\det V\), is a root of unity.
The same argument applies on changing \(D_0\).

Under \(\tau\mapsto\tau+1\), \(f_i\) becomes
\(\zeta_N^{i^2/2} f_i(\tau,z+1/2)\), with \(1/2\) taken modulo \(N\)
in the exponent. The coordinate change on torsion is the upper
unipotent of entry \(-1\). Under
\((\tau,z)\mapsto(-1/\tau,z/\tau)\), Poisson summation gives
\[
 (-\ii\tau)^{1/2}\e^{\pi\ii Nz^2/\tau}
                  N^{-1/2}\sum_j\zeta_N^{-ij}f_j(\tau,z).
\]
By the Chinese remainder theorem the finite matrices factor.
The first factor uses \(\xi\) as in \Eq{13.4}, with inverse Fourier
action for this change of periods. The other factors act separately
on a row or a column with determinant a root of unity, including
for composite \(a,b\). In \Eq{13.5} the exponential factors cancel,
and \(Nz+N/2\) differs from \(Nz+1/2\) by an integer. Thus
\(R_\psi^\theta\) has weight \((N-1)/2\) in each variable, up to
the marking change and a root of unity. Use
\begin{equation}
 \mathfrak R_\psi=p^{12N}
       \frac{(R_\psi^\theta)^{24}}{(\Delta(\tau)\Delta(\tau'))^{N-1}}.
                                                                    \eqn{13.6}
\end{equation}
As with the correspondence functions, we take a sufficiently
divisible common positive power before taking algebraic values,
and divide the logarithms, degrees and valuations by this power.
For fixed \(N\) the markings, chosen decompositions and phases
for the generators form finite lists. An even common multiple
kills these phases, giving a function on the product at full
level \(p\) with fixed pairing. No marking at the auxiliary
levels is needed.

At any cusp pair the denominators in \Eq{13.5} at zero have
constant term one, and \(p^{N/2}\) clears the denominators of
the determinant by \Eq{13.4}. Thus
\(q_1^{N-1}q_2^{N-1}\mathfrak R_\psi\) has integral expansion,
first in \(2N\)-th roots of the level-one parameters \(q_i\).
After powering, periodicity leaves only powers of \(q_i^{1/p}\).
For matched first lines the matrix is upper triangular, hence
no Fourier transform is needed, and the same expansion retains
the factor \(p^{12N}\) with our power convention.

The function is meromorphic on the compactified product by the
bounded cusp orders and therefore rational. Its powered expansion
has coefficients in \(\Q(\zeta_p)\), using even powers to remove
\(\sqrt p\). As in \Sec{7.4}, injectivity of expansion gives descent
to this field. For \(\zeta_p\mapsto\zeta_p^d\) divide the first
basis vector on both conjugate curves by \(d\). This changes the
matrix to \(D_d\psi D_d^{-1}\), \(D_d=\diag(d,1)\). On \Eq{13.4}
conjugation acts by \(g\mapsto D_dgD_d^{-1}\), since the upper
entry becomes \(dt\), the diagonal stays fixed and the Fourier
row uses output index \(dj\), up to a sign on \(\sqrt p\).
Since \(D_d\) commutes with \(D_0\), the expansion gives this
same conjugation law for the marking. At every embedding we may
use the chosen multiple of the rational isomorphism.
The monic orbit polynomial of \Sec{7.4} consequently has
coefficients in \(\ov\Z[j_1,j_2]\) with the \(i\)-th elementary
symmetric coefficient of degree at most \(i(N-1)\) in each
variable, scaled by the power. In particular for pole orders
\(m,n\), allowed to be zero,
\begin{equation}
                 \vord(\mathfrak R_\psi)/(N-1)\ge-(m+n).            \eqn{13.7}
\end{equation}

\subsection{Archimedean cost at a specified depth}\slabel{13.4}
Take a reduced parameter with \(v=\Im\tau\ge v_0=\sqrt3/2\),
\(u=\e^{-2\pi v}\) and \(d=\log\max(1,|j|/1728,|1-j/1728|)\).
Define
\begin{equation}
 \begin{aligned}
 y(x)&=(x+7.4)/(2\pi),\\
 \Theta(x)&=\begin{cases}
       5,&0\le x<7/2,\\
       7.50+12\log(1.00001/\sqrt{2y(x)}),&7/2\le x\le200,\\
       \Theta(200),&x>200 .
 \end{cases}
 \end{aligned}                                                     \eqn{theta-cost}
\end{equation}
At a shared endpoint either adjacent bound may be used. By
\Sec{8.6}, \(u<.00434,\ e(u)\le250u,\ 3e(u)+b(u)<800u\), whence
\[
          d\le\log(1+\exp(2\pi v-\log1728+800u)).
\]
We have \(-\log|\Delta|-d<8\). For \(v\le1.25\) use
\(2\pi\cdot1.25+b(.00434)<8\), and for \(v\ge1.25\) use
\(\log1728-3\log(1-e(.00039))<8\).
For \(d\ge7/2\) the displayed bound excludes \(v\le1.7\)
by convexity of the inner exponent and evaluation at \(v_0,1.7\).
Hence \(u<.000024\) and
\[
 \log1728-800u+\log(1-\e^{-7/2})>7.4,\qquad
 \log1728-3\log(1-e(u))<7.48.
\]
It follows that \(v\ge y(d)\) and \(-\log|\Delta|-d<7.48\).
For \(v\ge20\) we also have
\[
 d\le2\pi(v-20)+119,\qquad -\log|\Delta|-d<7.46 ,
\]
using the decreasing upper bound for \(d-2\pi v\) above.
In particular \(d>200\) implies \(v>20\). For \(d\le200\)
one has \(v\le34\), by the lower bound from \(|j|/1728\)
for \(v\ge34\).

For \(v\ge h\ge v_0\), expand the sum of squares at zero,
complete the square for two indices differing by \(lN\), and
bound each shifted Gaussian sum by the unshifted one using
Poisson summation. This gives
\[
 \begin{aligned}
 N^{-1/2}\sum_i |f_i(\tau,0)|^2
 &\le N^{-1/2}\left(\sum_{n\in\Z}\e^{-2\pi h n^2/N}\right)
                    \left(\sum_{l\in\Z}\e^{-\pi Nh l^2/2}\right)\\
 &=\frac1{\sqrt{2h}}\left(\sum_{m\in\Z}\e^{-\pi N m^2/(2h)}\right)
                    \left(\sum_{l\in\Z}\e^{-\pi Nh l^2/2}\right).
 \end{aligned}
\]
For \(h\le34,\ N\ge317\), the product in parentheses is at most
\((1+2z/(1-z))^2<1.00001\), \(z=\exp(-317\pi/68)\).
Use \(h=v_0\) in the first range, otherwise
\(h=y(\min(d,200))\). By unitarity the Frobenius norm of \(M_\psi\)
is the product of the two vector norms. The arithmetic mean bound
on squared singular values gives
\(|\det M_\psi|^2\le(\|M_\psi\|_{\rm F}^2/N)^N\).
Since \(|\theta(\tau,0)|\ge1-2\e^{-\pi v}/(1-\e^{-\pi v})>.85\),
the cost per curve after removing the scaling and \(d\) is at most
\[
 -\log|\Delta|-d+
     \frac{12N}{N-1}\log\frac{1.00001}{\sqrt{2h}}
                        -\frac{24}{N-1}\log(.85)\le\Theta(d).
\]
Here the logarithm with coefficient \(12N/(N-1)\) is negative,
and \(-24\log(.85)/316<.013\). Thus
\begin{equation}
 \frac{\log|\mathfrak R_\psi|}{N-1}\le
       \sum_{i=E,F}\big(d_i+\Theta(d_i)\big)
                         +\frac{12N}{N-1}\log p .                   \eqn{13.8}
\end{equation}

\section{Tate parameters and the contributions at double poles}\slabel{14}

For each prime \(\ell\) write
\[
                   m=\max(0,-\vord(j_E)),\qquad
                   n=\max(0,-\vord(j_F)).
\]
Suppose that at least one order is positive. We first determine
when the two Tate lines match and when either order must be
divisible by \(p\). At a matching pair we can count the cusp
factors of \(\wt R_n\) together. For orders prime to \(p\) we
can also bound the determinant terms for the globally chosen
markings. The two kinds of contribution will be combined only
after the calculation of vertical orders in \Sec{15}.

All assertions about the two orders use local restrictions
of the given isomorphism. Compare
\cite[Theorem 33.1 and Lemma 33.3]{PM} for twisting and pole
conditions. The latter lemma assumes semistability of both curves
over \(\Q_p\). We give the required local argument with a
potentially good end included, without choosing global minimal twists.

\subsection{Matching of lines and divisibility of the orders}\slabel{14.1}
For \(m>0\) the Tate parameter \(q_E\) of \Sec{1.5} has valuation
\(m\). In the basis \((\zeta_p,q_E^{-1/p})\), the two diagonal
characters are cyclotomic and trivial multiplied by a common
quadratic twist. After removing that sign the extension class
is the Kummer class of \(q_E^{-1}\).

\smallskip\noindent
\emph{Away from \(p\).}
Over the maximal unramified extension every unit has a \(p\)-th
root. Up to the sign, inertia acts by upper unipotents with
upper entry \(-m\) times a fixed nonzero tame character.
If \(n=0\), inertia on the other side comes from automorphisms
after good reduction and has order prime to \(p\).
Thus \(p\mid m\) and the projective inertia there is trivial,
so there is no numerator charge for \(\ell\ge5\).
The trace on the Tate side of an arithmetic Frobenius lift is
\(\pm(\ell+1)\bmod p\), whereas the trace on the potentially good
end is an integer of absolute value at most \(2\sqrt\ell\).
Indeed on the good special fibre the lift gives Frobenius followed
by the descent isomorphism, an endomorphism of degree \(\ell\),
and specialization identifies its action on prime-to-\(\ell\) torsion.
Since \(\ell+1>2\sqrt\ell\), this implies \(p\le(\sqrt\ell+1)^2\).

When both ends have poles, \(p\mid m\) if and only if \(p\mid n\).
For \(p\nmid mn\) a nontrivial unipotent determines the invariant
line at each end. The isomorphism in the two Tate bases is upper
triangular. Writing its diagonal entries as \(u,v\), we obtain
by intertwining the two unipotents
\begin{equation}\eqn{14.1}
                             um\equiv vn\bmod p .
\end{equation}
If \(p\mid m,n\) and \(\ell<(\sqrt p-1)^2\), then \(\ell<p-1\).
The Frobenius traces force equal twist signs on the lift, and
\(\ell,1\) are distinct modulo \(p\). Thus the cyclotomic lines
still match, and \Eq{14.1} holds. For larger \(\ell\) with
\(p\mid m,n\) we make no matching assertion here.

\smallskip\noindent
\emph{At \(p\).}
Pass to the field \(K=K_{12}\) of \Sec{1.2} with value group
\(\frac1{12}\Z\). It kills the quadratic Tate twists and gives
a good model at a potentially good end. The cyclotomic character
is nontrivial on \(G_K\). In the double Tate case the composition
from the cyclotomic line to the trivial quotient vanishes, so
these lines match. By pushforward and pullback of extension
classes,
\[
                 u[q_E^{-1}]=v[q_F^{-1}]
                                      \quad\text{in }K^\times/(K^\times)^p .
\]
Valuations and \(p\nmid12\) give \Eq{14.1}, including the
equivalence of divisibility by \(p\) of the two orders.

\smallskip\noindent
\emph{A single pole at \(p\).}
Suppose \(m>0\) and \(n=0\). The generic \(F[p]\) contains \(\mu_p\).
Use \cite[Corollaire 3.3.6, \(1^\circ\), p.~268]{Ray}
over the mixed-characteristic discrete valuation ring
\(\OO_K\) of absolute ramification \(12<p-1\), for commutative
finite flat groups killed by \(p\). The inclusion extends uniquely
and has flat kernel, hence is injective. The special fibre cannot
be supersingular. Its \(p\)-kernel and that of the dual would both
be connected, whereas a subgroup \(\mu_p\) gives an \'etale
quotient of the dual. Thus it is ordinary, with identity component
of rank \(p\) equal to \(\mu_p\). The \'etale quotient is constant
over the strictly Henselian base. The fibre over a generator is
a \(\mu_p\)-torsor, whose generic class is represented by a unit
by the flat Kummer sequence and triviality of the Picard group
of the local ring. Comparison with the Tate extension proves
\(p\mid m\).

There is no numerator charge at the potentially good end.
Indeed the connected line is characterized by specialization
to zero, so on full inertia the quotient has the same action
as the Tate quotient, a sign. Write \(d\) for the minimal
discriminant valuation at this end. Then \(0\le d<12\),
since otherwise the short equation of \Sec{1.2} permits a
further integral scaling by \(p\). On sending \(p^{1/12}\) to
\(\xi p^{1/12}\) for any twelfth root \(\xi\), inertia acts
on the special fibre by scaling with \(\xi^{\pm d}\).
It acts by a sign on the geometric \(p\)-torsion of the ordinary
fibre and must itself be that sign. Otherwise its difference
from the sign has degree at most four and cannot kill \(p\)
geometric points. Thus \(6\mid d\). From \(j=c_4^3/\Delta\)
and \(j-1728=c_6^2/\Delta\) the respective finite orders are
multiples of three and two. The charge vanishes.

In summary, with interchange allowed,
\begin{equation}\eqn{14.2}
 \begin{aligned}
 m>0,\ n=0 &\quad\Longrightarrow\quad p\mid m,\quad
                                      \ell\ge(\sqrt p-1)^2,\\
 mn>0 &\quad\Longrightarrow\quad
                       (p\mid m)\ \Longleftrightarrow\ (p\mid n).
 \end{aligned}
\end{equation}
At two and three a pole on only one side is impossible.
At \(p\), if either side has a pole, the ordinary connected or
Tate cyclotomic line on the other side always matches. This will
allow the use of matching components below.

\subsection{Both sets of binomial factors}\slabel{14.2}
Use the off-diagonal spaces \(S,Z\) of \Sec{6.1} with
\[
 T=\kappa\sqrt p,\qquad A=pT,\qquad B=p/T,\qquad q=\kappa^2 .
\]
Here \(\kappa\) denotes the width, to distinguish it from the two
auxiliary integers \(a,b\) in \Eq{rect}. Use \(W_{ij}\) for
\(W_{ij\bmod2}\). At matching double poles put
\(\delta=u/v\in\Fp^\times\). For \(i,j>0\), the reduction
of \(\twoby ib0j\) belongs to \(S\) for exactly one \(b\bmod p\)
if \(i\equiv\delta j\), and for none otherwise. It belongs to
\(Z\) for all \(p\) choices if \(i\equiv-\delta j\), and for none
otherwise. For \(Z\) this follows from \(\tr(X\psi^\#)=vi+uj\).
For \(S\) the two diagonal entries determine the scalar. These
statements include \(p\mid i,j\), where \(b=0\) for \(S\) and
all \(b\) work for \(Z\), since both spaces contain zero. Each
binomial in \Eq{7.7} contributes at least \(\min(mi,nj)/p\).
Consequently after the denominator and vertical terms we may use
\begin{equation}
 \begin{aligned}
 \Gamma_\delta(m,n)
  ={}&\frac{24}{p}\!
   \sum_{\substack{i,j>0\\ i\equiv\delta j\ (p)}}
            \min(mi,nj)W_{ij}(2\pi ij/A)\\
   &+24q\!
   \sum_{\substack{i,j>0\\ i\equiv-\delta j\ (p)}}
            \min(mi,nj)W_{ij}(2\pi ij/B).
 \end{aligned}                                                     \eqn{14.3}
\end{equation}
For fixed \(\delta\) this is nondecreasing, positively homogeneous
and concave in positive real \(m,n\). The congruence
\(n\equiv\delta m\bmod p\) is required only for the actual orders
and for arguments using the central line. All simultaneous uses
of sums of positive local terms can first be made for finite
subsets and then passed to the limit.

\smallskip\noindent
\emph{Specialization in the given bases.}
We justify the use of these two Tate parameters at the actual
point of the full-level surface. On
the affine moduli problem with equation and level basis, write a
regular function as a rational expression with denominator nonzero
at the specified point. Substitute the series for the coefficients,
basis points and inverse discriminant. For the uniformization
see \cite[Theorems 2.1 and 2.2]{Pap} and \cite[V \S\S1,3]{Adv}.
Explicitly, put \(s_j=\sum_{n\ge1}n^jq^n/(1-q^n)\). The equation
and coordinates are
\[
 \begin{aligned}
 y^2+xy&=x^3-5s_3x-(5s_3+7s_5)/12,\\
 X&=\sum_{n\in\Z}\frac{q^n u}{(1-q^n u)^2}-2s_1,\qquad
 Y=\sum_{n\in\Z}\frac{(q^n u)^2}{(1-q^n u)^3}+s_1 .
 \end{aligned}
\]
Here \(q=Q^p,\ u=\zeta_p^a Q^b,\ 0\le b<p\),
\((a,b)\not\equiv(0,0)\bmod p\).
Factor out negative powers in the terms with negative exponent.
The two tails then have positive orders tending to infinity
with \(|n|\), and zero exponents leave only fixed cyclotomic
denominators. Apart from fixed denominators and finitely many
negative powers all expansions converge for \(0<|Q|<1\).
Cross-multiplying the complex identity gives a formal identity
over algebraic numbers, hence permits finite-place evaluation
there too. For the actual lower bounds we use the integral
expansions of \Eq{7.7} and \Eq{13.6}.

\smallskip\noindent
\emph{An extra order from the units when \(\ell<p-1\).}
If \(\ell<p-1\), then raising to the \(p\)-th
power is an isomorphism on \(\Z_\ell^\times\). Use one common
\(\ell^{1/p}\) to write each \(Q_i=q_i^{1/p}\) as
\(\ell^{m_i/p}\) times a base-field unit. An arithmetic Frobenius
lift fixing \(\ell^{1/p}\) exists by linear disjointness of the
totally ramified and unramified extensions here. The two Frobenius
matrices are \(\diag(\ell,1)\) times the same sign, by the traces.
Thus the isomorphism in these bases is diagonal.

Suppose \(p\nmid mn\). Write \(d=(m,n),\ m_0=m/d,\ n_0=n/d\),
\(h=m_0n_0\). On \(i=n_0k,\ j=m_0k\) we have equality of the two
valuations and \(b=0\) in \Eq{7.7}. After extraction of the
common power of \(\ell\), the remaining expression is a difference
of \(k\)-th powers of \emph{base-field units}. For \(\ell-1\mid k\) their quotient has \(k\)-th power congruent
to one modulo \(\ell\). Raising to each successive \(\ell\)-th
power increases the valuation of the difference from one by
at least one. For \(\ell=2,\ 2\mid k\), an odd square is one
modulo eight, giving one further order. Thus the extra valuation
is at least \(1+\nu_\ell k+[\ell=2,\ 2\mid k]\). Define
\begin{equation}
 \begin{aligned}
 R_D&=24\sum_{j\ge1} W_{Dj^2}(2\pi Dj^2/A),\\
 U_\ell(h)&=\sum_{i\ge0}R_{h(\ell-1)^2\ell^{2i}}+[\ell=2]R_{4h}.
 \end{aligned}                                                     \eqn{14.4}
\end{equation}
This full expression can be added to \Eq{14.3}. Indeed when
\(p\mid k\), the triangular matrix with \(i=n_0k,\ j=m_0k\)
and zero upper right entry belongs to \(S\) as well.
Its binomial occurs in \Eq{14.3}, including its excess
at the stated units. The extra order does
not scale with \(d\).

\subsection{Packing and projections for the auxiliary marking}\slabel{14.3}
Fix \((K,D;a,b)\) as in \Sec{13}. Suppose \(p\nmid mn\) at a
double pole. Write \(\Xi\) for a lower bound on the additional
valuation of \(\mathfrak R_\psi\), measured after division
of the valuation by \(N-1\), beyond \Eq{13.7} and the vertical
scaling when \(\ell=p\). First we estimate the weighted Gauss
valuation of the numerator, using the two orders. The determinant
in \Eq{13.5} uses an upper triangular marking. With diagonal
\(u,v\), choose that diagonal as \(D_0\) in the rearrangement.
Only phases occur in \Eq{13.4}. In any expanded permutation
the \(N\) index pairs \((i,j)\) are distinct integer points.
Center a unit square on each. The integral of \(mX^2+nY^2\)
over the union is the sum at the centers plus \(N(m+n)/12\).
Among sets of area \(N\) it is least on the ellipse
\(mX^2+nY^2\le N\sqrt{mn}/\pi\), by comparing values on the
two set differences. That integral is \(N^2\sqrt{mn}/(2\pi)\).
With the factor \(24/(2N(N-1))\) this proves
\begin{equation}
 \Xi\ge\frac{6N\sqrt{mn}/\pi-m-n}{N-1}.                            \eqn{14.6}
\end{equation}
The same permutation estimate holds with smaller positive real
orders, since each monomial weight decreases. For \(m,n\ge1\)
and \(mn\ge h\) one can decrease them to have product \(h\)
and still be at least one, so their sum is at most \(h+1\).
For any fixed \(317\le P\le p\) it follows that we can take
\[
              g(h)=(6P\sqrt h/\pi-h-1)/(P-1),\qquad h\ge1 ,
\]
since \(h+1\ge6\sqrt h/\pi\). This estimate is independent of
the auxiliary integers.

Now remove a common factor from the orders, multiplying back
all Gauss bounds at the end. For the primitive pair \(m,n\),
choose coprime positive \(A_0,B_0\) prime to \(p\) with
\(B_0^2/A_0^2=\lambda n/m\bmod p\). Up to simultaneous sign
\(u=B_0/A_0,\ v=mB_0/(nA_0)\) by \Eq{14.1}. Put
\[
 g_0=(mB_0,nA_0),\quad h_1=(b,B_0)(a,A_0),\quad
 h_2=(a,nA_0/g_0)(b,mB_0/g_0)
\]
where parentheses denote gcd. In each permutation,
\(L_1=A_0 i+B_0j\) is determined modulo \(ph_1\) by the row,
and \(L_2=(mB_0i-nA_0j)/g_0\) modulo \(ph_2\) by the column.
The two residues separately occur uniformly. For example modulo
\((b,B_0)\) the first expression reads only \(i\), with invertible
coefficient \(A_0\), and similarly for the other three auxiliary
projections. The two coefficients of \(L_2\) are coprime.
Use
\[
 m i^2+n j^2=\frac{mnL_1^2+g_0^2L_2^2}{mB_0^2+nA_0^2}
\]
and the mean square \((d^2-1)/12\) of centered representatives
modulo an odd \(d\). Thus
\begin{equation}
 \Xi\ge z(p)=
 \frac{mn((ph_1)^2-1)+g_0^2((ph_2)^2-1)}
                {(pab-1)(mB_0^2+nA_0^2)} .                        \eqn{14.5}
\end{equation}
For \(KDmn\) a square and \(mn\le25\), take
\(A_0:B_0=aDm:b\sqrt{KDmn}\) in lowest terms. This choice is
valid throughout the half-line since all factors are prime to
\(p\). Reversal uses \(A_0':B_0'=nA_0/g_0:mB_0/g_0\), interchanging
\(h_1,h_2\) and replacing \(g_0\) by \(mn/g_0\), hence giving the
same bound. Put
\[
 e_0=\frac{mn h_1^2+g_0^2 h_2^2}{ab(mB_0^2+nA_0^2)},\qquad
 b_0=\frac{mn+g_0^2}{mB_0^2+nA_0^2}.
\]
Then \(z(p)=pe_0+e_0/(ab)+(e_0/(ab)-b_0)/(pab-1)\).
The last numerator is nonpositive since \(h_i\le ab\).
With \(t=1-\sqrt{P/p}\) we obtain
\begin{equation}
                     z(p)\ge z(P)+2Pe_0t.                          \eqn{14.7}
\end{equation}
The projection and the packing estimate concern the same
valuation. We may take their maximum.

\subsection{A second Gauss bound and the extra orders}\slabel{14.4}
Put \(w_h=\sum s\) over \Eq{rectord} of degree \(h\), zero in the
absence of such triples. We first give a lower bound on the two
pure cusp orders of \(R_\psi^\theta\).

\begin{lemma}\label{lem:pure}
Each pure order, measured in the corresponding level-one parameter,
is at least \((a^2+b^2-2)/24\).
\end{lemma}
\begin{proof}
For the second variable, in any expanded permutation of
\Eq{13.3}, the actual index \(j\) is uniform modulo \(a\) by rows
and modulo \(b\) by columns. This persists under the mod \(p\)
change in \Eq{13.4}. Write \(j=R-S\) with \(R\in b\Z,\ S\in a\Z\).
The two marginals modulo \(ab\) are uniform. We show
\[
              N^{-1}\sum j^2\ \ge\ (a^2+b^2-2)/12 .
\]
Define a periodic function \(U\) on \(b\Z\) by
\[
 U(R+b)-U(R)=(R+b-S_*)^2-(R-S_*)^2,
\]
where \(S_*\) is nearest to \(R+b/2\) among multiples of \(a\).
In case of a tie take the average of the two choices, giving
zero difference. The differences have period \(ab\) and sum
to zero by reflection \(R\mapsto-R-b\). Set
\(V(S)=\min_{R\in b\Z}((R-S)^2-U(R))\), also periodic.
Successive differences in the minimum are \(2b(S_*-S)\),
nondecreasing with \(R\). Therefore equality in
\((R-S)^2\ge U(R)+V(S)\) holds if \(R,S\) are both nearest to
a common integer \(x\) in their respective lattices. Indeed
\(R-b/2<x<R+b/2\) and rounding to the nearest multiple of
\(a\) is nondecreasing, including averaged ties.
For uniform \(x\bmod ab\), the two errors \(x-R,x-S\) are
independent centered residues by coprimality. The mean squared
difference is \((a^2+b^2-2)/12\), and the means of \(U,V\)
depend only on the marginals. This proves the inequality.
Multiply by \(1/(2N)\) and use the unit theta denominators.
For the other index exchange the two marginal roles.
\end{proof}

At a matched double pole with \(p\nmid mn\) we may now take
\begin{equation}
 \Xi\ge
 \frac{(a^2+b^2-2)(m+n)}{N-1}+
 \frac{24}{p(N-1)}
     \sum_{\substack{i,j>0\\ mi\equiv nj\ (p)}}w_{ij}\min(mi,nj).
                                                                    \eqn{auxmix}
\end{equation}
Indeed Proposition~\ref{prop:surford} and the local branch
calculation of \Eq{7.7} give the indicated binomials. For each
pair of positive diagonal entries with \(w_{ij}>0\), the marking
condition is exactly \(mi\equiv nj\bmod p\), with one upper right
entry modulo \(p\). The assertion includes all contents, and
coincident divisors are counted with multiplicity. After the common
power of \Sec{13.3}, clear the discriminant denominators and extract
the pure orders of Lemma~\ref{lem:pure}, increasing the power if
necessary. The remaining series is divisible by the product of
these monic binomials over the integers of the coefficient field,
by the successive division in \Eq{7.7}. At \(\ell=p\) first
extract the full \(p^{12N}\), possible because the marking is
upper triangular. This proves \Eq{auxmix} for the weighted Gauss
valuation.

At \(\ell<p-1\) we can in addition use
\begin{equation}
 \frac{24}{N-1}\sum_{\substack{k>0\\\ell-1\mid k}}
   w_{hk^2}\big(1+\nu_\ell k+[\ell=2,\ 2\mid k]\big),
 \qquad h=m_0n_0,\quad(m,n)=d(m_0,n_0),\quad(m_0,n_0)=1.           \eqn{auxunit}
\end{equation}
In fact the argument for \Eq{14.4} applies to every equality
binomial. This extra order can be used also with the maximum of
\Eq{14.6}, \Eq{14.5} and \Eq{auxmix}. To see this, use the
Gauss valuation with weights \(m/p,n/p\) on the two full-level
parameters. It is additive on products, by reducing the scaled
initial forms in a polynomial ring over a field. The first two
bounds hold termwise before cancellation. Subtract the Gauss
valuation of the explicit binomials from any bound for the
whole series. Evaluation of the quotient can only increase its
valuation, and evaluation of the binomials restores that subtraction
\emph{and} gives the excess \Eq{auxunit}. This also explains why
two Gauss lower bounds for the same determinant cannot be added.

For \(h\le25\) and \(KDh\) a square we will use just the following
part of \Eq{auxunit}. Keep \(4hk^2<P^2,\ \ell-1\mid k\) and require
\(i=k\sqrt{KDh}/(KD)\) integral. In \Eq{rectord} the zero level
with \((n,m)=(Ki,Di)\) supplies the coefficient
\((N-i(Kb^2+Da^2))_+\). Thus a bound valid on the whole half-line is
\begin{equation}
 \frac{24}{Pab-1}\sum_k (Pab-i(Kb^2+Da^2))_+
                   \big(1+\nu_\ell k+[\ell=2,\ 2\mid k]\big).        \eqn{unitsquare}
\end{equation}
Each normalized summand is nondecreasing in \(p\). Only the
Gauss contribution is multiplied back by the common factor of
the orders. The unit bound is used once at the very prime
\(\ell\) at which the base-field unit comparison was made.

\section{A positive transform for matched poles}\slabel{positive}

The two sums in \Eq{14.3} involve opposite congruences. This
allows the negative term of a Fourier transform on one lattice
to cancel the sum on the other. There is also a contribution
from each coordinate axis. The transform is integrable but its
periodization at the origin must be handled with care.

Write \(D=W_1-W_0\),
\(E_0=\int_0^\infty W_0(y)\,\dd y\) and
\(J_0=\pi^{-1/2}\int_0^\infty W_0(y)y^{-1/2}\,\dd y\).
Keep the notation \(T,A,B,q\) of \Sec{14.2}. Set
\[
       C=\frac{12T J_0}{\pi\sqrt{2B}},\qquad d_0=\frac{6T E_0}{\pi p}.
\]

\begin{proposition}\label{prop:positive}
For every \(\delta\in\Fp^\times\) and real \(m,n>0\),
\begin{equation}
             \Gamma_\delta(m,n)\ge C\sqrt{mn}-d_0(m+n).            \eqn{positivezero}
\end{equation}
If \(m,n\) are coprime positive integers prime to \(p\) with
\(\delta=n/m\bmod p\), put \(h=mn,\ X=\sqrt{\pi B y/(2h)}\).
Then
\begin{equation}
 \Gamma_\delta(m,n)\ge
   \frac{6T}{\pi}\int_0^\infty
       \left(W_0(y)\coth X+
           [2\nmid h]\frac{D(y)}2\tanh(X/2)\right)\dd y
                 -d_0(m+n).                                       \eqn{positiveline}
\end{equation}
\end{proposition}

\subsection{A transform with a subtraction term}\slabel{pos:transform}
Use duality \(xv+yu\) with Fourier exponent
\(-2\pi\ii(xv+yu)\). For an exponentially decreasing function
\(f\) on the positive half-line put
\[
 \begin{aligned}
 F_f(x,y)&=[xy>0]\min(|x|,|y|)f(2\pi xy),\\
 K_f(u,v)&=\frac{\sqrt2}{\pi^{3/2}}\int_0^\infty
       \frac{\sqrt z\,f(z+\pi(u+v)^2/2)}{2z+\pi(u-v)^2}\,\dd z .
 \end{aligned}
\]
The first function is taken to be zero off the indicated set.
It is integrable by considering \(0<x<y\) and symmetry.
For \(f_t(z)=\exp(-z/t),\ t>0\), one has
\begin{equation}
      \wh F_{f_t}=t^2\big(K_{f_{1/t}}-F_{f_{1/t}}\big).             \eqn{transformatom}
\end{equation}
First take \(t=1,\ v>0,\ u\ne v\). Integrating in \(x\) gives
\[
 \frac1{4\pi^2}\int_\R
  \frac{\exp(-2\pi\ii uy)-\exp(-2\pi y^2-2\pi\ii(u+v)y)}
       {(y+\ii v)^2}\,\dd y.
\]
The first term is \(-u[u>0]\exp(-2\pi uv)\) by residues.
In the second integral before its minus sign put
\(w=y+\ii(u+v)/2\). After extraction of
\(\exp(-\pi(u+v)^2/2)\) the denominator is
\((w-\ii(u-v)/2)^2\). On returning to the real axis a pole is
crossed only for \(u>v\). The original contour integral minus the
real one, with prefactors, is then
\(-(u-v)\exp(-2\pi uv)\). The combined elementary terms are
therefore \(-F_{f_1}\). On the real line use
\[
 -\frac1{4\pi^2(w-\ii(u-v)/2)^2}
  =\int_0^\infty s\exp\big(-\pi|u-v|s-2\pi\ii\operatorname{sgn}(u-v)ws\big)
                        \,\dd s .
\]
Gaussian integration leaves
\[
 \frac{\exp(-\pi(u+v)^2/2)}{\sqrt2}
       \int_0^\infty s\exp(-\pi s^2/2-\pi |u-v|s)\,\dd s .
\]
Reflection and continuity cover the remaining arguments.
Now replace \((u,v)\) by \(\sqrt t(u,v)\) and multiply by
\(t^{3/2}\), as required by scaling \(F_{f_t}\).
To express the remainder divided by \(t^2\), use
\[
 t^{-1/2}\e^{-b\sqrt t}=\pi^{-1/2}
             \int_0^\infty z^{-1/2}\exp(-tz-b^2/(4z))\,\dd z.
\]
For example, after \(z=w^2\), differentiate in \(b>0\) and
substitute \(w\mapsto b/(2\sqrt t w)\) to obtain the first-order
equation, with the initial value at zero. Taking \(b=\pi |u-v|s\)
and integrating out \(s\) yields exactly \(K_{f_{1/t}}\).

For \(P_i(y)=\exp(-y)L_i^{(1)}(2y)\) use
\(\sum_{i\ge0}P_i(y)z^i=(1-z)^{-2}\exp(-y(1+z)/(1-z))\)
in \Eq{transformatom}, with \(t=s(1-z)/(1+z)\).
The coefficient of \(z^i\) gives
\begin{equation}
 \wh F_{P_i(\cdot/s)}=s^2(-1)^i
                   \big(K_{P_i(s\cdot)}-F_{P_i(s\cdot)}\big).      \eqn{transformlag}
\end{equation}
Exponential majorants on a small circle about zero justify
coefficient extraction. Direct substitution gives
\(K_f(u/2,v/2)=K_{f(\cdot/4)}(u,v)/2\), and likewise for \(F_f\).

\subsection{Poisson summation and the axes}\slabel{pos:axis}
Put \(\lambda=\sqrt{m/(An)},\ \mu=\sqrt{n/(Am)}\) and
\[
 \begin{aligned}
 \Lambda&=\{(\lambda i,\mu j): i\equiv\delta j\bmod p\},\\
 \Lambda'&=\{(T\lambda i',T\mu j'):i'\equiv-\delta j'\bmod p\}.
 \end{aligned}
\]
These have areas \(1/T,T\) and pair by \((ij'+ji')/p\), so they
are dual. Write \(P_b=\sum_i b_iP_i,\ b_i^*=(-1)^ib_i\) and
\[
 H=P_c(y)+4P_{b^*}(2y)+P_b(y/2),\qquad
 J_1=P_d(y/2)/2,\qquad W_\nu=H+(-1)^\nu J_1
\]
in the kernel notation of \Sec{planes:parity}.
Since \(c,d\) have only even indices, \Eq{transformlag} gives
\(\wh F_H=K_H-F_H\). For the signed part periodize separately
on the four cosets modulo \(2\Lambda\). As \(p\) is odd, their
labels are precisely the two indices modulo two. At
\((u/2,v/2)\in\Lambda'/2\), with \((u,v)=(T\lambda i',T\mu j')\),
the signed average of the four phases is
\[
      \frac14\sum_{b,c\bmod2}(-1)^{bc+bj'+ci'}
                           =\tfrac12(-1)^{i'j'} .
\]
Indeed the integer \((ij'+ji')/p\) has the parity of its numerator.
Separately \(\tfrac12\wh F_{J_1}(u/2,v/2)=K_{J_1}(u,v)-F_{J_1}(u,v)\)
by \Eq{transformlag} with \(s=2\).

The value of the periodization at zero requires a limit. Each
periodization is in \(L^1\) on the torus, with Fourier coefficients
computed by integration on the plane. The dual series is absolutely
convergent. The \(F\)-terms are zero on the axes and decrease
exponentially in \(|i'j'|\) elsewhere, and splitting at
\(|u-v|=1\) gives
\[
             |K_f(u,v)|\ll\frac{\exp(-c'(u+v)^2)}{1+(u-v)^2}
                         \qquad(c'>0).
\]
This is summable on any fixed lattice by bounding point counts
in unit squares of the rotated coordinates. The periodizations
therefore agree almost everywhere with continuous Fourier series.
Approach zero along translations \((x_0,y_0)\) with both coordinates
nonzero for which all of these equalities hold. Off the axes
one can pass to the limit by exponential domination in \(|ij|\).
The origin term tends to zero. On the axis \(j=0,\ i=pk\ne0\)
only points of the sign of \(y_0\) contribute, with kernel \(W_0\).
Their limit is the Riemann sum limit
\[
 |y_0|\sum_{k\ge1}W_0\big(2\pi|y_0|
          (\lambda pk+\operatorname{sgn}(y_0)x_0)\big)
                      \longrightarrow E_0/(2\pi\lambda p).
\]
The other axis gives the term with \(\mu\). Thus, with the
indices in each sum taken at its own lattice point,
\begin{equation}
 \sum_\Lambda F_{W_{ij}}+T\sum_{\Lambda'} F_{W_{i'j'}}
   =T\sum_{\Lambda'}K_{W_{i'j'}}
                -\frac{E_0}{2\pi p}(\lambda^{-1}+\mu^{-1}).         \eqn{pos:sum}
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:positive}]
Multiply \Eq{pos:sum} by \(12\sqrt{Amn}/p\). The two quadrants
of like signs give exactly \Eq{14.3}, since \(T^2/p=q\).
The axis correction becomes \(-d_0(m+n)\).
Every \(K\)-term is nonnegative. Keeping the origin, where
\(K_{W_0}(0,0)=J_0/(\pi\sqrt2)\), proves \Eq{positivezero}.
Under the congruence of \Eq{positiveline} keep instead the
whole line \(i'=nk,\ j'=-mk,\ k\in\Z\).
There \(u+v=0,\ u-v=2k\sqrt{h/B}\). Under the integral use
\[
       \sum_{k\in\Z}\frac1{2y+4\pi hk^2/B}=\frac X{2y}\coth X .
\]
This follows by periodizing \(\exp(-2X|s|)\), whose Fourier
coefficients are \(X/(X^2+\pi^2 k^2)\), and evaluating at zero.
For the odd \(k\)'s replace \(\coth X\) by
\(\coth X-\frac12\coth(X/2)=\frac12\tanh(X/2)\).
Substitution proves \Eq{positiveline}. The line already includes
the origin.
\end{proof}

\subsection{An affine lower bound for every larger prime}\slabel{pos:affine}
Write \(p=Pr^2,\ r\ge1,\ t=1-1/r\). A subscript \(0\) on
\(T,B,C\) denotes evaluation at \(P\). Write \(d_P=6T_0E_0/(\pi P)\),
so \(d_0=d_P/r\). Then \(C=C_0\sqrt r,\ B=B_0r\).
For fixed \(m,n\), the positive terms of either
\Eq{positivezero} or \Eq{positiveline} are at least \(\sqrt r\)
times their values at \(P\). For the latter use monotonicity of
\(x\coth x,\ \tanh x\) for \(x>0\), and \(D\ge0\). If \(L_0\) is
any nonnegative lower bound for the corresponding positive term at
\(P\), define
\begin{equation}
 Z(m,n;t)=L_0-d_P(m+n)+\big(L_0/2+d_P(m+n)\big)t .                 \eqn{pos:Z}
\end{equation}
Then \(\Gamma_\delta(m,n)\ge Z(m,n;t)\) by \(\sqrt r\ge1+t/2\).
We use \(Z_{\rm line}\) when \(L_0\) comes from the integral and
\(Z\) alone for \(L_0=C_0\sqrt{mn}\). Only the actual prime
must satisfy the congruence. The numerical lower endpoint \(P\)
need not be prime.
For a variable second argument \(zr^2\), \Eq{positivezero} gives
\[
 \Gamma_\delta(m,zr^2)\ge
 C_0\sqrt{mz}-d_P(m+z)+
          \big(\tfrac32 C_0\sqrt{mz}-d_P z\big)(r-1)
\]
by convexity of \(r^{3/2}\) and \(1/r\le1\). Whenever we use it
the coefficient of \(r-1\) is positive, checked separately for
each width. Denote the resulting bound with \(r-1\) replaced by
\(t\) by \(A(m,z;t)\). In numerical evaluations of these three
affine expressions we permit a further subtraction of \(10^{-6}\)
times \(\min(m,n)\) in \Eq{pos:Z} or \(m\) in \(A\).

\subsection{Lower quadrature on the line}\slabel{pos:quad}
The integral in \Eq{positiveline} is needed only at \(P\).
Put \(y=s^2,\ k=\sqrt{\pi B_0/(2h)}\) and
\(g_k(s)=s\coth(ks)\), with \(g_k(0)=1/k\).
This is convex since
\[
        g_k''(s)=2k\,\operatorname{csch}^2(ks)(ks\coth(ks)-1)\ge0 .
\]
Drop \(s>8\), where the original integrand is nonnegative.
For even \(h\) the integral uses \(2W_0(s^2)g_k(s)\).
For odd \(h\) the integrand is
\[
        2W_1(s^2)g_k(s)-D(s^2)g_{k/2}(s).
\]
Split \([0,4]\) into intervals of length \(1/L\), with
\(L=64\) for \(h\le25\) and \(L=16\) otherwise.
On \([4,8]\) use length \(1/8\). On each interval \([a,b]\)
use the mass \(M=\int 2f(s^2)\,\dd s>0\) and first moment
\(U=\int 2sf(s^2)\,\dd s\) for the appropriate \(f\).
A positive term has integral at least \(M g_k(U/M)\) by Jensen's
inequality. For the subtracted term take \(f=D\) and subtract
at most
\[
          \frac{(bM-U)g_{k/2}(a)+(U-aM)g_{k/2}(b)}{2(b-a)}.
\]
For clarity the primitives for the mass of \(y^i\e^{-y/t}\) are
\[
 V_0(s)=\sqrt{\pi t}\operatorname{erf}(s/\sqrt t),\qquad
 V_i(s)=t\big((2i-1)V_{i-1}(s)/2-s^{2i-1}\e^{-s^2/t}\big).
\]
The first moment is the ordinary integral of \(y^i\e^{-y/t}\)
between the squared endpoints, obtained by integration by parts.
All the resulting bounds can be computed by interval arithmetic.

\section{Vertical orders on matching components at \texorpdfstring{\(p\)}{p}}\slabel{15}

The cusp expansions determine the orders of our functions at
generic points of components in characteristic \(p\). At an
ordinary point there is just one component on each side. At a
supersingular point all the components meet. We will show that
the least order on the matching pairs still gives a lower bound
at the actual point. This is needed both for the contribution
\(12q\log p\) in \Eq{15.5} and for cancelling the last term
of \Eq{13.8}.

Write \(\nu(p)=1,\ \OO=W(\ov{\F}_p)[\zeta_p]\) and
\(\varpi=1-\zeta_p\). Label a kernel line \(L\) on the first
factor and \(\vp L\) on the second by the same index. We call
such a pair \emph{matching}. For the local coordinates we may take
as reference basis on the second side the image of the first
basis by \(\vp\), using the two possibly different fixed pairing
components over the same \(\OO\). On changing bases always
transport the marking. Scalar multiples of \(\vp\) used for the
determinants give the same matching.

\subsection{A local algebra lemma}\slabel{15.1}
Write \([a]\) for the Teichm\"uller lift and set
\[
 D(x,y)=x^p y-xy^p=y\prod_{a\in\Fp}(x-[a]y)=\prod_L L(x,y).
\]
Here \(L\) indexes these linear forms. For \(X=(x,y),Y=(u,v)\)
put
\[
 \begin{aligned}
 R&=\OO[[x,y,u,v]]/(D(X)-\varpi,D(Y)-\varpi),\\
 P_L&=(L(X),L(Y)),\qquad H_0=xv-yu .
 \end{aligned}
\]
Let \(I\) be the ideal generated by \(H_0\) and all the mixed
products \(\prod_L L(X_{\epsilon(L)})\), choosing \(X_1=X\)
or \(X_2=Y\) independently for each \(L\).

\begin{lemma}\label{lem:vertical}
For \(f\in R\) and a local integer exponent \(N\ge0\),
\begin{equation}\eqn{15.1}
        \ord_{P_L}(f)\ge N\quad\text{for every }L
                               \quad\Longrightarrow\quad f\in I^N .
\end{equation}
In particular, if at a point over a complete valuation ring
\begin{equation}\eqn{15.2}
 \nu L(X)=\nu L(Y)\quad\text{for all }L,\qquad
                                      \nu H_0\ge1/(p-1),
\end{equation}
then the order assumptions give \(\nu f\ge N/(p-1)\).
\end{lemma}

\begin{proof}
Modulo \(\varpi\) the equations form a regular sequence in
disjoint variables. Thus \(R\) is a three-dimensional complete
intersection with \(\varpi\) a nonzerodivisor. Its special fibre
is the reduced union of \((L(X),L'(Y))\), with \(\varpi\)
a parameter at each generic point of the union in \(R\).
Indeed the products have distinct linear factors, and the
complete intersection, generically reduced, has no embedded
primes. After inverting \(\varpi\), the two Euler derivatives
are \((p+1)\varpi\), so the Jacobian has full rank. Hence
\(R\) satisfies \(R_1,S_2\) and is a normal local domain.
The single-factor ring \(R_X=\OO[[x,y]]/(D(X)-\varpi)\)
is regular local of dimension two.

\smallskip\noindent
\emph{Restriction to the horizontal diagonals.}
Proceed by induction, with \(N=0\) immediate. For \(N>0\)
and each \(\xi^{p+1}=1\) we have
\[
                       f(X,\xi X)/\varpi^N\in R_X .
\]
To justify the restriction, fix the generic point of \(L(X)=0\).
First invert in \(R\) all the other linear forms on both factors.
The only remaining vertical prime is \(P_L\), so \(f/\varpi^N\)
is regular on this open set by normality. We can now substitute
\(Y=\xi X\) at the required generic point. At other height-one
points of \(R_X\) away from \(\varpi\) there is no denominator.
Normality of \(R_X\) proves the assertion. An arbitrary
denominator chosen in the localization at \(P_L\) could vanish
on the diagonal, which explains the order of these steps.

\smallskip\noindent
\emph{Interpolation.}
Define
\[
 b_j(X)=\frac1{p+1}\sum_{\xi^{p+1}=1}\xi^{-j}
              f(X,\xi X)/\varpi^N,\qquad 0\le j\le p .
\]
Take any mixed product \(C_j\) with \(j\) factors from \(Y\).
It satisfies \(C_j(X,\xi X)=\xi^j\varpi\). Fourier inversion
shows that
\[
                 f'=f-\sum_{j=0}^p b_j(X) C_j\varpi^{N-1}
\]
vanishes on every \(Y=\xi X\). At all \(P_L\) it still has
order at least \(N\), since each \(C_j\) has at least one order
there. Both \(\varpi\) and \(C_j\) belong to \(I\).

\smallskip\noindent
\emph{Division by \(H_0\).}
The horizontal zeros of \(H_0\) are exactly those diagonals,
each simple. After inverting \(\varpi\) all four variables are
units. Put \(c=u/x\). Modulo \(H_0\) we have \(v=cy\) and
\(c^{p+1}=1\). The roots have unit differences, so at each
diagonal \(H_0\) generates its ideal. Among vertical components
only matching ones occur. For \(y,v\) units put \(R_1=x/y\)
and \(R_2=u/v\). Then
\[
 (R_1-R_2)\left(\sum_{i=0}^{p-1}R_1^{p-1-i}R_2^i-1\right)
                  =\varpi(y^{-p-1}-v^{-p-1}).
\]
At a matching generic point the parenthesis reduces to \(-1\),
and independence of \(y,v\) makes the right side divided by
\(\varpi\) a unit. Thus \(H_0\) has order exactly one. Exchange
the two coordinates on both sides for the remaining line.

It follows that \(f'/H_0\) is regular in codimension one, hence
in \(R\), and has orders at least \(N-1\) at the \(P_L\).
Induction proves \Eq{15.1}. Under \Eq{15.2} every mixed product
has valuation \(\nu D(X)=1/(p-1)\), giving the last assertion.
\end{proof}

\subsection{The full-level model}\slabel{15.2}
Add auxiliary full level three with fixed pairing to remove
automorphisms from the moduli problem. Since \(p\ge317\), full level three is
\'etale on elliptic curves and representable
\cite[\S4.6 and Corollary 4.7.2]{KM}. After adjoining
\(\zeta_3\) and inverting \(3\), fixing the pairing selects
an open and closed part. Its compactification is smooth and proper
with geometrically connected fibres by
\cite[Corollary 10.9.2(2)]{KM}, with
\(N=K=3,\ \Gamma=\{1\}\). The cusps are finitely many disjoint
sections with parameter \(q^{1/3}\)
\cite[Theorem 10.9.1]{KM}. Removing them leaves each geometric
fibre connected since it is a smooth connected curve.

We use \cite[Theorem 13.7.6, \S13.8 and Theorem 13.9.3]{KM} for
\(n=1,\ N=3,\ \Gamma=\{1\}\), together with
\cite[Theorems 2.1 and 2.3, Remark 2.2 and the intervening
coordinate construction]{EP}. The following are the inputs for
the fixed-pairing model before stable reduction.

\begin{enumerate}
\item Over \(\OO\) the arithmetic surface is regular, smooth
away from supersingular points. The geometric special fibre has
\(p+1\) reduced Igusa components meeting at supersingular points.
They are geometrically irreducible by the connectedness condition
on the auxiliary structure just checked. At an ordinary point the
component label is the kernel line of specialization of the basis
to geometric points.
\item Cusps are smooth and every component contains cusps. The
cusp specialization of \cite[pp.~434--435]{KM} takes the Tate
surjection to \(\Z/p\) up to scalars, equivalently its kernel
line, the \(\mu_p\) direction. Adding auxiliary level changes
the expansion by substituting a power of the parameter times a
root of unity, preserving the Gauss valuation.
\item At a supersingular point both basis points lie in the formal
group. The values of a formal parameter on the two basis points
generate the maximal ideal of the completed local ring.
The branches of the special fibre are given by the formal group
relations for the different lines. The initial equation is \(D\),
and the coefficient of \(\varpi\) in mixed characteristic is a
unit.
\end{enumerate}

\smallskip\noindent
\emph{Coordinates.}
We pass from the initial equation on the special fibre to the
exact equation over \(\OO\) used in \Sec{15.1}.
For a parameter \(T\) of the formal group put
\[
         Z(P)=\frac1{p-1}\sum_{a\in\Fp^\times}
                               [a]^{-1}T([a_0]_{\rm grp}P),
\]
where \(a_0\) is an integer representative and the subscript
denotes group multiplication. The linear coefficient is a unit.
On the \(p\)-kernel reindexing gives
\(Z([b_0]_{\rm grp}P)=[b]Z(P)\) exactly.
Let \(x_0,y_0\) be its values on the two basis points.
In the special fibre the branch equations are now precisely
\(x_0-[a]y_0\) or \(y_0\).
Indeed each of these linear forms vanishes on its corresponding
branch and all are distinct. Since the special fibre is reduced,
\(D(x_0,y_0)\) is a multiple of \(\varpi\), with unit quotient.
More explicitly, in \(\OO[[x_0,y_0]]\) factor out the lift of the
unit in the special-fibre equation. A generator of the relation
then has the form \(D+\varpi f_1\), and regularity forces \(f_1\)
to be a unit. Scale both coordinates by the same unit so that
\(D(X)=\varpi\), taking a \((p+1)\)-st root by Hensel's lemma
over the algebraically closed residue field. The surjection
from \(R_X\) to this completed local ring is now between domains
of the same dimension, hence an isomorphism. Applying this at
both ends gives the ring \(R\) of \Sec{15.1} for the completed
fibre product. The two unit scalings preserve \Eq{15.2}.

\subsection{Reading vertical orders from cusps}\slabel{15.3}
On the product of these models consider the finite functions
of \Secs{7.1}{7.4} and \Sec{13.3}. The necessary powers are
taken over the pairing field and the resulting estimates divided
back. Clear the prescribed horizontal poles at either cusp by
its own parameter.

The order at the generic point of a product of components is
the Gauss valuation of the expansion at any cusp pair on that
product times \(p-1\). Indeed the cusp pair is smooth with a
two-variable power series ring as completion. Extracting the
largest power of \(\varpi\) leaves a nonzero series modulo
\(\varpi\), hence a unit at the generic point of the unique
vertical component there. Completion preserves this order by
injectivity modulo \(\varpi\) into the completion. The parameters
clearing the horizontal poles are units at the vertical generic
point.

Integrality in the interior follows also from the monic orbit
polynomials. After clearing the cusp poles there are no other
horizontal poles, the vertical orders are nonnegative, and the
product model is normal. For a pair of supersingular points this
was proved in \Sec{15.1}. With just one such point use smoothness
of the other factor, and elsewhere use smoothness throughout.
Each prescribed formal branch at a supersingular point retains
the component order. For example invert the local equations of the
other components first, divide out the available power of \(\varpi\),
then base change to the corresponding generic point of the completion.

For \(\wt R_n\) denote the least order at matching component
products by \(N_n^*\). From \Eq{7.5}, \Eq{8.8} and the kernel
line labels,
\begin{equation}\eqn{15.3}
                    \frac{N_n^*}{(p-1)N_n}\longrightarrow12q .
\end{equation}
For every \(\mR_\psi\) the valuation in units \(\nu(p)=1\)
at every matching generic point is at least \(12N\), by the
integral expansion in \Sec{13.3} with upper triangular marking.
Here \(N=pab\), before division by \(N-1\).

If one end specializes to a cusp then the other is cuspidal
or ordinary by \Sec{14.1}. The actual pair is on a unique,
matching component product and has the indicated orders.
At two cusps the monic division of \Eq{7.7} still applies after
removing the common coefficient factor, as does the permutation
term estimate \Eq{14.5}. Thus these vertical contributions and
additional cusp contacts can be added. The same extraction precedes
the Gauss calculation of \Sec{14.4}.

\subsection{Matching inequalities at the actual supersingular points}\slabel{15.4}
When neither end has a pole, take good models over the same \(K\)
as in \Sec{1.2} and \Sec{14.1}.
Apply \cite[Corollaire 3.3.6, \(1^\circ\)]{Ray} to both the given
isomorphism and its inverse over this base of absolute ramification
twelve. We obtain an isomorphism \(\Phi\) of finite flat \(p\)-kernels.
The ends are both ordinary or both supersingular. In the ordinary
case \(\Phi\) preserves the connected line and we have a unique
matching component product.

In the supersingular case the special \(p\)-kernel is supported
at the origin, so the integral coordinates \(Z\) above can be
used at both ends. Pull back the target coordinate to the source
formal \(p\)-kernel and represent it by an integral power series
\(g(T)\) in the source coordinate. It has constant term zero and
unit linear term. Indeed the kernel is cut out by formal
multiplication by \(p\), its algebra is finite flat and the tangent
map modulo the maximal ideal is invertible. Replacing the series by
\[
                     \frac1{p-1}\sum_{a\ne0}[a]^{-1}g([a]T)
\]
preserves its values on the kernel since \(\Phi\) respects
multiplication. Only powers of degree \(1\bmod p-1\) remain.
Thus on the basis points
\[
                         g(T)=cT+O(T^p)
\]
with the same unit \(c\) and integral error coefficients.
Corresponding point valuations are equal. For \(L=x-[a]y\)
the coordinate difference is the parameter of the corresponding
group difference times a unit by the formal group law. Thus
\(\nu L(X)\) equals the valuation of the nonzero points on this
line, also for the coordinate axis.

As in \Sec{1.2} take a line of largest valuation as the first
axis, say with valuation \(\alpha_*\), and denote the common
valuation on the other lines by \(\beta_*\le\alpha_*\).
In case of equality take any axis. Then \(D(X)=\varpi\) gives
\(\alpha_*+p\beta_*=1/(p-1)\).
Before the two unit rescalings the linear terms in \(xv-yu\)
cancel, whence
\[
               \nu(xv-yu)\ge
         \min(\alpha_*+p\beta_*,\beta_*+p\alpha_*)=1/(p-1).
\]
This persists after rescaling, proving \Eq{15.2}. Apply
Lemma~\ref{lem:vertical} to the finite functions. Both \Eq{15.3}
and the vertical bound for each determinant now hold at the
actual points. We have used the least of the matching orders
once.

\subsection{The two product formulas after the vertical calculation}\slabel{15.5}
Fix one of the markings \((K,D;a,b)\) of \Sec{13} and set
\(\Xi=0\) at unused places. We can now apply the product
formula to the algebraic value of \Eq{13.6}. At \(p\) we have
the contribution of \(p^{12N}\) in addition to the horizontal
estimate at a double pole, when used. At infinity use \Eq{13.8}
for each conjugate, and at all finite places, including two and three, \Eq{13.7} and
the chosen lower bounds for \(\Xi\). This gives
\begin{equation}\eqn{15.4}
  \sum_{\ell}\Xi_\ell\log\ell
       \le\sum_{i=E,F}\{H_i+\Theta(d_i)-\log(N_i/b_i)\}.
\end{equation}
Here \(\Xi_\ell\) may include a horizontal order at an interior
point if this order has been established in the integral model.
Only the vertical bound is used at an interior point in characteristic
\(p\) for these auxiliary determinants.
The vertical part cancels the last term of \Eq{13.8}, and
\(d_i+\log b_i=H_i-\log(N_i/b_i)\). Thus the denominator
difference for this determinant is retained. Each marking has
its own full right side before we take nonnegative linear
combinations.

For the positive relation let \(G_p^{\rm hor}\) be a nonnegative lower bound on the
remaining gain after \Eq{15.3} and put \(G_\ell^{\rm hor}=G_\ell\)
for \(\ell\ne p\). Equation \Eq{8.9} becomes
\begin{equation}\eqn{15.5}
 \sum_\ell G_\ell^{\rm hor}\log\ell+12q\log p
          \le\limsup_n R_{\infty,n}+\alpha(\log b_E+\log b_F).
\end{equation}
The archimedean scaling cost is already included in \(R_{\infty,n}\).
To add horizontal zeros at \(p\) we must next establish
\Eq{15.2} on a whole disc containing them. Its validity at
one point would be insufficient.

\section{Additional horizontal zeros at the torsion prime}\slabel{16}

Suppose both invariants are integral at \(p\) and \(1\le\kappa\le1.44\).
The vertical contribution has been separated in \Eq{15.5}.
If neither of the orders in the proposition below occurs, the remaining inequality
\(G_p^{\rm hor}\ge0\) will suffice. In the other cases we need
horizontal zeros of the correspondence function, with one end
fixed. The next estimate is for this remaining contribution alone.

\begin{proposition}\label{prop:pdisc}
With \(T=\kappa\sqrt p\) and the two plane integrals of \Sec{planes:parity}, we have
\begin{equation}\eqn{16.1}
 G_p^{\rm hor}\ge
 \begin{cases}
 (1-2/p)(3T S_4-6.006)&\nu_p(j_i-1728)=1\text{ at some end},\\
 (1-2/p)(4T S_3/\sqrt3-4.004)&\nu_p(j_i)\in\{1,2\}\text{ at some end}.
 \end{cases}
\end{equation}
\end{proposition}
There are three steps. We identify a lattice of special
endomorphisms by working with the entire finite flat kernel.
We then lift them to zeros on a disc through the actual target,
keeping its level basis. Finally we divide out the vertical order
on that disc and count the zeros by a Gauss norm.

We have excluded CM in \Sec{1.4} using Proposition~\ref{prop:exclude}.
Take either non-CM curve as source. On interchanging the curves
use dual isogenies and \(\vp^{-1}\). Adjugation transports the scalar line and its
orthogonal complement, so this uses the same divisor.
Write \(b=2,3\) for the two respective lines of \Eq{16.1}.

\subsection{A common ramified base and the special-fibre isomorphism}\slabel{16.1}
The group-scheme isomorphism \(\Phi\) of \Sec{15.4} over the
base of ramification twelve respects Galois descent by uniqueness.
On a good model obtained from a minimal short equation of
discriminant valuation \(d_i\), inertia sending \(p^{1/12}\)
to \(\xi p^{1/12}\) acts on the special tangent line by
\(\xi^{\pm d_i}\), with the same convention at both ends.
The special \(p\)-kernel has the full tangent space of the curve.
The differential of \(\bar\Phi\) is invertible, so \(d_E=d_F\)
since \(0\le d_i<12\). Denote this value by \(d\).

\smallskip\noindent
\emph{Discriminants and the common centre.}
In the first case, on the charged equation
\(3\nu_p(a_4)=d,\ 2\nu_p(a_6)=d+1\), so \(d=3,9\).
In the second case \(2\nu_p(a_6)=d,\ 3\nu_p(a_4)-d\in\{1,2\}\),
so \(d=2,4,8,10\). At the other end integrality of the short
equation gives the same special centre, since the coefficients
can have valuation \(d/3\) or \(d/2\) only when these are integers.
That end may at this stage equal the centre in characteristic
zero. The two cases are disjoint.

After unramified unit scalings take
\[
 X(t):\quad y^2=x^3+x+t\quad(b=2),\qquad
              y^2=x^3+tx+1\quad(b=3).
\]
Writing \(K_0\) here for a sufficiently large finite unramified extension of
\(\Q_p\) both models are defined over \(K=K_0(p^{1/b})\).
Indeed \(p^{2d/12}\in K\), and the normalizing scales can change
under \(G_K\) only by the same sign, so the transported generic
isomorphism is defined over \(K\). Raynaud's corollary applies
again over \(\OO_K\) since \(b<p-1\), giving \(\Phi\) there.
Later unramified extensions, including completion after passing to
the maximal unramified extension, leave the precision \(1/b\)
unchanged.
Both parameters \(t_i\) lie in the maximal ideal.

\smallskip\noindent
\emph{The full special kernel.}
Let \(X\) be the geometric special fibre of \(X(0)\) and
\(O_b=\Z[\ii],\Z[\zeta_3]\), respectively.
By common inertia and the signs, \(\bar\Phi\) commutes with
all units of order dividing \(2b\). In detail the inertia image
has order \(12/(12,d)\). For \(d=4,8\) this is three, and one
must adjoin the common minus sign to obtain order six.
We claim on the \emph{whole group scheme} that
\begin{equation}\eqn{16.2}
                 \bar\Phi\in(O_b/pO_b)^\times\subset\End(X[p]).
\end{equation}

The action of \(O_b/pO_b\) is injective. If \(f\) kills \(X[p]\)
as a group scheme it factors through \([p]\) and \(f/p\) is an
integral endomorphism in the quadratic field, hence belongs to
the maximal order \(O_b\). The constant term in the family version
of \Eq{1.4} gives ordinary reduction for split \(p\) and
supersingular reduction for inert \(p\).
In the ordinary case \(X[p]\simeq\mu_p\times\Z/p\) over the
algebraic closure and its endomorphism algebra is \(\Fp^2\).
This proves \Eq{16.2} there.

In the supersingular case let \(a_0\ne0\) be the differential
of \(\bar\Phi\). For a lift of arithmetic Frobenius the two
semilinear actions on the special fibre are the \(p\)-power
on coefficients composed with \(2b\)-th roots of unity.
Hence \(a_0^p/a_0\in\mu_{2b}\), giving \(a_0^{p^2}=a_0\)
since \(p\equiv-1\bmod2b\). The field \(O_b/pO_b\simeq\F_{p^2}\)
acts faithfully on the tangent line. Subtract from \(\bar\Phi\)
the element with the same differential. If the difference is
nonzero, in the local ring \(\ov{\F}_p[T]/(T^{p^2})\) its least
nonzero degree is between two and \(p^2-1\). In the group law
the least homogeneous term must be additive, forcing degree \(p\)
by the binomial theorem. Commutation with a primitive unit of
order \(2b\) would give \(\xi^p=\xi\) for its tangent multiplier,
a contradiction. This proves \Eq{16.2}.

\smallskip\noindent
\emph{The congruence lattice.}
Take the index-\(p\) lattice
\(L_b=\{f\in O_b:f[p]\in\Fp\bar\Phi\}\).
For \(f\in L_b\setminus pO_b\) write
\(f[p]=c_f\bar\Phi,\ c_f\in\Fp^\times\). Then
\(p\nmid\deg f\) and \(\deg f\equiv c_f^2\det\vp\bmod p\).
Here the Weil pairing specializes as a finite flat group-scheme
pairing. The power maps on \(\mu_p\) still distinguish exponents
modulo \(p\).

\subsection{Comparing the targets with fixed source}\slabel{16.2}
Fix the actual good source \(\mathcal E\). Lift \(\ker f\)
to the corresponding unique finite \'etale subgroup, take the
quotient, identify its special fibre by \(f\) and normalize it
to \(X(t_f)\) by the Hensel lift of the prescribed residue scaling.
Write \(\wt f\) for the isogeny. For any finite set of \(f\)'s
we may first enlarge \(K_0\) to define all the residual kernels
and identifications over its residue field. Thus comparison of
the targets still takes place over a common base with uniformizer
valuation \(1/b\).

For the same integral local coordinate at a common special point
on the target family, the two maps
\[
          P\longmapsto\Phi(P),\qquad
          P\longmapsto[c_f^{-1}]\wt f(P),\qquad P\in\mathcal E[p],
\]
give coordinate functions agreeing modulo \(\fm_K\) in the
integral coordinate algebra on the corresponding part of the
source kernel, by the group-scheme statement \Eq{16.2}.
Their difference at any point over any extension has valuation
at least \(1/b\). In the supersingular case take the origin
parameter \(T\). We gain a further factor \(T(P)\).
Indeed after division by a generator of \(\fm_K\) the difference
in the finite flat algebra is still in the augmentation ideal,
generated by \(T\). Hence
\begin{equation}\eqn{16.3}
 \nu\big(T([c_f^{-1}]\wt f(P))-T(\Phi(P))\big)
                                           \ge 1/b+\nu(T(P)).
\end{equation}
The linear terms of both maps on the formal kernel are units,
so they preserve the positive valuations at the nonzero points.

\subsection{The ordinary disc}\slabel{16.3}
Use on the source a basis \((C,P)\) with \(C\) generating the
connected line and \(P\) of nonzero reduction.
Take a smooth integral coordinate \(T\) vanishing at the common
target closed point \(\bar Q=\bar\Phi(\bar P)\).
Express the image by \([p]\) in an origin parameter as \(D(t,T)\).
We claim \(\partial_tD\) is a unit at the closed point.

Otherwise \(t=\epsilon,T=0\) gives a lift of \(\bar Q\) in the
\(p\)-kernel over \(\ov{\F}_p[\epsilon]/\epsilon^2\). The multiples
have distinct reductions and give a constant \'etale subgroup
\(\Z/p\). Write \(Y\) for the quotient. The dual isogeny
\(Y\to X(\epsilon)\) has kernel \(\mu_p\), killed by relative
Frobenius and of the same rank as its kernel. Hence
\(X(\epsilon)\simeq Y^{(p)}\), which is constant. An
origin-preserving isomorphism between short equations can only
scale the coefficients. It cannot change the zero coefficient
of the centre to \(\epsilon\). This is the desired contradiction.

Thus \(t\) is an integral implicit series in \(T\), defining
the target and a section \(Q(T)\) throughout the open unit
disc. Over the strictly Henselian complete power series base,
idempotents lift the connected components of the special fibre
of \(X(t)[p]\). The identity component has rank \(p\).
Its Cartier dual has \'etale special fibre, so is \'etale and
constant. Hence the identity component is isomorphic to \(\mu_p\).
After adjoining \(\zeta_p\) choose a generating section whose
value at the actual point is \(\Phi(C)\). Its pairing with
\(Q(T)\) is constant on the connected open disc.

Each \(f\) supplies \(T_f=T([c_f^{-1}]\wt f(P))\), differing from
the actual coordinate by valuation at least \(1/b\). The point
\([c_f^{-1}]\wt f(C)\) is on the connected line, and its pairing
with \(Q(T_f)\) is the actual prescribed pairing by the degree
congruence of \Sec{16.1}. This uniquely specifies the generator
on that line. Thus the target with its basis is on the prescribed
\(S\)-graph. The connected lines remain matched throughout the
disc, so the vertical bound of \Sec{15.3} holds everywhere on it.

\subsection{The supersingular disc}\slabel{16.4}
Use the formal parameter \(T=x^{-1/2}\) of \Sec{1.5} and write
\[
                        [p]_t(T)=pT+\sum_{i\ge2}a_i(t)T^i .
\]
By the argument of \Eq{1.4},
\(a_i(t)\in p\Z_p[[t]]\) for \(2\le i<p\), and \(a_p'(0)\)
is a unit, since in the inert case the least term of the relevant
binomial expansion is a unique linear term. Height two at the
centre gives \(a_i(0)\in p\Z_p\) for \(p\le i<p^2\) and
\(a_{p^2}(0)\) a unit.

At least one actual \(t\) has valuation \(h=1/2\) for \(b=2\)
or \(h=1/3,2/3\) for \(b=3\). The Newton polygon has vertices
\((1,1),(p,h),(p^2,0)\), since all other coefficients lie above
the corresponding segments by the stated bounds. The other
model has the same two sets of point valuations by \(\Phi\).
Thus the same middle vertex is attained there, which forces
\(\nu(a_p(t))=\nu(t)=h\) as \(h<1\) and \(a_p'(0)\) is a unit.

\smallskip\noindent
\emph{Two implicit equations.}
Choose a source basis \((C,P)\) with \(C\) on the highest line
and \(P\) outside it. Write \(\gamma=T(\Phi(C)),\ T_0=T(\Phi(P))\).
Their valuations are
\[
            \alpha_*=\nu(\gamma)=\frac{1-h}{p-1},\qquad
            \beta_*=\nu(T_0)=\frac{h}{p(p-1)} .
\]
Let \(t_0\) be the actual target parameter. Substitute
\(T=T_0(1+Z),\ t=t_0Y\) with \(\nu(Z)>0\).
Over a complete discrete valuation ring containing these constants
consider
\[
                         \frac{[p]_{t_0Y}(T)}{t_0T^p}.
\]
Modulo the maximal ideal the only terms are \(a_p'(0)Y\) and
\(a_{p^2}(0)T_0^{p^2-p}(1+Z)^{p^2-p}/t_0\).
In fact the linear term \(pT\) after division has valuation
\(1-h-h/p>0\), and the remaining bounds follow from those on
\(a_i\). The integral implicit function theorem at \(Y=1,Z=0\)
solves for \(Y=Y(Z)\) with \(Y(0)=1\). This defines a target
and one point section. Now consider
\[
                      \frac{[p]_{t_0Y(Z)}(\gamma U)}{p\gamma}.
\]
Only \(U\) and a unit times \(Y(Z)U^p\) remain on reduction.
In particular \((p+1)(1-h)>1\) removes the degree \(p^2\) term.
The derivative in \(U\) is a unit, giving the other section
near \(U=1,Z=0\). The implicit series converge on the open
unit disc since the scaled expressions have integral coefficients
and the high-degree summands tend to zero there. The points
have distinct valuations and form a basis. Their pairing is
constant. Indeed in both disc constructions the pairing satisfies
\(X^p-1=0\). After adjoining the roots, the analytic function
ring embeds into the formal series ring at zero and is a domain.
The pairing equals one constant root.

\smallskip\noindent
\emph{The marked targets lie on the disc.}
For each \(f\), \Eq{16.3} gives
\[
             Z_f=T([c_f^{-1}]\wt f(P))/T_0-1,\qquad \nu(Z_f)\ge1/b .
\]
Use the same point in \([p]_{t_f}\). If \(\nu(t_f)<h\), the
term \(a_p(t_f)T^p\) is uniquely lowest. If \(\nu(t_f)>h\),
the term \(a_{p^2}(t_f)T^{p^2}\) is uniquely lowest.
Thus \(\nu(t_f)=h\). The two leading terms must cancel on
reduction, giving \(t_f/t_0\equiv1\) modulo the maximal ideal.
It follows that \(t_f\) is the specified solution of the first
implicit equation. By \Eq{16.3} on \(C\) the second equation
gives the prescribed point as well. The marking is unchanged.

\smallskip\noindent
\emph{Preservation of the vertical order.}
To keep the vertical contribution on this same disc restrict to
\begin{equation}\eqn{16.4}
                         \nu(Z)>(p-1)\beta_*=h/p .
\end{equation}
The changes of the two target point parameters have valuations
at least \(\alpha_*+\nu(Z),\ \beta_*+\nu(Z)\).
These estimates persist in the eigen-coordinates of \Sec{15.2}.
Their coefficients vary integrally with \(t\), the constant term
is zero and \(t-t_0\) has valuation at least \(h+\nu(Z)\).
We can compute before the unit rescaling. All line valuations
are unchanged. Indeed a combination involving the low point
with nonzero coefficient has valuation \(\beta_*\), and the
remaining line has valuation \(\alpha_*\). The change in \(H_0\)
has valuation at least
\[
          \alpha_*+\beta_*+\nu(Z)>
                         \alpha_*+p\beta_*=1/(p-1).
\]
This proves \Eq{15.2} everywhere on \Eq{16.4}, allowing the
vertical order to be taken before counting horizontal zeros.
All the \(Z_f\) still lie on this smaller disc.

\subsection{Gauss norms and the omitted tail}\slabel{16.5}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:pdisc}]
On both discs fix the source and centre the coordinate at the
actual target. The radii are one and \(p^{-h/p}\), respectively.
Substitution in \(\wt R_n\) gives an analytic function on the
open disc, nonzero at the origin. Indeed one may restrict the
marked short family to any strictly interior closed disc. The
sections are analytic and the characteristic-zero modular function
is regular in the interior.

The lifts above give zeros. If two \(f\)'s of equal degree
produce the same target at the same coordinate, the lifts from
the non-CM source coincide up to sign, hence so do their reductions.
When degrees differ, multiplicities still add in the original
divisor. Each \(f\) up to sign therefore contributes at least
\(d_p w_{\deg f,S,n}\) orders, since a local graph equation
vanishes there and the function is nonzero at the origin.

On a closed disc \(\nu(Z)\ge r_0\) first divide out the common
\(\varpi^{N_n^*}\) guaranteed above. The remaining function has
absolute value at most one at every point, hence Gauss norm
at most one for radii in the value group since the residue field
is infinite. We may extend the coefficient field for such radii.
Let \(r_0\) tend from above to the boundary valuation of the open
disc. For each prescribed zero in the closed disc the linear factor
has Gauss norm \(p^{-r_0}\), and valuation at the origin at least
\(1/b\). By multiplicativity of Gauss norms its removal gives
a net gain at least \(1/b-r_0\). The boundary valuation is zero
in the ordinary case and \(h/p\le2/(bp)\) in the supersingular
case. Thus each zero gives at least \((1-2/p)/b\).

This works for each finite \(n\) and any fixed finite list of
\(f\)'s. Following the product formula order of \Sec{6.4}, let
\(n\to\infty\) and then exhaust the isogenies to get
\[
       G_p^{\rm hor}\ge\frac{12}{b}(1-2/p)
        \sum_{f\in L_b\setminus pO_b} W_{|f|^2}(2\pi|f|^2/A).
\]
Write \(v_2=1,\ v_3=\sqrt3/2\) for the areas of the two orders.
The index \(p\) of \(L_b\) is odd, so the full sum including
zero is at least \(T S_\ast/(2v_b)\), with \(S_\ast=S_4,S_3\) respectively, by
\Sec{planes:parity}. To remove \(pO_b\), nonzero vectors have
argument at least \(2\pi\sqrt{317}/1.44>76\). Both kernels satisfy
\(W_i(y)\le.4\e^{-y/4}\) there. Using
\(|m+n\zeta|^2\ge(m^2+n^2)/2\) in either order gives the upper bound
\[
       1+.4\left(\left(1+\frac{2w}{1-w}\right)^2-1\right)<1.001,
       \qquad w=\exp(-\pi\sqrt{317}/(4\cdot1.44)).
\]
This proves \Eq{16.1}. The vertical term of \Eq{15.3} is still
separate in \Eq{15.5}.
\end{proof}

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{The ranges and the plane estimates for a pair}\slabel{pair:parameters}
We spell out how the dependence on the prime will be handled.
The geometric estimates so far were for the actual prime \(p\).
For the comparison fix an integer lower endpoint \(P\) and
a list of prescribed quadratic characters. An entry \(d\)
in the list, positive or negative, means
\(\chi_{|d|}=\operatorname{sgn}(d)\). Use the following ranges,
with \(p\ge P\) in each row.
\begin{center}
\begin{tabular}{crlcc}
\toprule
Row&\(P\)&Character list&\(\eps\)&Pair of kernels in \Eq{offkernel}\\
\midrule
1&317&\(-2,-3,-5,7,11,-13\)&\(+,-\)&first\\
2&331&\(-2\)&\(+,-\)&first\\
3&331&empty&\(-\)&first\\
4&337&\(2,3,-5,7,-11\)&\(+\)&second\\
5&351&\(2,-3\)&\(+\)&first\\
6&359&\(2,3,5,-7\)&\(+\)&first\\
7&364&empty&\(+\)&first\\
\bottomrule
\end{tabular}
\end{center}
These rows overlap. For \(317\le p<364\) the primes are
\(317,331,337,347,349,353,359\). In this order rows
\(1,2,4,2,2,5,6\) apply for the square sign, by Euler's
criterion, and rows \(1,3\) suffice for the nonsquare sign.
Past this interval rows 3 and 7 suffice. The hypotheses
on the characters are imposed at \(p\), even if \(P\)
is composite or has different characters. Each row will
be verified on its whole stated range.

We use the notation
\begin{equation}\eqn{18.1}
 \begin{gathered}
 X=\sqrt P,\quad r=\sqrt{p/P},\quad t=1-1/r,\quad
 T=\kappa\sqrt p,\quad A=pT,\quad B=\sqrt p/\kappa,\\
 q=\kappa^2,\quad s=1+q,\quad
 \delta_0=\frac{6\kappa E_0}{\pi X},\qquad
 \alpha=s-\delta_0/r,\quad \alpha_0=s-\delta_0 .
 \end{gathered}
\end{equation}
Here the three widths \(\kappa=1.145,1.2,1.44\) are assigned
in \Sec{pair:types}. Use \(E_0,S_4,S_3,J_0\) from
\Sec{planes:parity} for the chosen pair of kernels. The
variable \(t\) will be used only for affine bounds, with
the normalized invariant always written \(j/1728\) when
both are in play.

\subsection{Bounds as functions of the area}\slabel{pair:area}
We need a lower bound for an \(S\)-lattice of area at most
\(p v\) or a \(Z\)-lattice of area at most \(v\) in the
degree norm. In the latter case include the factor \(q\)
of \Eq{off:weights}. The parity type \(k=2,3\) specifies
the number of nonzero classes modulo two of odd norm.
Use \(k=0\) for an unrestricted estimate. The proof of
\Sec{planes:lattice} uses only this parity information.
For type 3 the even vectors form the double lattice.
For type 2 they form the kernel of a nonzero linear form
modulo two. Write
\[
  D_0=E_0,\quad D_2=S_4,\quad D_3=S_3,\qquad
  x=\begin{cases}\kappa X/v&S,\\X/(\kappa v)&Z,\end{cases}
  \quad w=\begin{cases}1&S,\\q&Z.\end{cases}
\]
In either case \Eq{10.5} gives the lower bound
\begin{equation}
           w(6D_k x r-12)_+\ \ge\ w(6D_k x(1+t)-12).              \eqn{pair:area}
\end{equation}
For constant bounds at two and three use the notation
\[
 G_k(v)=(6D_k\kappa X/v-12)_+,\qquad
 H_k(v)=(6D_k\kappa X/v-12q)_+ .
\]
The subscripts on these functions indicate parity type,
as distinguished from the prime on a horizontal order
\(G_\ell\). We will also use the line \(R_D\) of \Eq{14.4}
and the second sum there. For a constant lower bound on
a term \(W_\nu(y)\) with \(y\le y_0\), round \(y_0\)
up to a multiple \(z\) of \(1/4096\), use \(W_\nu(z)\)
when \(z\le6+6\nu\), and use zero otherwise. This
convention for positive arguments will be denoted by
\(W_\nu^-(y_0)\). In \(R_D\) use \(A|_{r=1}\) to obtain
\(y_0\), so the resulting sum \(R_D^-\) is finite.

\subsection{Three short vectors}\slabel{pair:triangle}
For \(1/2<x<7\) we use an additional affine estimate.
Take a shortest vector \(e\), which is primitive, and
complete to a basis \(e,f\). Translate \(f\) by a multiple
of \(e\) and change its sign to arrange
\(0\le c=\langle e,f\rangle/|e|^2\le1/2\).
Writing \(V\) for the actual area, put \(u=|e|^2/V\).
The squared lengths of \(e,f,f-e\), divided by \(V\), are
\[
                 u,\qquad u^{-1}+c^2u,\qquad
                              u^{-1}+(1-c)^2u .
\]
Here \(u^2(1-c^2)\le1\) by shortest length. These three
vectors represent the three distinct nonzero classes modulo
two, counted up to sign.

Use the rectangles
\[
       i\le64u\le i+1,\qquad j\le64c\le j+1
\]
with \(0\le i\le\lfloor128/\sqrt3\rfloor,\ 0\le j<32\)
and \(i^2(64^2-(j+1)^2)\le64^4\). There are \(2169\).
Use the upper endpoint for the first length. For either
remaining length use the larger endpoint value in \(u\)
by convexity and the larger value of \(c\) or of \(1-c\),
as applicable. Discard both when \(i=0\). Round the bounds
up to multiples of \(10^{-6}\).

For any such upper bound \(b\) the argument of the kernel
is at most \(2\pi b(1-t)/x\). Round \(4096\cdot2\pi/x\)
up to a multiple of \(10^{-4}\), multiply by \(b\), round
up to an integer and divide by \(4096\), obtaining \(z\).
Use zero beyond \(6+6\nu\) and otherwise use
\begin{equation}
            W_\nu(z)-z W'_\nu(z)t                                  \eqn{pair:tangent}
\end{equation}
by monotonicity and convexity. Round both coefficients down to
multiples of \(10^{-10}\), also for the constant use of
\(W_\nu^-\). For type zero one may use \(\nu=0\) throughout
by \(W_1\ge W_0\). For type two allow each of the three
positions for the sole even class. For type three all
positions are odd. Sum the three bounds and multiply by
\(24w\). At each of \(t=0,1\) take the least result over
rectangles and allowed assignments. Their linear interpolation
is a lower bound because any actual choice gives one affine
function valid throughout.

Write \(\mathcal G_k(v;t)\), \(\mathcal H_k(v;t)\) for a
selected affine lower bound for the two spaces. Choose
between the zero function, \Eq{pair:area} and, where
available, the preceding three-vector bound, taking the
lexicographically largest pair of endpoint values.
For this choice, first round \(6D_k x\) down to a multiple
of \(10^{-28}\) in \Eq{pair:area} and use the rounded
coefficients of \Eq{pair:tangent} above. The common factor
\(w>0\) may be restored after selection.
This selects one whole line. Interpolating the pointwise
maximum at the endpoints would in general be invalid.
The verification uses \texttt{product/integral.py}.

\section{Common Frobenius and a tangent condition at split primes}\slabel{17}

We now evaluate the horizontal bound of \Sec{10.2} when both
invariants are integral at \(\ell\ne p\). For \(16\ell<p^2\)
we can use a common integral trace, including at two and three.
At genuinely additive places we can also use the orientations
of the two inertia actions. There is an additional estimate for
split centres when the two relevant orders are one.

In bounding \(G_\ell\) of \Eq{8.9}
we count factors at a chosen embedding and then average over
conjugates.

\subsection{A plane lattice from equality of traces}\slabel{17.1}
Suppose \(16\ell<p^2\). The common lift of arithmetic Frobenius
in \Sec{10.4} gives degree-\(\ell\) endomorphisms \(\pi_i\).
We may descend the fibres to \(\F_\ell\) with these Frobenius
endomorphisms. Indeed the models and the associated isomorphisms
\(A_i^{(\ell)}\to A_i\) are defined over some finite field.
Composing the cyclic descent data around it gives a finite-order
automorphism. Multiplying the extension degree by its order gives
genuine finite Galois descent data. Since \(\vp\) intertwines the
actions, the traces agree modulo \(p\), and Hasse gives
\(|t_1-t_2|\le4\sqrt\ell<p\). Thus they agree as integers, say \(\tau\).
The two fibres are both ordinary or both supersingular. In the
latter case Frobenius and its dual have zero differential, so
\(\ell\mid \tau\). In the former, Frobenius acts invertibly on the
geometric \'etale \(\ell\)-torsion, so its characteristic equation
forces \(\ell\nmid \tau\).

\smallskip\noindent
\emph{A lattice before imposing the marking.}
By Tate's characteristic polynomial criterion over a finite
field \cite[Theorem 1(c), p.~139]{Tate}, also
\cite[Corollary 2.3(c)]{Lich}, take an \(\F_\ell\)-isogeny
\(f:A_1\to A_2\) of least positive degree \(d\). If \(\ell\mid d\)
then \(f\) or its dual is inseparable since the composite is
\([d]\). Factor out the relative Frobenius on that side and
dualize if necessary. Both models are over \(\F_\ell\), so this
gives a smaller degree. Thus \(\ell\nmid d\).
The kernel \(K\) is cyclic, since otherwise it would contain
a full multiplication kernel and again give a smaller degree.

In \(\OO_0=\Z[\pi_1]\) take the ideal \(I\) annihilating
\(A_1[d]/K\). This quotient is cyclic of order \(d\) and the
integers already surject onto its endomorphism ring. Thus
\([\OO_0:I]=d\). For \(\alpha\in I\) there is a unique
\(h_\alpha\) with \(h_\alpha[d]=f\alpha\), since the right side
kills \(A_1[d]\). This is defined over \(\F_\ell\), of degree
\(|\alpha|^2/d\) in the imaginary quadratic norm, since
\(\tau^2-4\ell<0\). The lattice so obtained is isometric to
\(d^{-1/2}I\) and has area \(\sqrt{\ell-\tau^2/4}\).

\smallskip\noindent
\emph{The index imposed by the marking.}
Neither \(\pi_i\) is scalar on \(p\)-torsion. Otherwise
\(\pi_i-[c]\) for an integer lift would factor through \([p]\),
giving \(p^2\mid \tau^2-4\ell\), impossible since \(0<4\ell-\tau^2<p^2\).
We allow \(p\mid \tau^2-4\ell\). A nonscalar two-by-two matrix
has a cyclic vector, so its centralizer algebra has dimension
two even with a repeated eigenvalue. Thus the space of intertwiners
modulo \(p\) is two-dimensional and contains \(\Fp\vp\).
Imposing \(h_\alpha[p]\in S\) costs at most one linear condition.
We obtain a lattice \(\Lambda\) of index one or \(p\)
in the preceding plane, with
\begin{equation}\eqn{17.1}
                       \area\Lambda\le p\sqrt{\ell-\tau^2/4}.
\end{equation}
The index is odd. By \Eq{10.3} we may multiply the sum
on this lattice by any common lifting depth, in particular
by \(1/e_\ell\) by \Eq{10.4}. For \(e_\ell=1\) we also use
the following refinements.

\boxnote{The zero trace}
Twist the target over \(\F_\ell\) by the nontrivial quadratic
character, still with trace zero. This construction uses
\([-1]\) and works also at two. Transporting the full
intertwining plane before imposing the line condition
back to the original geometric curves gives a lattice of
area \(\sqrt\ell\) satisfying
\[
            \pi_2 f=-f\pi_1,\qquad
            \pi_2(f[p]\vp^{-1})\pi_2^{-1}=-f[p]\vp^{-1}
                    \quad\text{on torsion in the second equality}.
\]
Its restriction therefore lies in \(Z\). This gives a
second sum, with width \(B\) and factor \(q\).

\boxnote{Parity of the degree form}
For an integral form \(a x^2+bxy+cy^2\) on a basis of
the full plane we have
\[
                         b^2-4ac=\tau^2-4\ell
\]
by its area. An odd index preserves the form modulo two up
to change of basis. For \(\ell\) odd, odd trace gives
discriminant \(5\bmod8\), so all three coefficients are odd
and the parity type is three. If the trace is even, \(b\)
is even, and either the type is two or every norm is even.
In the latter case division of the form by two shows that
\((\tau/2)^2-\ell\) is zero or one modulo four. Thus
\(\tau\equiv2\bmod4\) if \(\ell\equiv1\bmod4\), and
\(\tau\equiv0\bmod4\) if \(\ell\equiv3\bmod4\).
The same restrictions hold for the second plane at trace zero.

For later reference put \(d=1\) if \(\ell\equiv1\bmod4\)
and \(d=4\) otherwise. Set \(k=2\) in the first case and
\(k=0\) otherwise. For \(\ell\ge5\), nonzero trace gives
an affine lower bound \(L_\ell^{\rm ord}\) by taking the
lower endpoint values, separately at \(t=0,1\), of
\[
 \mathcal G_3(\sqrt{\ell-1/4};t),\quad
 \mathcal G_2(\sqrt{\ell-1};t),\quad
 \mathcal G_0(\sqrt{\ell-d};t).
\]
We can select the lexicographically larger of this interpolated
line and \(\mathcal G_0(\sqrt{\ell-1/4};t)\). At trace zero use
\[
 L_\ell^0=\mathcal G_k(\sqrt\ell;t)+\mathcal H_k(\sqrt\ell;t).
\]
These choices only use the area and the possible parities.
For \(\ell\ge5\), \(\ell\mid\tau\) forces \(\tau=0\) in
the supersingular case by Hasse's bound.

\subsection{Two orientations at a genuinely additive place}\slabel{17.2}
Let \(\ell\ge5,\ \ell\ne p,\ b=e_\ell=2\) or \(3\).
Identify both special fibres with \(X(0)\) from the same row
of the following table. Here \(u_i\) is the scale on the original
equation \(y^2=x^3+A_i x+B_i\). Write \(O_b\) for the order
generated by the centre automorphisms, of area \(v_b\).
\begin{center}
\begin{tabular}{ccccc}
\toprule
\(b\)&\(X(S)\)&Scale and parameter&\(O_b\)&\(v_b\)\\ \midrule
2&\(y^2=x^3-x+S\)&\(u_i^4=-A_i,\ S_i=B_i/u_i^6\)&\(\Z[\ii]\)&\(1\)\\
3&\(y^2=x^3+S x+1\)&\(u_i^6=B_i,\ S_i=A_i/u_i^4\)&\(\Z[\zeta_3]\)&\(\sqrt3/2\)\\
\bottomrule
\end{tabular}
\end{center}

Choose an inertia element generating the projective image.
Its two actions have the same order and trace, so in \(\mu_{2b}\)
they agree or are conjugate. Call the orientations equal if
\(\vp\) commutes with \(O_b\), and opposite if
\(\vp t=\bar t\vp\) for \(t\in O_b\), as given by the respective
cases. The nonscalar unit still generates a two-dimensional
algebra modulo \(p\). For equal orientations \(\vp\in(O_b/pO_b)^\times\).
The lattice \(L_b\) of \(f\in O_b\) with \(f[p]\in S\) has
index \(p\). For opposite orientations all of \(O_b\) maps into
\(Z\), since \(f[p]\vp^{-1}\) interchanges the two geometric
eigenlines of the unit, or has zero entries along them, and has
trace zero. With depth \(1/b\) in \Eq{10.3}, \Eq{10.5} gives
the following lower bounds on \(G_\ell\).
Put
\[
        g_4=3\kappa X S_4,\qquad g_6=4\kappa X S_3/\sqrt3 .
\]
Both the index-\(p\) lattice and the full order have their
original parity types. We obtain
\begin{equation}\eqn{17.2}
 \begin{array}{c|cc}
 b&\text{equal}&\text{opposite}\\\hline
 2&g_4 r-6&g_4 r-6q\\
 3&g_6 r-4&g_6 r-4q .
 \end{array}
\end{equation}
For \(b=2\) the smaller opposite-orientation bound works
in both cases. For \(b=3\) we have
\[
       \vord(j_i)=3\vord(S_i)=3\vord(A_i)-2\vord(B_i).
\]
We are working with non-CM curves, so the two invariants
are nonzero. Units have sixth roots over unramified extensions.
Inertia on \(u_i\) is determined by \(\vord(B_i)\bmod6\).
The orders of \(j_i\) therefore agree modulo three for equal
orientations and are negatives of each other for opposite
orientations. In terms of \Eq{charges:ordinary}, for opposite
orientations at most one first-order and one second-order
charge occur. For equal orientations, unless both orders
are one, the total is at most the larger of the two first-order
charges by \(2j_2\le v_0\). This comparison remains true
after multiplying each table by a positive coefficient.

Let \(\pi\) be standard Frobenius of \(X(0)\). Our lift acts on
the two curves by \(u_E'\pi,u_F'\pi\) for descent units
\(u_i'\in O_b^\times\).
We exclude opposite orientations in the split case only in the
range \(4\ell<p^2\).

\smallskip\noindent
\emph{Split case \(\ell\equiv1\bmod 2b\).}
Here \(\pi\) commutes with \(O_b\). The centre is ordinary, as is
seen from the nonzero binomial coefficient of \(x^{\ell-1}\) in
\((x^3-x)^{(\ell-1)/2}\) or \((x^3+1)^{(\ell-1)/2}\),
respectively, by the Hasse invariant criterion, equivalently the
calculation of \Eq{1.4}. The centralizer is the given quadratic
field, since it has dimension at most two on an auxiliary Tate
module away from \(\ell\). As the order is maximal, \(\pi\in O_b\).
With opposite orientations
\(u_F'\pi-\bar u_E'\bar\pi\) kills the full \(p\)-torsion and
has degree at most \(4\ell\). If \(4\ell<p^2\) it must vanish.
This contradicts inseparability of \(\pi\) and separability of
its dual \(\bar\pi\) on the ordinary centre.

\smallskip\noindent
\emph{Inert case \(\ell\equiv-1\bmod 2b\).}
We have \(\pi t=\bar t\pi\). On \(p\)-torsion write
\(\vp=\alpha\) in the equal case and \(\vp=\alpha\pi\) in the
opposite case, with \(\alpha\in(O_b/pO_b)^\times\).
The Frobenius intertwining relation gives
\(\bar\alpha/\alpha\in\mu_{2b}\). The ratios \(\bar\omega/\omega\)
for units \(\omega\) run over \(\mu_b\). Multiplying the units
also by \(1-\ii\) or \(1-\zeta_3\) supplies the other coset of ratios.
The subalgebra fixed by conjugation modulo \(p\) is \(\Fp\),
including in the split quadratic algebra. Thus \(S\) contains
the reduction of such an element of degree at most \(b\) for
equal orientations, or its composite with \(\pi\), of degree
at most \(b\ell\), for opposite ones. All its integer multiples
are available and \Eq{planes:line} gives the additional option
\begin{equation}\eqn{17.3}
        \frac{12}{b}\left(J_0\sqrt{\kappa PX/(2D)}-1\right)_+,
                 \qquad D=b\ \text{or}\ b\ell .
\end{equation}
For equal orientations choose either this or the original
\(S\)-lattice estimate. For opposite orientations we can
add the \(Z\) estimate to this \(S\)-line. Even when restrictions
vanish modulo \(p\), the two graph weights occur separately.

\subsection{A tangent lift for both split centres}\slabel{17.3}
\begin{lemma}\label{lem:tangent}
Suppose \(\ell\equiv1\bmod 2b,\ 4\ell<p^2\) at a place of
\Sec{17.2}. If both corresponding numerators have order one,
then, with \(k=2\) for \(b=2\) and \(k=3\) for \(b=3\),
\begin{equation}\eqn{17.4}
        G_\ell\ge g_{2b}r-12/b+\mathcal G_k(\ell v_b;t) .
\end{equation}
\end{lemma}
The first term counts depth \(1/b\) on the whole lattice.
The second comes from a further unit of depth on a sublattice.
The argument applies also to isogenies of degree divisible
by \(\ell\).

\begin{proof}
We have \(\vord(S_E)=\vord(S_F)=1/b\). By \Sec{17.2} the
orientations are equal, and both \(\vp,\pi\) commute with \(O_b\).
Since \(\pi\) is invertible on \(p\)-torsion, the two Frobenius
descent units coincide, by faithfulness on that torsion.
The inertia descent units already coincide. Reduction on the
units \(u_i^\sigma/u_i\in\mu_{2b}\) is injective. As inertia
and the common Frobenius lift generate a dense subgroup of the
local Galois group, these ratios agree at both ends for every
\(\sigma\). Thus \(u_F/u_E\in\Q_\ell\), and the slice formulas imply
\[
                         c=S_F/S_E\in\Z_\ell^\times .
\]

\smallskip\noindent
\emph{The lifting equation.}
At the common centre choose an \'etale Tate module generator
and a generator on the dual side. Apply Serre--Tate theory
\cite[Theorem 2.1(1), (2), (4)]{Katz} to this ordinary abelian
variety over the algebraically closed residue field and to lifts
over Artin local rings, proceeding through the Artin quotients
for complete bases. Use the same Serre--Tate coordinate \(Q(S)\)
on both slices, with \(Q-1\) a formal parameter for deformations
of the closed fibre. For \(f\in O_b\) let \(a_f,b_f\in\Z_\ell\)
be the actions of the dual isogeny and \(f\) itself on the
corresponding \'etale Tate modules, identifying the dual curve
by the principal polarization. They give the conjugate embeddings
since a nonreal fundamental unit has inverse dual and \(\ell\)
splits. The necessary and sufficient condition for a lift of \(f\)
is
\begin{equation}\eqn{17.5}
                          Q(S)^{a_f}=Q(T)^{b_f}.
\end{equation}
The lift, when it exists, is unique.

\smallskip\noindent
\emph{The tangent condition.}
At \(S=0\) the fundamental automorphism lifts in characteristic
zero and the two actions differ by a unit. Thus \(Q(0)=1\).
The coordinate change for this automorphism sends \(S\) to
\(\xi S\) for a primitive \(b\)-th root \(\xi\).
By \Eq{17.5} we have \(Q(\xi S)=Q(S)^\rho\).
Comparison of linear terms gives \(\rho=\xi\), so \(\log Q(S)\)
is supported on degrees \(1\bmod b\) with first term \(c_1 S\),
\(c_1\) a unit. Integrality of \(Q'/Q\) bounds the denominator
order in degree \(n\) by \(\vord(n)\).
For \(n\ge b+1\),
\[
                           n/b-\vord(n)\ge1+1/b .
\]
Indeed when \(j=\vord(n)>0\),
\(n\ge(2b+1)^j\ge1+b+bj\). Thus
\(\log Q(S_i)=c_1 S_i+O(\ell^{1+1/b})\), with the error
notation denoting a lower valuation bound. Since
\(1/b>1/(\ell-1)\), the logarithm preserves distances on the
principal units in this range. The difference in \Eq{17.5}
has valuation at least \(1/b\) for every nonzero \(f\in L_b\)
and at least \(1+1/b\) on the sublattice
\[
                L_b'=\{f\in L_b:a_f-cb_f\in\ell\Z_\ell\},
                       \qquad [L_b:L_b']\le\ell .
\]

\smallskip\noindent
\emph{The full difference and its multiplicity.}
The Serre--Tate equation cuts out the functor of lifts
of this very \(f\) over all Artin quotients. Thus it generates
the ideal \((H_f)\) of Lemma~\ref{lem:equation}, by uniqueness
of the representing quotient and completeness. We may use
the entire valuation of the difference, even if both exponents
are divisible by \(\ell\). Alternatively, if
\(d=\min(\vord a_f,\vord b_f)\), after adjoining the
\(\ell^d\)-th roots of unity the difference factors into
the distinct smooth horizontal factors
\[
          Q(S)^{a_f/\ell^d}-\omega Q(T)^{b_f/\ell^d},
                                      \qquad\omega^{\ell^d}=1 .
\]
At least one exponent is a unit, and these factors are
pairwise nonassociate. There is no additional contribution
here from counting elementary divisor types.

Consequently \Eq{10.3} gives
\[
                  G_\ell\ge b^{-1}\mS(L_b,A)+\mS(L_b',A).
\]
The areas are bounded by \(pv_b,\ell pv_b\), and the second
index is one or \(\ell\), since the congruence defining the
sublattice is additive into \(\F_\ell\). In particular both
lattices have the same norm parity type as \(O_b\). This
justifies using that parity also on the three vectors of the
second lattice. Equations \Eq{17.2} and \Eq{pair:area} with
\Sec{pair:triangle} now give \Eq{17.4}.
\end{proof}

\section{Two and three away from the cusps}\slabel{21}

Let \(\ell=2\) or \(3\) and suppose both invariants are
integral. We need lower bounds independent of \(r\).
Both the horizontal order and some terms from the height
bounds will occur here. To specify their coefficients without
anticipating the choice of weights, let \(X_i\ge0\) be
multipliers of \Eq{2.1} for the two curves, and let
\(\lambda\ge\alpha_0\). In this section a sum such as
\(\sum s_2\) means \(\sum_i X_i s_2^{(i)}\), with the
discount belonging to the interval of the corresponding
curve. Put \(n_2=6,\ n_3=3\), so that
\[
             \nu_\ell(N_i/b_i)=(n_\ell-\vord(j_i))_+ .
\]
We give bounds for
\begin{equation}\eqn{21.1}
          G_\ell+\sum_i\{\lambda\nu_\ell(N_i/b_i)+X_i c_\ell(j_i)\}.
\end{equation}
By \Sec{17.1} the two fibres are both ordinary or both
supersingular and have the same trace \(\tau\) for a common
Frobenius lift. We use \(e=e_\ell\).

\subsection{Successive obstructions over the prime field}\slabel{small:stack}
Suppose \(e=1\). In the descent of \Sec{17.1} take the
models over \(\F_\ell\) with the prescribed Frobenius.
Choose their slices over \(\Z_\ell\), using the nonzero
minor in \Eq{10.2}. Inertia acts by signs and the sign
lifts as \([-1]\). Thus the parameters are unramified.
The chosen arithmetic Frobenius acts by coefficient
Frobenius in these identifications, hence the parameters
are in \(\Z_\ell\). Equivalently, after killing the sign
by the common twist of \Sec{10.4}, the two models descend
with good reduction. The anticommuting plane at trace zero
is treated over the prime field by twisting the target over
the unramified quadratic extension, which preserves the
geometric lifting depth.

In the relevant lattice, with the marking already imposed,
let \(\Lambda_j\) consist of maps lifting modulo
\(\ell^{j+1}\), including zero. By \Eq{obstruction} the
obstruction at each step is additive with values in a
one-dimensional space \emph{over \(\F_\ell\)}. The same
local lifting proof works over this field. Thus
the index \([\Lambda_j:\Lambda_{j+1}]\) is one or \(\ell\). We may count each of \(j=0,\ldots,5\)
with depth one, since a map present in several lattices
lifts to at least the sum of the depths used for it.
Use the abbreviation
\[
 \mathcal B_\ell(v,k)=\sum_{j=0}^{5}G_k(\ell^j v),
 \qquad
 \mathcal B_\ell^\pm(v,k)=\sum_{j=0}^{5}(G_k+H_k)(\ell^j v).
\]
At two use only type zero for these sums. At three the
indices are odd, so the norm parity is preserved.

Ordinary reduction gives units \(j_i\) and \(\ell\nmid\tau\).
The possibilities for \(|\tau|\) are \(1\) at two and
\(1,2\) at three. At three the discriminants \(-11,-8\)
give types \(3,2\), respectively. Thus the ordinary bounds
for \Eq{21.1} are
\begin{equation}\eqn{small:ordinary}
 \begin{cases}
  \mathcal B_2(\sqrt7/2,0)+12\lambda+\sum s_2,&\ell=2,\\
  \min\{\mathcal B_3(\sqrt{11}/2,3),\mathcal B_3(\sqrt2,2)\}
                +6\lambda+\sum s_3,&\ell=3 .
 \end{cases}
\end{equation}
If the trace is zero, we have the two planes and the
horizontal lower bound \(\mathcal B_\ell^\pm(\sqrt\ell,0)\).
We add the discounts for trivial projective inertia below.

\subsection{A supersingular lifting bound using both curves}\slabel{small:ss}
The following applies for any residue characteristic
\(\ell\ne p\). Work over a complete valuation ring as in
\Sec{10.2}, with algebraically closed residue field and discrete
value group. Suppose both curves modulo \(I_\delta\), for
\(0<\delta\le1\), are pulled back from supersingular curves
over the residue field. This holds when both parameters
have valuation at least \(\delta\). The ring modulo \(I_\delta\)
has characteristic \(\ell\) and a coefficient field from the
unramified base.

\begin{lemma}\label{lem:ssstep}
If a homomorphism \(f\) lifts modulo \(I_v\), \(v\ge\delta\),
then \([\ell]f\) lifts modulo \(I_w\) for
\[
                     w=\min(1+v,\ell v+2\delta).
\]
Here the depths are in the value group.
\end{lemma}
\begin{proof}
On an affine cover of the source with affine intersections
take arbitrary local lifts \(f_i\) as maps modulo \(I_w\).
Write \(x_{ij}\in I_v\) for the formal parameter of
\(f_i-f_j\) in the target. In the power series
\([\ell](X)=\sum b_n X^n\), all coefficients of degrees
prime to \(\ell\) are divisible by \(\ell\), by the invariant
differential identity in \Sec{10.6}. Moreover \(b_\ell\in
I_\delta\) because on the supersingular target multiplication
by \(\ell\) has purely inseparable degree \(\ell^2\), and the
target is constant to this depth. As \(2\ell v\ge\ell v+2\delta\),
\[
                  [\ell](x_{ij})=b_\ell x_{ij}^{\ell}
                                          \pmod {I_w}.
\]
Take \(\nu_\ell(c)=v\). By flatness,
\(z_{ij}=x_{ij}/c\bmod I_\delta\) is well defined, since
\(w\ge v+\delta\). It is an additive one-cocycle of the
structure sheaf, by the formal group law and \(2v\ge v+\delta\).

The absolute Frobenius kills its class. Indeed relative
Frobenius on the supersingular source induces Verschiebung
on the dual elliptic curve. Its differential is zero, which
is the assertion about pullback on \(H^1(\OO)\). Over the
constant family modulo \(I_\delta\), base change and the
\(\ell\)-power map on scalars give the same vanishing for
absolute Frobenius. Write
\(z_{ij}^{\ell}=z_i-z_j\). Lift the \(z_i\) arbitrarily
and subtract from \([\ell]f_i\) the formal group sections
with parameters \(b_\ell c^\ell z_i\). Their valuations
are at least \(\ell v+\delta\). Changing a lift or retaining
terms of degree two or higher in the correction makes no
difference modulo \(I_w\). Also raising \(x_{ij}/c\) to the
\(\ell\)-th power needs only its reduction modulo \(I_\delta\).
Thus the corrected maps agree. After gluing, translate to
preserve the origin and apply the group law argument of
\Sec{10.2}. The result still agrees with the prescribed
multiple modulo \(I_v\).
\end{proof}

For \(\delta=1/e_0,\ e_0\ge2\) define
\begin{equation}\eqn{small:depth}
 b_0=1,\qquad b_1=2,\qquad
 b_{n+2}=\min(b_n+e_0,\ell b_n+2).
\end{equation}
Every nonzero special isogeny of degree of valuation \(n\)
has depth at least \(b_n/e_0\). Indeed for \(n\ge2\)
it factors through \([\ell]\), since the \(\ell\)-primary
kernel is supported at the origin, where the subscheme
of a given length on the smooth curve is unique. For
\(n=0\) use the constant family, and for \(n=1\) use the
two directions of \Sec{10.3}, which give
\(H_f\in(\ell,S^2,ST,T^2)\). Then apply Lemma~\ref{lem:ssstep}
inductively. This is a bound on the valuation of a single
\(H_f\). We do not add to it the earlier elementary divisor
estimate. The sequence is nondecreasing by induction and
\(b_n\ge n+1\).

For a line in \(S\) generated in degree \(D\), with
\(j=\nu_\ell D=0\) or \(1\), put
\begin{equation}\eqn{small:ray}
       \mathcal R_{\ell,e_0}(D)=
       \frac1{e_0}\sum_{i=0}^{9}
                (b_{2i+j}-b_{2i+j-2})\,R_{D\ell^{2i}}^- ,
             \qquad b_{-2}=b_{-1}=0 .
\end{equation}
Grouping multiples divisible by \(\ell^i\) proves this
lower bound. For example, at \(\ell=2,e_0=12\) the first
ten \(b_n\) are \(1,2,4,6,10,14,22,26,34,38\).
The line already accounts for the scalar graph on those
multiples.

\subsection{Two quadratic lattices}\slabel{small:quadratic}
Suppose the fibres are supersingular, and either
\(e=\ell\) or \(e=1,\ \tau\ne0\). For \(e=\ell\), align
the actions of an inertia element of order four at two,
or one of order three at three. At two conjugation in
\(Q_8\) changes signs and an order-three automorphism
cycles the axes. At three the order-four unit inverts
the order-three translations. For \(e=1,\tau\ne0\)
we have \(\tau=\pm\ell\), and
\(\pi_i-\operatorname{sgn}(\tau)\) has degree one and
trace zero at two or \(\pm1\) at three. The same alignment
is possible, multiplying both by \(-1\) if necessary.
Thus \(\vp\) commutes with a common quadratic order \(O\),
the Gaussian integers at two or the Eisenstein integers at
three. We have the index-\(p\) lattice in \(O\) for \(S\)
and the whole \(uO\) in \(Z\), where \(u\) is an automorphism
inverting the chosen unit. The latter assertion follows by
taking the trace on the geometric eigenlines of the unit.

Use the slices
\[
    y^2+Sxy+y=x^3 \quad(\ell=2),\qquad
    y^2=x^3+Sx^2-x \quad(\ell=3),
\]
writing \(T'\) for the other parameter. At two
\(c_4=S^4-24S\), and at three
\(c_4=16S^2+48,\ c_6=-64S^3-288S\).
If \(e=1\) both parameters have valuation at least one.
Thus \(\nu_2j_i\ge12\) or, at three,
\(\nu_3(j_i/1728)=0,\ \nu_3(1-j_i/1728)\ge3\).
These assertions also hold in the zero-trace case by the
same depth. At two both lattices lift to depth one when
\(\tau\ne0\), and their doubles to depth two by \Sec{10.6}.
At three their full first layer suffices. For later use set
\[
 \begin{aligned}
  V_2&=G_2(1)+H_2(1)+G_0(4)+H_0(4),\\
  v&=\sqrt3/2,\quad
  g=G_3(v),\quad h=H_3(v),\quad j'=G_3(3v),\quad k'=H_3(3v).
 \end{aligned}
\]
In particular at \(e=1\) the supersingular bounds are
\begin{equation}\eqn{small:trivial}
 \begin{cases}
 \min(\mathcal B_2^\pm(\sqrt2,0),V_2)+\sum d_2,&\ell=2,\\
 \min(\mathcal B_3^\pm(\sqrt3,0),g+h)+\sum d_3,&\ell=3.
 \end{cases}
\end{equation}

\subsection{Cyclic wild inertia}\slabel{small:wild}
Now let \(e=\ell\). The parameters belong to the same
extension of ramification index \(\ell\) over the completed
maximal unramified field, since the projective inertia
kernels agree. Let \(\varpi\) be a uniformizer there. In
this subsection an order means order in \(\varpi\).
Choose \(\sigma\) as in the alignment above. It acts
trivially on each graded piece of the valuation ring,
since the multiplicative group of the residue field has
no element of order \(\ell\). We use the action on the
slice of the same closed automorphism on both sides,
choosing the direction so that \(\sigma S=h(S)\) and
\(\sigma T'=h(T')\). Replacing the automorphism by its
inverse in both identities has no effect on the argument.
The change of variables is integral over the unramified base
in the formal parameter by the same unit minor as in
\Sec{10.1}.

\boxnote{Agreement of first terms}
At two the change gives
\(h(S)=(S+2s_0(S))/U(S)\), with \(U(0)\equiv1\bmod2\)
and \(s_0(0)\not\equiv0\bmod2\) by the order-four elements
of \Sec{10.5}. Hence \(h(0)\) has order two and
\(h'(0)\equiv1\bmod2\). If \(S\) had order at least two,
\(\sigma S-S\) would have order at least three whereas
\(h(S)-S\) would have order two. Both parameters have
order one.

In either residue characteristic, if both parameters have
order one, then
\[
                         \overline{T'/S}\in\F_\ell^\times .
\]
Indeed take the same lift of arithmetic Frobenius, acting
on the two closed curves by coefficient Frobenius followed
by automorphisms \(v_1,v_2\). The images of \(\sigma\)
have been aligned. Its conjugate by the Frobenius lift
therefore acts by the same generating power of that element
on both sides, by faithfulness and the identification of
the two inertia actions. Thus \(v_2v_1^{-1}\) centralizes
this power. By \Sec{10.5} the centralizer is the cyclic
group of order four at two, or the translations together
with the signs at three. All its elements act trivially on
the tangent to the slice. In fact, in the change of variables
of \Sec{10.1} the linear multiplier modulo \(\ell\) is
\(U(0)^{-1}\) at two and \(U(0)^{-2}\) at three, from
\(a'_1=(S+2s_0)/U\) or \(a'_2=(S+3r_0)/U^2\) respectively.
The constant term of the action has order at least \(\ell\).
It follows that applying this Frobenius lift to the ratio
preserves its residue, as claimed.

\boxnote{At two}
The ratio is one in the residue field. Modulo \(\varpi^2\)
the two deformations are identical, and the order-four
generator and the element \(u\) inverting it both preserve
this parameter, since both lie in \(Q_8\). By taking sums
and composites all of \(O,uO\) lift to depth one. Their
doubles lift to depth two, as above. Also \(\nu_2j_i=6\)
by \(c_4=S^4-24S\) at order one. Thus we can take
\begin{equation}\eqn{small:wild2}
                               V_2+\sum a_2 .
\end{equation}

\boxnote{At three}
Call an end shallow here if its parameter has order one.
At such an end \(\nu_3j_i=2\), contributing \(\lambda\).
Otherwise \(\nu_3j_i=3\) and
\(\nu_3(1-j_i/1728)\ge1\), from the formulas for \(c_4,c_6\).
We can use \(r_3\) also at higher order because \(d_3\ge r_3\).

Let \(\omega\) be the translation of order three, and \(u\)
the order-four unit conjugating it to its inverse. Standard
Frobenius \(\Pi\) of \(y^2=x^3-x\) has trace zero by counting
points and commutes with \(\omega\). The quadratic field of
\(\omega\) is its own centralizer in the quaternion algebra,
so \(\Pi^2=-3\) gives \(\Pi=\pm(1+2\omega)\).
In particular \(\Pi\) generates the ramified ideal
\(\mathfrak l\) of \(O\). In characteristic three the
equation \(H_\Pi\) is divisible by
\begin{equation}\eqn{small:pi}
                          (T'-S^3)(S-T'^3).
\end{equation}
Indeed one family is relative Frobenius and the other is
the negative of its dual with source and target reversed,
both with closed map \(\Pi\). Hence the equation vanishes
on both distinct prime divisors. The same proof applies
in the formal rings by taking their Artin quotients.

If both ends are shallow, the ratio is \(1\) or \(-1\).
The translation has tangent multiplier one and \(u\)
has multiplier \(-1\). Thus modulo \(\varpi^2\) either all
of \(O\) or all of \(uO\) lift. In the other lattice the
multiples of \(\mathfrak l\) also lift, by \Eq{small:pi}
and composing with the units, changing the sign of the
target parameter when necessary. The intersection of the
scalar lattice with \(\mathfrak l\) has index three in
that lattice, since \(p\ne3\), and there is the same index
on the other side. The parity type remains three.

When just one end is shallow, \Eq{small:pi} vanishes modulo
\(\varpi^3\) because the two factors have orders at least
one and two in some order. At the deeper end, modulo
\(\varpi^3\) the parameter has square zero, and the ring
has characteristic three. The translation fixes that
parameter and \(u\) negates it. If this end is the target,
use \Eq{small:pi} with either sign of its parameter and
then compose there. This lifts \(\mathfrak l\) and
\(u\mathfrak l\) to order three. If it is the source,
use duality, since \(\bar{\mathfrak l}=\mathfrak l\)
and \(u\) normalizes \(O\). When neither end is shallow
both curves are constant modulo \(\varpi^2\).
The three bounds for \Eq{21.1}, in order of decreasing
number of shallow ends, are therefore
\begin{equation}\eqn{small:wild3}
 \begin{aligned}
 &\tfrac13\min(2g+h+k',\,2h+g+j')+2\alpha_0,\\
 &\tfrac13(g+h+2j'+2k')+\lambda+\min_i X_i r_3^{(i)},\\
 &\tfrac23(g+h)+\sum r_3 .
 \end{aligned}
\end{equation}
We have weakened \(2\lambda\) to \(2\alpha_0\) in the first
line. In each bound a further layer on a sublattice adds
only its extra depth beyond the preceding layer.

\subsection{Cyclic tame inertia and noncyclic inertia}\slabel{small:remaining}
First let \(e=b=5-\ell\). Identify the two lifted groups with the diagonal units
\(\mu_{2b}\), since the order-three subgroups at two and order-four
subgroups at three are respectively conjugate. Here \(\mu_{2b}\)
denotes the abstract cyclic group of geometric automorphisms.
In particular at two the diagonal subgroup of order three
together with the central minus sign generates a group of order
six. The field \(\ov{\F}_2\) contains exactly three
distinct sixth roots of unity.

Let \(O_b\) be the corresponding quadratic order and \(\Pi\)
standard Frobenius. We have \(\Pi u=\bar u\Pi\).
At two it inverts the cube roots and fixes the rational central
sign. The chosen Frobenius lift acts by the \(\ell\)-th power
on the tame cyclic quotient of inertia. It therefore inverts
these lifted units as well, preserving the central sign and
orders of elements. The two actual Frobenius endomorphisms have
the form \(u_E'\Pi,u_F'\Pi\). Indeed the automorphism comparing
each with \(\Pi\) centralizes the unit group, whose centralizer
in the list of \Sec{10.5} is exactly \(\mu_{2b}\).

For equal or opposite orientations write \(\vp=\alpha\) or
\(\alpha\Pi\), respectively, on \(p\)-torsion. The conjugate
unit ratios of \Sec{17.2} give an isogeny in \(S\) of some
degree \(D=1,b,\ell,b\ell\). Apply \Eq{small:ray} with \(e_0=b\). In the tame
case we have the bound
\begin{equation}\eqn{small:tame}
               \min_{D\in\{1,b,\ell,b\ell\}}\mathcal R_{\ell,b}(D).
\end{equation}
The minimum is taken over the actual possible degrees,
without any monotonicity assumption beyond the two intervals
in \Sec{planes:transforms}.

\smallskip\noindent
\emph{Supersingular with noncyclic projective inertia.}
Put \(e_0=12,6\) at two and three respectively. We claim that
some geometric endomorphism of degree one or \(\ell\) has its
matrix in \(S\).

At two the lifted group is \(Q_8\) or the full group.
An automorphism of \(Q_8\) is determined by the images of two
generators \(i,j\), giving \(6\cdot4\) choices. Conjugation by
the full group gives twelve, since only the signs centralize
\(Q_8\). Conjugation by the degree-two endomorphism \(1+i\)
fixes \(i\), sends \(j\) to \(k=ij\) and \(k\) to \(-j\).
This transposes axes, supplying the other twelve.

The endomorphism \(1+i\) also normalizes the full group in the
rational endomorphism algebra. Its conjugation carries the image
of the full group in \(\Aut(Q_8)\) into itself since that image
has index two. Thus \((1+i)u(1+i)^{-1}\) induces the same
conjugation on \(Q_8\) as some group element. Their ratio commutes
with \(i,j\), hence is a rational scalar, because \(1,i,j,k\)
span a quaternion algebra and the geometric endomorphism algebra
has dimension at most four. Degree one forces this ratio to
be a sign. Finally the restriction of an automorphism of the
full group to its characteristic subgroup \(Q_8\) determines it.
An automorphism fixing \(Q_8\) pointwise could give only a
character \(C_3\to\{\pm1\}\) in the centralizer.

At three the lifted group is the full group. Let \(g\) be a
translation of order three and \(u\) the element of order four
without translation. An automorphism takes \(g\) to \(g^{\pm1}\)
and \(u\) to \(\pm g^i u\). Conjugation by \(u,g\) realizes
inversion and all \(i\). The degree-three Frobenius fixes
\(g\) and takes \(u\) to \(-u\), as required.

The centralizer on \(p\)-torsion of each of these groups is
scalar, since the two geometric eigenlines of one generator
are interchanged by another. The endomorphism just constructed
to give the inertia identification is therefore a nonzero
scalar multiple of \(\vp\) on \(p\)-torsion. Denote it by \(f_*\), of degree \(D=1\) or \(\ell\).
Using geometric automorphisms before or after it merely
changes coordinates on these lattices. In addition to its
\(S\)-line we have the maps \(f\) with
\(\Tr(f f_*^{-1})=0\) in \(Z\), since \(p\nmid D\).
We use the following sublattices, retaining both signs of
every vector.
\begin{equation}\eqn{small:orthogonal}
\begin{array}{cc|l|l}
 \ell&D&N(i,j,k)=\deg f&\text{restrictions}\\\hline
 2&1&i^2+j^2+k^2&\\
 2&2&(2i^2+j^2+k^2)/4&i\equiv j\equiv k\bmod2\\
 3&1&3i^2+j^2-jk+k^2&\\
 3&3&i^2+j^2-jk+k^2&
\end{array}
\end{equation}
For two use quaternion generators \(I,J,K=IJ\) from
\(Q_8\). The endomorphism ring also contains
\((1+I+J+K)/2\). Indeed, with suitable signs and orientation
of the generators, its conjugation is that of the automorphism
cycling the three axes. Their ratio is a scalar of norm one. Thus we have the Hurwitz order. Taking \(f_*=1\)
or \(1+I\) gives respectively the pure integral quaternions
or \((i(1-I)+jJ+kK)/2\). For three take
\(O+Ou\) with \(u^2=-1\), \(u\omega=\bar\omega u\).
The norm is the sum of the two Eisenstein norms. The
orthogonal complement of \(1\) or \(\Pi\) in the first
summand is generated by \(\Pi\) or \(1\), as asserted.

In \Eq{small:orthogonal} take \(|i|,|j|,|k|\le19\)
at two or \(\le12\) at three and \(1\le N\le90\).
Define the combined estimate for this same \(D\) by
\begin{equation}\eqn{small:two-spaces}
 \mathcal N_{\ell,e_0}(D)=\mathcal R_{\ell,e_0}(D)
       +\frac{12q}{e_0}\sum_{i,j,k} b_{\nu_\ell N}\,
                      W^-_{N\bmod2}(2\pi\kappa N/X).
\end{equation}
The factor \(12\) accounts for both signs in the sum.
Use \Eq{small:depth} with the indicated \(e_0\) in each term.
At three \(e_0=6\) suffices. At two we may always take
\(e_0=12\). If some \(\nu_2j_i=1\) we also have at least
\(5\alpha_0\) from the denominator difference. If both
orders are at least two, both parameters have valuation
at least \(1/6\), since below this value \(c_4=S^4-24S\)
would give \(\nu_2j_i=12\nu_2S<2\). The noncyclic bounds
are therefore
\begin{equation}\eqn{small:nc}
 \begin{cases}
 \displaystyle\min_{D=1,2}\min\{\mathcal N_{2,12}(D)+5\alpha_0,
                                  \mathcal N_{2,6}(D)\},&\ell=2,\\[2pt]
 \displaystyle\min_{D=1,3}\mathcal N_{3,6}(D),&\ell=3 .
 \end{cases}
\end{equation}
The recurrence is recomputed at each depth. Doubling its
initial value need not double subsequent gains.

In conclusion, take the least of \Eq{small:ordinary},
\Eq{small:trivial}, the applicable \Eq{small:wild2} or
\Eq{small:wild3}, \Eq{small:tame}, and \Eq{small:nc}.
They exhaust the groups of \Sec{10.5}. We have used no
auxiliary determinant at these integral places.

\section{Two real lattices selected by complex conjugation}\slabel{18}

We need a sharper bound at infinity than the uniform estimate
of \Sec{8.1}. We return to the Green function before its
nonpositive part was dropped. At a real pair with the given
marking, complex conjugation selects two plane lattices in that
part, one for each of \(S,Z\). We use them only at points with
the required conjugation action.

Use \Eq{18.1} and set
\[
 K^\circ=6(\log B+q\log A)+(6H_*-11.5)s=K_W-13s .
\]
Write \(z_i\) for reduced periods of the real curves and
\(v_i=\Im z_i\), with \(i=1,2\) corresponding to \(E,F\).
Keep \(H_i,d_i,N_i,b_i\) of \Sec{1.1}.

\subsection{Symmetrizing the archimedean constant}\slabel{18.1}
Write \(\cF(z)=-\log\Del(z)\) for a variable period \(z\).
The constant \(C_z=C_{\Z^2}\) of \Secs{8.3}{8.4} satisfies
\begin{equation}\eqn{18.2}
                             6C_z-\cF(z)\le-11.5 .
\end{equation}
We give the proof to fix the additive normalization.
Use the positive Laplacian \(\cL\) of \Sec{8} and
\(\theta_z(t)=\sum_{m,n}\exp(-\pi t Q_z(m,n))\).
As \(\cL Q_z=-2Q_z\) and the hyperbolic gradient square is
\(Q_z^2\), we have
\[
            \cL\theta_z(t)=-((t\partial_t)^2+t\partial_t)\theta_z(t).
\]
Apply this identity to
\(\int_\epsilon^\infty(\theta_z(t)-1)\,dt/t\).
It gives \(\epsilon\theta_z'(\epsilon)+\theta_z(\epsilon)-1\to-1\)
by \(\theta_z(t)=t^{-1}\theta_z(1/t)\).
On compacta in \(z\) the dual tail and its first two derivatives
are uniformly exponentially small. Hence \(\cL C_z=-1\).
Since \(\cL\cF=-6\), the left side of \Eq{18.2} is harmonic
and invariant at level one.

Both terms grow at most as \(O(v)\) at the only cusp, \(v=\Im z\).
For \(C_z\) use
\[
              C_z=-1+\int_1^\infty(\theta_z(t)-1)(1+1/t)\,dt .
\]
The nonzero terms with \(m=0\) give at most
\(2\sum_{n\ne0}v/(\pi n^2)\). For \(m\ne0\) the shifted Gaussian
sum in \(n\) is at most \(1+\sqrt{v/t}\). Integrate against
\(\e^{-\pi t m^2v}\) and sum. The horizontal Fourier expansion
of a harmonic function of this growth has only exponentially
decaying modes apart from its affine constant mode.
The divergence theorem on a truncated fundamental domain cancels
the paired edges, so the affine slope is zero. The cusp is
removable and the harmonic function is constant. At \(z=\ii\),
\[
 \theta_{\ii}(1)-1\le
       (1+2\cdot.0433/(1-.0433^3))^2-1<.181 ,
 \quad
 \theta_{\ii}(t)-1\le(\theta_{\ii}(1)-1)\e^{-\pi(t-1)}
                       \quad(t\ge1).
\]
Together with \(\log|\Delta(\ii)|\le-2\pi\) this proves \Eq{18.2}.

In the subharmonic mean argument of \Sec{8.7} we can retain
\(T_W\) itself. First keep in \(-T_W\) only a finite number
of nonnegative terms on bounded integration intervals, which
are continuous. After taking the limit and shrinking the disc
use monotone convergence. With the scaling in \Eq{8.8} and
\Eq{8.6}, \Eq{18.2} gives for any fixed marking
\begin{equation}\eqn{18.3}
 \limsup_n N_n^{-1}\log|\wt R_n(z_1,z_2)|
       \le K^\circ+s\{\cF(z_1)+\cF(z_2)\}+T_W(z_1,z_2).
\end{equation}
On fixed compact sets the bound after dropping \(T_W\le0\)
is uniform by the proof of \Sec{8.7}. We use this on the
boundaries of complex discs. The extra real lattices below
will be used only at the actual Galois markings.

\subsection{The areas and the intertwining condition}\slabel{18.2}
The form \(R_M\) of \Sec{6.2} is the squared Frobenius norm of
\(g_{z_2}^{-1}Mg_{z_1}\), and \(D_M=R_M-2\det M\).
In the lattice bases \((1,-z_i)\), complex conjugation on the
real curves induces antiholomorphic group automorphisms of
the complex tori. They lift to \(u\mapsto c_i\bar u\) with
\(|c_i|=1\) since their squares are the identity.
Write \(C_i\) for their integral matrices.
The map \(g_{z_i}^{-1}\) sends \((m,n)\) to the real part and
negative imaginary part of \((m-z_in)/\sqrt{v_i}\).
Thus \(g_{z_i}^{-1}C_i g_{z_i}\) is a Euclidean reflection.
This also covers periods on the circular arc of the fundamental
domain, real twists and special \(j\)'s.

Put
\[
                  L_\pm=\{M\in M_2(\Z):C_2MC_1=\pm M\}.
\]
The two real planes are orthogonal for both \(R\) and \(\mB\),
since the involution preserves both forms. Rotate the two
reflections separately to \(\diag(1,-1)\).
The planes become the diagonal and antidiagonal planes.
In their respective orthonormal coordinates \(u',v'\) one has
\(R_M=(u')^2+(v')^2,\ D_M=(u'\mp v')^2\).
For \(b\ge1\) replacing \(R_M\) by \(R_M+(b-1)D_M\) therefore
multiplies area on each plane by \(\sqrt{2b-1}\).

\smallskip\noindent
\emph{The integral lattices.}
Each \(L_\pm\) has area at most two in \(R\).
On either side complete a primitive invariant vector to an
integral basis. The reflection becomes \(\twoby1u0{-1}\).
By shearing take \(u=0\) or \(1\). In the latter case the
second vector and its image form a basis in which the reflection
is a swap. First give the two resulting integral bases the
orthonormal metric. If both reflections are diagonal, each
plane has a coordinate basis of area one. If at least one is
a swap, the involution on four entries consists of two signed
transpositions. The two lattices each have two orthogonal
generators of length \(\sqrt2\), giving area two.
In the original metric the eigenlines remain orthogonal and on
each side the stretches along the axes are reciprocal since
the determinant of the metric is unchanged. Both plane areas
are preserved, by multiplying the two stretches on each plane.

\smallskip\noindent
\emph{The congruence condition.}
At our complex points, \(C_2\psi C_1=\psi\) modulo \(p\).
The same is true at each algebraic conjugate by rationality of
the curves and Galois equivariance, transporting all three
matrices when returning to the reference bases. As \(p\) is odd,
\(L_\pm\) map onto the two modular eigenplanes. Lift an arbitrary
matrix, apply \(1\pm C_2(\cdot)C_1\) and multiply by a lift of
the inverse of two modulo \(p\). Hence
\[
         L_S=\{M\in L_+:M\bmod p\in S\},\qquad L_Z=L_-
\]
have areas at most \(2p,2\) respectively. The second lattice
maps entirely into \(Z\) by orthogonality, and in the first
we impose only one linear condition.

\subsection{Integrating over the two lattices}\slabel{18.3}
After coefficient extraction in \Sec{8.2} we have
\[
 -T_W=6\!\!\sum_{(U,D,w)=(S,A,1),(Z,B,q)}\!\! w
 \sum_{\substack{M\ne0\\M\bmod p\in U}}
  \int_1^\infty W_{\det M\bmod2}
   \left(\frac\pi D(R_M+(b-1)D_M)\right)\frac{\dd b}b .
\]
On \(L_S,L_Z\) use \(W_{\det M\bmod2}\ge W_0\).
For each integration parameter \(b\) apply \Sec{planes:lattice}
with scale \(2D\). Here we count both signs and remove the
origin. This leaves a sum at least
\((u/\sqrt{2b-1}-1)_+\) with
\(u=E_0 A/(2p)\) or \(E_0 B/2\).
Substitute \(h=\sqrt{2b-1}\) to integrate
\(2(u-h)/(1+h^2)\) from one to \(u\) when \(u\ge1\).
Thus
\begin{equation}\eqn{18.4}
 \begin{aligned}
 \mathcal J(u)&=
 \begin{cases}
 2u(\arctan u-\pi/4)-\log((1+u^2)/2)&u\ge1,\\
 0&0\le u<1 ,
 \end{cases}\\
 -T_W&\ge\cT(r):=6\{\mathcal J(u_1 r)+q\mathcal J(u_2 r)\},\\
 u_1&=\kappa X E_0/2,\qquad u_2=X E_0/(2\kappa).
 \end{aligned}
\end{equation}
The two lattices occur in separate sums. Here \(u_1,u_2>1\)
and \(\mathcal J'(u)=2(\arctan u-\pi/4)\) increases on
\(u\ge1\). By convexity and \(r-1\ge t\) we have
\begin{equation}\eqn{18.5}
                     \cT(r)\ge\cT(1)+\cT'(1)t .
\end{equation}
We will use this improvement at the marked real points only.

\section{Real depths and the combined product formula}\slabel{19}

The contribution \(\cT(r)\) was obtained at the actual pair of
real curves. If an end has large real depth we use the maximum
principle at the fixed height \(20\), where the point on the
circle need no longer have the same real structure. In that
case the orders already computed at the cusps will be used to
control the extension. We keep a single notation for the resulting
upper bound and then add the determinant inequalities.

\subsection{Bounded and deep ends}\slabel{19.1}
Put \(f_i=s\cF(z_i)-\alpha d_i\).
Call an end bounded if \(d_i\le200\) and deep otherwise.
Define the following upper costs by interval, using \(y\)
from \Eq{theta-cost}.
\begin{equation}\eqn{19.1}
 \wh f(d)=\begin{cases}
       10s&\mathrm s,\\
       s(7.48-6\log y(d))+\delta_0 d &\mathrm b,\mathrm u,\\
       s(7.46-6\log20)+40\pi\delta_0&\mathrm d.
       \end{cases}
\end{equation}
Write \(\wh f_i=\wh f(d_i)\). At bounded ends
\(f_i\le\wh f_i\). Indeed
\[
 f_i=s(-\log|\Delta|-d_i-6\log v_i)+(\delta_0/r)d_i .
\]
Use \Sec{13.4} for both middle intervals with \(v_i\ge y(d_i)\).
On the first interval use \(v_i\ge\sqrt3/2\) and
\(8-6\log(\sqrt3/2)+(7/2)\delta_0/s<10\), valid for both
kernels and all the stated widths. At a deep end the last
bound represents a cost on a circle, and we make no assertion
that it bounds the same expression at the point.

\subsection{Simultaneous extension toward two cusps}\slabel{19.2}
Let \(I=\{i:d_i>200\}\). Take a constant
\(\gamma_*\ge0\), zero unless both ends are deep, with
the upper bound in \Eq{19.3}. Put
\(\gamma_r=\gamma_*/r^2\).
When \(I=\{1,2\}\) set \(m_\infty=2\pi\min_i(v_i-20)\), and
otherwise \(m_\infty=0\). We claim
\begin{equation}\eqn{19.2}
 \begin{aligned}
 \limsup_n N_n^{-1}\log|\wt R_n(z_1,z_2)|
 &\le K^\circ+\sum_i(\alpha d_i+\wh f_i)\\
 &\hspace{1em}-[I=\varnothing]\cT(r)-\gamma_r m_\infty .
 \end{aligned}
\end{equation}
With no deep end this is \Eq{18.3}--\Eq{18.4}.
For any deep end \(v_i>20\). Take \(Q_i=\exp(2\pi\ii z_i/p)\)
and use the circle \(|Q_i|=\exp(-40\pi/p)\).
On these circles use the uniform compact bound of \Eq{18.3}
with the entire \(T_W\) dropped. With the other ends fixed,
\(\prod_{i\in I}Q_i^{pD_n}\wt R_n\) is holomorphic on the
polydisc since the powers clear all poles.
For each deep end use \(-\log|\Delta|\le40\pi+.001\) at the
boundary and the maximum principle. Restoring the powers and
taking the upper limit gives for that end the cost
\[
 s(40\pi+.001-6\log20)+2\pi\alpha(v_i-20)
              \le\alpha d_i+s(7.46-6\log20)+40\pi\delta_0 .
\]
Here \(d_i\ge2\pi v_i-7.459\) and
\(.001s+7.459\alpha\le7.46s\).

\smallskip\noindent
\emph{Vanishing at a pair of cusps.}
If both ends are deep, by \Eq{7.7} the function after clearing
the poles has total order at the origin at least
\[
               c_n=d_p\sum_{i,j>0,\ b\bmod p}
                                 \min(i,j)\,w_n(i,b,j)
\]
with the finite integer weights of \Sec{7.5}.
Write \(u_*=\max_i |Q_i|/\exp(-40\pi/p)<1\).
On \(|\zeta|\le1\) substitute
\((\zeta Q_1/u_*,\zeta Q_2/u_*)\) and divide by \(\zeta^{c_n}\).
The maximum principle applies, with the bidisc controlled by
the distinguished boundary by two one-variable applications.
Restoring \(\zeta=u_*\) saves \(m_\infty c_n/(pN_n)\) in the
normalized logarithm. This argument is at each finite \(n\).

\smallskip\noindent
\emph{A lower bound independent of the cusp bases.}
For \(\gamma_*>0\) we need
\(\liminf c_n/(pN_n)\ge\gamma_r\). If \(\psi_{21}\ne0\)
in these cusp bases, \(Z\) has precisely one admissible
\(b\bmod p\) at each \((i,j)\), by
\(i\psi_{22}+j\psi_{11}-b\psi_{21}=0\).
Keep the terms \(ij\le24\). If \(\psi_{21}=0\), the two
sums for the order contain \(\Gamma_\delta(1,1)\), with
\(\delta\) the diagonal ratio in the chosen bases. There
is no condition \(\delta=1\) in \Eq{positivezero}.
By \Eq{pos:Z} the lower bound \(Z(1,1;0)\) works for
all \(r\ge1\). Hence it suffices that
\begin{equation}\eqn{19.3}
 \gamma_*\le\min\left\{
 \frac{24q}{P}\sum_{ij\le24}\min(i,j)W_{ij\bmod2}^-(2\pi\kappa ij/X),
                    \ Z(1,1;0)\right\}.
\end{equation}
Both are lower bounds for the order after taking out the
factor \(1/r^2\). This uses the relative approximations to
positive weights and first taking a finite subsum in the
upper triangular case. It proves \Eq{19.2}.

\subsection{Combining the product formulas}\slabel{19.3}
Use any finite family of fixed markings \(z=(K,D;a,b)\)
as in \Sec{13}, with nonnegative rational weights \(f_z\).
Set
\[
 \mf=\sum_z f_z,\qquad
 \cP_\ell=G_\ell^{\rm hor}+\sum_z f_z\Xi_{\ell,z}.
\]
Here an unused horizontal estimate is zero. In particular we
may use \Eq{14.6}, \Eq{14.5} and \Eq{auxmix} also at two
and three when they are applicable. Each determinant uses a
single marking globally. For the first graph relation apply
\Eq{19.2} to every conjugate occurring in \Eq{15.5}. Then
add the weighted inequalities \Eq{15.4}. Since
\(\log b_i=\log N_i-\log(N_i/b_i)\) and
\(K^\circ-12q\log p\le K_{\infty}\) for
\[
        K_{\infty}=3(1-q)\log P+6(q-1)\log\kappa+(6H_*-11.5)s
\]
by \(q>1\), we obtain
\begin{equation}\eqn{19.4}
 \begin{aligned}
 \sum_\ell\cP_\ell\log\ell
 &\le K_{\infty}-[I=\varnothing]\cT(r)-\gamma_r m_\infty\\
 &\quad+\sum_i\big\{(\alpha+\mf)H_i+\wh f_i
             +\mf\Theta(d_i)-(\alpha+\mf)\log(N_i/b_i)\big\}.
 \end{aligned}
\end{equation}
The same coefficient \(\alpha+\mf\) occurs for both the height
and the denominator difference. We next describe the additional
simultaneous lower bounds for the auxiliary terms.

\section{Two integral forms of the auxiliary multiplicities}\slabel{linked}

At the square sign there is a range in which the least orders
for different markings must be compared at a \emph{common}
centre. We give the two calculations needed for row 4 of
\Sec{pair:parameters}. Both use the multiplicities of
Proposition~\ref{prop:surford}. One involves positive semidefinite
Hermitian matrices, the other integral matrices without a symmetry
condition. We count only positive contributions, so partial lists
of matrices will suffice.

\subsection{A common Eisenstein line}\slabel{link:CM}
Consider equal orientations with \(e_\ell=3\) as in
\Sec{17.2}, \(\ell\ge5,\ \ell\ne p\).
Write \(O=\Z[\omega]\), \(\omega^2+\omega+1=0\).
The line \(\cL=\Fp\vp\subset O/pO\) is common to all the markings
at this embedding. The norm on \(O/pO\) is the determinant on
\(p\)-torsion. It is nonzero of character \(\eps\) on
\(\cL\setminus0\). For each enabled \(z=(K,D;a,b)\), take
\(\alpha\in O\) representing a vector of norm \(K/D\bmod p\)
on the line. The residue is unique up to sign.

Write \(w_h\) for the sum of \(s\) in \Eq{rectord} at degree
\(h\), for this \(z\). Then one can use
\begin{equation}\eqn{link:depth}
 \Xi_{\ell,z}\ \ge\
 \frac8{N-1}
   \sum_{\substack{0\ne f\in O\ \bmod\,\{\pm1\}\\ f\bmod p\in\cL}}
                         w_{|f|^2}.
\end{equation}
Indeed pull the powered function of \Eq{13.6} back to the two
deformation spaces. The monic polynomial of \Sec{13} gives
integrality over the normal ring of the two parameters, after
extending unramified coefficients to lift the bases. The
prime-to-\(\ell\) level is \(p\), even if \(\ell\mid ab\).
As in \Eq{allH}, Lemma~\ref{lem:equation} lets us remove the
product of the horizontal factors, here with multiplicities
\(24w_{|f|^2}\) before normalization by \(N-1\) and apart from
the common power. The quotient is integral. Each such factor
has depth at least \(1/3\) by \Sec{17.2}. This gives
\Eq{link:depth}, using just the indicated suborder even in
supersingular characteristic. This contribution is additional
to \Eq{17.2}, which concerns a different function.

Let \(U\) have columns an \(O\)-basis of
\(\{(x,y)\in O^2:x\equiv\alpha y\bmod p\}\), and put
\(G=U^*\diag(b^2,a^2)U\), so \(\det G=N^2\).
The sum in \Eq{link:depth}, without \(8/(N-1)\), is
\begin{equation}\eqn{link:hermitian}
 \sum_{j\ge0}\ \
 \sum_{\substack{T\in M_2(O),\ T=T^*\ge0,\ T\ne0\\ \det T=j(j+1)}}
             \big((2j+1)N-\operatorname{tr}(GT)\big)_+ .
\end{equation}
To see this start with the columns \((p,0),(\alpha,1)\).
In a term of \Eq{link:depth} use \(n,m\) of \Eq{rectord}
and take the unique sign giving \(f\equiv m\alpha\).
Write
\[
             Y=\begin{pmatrix}n&f\\\bar f&m\end{pmatrix}=UTU^* .
\]
Then \(T\) is positive semidefinite, \(T_{22}=m\),
\(T_{12}=(f-m\alpha)/p\in O\), \(T_{11}\in p^{-2}\Z\).
The determinant gives \(mT_{11}\in\Z\), so \(T\) is integral
since \(p\nmid m\).

Conversely a matrix contributing to \Eq{link:hermitian}
gives \(Y\) with \(f\equiv m\alpha,\ Dn\equiv Km\bmod p\)
and \(nm-|f|^2=j(j+1)p^2\). If \(f=0\) then both \(n,m\)
are multiples of \(p\), and \(T_{11}\in\Z\) gives
\(D(n/p)+K(m/p)\equiv0\bmod p\). The argument excluding
\(f=0\) after \Eq{pushrect} applies verbatim, since the
trace is \(b^2n+a^2m\) and \(T\ne0\). Thus \(n,m>0\) and
\Eq{rectord} applies, including \(p\nmid nm\).
This proves the identity, with no unit factor. Changing the
basis simply permutes the integral \(T\)'s by congruence.
Replacing \(\alpha\) by a unit multiple gives an isometric
lattice by multiplication in the first coordinate. Conjugation
also preserves the sum.

\boxnote{An integer calculation}
Reduce \(G=\twoby{u}{z'}{\bar z'}{v}\) by subtracting a
nearest Eisenstein multiple of the first column from the
second and interchanging columns if \(v<u\). The first norm
strictly decreases at each interchange. At termination,
\(u\le v,\ 3|z'|^2\le u^2,\ uv-|z'|^2=N^2\), by the equilateral
triangle tessellation. Nearest residues modulo \(u\) can be
found by trying the two bracketing multiples of \(u\) for
each coefficient. Indeed the Voronoi cell has radius
\(u/\sqrt3\), so both coefficients in the basis \(1,\omega\)
have absolute value at most \(2u/3\).

For \(T=\twoby{l}{e}{\bar e}{r'}\) with \(r'=0\) obtain the
sum \(\sum_{l\ge1}(N-ul)_+\). For \(r'>0\), put
\(s=(2j+1)N-\operatorname{tr}(GT)\). The determinant gives
\begin{equation}\eqn{link:one}
 u r' s=(r'N-ju)((j+1)u-r'N)-|ue+r'z'|^2 .
\end{equation}
Positivity forces \(j=\lfloor r'N/u\rfloor,\ r'\le u/4\)
and \(e\) the unique nearest integer of \(O\) to \(-r'z'/u\)
at distance less than \(1/2\). Conversely test
\(r'\mid |e|^2+j(j+1)\), set \(l\) equal to the quotient
and retain \(s\) when positive. We use the full first sum and
only \(1\le r'\le32\) in the second. Multiply by \(8/(N-1)\).

\subsection{Signed entries at a double pole}\slabel{link:real}
Suppose now \(m,n\) are coprime positive orders,
\(h=mn,\ p\nmid h,\ \chi(h)=\chi(KD)\).
Choose \(\rho^2\equiv Kn/(Dm)\bmod p\). Let \(U\) have
columns a basis of the lattice
\[
         x\equiv\rho y\bmod p,\qquad (x,y)\in\Z^2,
                      \qquad \det U=p .
\]
We use integer matrices \(S_0\) and integers \(j\ge0\)
subject to the conditions
\begin{equation}\eqn{link:real}
 \begin{gathered}
 S_0=\begin{pmatrix}l&e\\e-k&r'\end{pmatrix},\qquad
       \det S_0=h j(j+1),\qquad
 Y=US_0U^t=\begin{pmatrix}nA&mI\\ nJ&mB\end{pmatrix},\\
 A,B,I,J\in\Z,\qquad A,B>0,\quad IJ>0,\qquad
           0<s=(2j+1)N-b^2A-a^2B<N .
 \end{gathered}
\end{equation}
The bound on the right in \Eq{auxmix} equals
\begin{equation}\eqn{link:mixed}
 \frac{(a^2+b^2-2)(m+n)}{N-1}
       +\frac{24}{p(N-1)}\sum_{S_0}s\min(|Y_{12}|,|Y_{21}|).
\end{equation}

In fact, take the terms of \Eq{auxmix} and use \(A,B\)
for the two positive integers \(n,m\) of \Eq{rectord}.
We have \(DA\equiv KB,\ IJ=AB-j(j+1)p^2,\ mI\equiv nJ\).
Changing both signs if necessary gives \(I\equiv\rho B\)
uniquely. Hence the rows and columns of \(Y\) reduce onto
the indicated line. In the basis \((p,0),(\rho,1)\) only
the upper left entry of \(S_0\) could have a denominator,
dividing \(p^2\). Its product with \(mB\) is integral and
\(p\nmid mB\), proving integrality in any basis. Conversely
\Eq{link:real} gives all the congruences, and the determinant
gives \(IJ=AB-j(j+1)p^2>0\). The bound \(4IJ<p^2\) and
\(p\nmid AB\) follow from Proposition~\ref{prop:surford}.
This proves \Eq{link:mixed}. Interchanging \(m,n\) interchanges
the two indices in \Eq{auxmix}, so a bound obtained for the
ordered pair works in either order.

For reproducibility reduce the basis properly for
\(\diag(mb^2,na^2)\), with Gram matrix
\(\twoby{u}{z'}{z'}{v}\). If \(u>v\) send the columns to
the second and the negative of the first. Otherwise, when
\(2|z'|>u\), subtract \(\lfloor z'/u+1/2\rfloor\) times the
first from the second. Repeat to \(2|z'|\le u\le v\).
Use all the terms of \Eq{link:real} with
\begin{equation}\eqn{link:box}
             0\le j\le24,\qquad |k|\le38,\quad |r'|\le20 .
\end{equation}
One can enumerate without a bound on \(l,e\) using
\[
 \begin{aligned}
 h s&=(2j+1)Nh-ul-z'(2e-k)-vr',\\
 ur'h s&=h(r'N-ju)((j+1)u-r'N)-(ue+r'z')(u(e-k)+r'z').
 \end{aligned}
\]
If \(r'=0\) solve \(e(k-e)=hj(j+1)\) and use the first
equation for the range of \(l\). Otherwise the second and
\(0<s<N\) give
\[
 \big(u(2e-k)+2r'z'\big)^2
 <u^2k^2+
 \begin{cases}
 4h(r'N-ju)((j+1)u-r'N),&r'>0,\\
 -4h(r'N-ju)^2,&r'<0 .
 \end{cases}
\]
Use the determinant for \(l\), and test \Eq{link:real} directly
on every retained term. Missing a positive term can only weaken
the lower bound. Counting it twice would invalidate the bound.

\section{Uniform bounds with a common centre}\slabel{prefix}
We now turn the two calculations into affine functions of \(t\)
on the entire range of row 4. In this section only,
\[
   P=337,\qquad Q=409,\qquad
   \cS=(2,3,-5,7,-11),\qquad \eps=1 .
\]
For an unsigned integer \(i>0\), let \(\chi_\cS(i)\) be its
character if determined by the list, zero otherwise. Thus we
remove the powers of the listed primes with their signs and
test if the remaining integer is a square. We use only
\(KD\le25\) and \(mn\le25\) in the two applications. The
upper cutoff \(Q\) is used for a finite lower bound argument,
with no dependence of the weights on the individual prime.

\subsection{Bases of congruence lattices}\slabel{prefix:bases}
Let \(m,n,K,D>0,\ h=mn\le25,\ KD\le115\), with
\(hKD\) nonsquare. The larger bound \(115=5\cdot23\)
allows some auxiliary tests below. Suppose \(P\le p\le Q\)
and \(\chi(hKD)=1\). We describe a finite set
\(\cU_{m,n;K,D}\) containing a basis of the lattice in
\Sec{link:real} for one sign of \(\rho\).
Take a shortest vector \((x,y)\) for the form \(mX^2+nY^2\).
Extending to a basis and reducing the projection of the
second vector gives angle with sine at least \(\sqrt3/2\).
The squared length therefore satisfies
\[
                 R=mx^2+ny^2\le 2p\sqrt{h/3}<P^2 .
\]
Neither coordinate vanishes modulo \(p\), and the coordinates
are coprime by minimality. We may take both positive by changing
signs, including the choice of root. Write
\[
 A=Dm,\quad B=Kn,\quad Ax^2-By^2=s'p,\quad
 J=|Ax^2-By^2|,\quad i=|s'|.
\]
Here \(J>0\) by the nonsquare hypothesis. For a second column
\((z,w)\) completing to determinant \(p\),
\(e=(Axz-Byw)/p\) is an integer. Solving gives
\begin{equation}\eqn{prefix:basis}
         z=(ex+By)/s',\qquad w=(Ax+ey)/s' .
\end{equation}
Changing \(e\) by \(s'\) adds the first column to the second.

For the enumeration use all positive coprime \(x,y\) with
\(3R^2\le4hQ^2\). Try the positive divisors \(i\) of \(J\)
satisfying
\[
 P\le J/i\le Q,\qquad 3(iR)^2\le4hJ^2,\qquad
                 J\equiv\pm i\pmod8,\quad J\equiv\pm i\pmod{12}.
\]
The last two necessary tests use only \(\chi(2)=\chi(3)=1\),
and their signs are independent. Put \(s'=\pm i\) with
the sign of \(Ax^2-By^2\). Seek \(e\) in
\([-i/2,i/2)\) giving integers in \Eq{prefix:basis}. There
is at most one, by coprimality. Retain the basis if both rows
are primitive and the first column is shortest. Test the latter
by integral reduction as in \Sec{link:real}, this time for
\(mX^2+nY^2\). Indeed a reduced binary form with first coefficient
\(u\) is bounded below by \(u(X^2-|XY|+Y^2)\). Both projections
of the actual lattice are surjective. Thus the set contains
the required basis. Its other determinants \(L\) need not be
prime. In a prefix ending at \(c\) we retain just \(L\le c\).

\boxnote{An implication for signs}
For \(1\le i\le25\) and \(e=\pm1\) define \(a(i,e)\le Q+1\)
so that \(\chi(i)=e\) implies \(p\ge a(i,e)\). For a determined
sign use \(P\) for agreement and \(Q+1\) for disagreement.
Otherwise remove the listed primes, adjusting \(e\) accordingly,
to obtain a prime \(i'\in\{13,17,19,23\}\) and a sign \(e'\).
With \(D_+=\{1,2,3\},\ D_-=\{5\}\), take
\begin{equation}\eqn{prefix:sign}
 a(i,e)=\max_{d\in D_{e'}}
     \min\big(\{Q+1\}\cup\{\det U:U\in\cU_{1,1;d,i'}\}\big).
\end{equation}
For every \(d\) used, \(di'\) would be a square modulo \(p\),
so the containment just proved gives this implication.
In order of the four primes the pairs \(a(i',+),a(i',-)\)
are \((337,383)\), \((359,337)\), \((353,337)\), \((359,337)\).
For actual \(p\le c\), a marking with \(a(KD,-)>c\) must
therefore be enabled.

\subsection{Representing the line in all the lattices}\slabel{prefix:beta}
Suppose that we are in \Sec{link:CM}. Fix a vector \(\mu\)
of norm one on \(\cL\), possible by the sign of the multiplier.
In \(O/pO\) the equation
\begin{equation}\eqn{prefix:mu}
                       \beta=\mu\bar\beta
\end{equation}
defines a line. Indeed the involution is not the identity
and \(1+\mu\) is a nonzero solution unless \(\mu=-1\), when
one takes \(1+2\omega\). The lattice of integral lifts has
area \(p\sqrt3/2\), so a shortest nonzero vector has norm
\(q'=|\beta|^2\le p\). Nonzero solutions modulo \(p\)
are units even in the split algebra, since conjugation
interchanges the factors. Hence \(q'<p\), and the coefficients
of \(\beta\) are coprime.

Remove factors of \(1-\omega\) and multiply by a unit.
These operations multiply \(\beta/\bar\beta\) by a unit,
which preserves \Eq{link:hermitian} for every marking.
Simultaneous conjugation also preserves all the sums.
Rotations and reflection of the lattice allow us to use just
\[
       \beta=x+y\omega,\qquad x\ge2y\ge0,\quad (x,y)=1,
       \quad 3\nmid q'=x^2-xy+y^2<c .
\]
For a prefix through \(c\) further require, for each of
\(d=2,3\), some \(U\in\cU_{1,1;1,d}\) with
\(q'<\det U\le c\) coprime to \(q'\). Let \(\cB(c)\) be
this list. Both tests hold using the actual determinant \(p\).

For each marking with \(a(KD,-)>c\), use
\(U\in\cU_{1,1;K,D}\), requiring \(q'<L=\det U\le c\)
and \((q',L)=1\). If \(KD\) is a square, instead complete
the primitive column \((\sqrt K,\sqrt D)\) to determinant \(L\)
by B\'ezout, using all \(L\) from \(\cU_{1,1;1,2}\) with
the same restrictions. At the actual prime this gives the
congruence lattice for a square root \(\rho\) of \(K/D\).
Transform the columns to \((1,u_0),(0,L)\) by a unimodular
change. The \(O\)-lattice of \((X,Y)\) such that
\((\bar\beta X,\beta Y)\in UO^2\) has basis
\begin{equation}\eqn{prefix:CMbasis}
 (1,g),(0,L),\qquad
 g=\bar\beta^2(u_0+Lv)/q',\qquad u_0+Lv\equiv0\pmod {q'} .
\end{equation}
Indeed \(\beta g=\bar\beta(u_0+Lv)\) and \(\beta\)
is invertible modulo \(L\). At the actual basis this gives
the required residue \(\alpha=\rho\beta/\bar\beta\), up
to the harmless unit and conjugation already described.
Use \Eq{link:one} with \(N=Lab\) for each of these bases.
Call the minimum of the truncated bounds, including
\(8/(N-1)\), \(A_z(\beta,c)\). Take zero for an empty list
or a marking with \(a(KD,-)\le c\). The calculation uses
the same \(\beta\) for all the markings, although minimizing
over bases separately can enlarge the set of possibilities.

\subsection{Affine bounds from integer intervals}\slabel{prefix:lines}
Let \(f_z\ge0\) be weights for a list of markings. At the
actual prime only the enabled ones are used. For \(i=0,\ldots,8\)
take
\[
 L_i=P+9i,\quad c_i=\min(L_i+8,Q),\qquad
 \theta(L)=1-10^{-9}\left\lceil10^9\sqrt{P/L}\right\rceil,\quad
 t_i=\theta(L_i),\quad t_*=\theta(Q+1).
\]
The sizes of \(\cB(c_i)\) are \(46,46,49,49,49,53,53,53,56\).
For a chosen nonnegative slope \(\sigma\), set
\begin{equation}\eqn{prefix:centre}
 C_0=\min\left(\sigma t_*,\
    \min_{i,\,\beta\in\cB(c_i)}
       \left(\sigma t_i+\sum_z f_z A_z(\beta,c_i)\right)\right).
\end{equation}
At any equal threefold centre of \Sec{link:CM}, we can use
\(C_0-\sigma t\) for the weighted sum of the additional
contributions \(\Xi_{\ell,z}\). Indeed \(t\ge t_i\)
in the indicated interval, and a representative of the actual
line belongs to the list. Above \(Q\) the claimed lower bound
is nonpositive. This is a statement at each embedding, so we
need no matching between lines at different embeddings.

For a coprime \(m,n\) with \(h=mn\le25,\ \chi(h)=1\),
use the same intervals. Let \(g_-(h)\) be the common rational
lower value used for \(g(h)\) of \Sec{14.3}. Use just the
markings with \(hKD\) nonsquare for which
\(a(KD,-)>c\) or \(\chi_\cS(hKD)=1\). Each is necessarily
enabled if \(p\le c\). Take the minimum of \Eq{link:mixed}
with \Eq{link:box} over \(U\in\cU_{m,n;K,D}\) of
determinant \(L\le c\), substituting \(L\) for \(p\) in the
formula. Let \(B_z(m,n,c)\) be the positive part of this
minimum minus \(g_-(h)\), and zero for an empty set or an
omitted marking. For a nonnegative slope \(\sigma_{m,n}\) put
\begin{equation}\eqn{prefix:mixt}
 C_{m,n}=\min\left(\sigma_{m,n}t_*,\
   \min_{i:\,a(h,+)\le c_i}
   \left(\sigma_{m,n}t_i+
                \sum_z f_z B_z(m,n,c_i)\right)\right).
\end{equation}
The same containment argument proves that
\(C_{m,n}-\sigma_{m,n}t\) may be added to the basic weighted
bound from \(g_-(h)\) at such a double pole. We used the
maximum of two Gauss lower bounds on each individual
determinant. Contributions for square \(hKD\) are still
available separately, as is the excess from the units.
The two affine bounds may be negative near \(t=1\).
We keep their signed values throughout the comparison.

\addtocontents{toc}{\protect\addvspace{5pt}}
\section{Eliminating the two heights}\slabel{balance}

Suppose we have a pair with \(\Hom_{\Qbar}(E,F)=0\) and the
specified isomorphism \(\vp\). We derive a necessary inequality
in which the only varying real parameter will be \(t=1-\sqrt{P/p}\).
We first fix the choices which have to be common to all places.
At each finite place we will bound the difference between
the orders of the functions and the local charges from the
height inequalities. Large pole orders require an additional
comparison at one place per curve on which they occur.

\subsection{Types of ends}\slabel{pair:types}
Write \(m_{i,\ell}=(-\vord j_i)_+\). Put
\[
 k_\ell=
 \begin{cases}
  1380&\ell=2,\\
  1000&\ell=3,\\
  530&\ell\ge5 .
 \end{cases}
\]
An end \(i\) is of type \(\mathrm D\) if it satisfies at
least one of the following two conditions.
\begin{enumerate}
\item for some \(\ell\ge(\sqrt p-1)^2\), the order \(m_{i,\ell}\)
      is a positive multiple of \(p\),
\item for some prime \(\ell\), the order \(m_{i,\ell}\) is at
      least \(k_\ell r^2\).
\end{enumerate}
All other ends are of type \(\mathrm B\). Order the ends
and choose the width in \Eq{18.1} according to the table.
\[
\begin{array}{c|ccc}
 &\mathrm{DD}&\mathrm{DB}&\mathrm{BB}\\\hline
 \kappa&1.145&1.2&1.44 .
\end{array}
\]
For like types put the depth intervals in the order
\(\mathrm s,\mathrm b,\mathrm u,\mathrm d\) of \Sec{height:pair}.
In the \(\mathrm{BB}\) case with two deep ends put
\(d_1\ge d_2\). Swapping the curves only inverts the determinant
and leaves its quadratic character unchanged. The markings are
chosen \emph{after} the ordering.

The constants for a choice of character row, sign, types
and real intervals are given in \Sec{data:product}. They
specify two nonnegative numbers, written \(\rho_i\) on a
\(\mathrm D\) end and \(\gamma_i\) on a \(\mathrm B\) end.
Set the other number on that end equal to zero. We require
\(\gamma_i<\alpha_0\). At a deep end \(\gamma_i=0\) except
possibly for the second of two deep \(\mathrm B\) ends.
In this case put \(\gamma_*=\gamma_2\) in \Eq{19.3} and
verify that inequality. Otherwise take \(\gamma_*=0\).

\subsection{Making a single choice of determinants}\slabel{balance:weights}
In the same table a list of nonnegative weights \(f_z\)
is supplied with \(z=(K,D;a,b)\) satisfying
\[
 K\le D,\quad KD\le25,\quad a\le b\le7,\qquad
        (K,D)=(a,b)=1,\quad ab\text{ odd},\quad Da^2+Kb^2<P.
\]
At the actual prime use every listed marking with
\(\chi(KD)=\eps\), and only these. For row 4 take
\(\mf=\sum_z f_z\) over the entire list. For the other
rows use
\begin{equation}\eqn{balance:F}
              \mf=\max_{\mathcal S'}\sum_{\chi_{\mathcal S'}(KD)
                                             \ne-\eps}f_z ,
\end{equation}
where the maximum runs over all completions of the character
list to the primes through \(17\). As in \Sec{prefix},
undetermined characters have value zero. In particular the
actual enabled weight is at most \(\mf\). Assign the unused
weight to \((1,j';1,1)\) with \(1\le j'\le p-2\) and
\(\chi(j')=\eps\). Such a representative exists for either
sign, since there are \((p-1)/2\) of each before omitting
\(p-1\). This completes the family for \Eq{19.4}. Only the
basic packing estimate will be used on the extra weight.
The same family and the same multiples of \(\vp\) are used
at every place, including both real and finite estimates.

\subsection{The local and real terms}\slabel{balance:cost}
Write \(\lambda=\alpha_0+\mf\). For the multipliers of
Proposition~\ref{prop:pairheight} choose the affine functions
\begin{equation}\eqn{balance:X}
 X_i(t)=\alpha_0^++\mf+\rho_i-\gamma_i+
                               (\delta_0^++2\gamma_i)t,
\end{equation}
where \(+\) indicates an upper rounding specified below.
Indeed
\[
 0<\alpha+\mf+\rho_i-\gamma_i/r^2
 =\alpha_0+\mf+\rho_i-\gamma_i+(\delta_0+2\gamma_i)t-\gamma_i t^2
 \le X_i(t).
\]
As \(H_i\ge0\), we may use \Eq{2.1} multiplied by this
larger number, \emph{including} all its discounts. Henceforth
write \(u_i,v_i,j_{2,i},w_i(m),c_{\ell,i},\phi_{\ell,i}\)
for the corresponding quantities after multiplication by
\(X_i(t)\). Similarly write \(s_{2,i},p_{2,i},\ldots\) for
individual scaled discounts. We keep \(C_i(x)\) unscaled.

Define the adjusted local quantity
\begin{equation}\eqn{balance:local}
 \begin{aligned}
 P_\ell=\cP_\ell+\sum_{i=1}^2\big\{
   &\lambda\nu_\ell(N_i/b_i)+c_{\ell,i}
     +(\rho_i-\gamma_i/r^2)m_{i,\ell}\\
   &\hspace{7em}-[\ell\ge5]\phi_{\ell,i}\big\}.
 \end{aligned}
\end{equation}
Here \(N_i\) is the denominator of \(j_i/1728\), while \(b_i\)
is the denominator of \(j_i\). In particular
\(0\le\log(N_i/b_i)\le\log1728\). For a middle interval \(J_i\),
that is, \(\mathrm b\) or \(\mathrm u\), take
\begin{equation}\eqn{balance:real}
 M_i=\max_{x\in\partial J_i}
 \big\{X_i C_i(x)+\wh f(x)+\mf\Theta(x)
                         -\rho_i x+\gamma_i(x+\log1728)\big\}.
\end{equation}
For the first and last intervals take respectively
\[
 \begin{aligned}
 \mathrm s:\quad &X_i C_i(0)+10s+5\mf+\gamma_i(7/2+\log1728),\\
 \mathrm d:\quad &X_i C_i(200)+s(7.46-6\log20)+40\pi\delta_0
           +\mf\Theta(200)-200\rho_i+\gamma_i(119+\log1728).
 \end{aligned}
\]
On \(\mathrm d\) use the constant extension of the height bound
at \(200\). On each middle interval the functions in braces
in \Eq{balance:real} are convex in \(x\), by the affine bounds
of \Sec{height:tables} and the negative logarithms in
\Eq{19.1} and \Eq{theta-cost}. Thus all terms can be estimated
at the \emph{same} endpoint.

We obtain the necessary inequality
\begin{equation}\eqn{balance:necessary}
 \sum_\ell P_\ell\log\ell+[I=\varnothing]\cT(r)
                            \ \le\ K_\infty+M_1+M_2 .
\end{equation}
In fact in \Eq{19.4} add and subtract
\((\rho_i-\gamma_i/r^2)H_i\). Bound the increased height term as
above. For the remainder use
\(H_i=d_i+\log b_i+\log(N_i/b_i)\). Transfer the terms in
\(\log b_i\) to the left, use \(\alpha+\mf\ge\lambda\)
and bound \(-\rho_i\log(N_i/b_i)\) by zero. In the exceptional
case \(\gamma_2>0\) at a deep end,
\[
             d_2=\min_i d_i\le m_\infty+119 .
\]
Indeed \(d_i\le\log(1+\exp(2\pi v_i-\log1728+800\e^{-2\pi v_i}))\)
by \Sec{13.4}, and its upper bound minus \(2\pi(v_i-20)\)
is decreasing for \(v_i\ge20\) and less than \(119\) there.
This cancels \(\gamma_r m_\infty\) before we use \(r\ge1\).
The resulting real costs are bounded by the stated \(M_i\).
This proves \Eq{balance:necessary}. The subtraction of the
height charges in \Eq{balance:local} is essential. Without
the spectral height bounds one would still have two positive
coefficients of unbounded heights on the right.

\subsection{How the finite estimates are combined}\slabel{balance:affine}
Let
\[
              \cP(P)=\{\ell\text{ prime}:\ell<(\sqrt P-1)^2\}.
\]
For each \(\ell\in\cP(P)\) we will give a nonnegative affine
lower bound \(Y_\ell\) for \(P_\ell\), taking the smaller of
the integral and polar bounds. Put \(Y_\ell=0\) elsewhere.
Outside this set we need nonnegativity, with an allowed loss
at \(p\) of \(E_{\rm loss}(1-t)\) specified in \Sec{balance:integral}.
We also give a bound \(D_{\rm loc}\) for additional terms at
the places required by the definition of type \(\mathrm D\).
Those terms will always be counted \emph{after} subtracting
the \(Y_\ell\)'s. Since
\((1-t)\log p=(\log P+2\log r)/r\le\log P\) and by \Eq{18.5},
\Eq{balance:necessary} will imply
\begin{equation}\eqn{balance:test}
 \begin{aligned}
 0\ \ge\ &\sum_{\ell\in\cP(P)}Y_\ell\log\ell+D_{\rm loc}
       +[I=\varnothing]\big(\cT(1)+t\cT'(1)\big)\\
        &\hspace{6em}-K_\infty-E_{\rm loss}\log P-M_1-M_2 .
 \end{aligned}
\end{equation}

We use the following convention about endpoints throughout.
A lower bound given by two values means the affine function
interpolating the values at \(t=0,1\). When taking the minimum
of lower bounds for a list of possibilities we can take the
minimum at each endpoint, then interpolate. Indeed every
possibility lies above the resulting line. This works with
upper bounds and maxima in the opposite direction. When two
lower bounds hold simultaneously, choosing the larger at
each endpoint separately need not be valid. Any choice
between them is made for the \emph{whole} interval, as in
\Sec{pair:area}. In particular \(Y_\ell\) is fixed by
interpolation before computing the additional bounds at
designated places. The endpoint \(t=1\) is used only to bound
affine functions and requires no limiting elliptic curve.

\section{The local inequalities for the comparison}\slabel{balance:local}

We give the precise lower bounds used in \Eq{balance:test}.
The same local specialization must supply the orders, charges
and discounts at a prime. In particular, taking independent
minima over the two curves before imposing the constraints
on their orders would lose some of the terms needed here.

\subsection{Both invariants integral}\slabel{balance:integral}
For two and three use the minimum at the end of \Sec{21}
with \(\lambda,X_i\) as above. At two the two occurrences
of \(V_2\) can be combined as
\[
              V_2+\min\Big(\sum a_2,\sum d_2\Big).
\]
These minima include all the terms needed for \Eq{balance:local}.
At \(\ell\ge5,\ \ell\ne p\) define
\begin{equation}\eqn{balance:basic}
 \begin{aligned}
 B_4&=g_4(1+t)-6q-u_1-u_2,\\
 B_6&=g_6(1+t)-4+C_0-\sigma t-v_1-v_2,\\
 B_R&=g_6(1+t)-4q-\max(v_1+j_{2,2},v_2+j_{2,1}).
 \end{aligned}
\end{equation}
Use \Eq{prefix:centre} just in row 4, taking
\(C_0=\sigma=0\) elsewhere.
By \Eq{17.2}, \(r\ge1+t\), and the orientation and charge
rules in \Sec{17.2}, these are lower bounds in the cases of
projective inertia order two, order three with equal orientations,
and order three with opposite orientations, respectively.
Trivial projective inertia gives no charge. This exhausts
the possibilities by \Sec{10.4}. We verify that all three
bounds are positive. Here we need no smallness of \(\ell\).

If also \(\ell\in\cP(P)\), then \(16\ell<p^2\).
Write
\[
  c_5=[\ell=5](s_{5,1}+s_{5,2}),\qquad
  D(c)=4\big(J_0\sqrt{\kappa PX/(6c)}-1\big)_+ .
\]
We can use the minimum of the following bounds.
\begin{enumerate}
\item For trivial projective inertia take
 \(\min(L_\ell^{\rm ord}+c_5,L_\ell^0)\) by \Sec{17.1}.
 At five an ordinary curve has \(j\) a unit, since \(j=0\)
 is supersingular there by the Hasse invariant criterion.
\item For order two take
 \[
 B_4+\min\big(T_4,u_1,u_2\big)+c_5,\qquad
 T_4=\begin{cases}\mathcal G_2(\ell;t)&\ell\equiv1\bmod4,\\
                       0&\text{otherwise}.\end{cases}
 \]
 At a split prime opposite orientations are excluded. If
 both orders at \(1728\) are one, we can add the tangent
 estimate \Eq{17.4}. Otherwise at least one charge is absent.
 At five this centre has \(j\) a unit.
\item For order three at a split prime take
 \[
             B_6+\min\big(\mathcal G_3(\ell\sqrt3/2;t),v_1,v_2\big).
 \]
 Again we have equal orientations. Either the tangent estimate
 applies or the total charge is at most \(\max(v_1,v_2)\) by
 \Sec{17.2}. At an inert prime take instead
 \[
                \min\big(B_R+D(\ell),D(1)-v_1-v_2\big).
 \]
 In the second term the line of \Eq{17.3} replaces the
 plane bound. In the first it can be added to the bound
 from the trace-zero space.
\end{enumerate}

At \(p\) itself use \Eq{16.1}. The two cases there
cannot occur together by \Sec{16.1}. Thus the deficit
of \Eq{balance:local} below zero is at most
\begin{equation}\eqn{balance:loss}
 \max\left\{0,\
 \begin{aligned}
 &u_1+u_2-(1-2/P)(g_4(1+t)-6.006),\\
 &v_1+v_2-(1-2/P)(g_6(1+t)-4.004)
 \end{aligned}\right\}.
\end{equation}
For the two positive factors before subtraction one uses
\(g_4>6.006,\ g_6>4.004\). At \(t=0\) take the value of
this maximum as \(E_{\rm loss}\), using lower bounds on
the \(g_i\)'s. At \(t=1\) it is checked to be zero. The
maximum is convex, giving the required
\(E_{\rm loss}(1-t)\) bound.

\subsection{Separating the poles}\slabel{balance:poles}
If there is a pole and its order is a multiple of \(p\)
at \(\ell\ge(\sqrt p-1)^2\), this place is outside
\(\cP(P)\). By \Eq{14.2} all positive orders are at least
\(p\) and the corresponding ends have type \(\mathrm D\).
Their \(w_i\) vanish. A nonpolar end has no charge by
\Sec{14.1}. Hence the terms \(\sum_i\rho_i m_{i,\ell}\)
alone are available, with no use of \Eq{14.3}.

All remaining places with a pole are matched double poles,
with orders \(m,n>0\). If \(p\) divides one order it divides
both. Otherwise \Eq{14.1} gives
\begin{equation}\eqn{balance:sign}
              \delta=n/m\bmod p,\qquad \chi(mn)=\eps ,
\end{equation}
since \(\det\vp\) has the character of the ratio of the two
diagonal entries. For all matched double poles we may add to
the following estimates
\begin{equation}\eqn{balance:credit}
   D_\ell=\begin{cases}
         12\lambda+p_{2,1}+p_{2,2},&\ell=2,\\
         6\lambda+p_{3,1}+p_{3,2},&\ell=3,\\
         s_{5,1}+s_{5,2},&\ell=5,\\
         0,&\text{otherwise}.
         \end{cases}
\end{equation}
Indeed the denominator differences at two and three are six
and three per pole. We can always use \(p_{2,i}\) there since
\(l_{2,i}\ge p_{2,i}\). At five a pole forces \(\nu_5 V_i=0\).
In \Eq{balance:local} the costs \(w_i\) apply only at
\(\ell\ge5\).

\subsection{Orders of small product}\slabel{balance:short}
If \(mn<400\), both orders are prime to \(p\). First let
\((m,n)=1\), \(h=mn\). In a row with character list \(\cS\)
we take all such directions with \(\chi_\cS(h)\ne-\eps\).
This necessary test may keep directions that are impossible
for a given \(p\). Denote by \(g_-(h)\) the downward rounding
of \(g(h)\) in \Sec{14.3}. For \(h\le25\) form
\[
 Q_{m,n}(t)=\mf g_-(h)+
 \sum_{\substack{z:\,KDh\ \mathrm{square}\\ z(P)\ge g_-(h)}}
             f_z\big(z(P)+2Pe_0t-g_-(h)\big)
                    +C_{m,n}-\sigma_{m,n}t ,
\]
with the \(z(P),e_0\) for that marking in \Eq{14.7}.
Use \Eq{prefix:mixt} only in row 4, taking the last two
terms zero elsewhere. For \(25<h<400\) simply take
\(Q_{m,n}=\mf g_-(h)\). By \Eq{balance:sign} a square
\(KDh\) ensures that the marking is enabled. We have used
only improvements over the packing estimate, on disjoint
sets of markings. The order of \(m,n\) does not affect this
calculation, by \Sec{14.3} and \Sec{link:real}.

Set
\begin{equation}\eqn{balance:R}
 \begin{aligned}
 R_{m,n}={}&Z_{\rm line}(m,n;t)+Q_{m,n}(t)\\
       &+m(\rho_1-(1-t)\gamma_1)+n(\rho_2-(1-t)\gamma_2).
 \end{aligned}
\end{equation}
We used \(1/r^2\le1-t\) and the line estimate of
\Sec{pos:affine}. For \(\ell\in\cP(P)\) let \(U_\ell^-(h)\)
be the constant lower bound of \Eq{14.4} using \(R_D^-\)
of \Sec{pair:area}, dropping it when both \(\ell>13\)
and \(h>25\). For \(h\le25\) add to \(U_\ell^-(h)\) the
sum of \Eq{unitsquare} weighted by \(f_z\) over square
\(KDh\). Outside \(\cP(P)\) set the total unit bound to zero.
All primes where we use units satisfy \(\ell<p-1\). By the
Gauss valuation argument of \Sec{14.4} we can take
\begin{equation}\eqn{balance:short}
 P_\ell\ \ge\ D_\ell+U_\ell^-(h)+R_{m,n}
                          -[\ell\ge5]\big(w_1(m)+w_2(n)\big).
\end{equation}
Use the minimum over directions and both orderings.
We verify the additional strict inequality for each direction
and each ordering
\begin{equation}\eqn{balance:nonnegative}
                      R_{m,n}-w_1(m)-w_2(n)>0 .
\end{equation}
It justifies using the same primitive bounds if the orders
have a common divisor. Indeed writing the actual orders as
\(dm,dn\) with \(d\ge1\), the homogeneous part giving
\(R_{m,n}\) can be multiplied by \(d\). This includes the
Gauss bound on every determinant, since the weights on the
two variables scale together. The unit excess is used once,
and \(w_i\) is nonincreasing for positive orders. This proves
\Eq{balance:short} in all the stated cases.

\subsection{Orders of large product}\slabel{balance:long}
Write \(k=k_\ell,\ Y=\gamma_1+\gamma_2\). Use \(Z\)
without the line in \Sec{pos:affine}, and \(Z_1=Z(1,1;t)\).
We verify \(Z_1\ge Y\). If both orders are multiples of \(p\)
at a remaining matched place, use
\begin{equation}\eqn{balance:multiples}
                   P_\ell\ge D_\ell+PZ_1-kY .
\end{equation}
Indeed both orders are at least \(p\), and every end with
positive \(\gamma_i\) has order at most \(kr^2\). Apply
monotonicity and homogeneity of \(\Gamma_\delta\), then
\Eq{positivezero}. There is no \(w_i\) charge.

For \(mn\ge400,\ p\nmid mn\), truncate both orders from
above at \(kr^2\), which affects only ends with
\(\gamma_i=0\). Order the results as \(u\le v\), with
ends \(i,j\) in that order. We still have \(uv\ge400\)
and \(v\ge20\). The three affine expressions we need are
\begin{equation}\eqn{balance:corners}
 \begin{aligned}
 &Z(20,20;t)-20(1-t)Y+\mf g_-(400),\\
 &Z(1,400;t)-(1-t)(\gamma_i+400\gamma_j)+\mf g_-(400),\\
 &A(1,k;t)-(1-t)\gamma_i-k\gamma_j+\mf g_-(k).
 \end{aligned}
\end{equation}
We may take their minimum, subtract
\([\ell\ge5](w_i(1)+w_j(20))\), and add \(D_\ell\).
As before take the minimum over both orders.

Here are details of this reduction. Discard all positive
\(\rho\)-terms. Keep \(\delta\) fixed even when varying
the arguments. By \Eq{14.6} the packing bound may be used
with smaller real arguments. The function \(g\) is increasing
and concave on \([400,7200]\) since \(6P/\pi>2\sqrt{7200}\).
For \(20\le v\le400\) use \(\mf g(400)\). The remaining
expression
\[
             \Gamma_\delta(u,v)-(\gamma_i u+\gamma_j v)/r^2
\]
is concave in \(u\), so it suffices to consider \(u=v\)
and \(u=400/v\). At equality use \(v(Z_1-Y/r^2)\),
whose lower bound is nondecreasing in \(v\). More precisely,
use \(v\) times the exact origin lower bound at \((1,1)\)
less \(Y/r^2\), nonnegative by the test on \(Z_1\).
This gives the first line. At \(400/v\) use \Eq{positivezero}
directly. The positive part is constant and the remaining
terms have form \(-a/v-bv\) with \(a,b\ge0\), hence are
concave in \(v\). The two endpoints give the first two lines.

For \(400\le v\le kr^2\) use
\(\mf g(\min(v,k))\), a concave function of \(v\).
Again it suffices to consider \(u=v\) and \(u=1\).
The former gives at least the first line. For \(u=1\)
use concavity in \(v\) and the two endpoints \(400,kr^2\).
At the latter endpoint use \(A(1,k;t)\) from
\Sec{pos:affine}. The negative term in \(v\) is then exactly
\(-k\gamma_j\). This proves \Eq{balance:corners}, applying
any rounding or downward allowances to the final bounds only.

\boxnote{Choice of \(Y_\ell\)}
For each prime of \(\cP(P)\), at each endpoint take the
minimum among the bounds of \Sec{balance:integral},
\Eq{balance:short}, \Eq{balance:multiples} and the bounds from
\Eq{balance:corners}, including all indicated charges and
discounts. Round down and interpolate to get \(Y_\ell\).
We check that both values are nonnegative. The same pole
bounds with \(k=530,\ D_\ell=0\) are checked positive
without the unit terms for all unreserved matched places.
Together with \Eq{balance:basic} and \Eq{balance:loss}
this accounts for every prime.

\section{The designated places and the final comparison}\slabel{balance:end}

\subsection{One place per end of type D}\slabel{balance:witness}
For each end \(i\) of type \(\mathrm D\) select a place
witnessing that condition, giving priority to the first
alternative in \Sec{pair:types}. In the first alternative
the place lies outside \(\cP(P)\). By \Sec{balance:poles}
the contribution of that end alone is at least
\begin{equation}\eqn{balance:large}
                    \rho_i P(1+2t)\,2\log(X-1)
\end{equation}
after multiplication by \(\log\ell\), since \(r^2\ge1+2t\).

Otherwise the pole is matched and has order at least \(kr^2\),
where \(k=k_\ell\). Denote the other end by \(j\). Define
\begin{equation}\eqn{balance:W}
 W_i(k)=k(1+2t)\rho_i+
 \min\left\{\begin{aligned}
     &A(1,k;t)-(1-t)\gamma_j+\mf g_-(k),\\
     &k Z_1-k\gamma_j,\\
     &P Z_1-k\gamma_j
 \end{aligned}\right\}.
\end{equation}
The first two terms in the minimum are for orders prime to
\(p\). Use monotonicity of the original sum at fixed
\(\delta\) to take the designated order down to \(kr^2\)
and truncate the other one at the same bound, which
does not reduce any negative charge. For the latter order on
\([1,kr^2]\), concavity gives the two endpoints, with the
packing bound \(\mf g(k)\) available throughout. At the
second endpoint drop this positive term and take
\(kr^2 Z_1\ge k Z_1\). For the opposite order in \(A(1,k;t)\)
we use the symmetric origin estimate. The third term covers
two multiples of \(p\) by \Eq{balance:multiples}.
These estimates do not yet include the discounts,
denominator differences, costs \(w\), or the subtraction of
\(Y_\ell\).

For \(a=2,3,5\) write \(k_a=1380,1000,530\), respectively.
Take \(Y^*_a=Y_a\) at two and three, and
\(Y_5^*=\max(\{0\}\cup\{Y_\ell:\ell\in\cP(P),\ \ell\ge5\})\)
at each endpoint, interpolating as an upper bound for this
maximum. From \Eq{balance:W} subtract
\begin{equation}\eqn{balance:deduct}
 \begin{aligned}
 L_{i,2}&=Y_2^*-12\lambda-l_{2,i}-p_{2,j},\\
 L_{i,3}&=Y_3^*-6\lambda-p_{3,i}-p_{3,j},\\
 L_{i,5}&=Y_5^*+w_j(1).
 \end{aligned}
\end{equation}
Indeed \(k_2\ge993\) gives the large-order discount at
the designated end. At primes at least five the designated
order incurs no charge, since \(k_5\ge311\). The charge at
the other end is at most \(w_j(1)\).
Verify \(W_i(k_a)-L_{i,a}\ge0\) before using
\(\log\ell\ge\log a\). Take \(D_i\) to be the minimum of
\Eq{balance:large} and the three numbers
\((W_i(k_a)-L_{i,a})\log a\).

With no designated ends take \(D_{\rm loc}=0\).
For \(\mathrm{DB}\) take \(D_{\rm loc}=D_1\). For
\(\mathrm{DD}\) and distinct places we can take \(D_1+D_2\).
The same applies at a shared place in the first alternative,
where each bound uses just its own \(\rho_i\)-term.
By \Eq{14.2} and the priority rule the two alternatives
cannot occur at the same designated place. When both are
in the second alternative at the same place, the order pair
is bounded below componentwise by \((kr^2,kr^2)\).
Use the sum \(\Gamma_\delta\) just once there. Thus in
\(\mathrm{DD}\) take the minimum of \(D_1+D_2\) and
\begin{equation}\eqn{balance:joint}
       \big\{k_a\big((1+2t)(\rho_1+\rho_2)+Z_1\big)
                           -Y_a^*\big\}\log a,\qquad a=2,3,5 .
\end{equation}
Again check nonnegativity before reducing the logarithm.
This proves the asserted lower bound for the extra contribution
over the sum of the \(Y_\ell\log\ell\), with no double use
of a local inequality.

\subsection{Evaluation of the inequalities}\slabel{balance:result}
We describe a finite computation over rational numbers with
directed enclosures of the transcendental constants. The
input weights are in \Sec{data:product}. There are ten
unordered depth pairs in each of \(\mathrm{DD},\mathrm{BB}\)
and sixteen ordered pairs in \(\mathrm{DB}\). Thus the nine
signed rows require \(324\) pairs of endpoint checks.
There is no sampling of the variable prime in these checks.

Use exact arithmetic with the indicated grid bounds for
the kernels and the integral matrices. Evaluate the constants
by real balls with \(224\) bits of working precision for
this comparison. Outside the specified coarser grids one
can round lower values down and upper values up to multiples
of \(10^{-28}\). In particular take \(\alpha_0^+,\delta_0^+\)
in \Eq{balance:X} by upper rounding. Use a lower rounding
of \(\alpha_0\) for the positive contributions with
\(\lambda,\alpha_0\) in the finite lower bounds, including
the credits in \Eq{balance:deduct}. Use \(g_-(h)\) also
in the comparison deciding which terms to retain in
\Sec{balance:short}. These rules evaluate differences
of two lower bounds only when the subtracted quantity is the
\emph{actual rational amount} previously assigned. This
is the case for \(g_-(h)\) in the additional terms, and
for \(Y_\ell\) at the designated places.

For each signed row the following are lower bounds rounded
down. The three middle columns are the minima of the
right side of \Eq{balance:test} by types. The last column
is the minimum of the checks in \Eq{balance:basic},
\Eq{balance:nonnegative}, and the long-order bounds with
\(D_\ell=0,\ k=530\), including \Eq{balance:multiples}.
\begin{center}
\begin{tabular}{cccrrrr}
\toprule
 Row&\(P\)&\(\eps\)&\(\mathrm{DD}\)&\(\mathrm{DB}\)&\(\mathrm{BB}\)&Local\\
\midrule
 1&317&\(+\)&44.366745&64.295616&79.033256&.007804\\
 1&317&\(-\)&48.709769&94.406871&81.367093&.004434\\
 2&331&\(+\)&109.076914&87.447786&66.978537&.013339\\
 2&331&\(-\)&157.370146&44.716469&142.128511&.004535\\
 3&331&\(-\)&127.773617&175.109275&112.667381&.013348\\
 4&337&\(+\)&46.250478&126.313573&59.634881&.019704\\
 5&351&\(+\)&294.255510&105.806918&90.183595&.179865\\
 6&359&\(+\)&137.383658&162.354860&44.298312&.031448\\
 7&364&\(+\)&75.386790&162.847349&150.629642&.080712\\
\bottomrule
\end{tabular}
\end{center}
For example the smallest global entry occurs in row 6
with two \(\mathrm B\) ends in interval \(\mathrm b\)
at \(t=0\). In this case the sum of the \(Y_\ell\log\ell\)
is greater than \(1299.788826\), \(D_{\rm loc}=0\),
the term \(\cT(1)-K_\infty-E_{\rm loss}\log P\)
is greater than \(195.232504\), and the sum of the real
costs is less than \(1450.723019\). The smallest local
entry occurs in a different row, for the negative sign
with two \(\mathrm D\) ends in interval \(\mathrm s\).

For clarity, the order of calculation is as follows.
\begin{enumerate}
\item Form the two height tables for the given depths from
 \Sec{height:tables}. Calculate \Eq{balance:F} or the sum
 for row 4. In row 4 compute \Eq{prefix:centre} and
 \Eq{prefix:mixt} first, using integer square comparisons
 for the ceilings in \(\theta\).
\item For this \(P,\kappa\), compute all the affine bounds
 in \Sec{pair:parameters} and \Sec{pos:affine}. Enumerate
 \(1\le m\le19,\ m\le n\le\lfloor399/m\rfloor\)
 with the gcd and sign tests of \Sec{balance:short}.
 Keep each direction until both orderings and the charges
 have been evaluated. Only then may one group by \(h\)
 for adding the unit terms.
\item For each endpoint evaluate \Eq{balance:X} and the
 real costs. Check \Eq{19.3} when required, the two
 endpoint conditions of \Eq{balance:loss}, and the
 inequalities of \Sec{balance:local}. Form \(Y_\ell\)
 from their minima and then calculate \(D_{\rm loc}\)
 by \Sec{balance:witness}, checking the signs before
 logarithmic comparison. Finally evaluate \Eq{balance:test}.
\end{enumerate}
The numerical verification in \texttt{product/comparison.py}
uses these operations. It recomputes the terms of the
inequalities from the input weights. The real estimates are
used in the indicated direction, so that rounding a final
positive lower bound down preserves the contradiction.

\begin{proposition}[Geometric isogeny]\label{prop:geometric}
Let \(p\ge317\) be prime. For any pair \(E,F/\Q\) with
a marking we have \(\Hom_{\Qbar}(E,F)\ne0\).
\end{proposition}
\begin{proof}
If either curve has CM, Lemmas~\ref{lem:cm} and~\ref{lem:reduction}
and Proposition~\ref{prop:exclude} already give this conclusion.
Otherwise suppose \(\Hom_{\Qbar}(E,F)=0\).
Take a row of \Sec{pair:parameters} for the given prime and
the sign of the marking. Choose the types and depths of the
two ends as in \Sec{pair:types}. By the table above, the
right side of \Eq{balance:test} has a strictly positive
lower bound at both endpoints, and hence throughout by
\Sec{balance:affine}. This contradicts the necessary inequality.
\end{proof}

\begin{proof}[Proof of the main theorem]
For the given full module isomorphism, apply
Proposition~\ref{prop:geometric} and then
Theorem~\ref{thm:descent}. Their ranges overlap at every
prime \(p\ge317\), for either sign of the multiplier.
\end{proof}

\addtocontents{toc}{\protect\addvspace{5pt}}
\appendix
\section{Rational parameters for the product comparison}\slabel{data:product}

The following tables specify the choices for
\Secs{balance}{balance:end}. All unspecified weights and
slopes are zero. The same choice is used at both endpoints
of the affine comparison and at every place. The integers
in the weight, slope and two end columns are to be divided
by \(10^8\) in row 4 and by \(10^6\) in all other rows.

\subsection{Markings}
Here \(i\) is the index in the weight table, and
\(z_i=(K,D;a,b)\) in the notation of \Eq{rect}. The table
lists the four integers without scaling.
\begin{center}
\begin{tabular}{r@{\quad}rrrr@{\hskip 28pt}r@{\quad}rrrr@{\hskip 28pt}r@{\quad}rrrr}
\toprule
\(i\)&\(K\)&\(D\)&\(a\)&\(b\)&\(i\)&\(K\)&\(D\)&\(a\)&\(b\)&\(i\)&\(K\)&\(D\)&\(a\)&\(b\)\\
\midrule
1&1&1&1&1&19&1&10&3&7&37&2&5&1&5\\
2&1&2&3&5&20&1&11&1&3&38&2&5&3&5\\
3&1&2&5&7&21&1&13&1&3&39&2&5&3&7\\
4&1&3&3&5&22&1&13&1&5&40&2&5&5&7\\
5&1&3&3&7&23&1&14&1&3&41&2&7&1&1\\
6&1&4&3&5&24&1&14&1&5&42&2&7&1&3\\
7&1&5&3&7&25&1&14&3&5&43&2&7&1&5\\
8&1&6&1&1&26&1&14&3&7&44&2&7&1&7\\
9&1&6&1&3&27&1&15&1&3&45&2&7&3&5\\
10&1&6&1&5&28&1&15&1&7&46&2&7&3&7\\
11&1&6&3&5&29&1&17&1&5&47&2&11&1&3\\
12&1&6&3&7&30&1&19&1&5&48&2&11&1&7\\
13&1&6&5&7&31&1&21&1&1&49&3&5&1&1\\
14&1&7&1&3&32&1&22&3&7&50&3&5&1&3\\
15&1&10&1&1&33&2&3&1&1&51&3&5&3&5\\
16&1&10&1&3&34&2&3&3&5&52&3&5&3&7\\
17&1&10&1&5&35&2&3&3&7&53&3&5&5&7\\
18&1&10&3&5&36&2&3&5&7&54&3&8&1&7\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Assignment to the two ends}
The row and sign refer to \Sec{pair:parameters}. Depth letters
are those of \Sec{height:pair}, in the order of
\Sec{pair:types}. An asterisk takes all remaining depth
pairs with those types in that signed row, after the explicit
lists for the same types. The two end entries give \(\rho_i\)
on a \(\mathrm D\) end and \(\gamma_i\) on a \(\mathrm B\) end.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rcccrrl}
\toprule
No.&Row&Sign&Types&End 1&End 2&Depth pairs\\
\midrule
\endfirsthead
\toprule
No.&Row&Sign&Types&End 1&End 2&Depth pairs\\
\midrule
\endhead
\bottomrule
\endfoot
1&1&\(+\)&DD&56011&200832&\texttt{sb}\\
2&1&\(+\)&DD&138470&138470&\texttt{bb}\\
3&1&\(+\)&DD&201092&42901&\texttt{bu bd}\\
4&1&\(+\)&DD&122312&122312&\texttt{*}\\
5&1&\(+\)&DB&286082&201287&\texttt{*}\\
6&1&\(+\)&DB&210595&0&\texttt{sd bd ud dd}\\
7&1&\(+\)&BB&344908&344908&\texttt{*}\\
8&1&\(+\)&BB&207036&0&\texttt{sd bd ud}\\
9&1&\(+\)&BB&0&206363&\texttt{dd}\\
10&1&\(-\)&DD&50134&201118&\texttt{sb}\\
11&1&\(-\)&DD&137317&137317&\texttt{bb}\\
12&1&\(-\)&DD&201273&39729&\texttt{bu bd}\\
13&1&\(-\)&DD&116549&116549&\texttt{*}\\
14&1&\(-\)&DB&201264&0&\texttt{sd bd ud dd}\\
15&1&\(-\)&DB&312541&201284&\texttt{*}\\
16&1&\(-\)&BB&345317&345317&\texttt{*}\\
17&1&\(-\)&BB&207482&0&\texttt{sd bd ud}\\
18&1&\(-\)&BB&0&206580&\texttt{dd}\\
19&2&\(+\)&DD&126770&176526&\texttt{*}\\
20&2&\(+\)&DD&185641&106314&\texttt{sb bb bu bd}\\
21&2&\(+\)&DB&236650&0&\texttt{sd bd ud dd}\\
22&2&\(+\)&DB&290539&222760&\texttt{*}\\
23&2&\(+\)&BB&351333&351333&\texttt{*}\\
24&2&\(+\)&BB&212279&0&\texttt{sd bd ud}\\
25&2&\(+\)&BB&0&212958&\texttt{dd}\\
26&2&\(-\)&DD&117774&185542&\texttt{sb}\\
27&2&\(-\)&DD&185524&112459&\texttt{bb bu bd}\\
28&2&\(-\)&DD&151555&151555&\texttt{*}\\
29&2&\(-\)&DB&196127&0&\texttt{*}\\
30&2&\(-\)&BB&351173&351173&\texttt{*}\\
31&2&\(-\)&BB&212958&0&\texttt{sd bd ud}\\
32&2&\(-\)&BB&0&212989&\texttt{dd}\\
33&3&\(-\)&DD&132617&176332&\texttt{*}\\
34&3&\(-\)&DD&185091&120738&\texttt{sb bb bu bd}\\
35&3&\(-\)&DB&312204&212817&\texttt{*}\\
36&3&\(-\)&DB&195591&0&\texttt{sd bd ud dd}\\
37&3&\(-\)&BB&349626&349626&\texttt{*}\\
38&3&\(-\)&BB&212466&0&\texttt{sd bd ud}\\
39&3&\(-\)&BB&0&212516&\texttt{dd}\\
40&4&\(+\)&DD&8808887&18640669&\texttt{sb}\\
41&4&\(+\)&DD&15030763&15030763&\texttt{bb}\\
42&4&\(+\)&DD&18668336&7452374&\texttt{bu bd}\\
43&4&\(+\)&DD&12397122&12397122&\texttt{*}\\
44&4&\(+\)&DB&28518047&22937062&\texttt{*}\\
45&4&\(+\)&DB&20457944&0&\texttt{bd}\\
46&4&\(+\)&DB&27416031&22674866&\texttt{ub uu db}\\
47&4&\(+\)&DB&19558067&0&\texttt{sd ud dd}\\
48&4&\(+\)&BB&31852141&31852141&\texttt{*}\\
49&4&\(+\)&BB&22069022&0&\texttt{sd bd ud}\\
50&4&\(+\)&BB&0&21936679&\texttt{dd}\\
51&5&\(+\)&DD&196934&162621&\texttt{*}\\
52&5&\(+\)&DD&170010&163413&\texttt{sb bb bu bd}\\
53&5&\(+\)&DB&230192&0&\texttt{*}\\
54&5&\(+\)&BB&221132&0&\texttt{*}\\
55&5&\(+\)&BB&0&221527&\texttt{bb bu uu dd}\\
56&6&\(+\)&DD&164892&114467&\texttt{sb bb bu bd}\\
57&6&\(+\)&DD&148572&148572&\texttt{*}\\
58&6&\(+\)&DB&207829&0&\texttt{sd bd ud dd}\\
59&6&\(+\)&DB&266092&237092&\texttt{*}\\
60&6&\(+\)&BB&227048&0&\texttt{sb sd bb bd ud}\\
61&6&\(+\)&BB&0&226309&\texttt{ss su bu uu dd}\\
62&7&\(+\)&DD&156884&156884&\texttt{bb}\\
63&7&\(+\)&DD&161603&122633&\texttt{sb bu bd}\\
64&7&\(+\)&DD&150728&150728&\texttt{*}\\
65&7&\(+\)&DB&177189&0&\texttt{sd bd ud dd}\\
66&7&\(+\)&DB&238587&237103&\texttt{*}\\
67&7&\(+\)&BB&367253&367253&\texttt{*}\\
68&7&\(+\)&BB&230540&0&\texttt{sd bd ud}\\
69&7&\(+\)&BB&0&227627&\texttt{dd}\\
\end{longtable}
\endgroup

\subsection{Weights}
An entry \texttt{i=w} assigns the integer \(w\) to the
weight \(f_{z_i}\), with the scaling at the start of the appendix.
The total weight is determined by \Sec{balance:weights}.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r>{\raggedright\arraybackslash\ttfamily}p{142mm}}
\toprule
No.&\normalfont\small Indices and weight numerators\\
\midrule
\endfirsthead
\toprule
No.&\normalfont\small Indices and weight numerators\\
\midrule
\endhead
\bottomrule
\endfoot
1&1=87877 12=24115 14=30736 16=10223 20=11660 36=27232 38=15563 53=3721\\
2&1=90606 12=24977 14=33001 16=11521 20=13833 36=29520 38=17100 53=4657\\
3&1=89202 12=24160 14=31609 16=10377 20=12378 36=28473 38=16493 53=4809\\
4&1=87930 12=19725 14=27198 16=4845 20=6862 36=29308 38=16929 53=1574\\
5&1=94465 12=30195 14=37784 16=15296 20=17293 27=1848 36=29473 38=17096 53=3990\\
6&1=93238 12=23630 14=30819 16=8277 20=9801 36=29292 38=16605 53=2489\\
7&1=91129 12=29479 14=40817 16=14224 20=18358 36=35054 38=21082 53=7922\\
8&1=115801 12=39215 14=47289 16=21840 20=22624 27=6594 29=1804 36=33489 38=17499 53=1061\\
9&1=115922 12=34778 14=45887 16=15924 20=19451 36=38788 38=22003 53=7444\\
10&3=87731 4=65645 7=46154 21=5832 23=1349 45=8340\\
11&3=89816 4=67706 7=48235 21=8203 23=3021 45=9569\\
12&3=88984 4=66800 7=47148 21=6518 23=1536 45=9126\\
13&3=86330 4=63680 7=43291 21=504 45=6507\\
14&3=92641 4=68919 7=47574 21=4456 45=9186\\
15&3=95822 4=73118 7=52319 21=10996 23=6016 45=9108\\
16&3=98152 4=74601 7=60848 21=12692 23=5064 45=13156\\
17&3=120230 4=92845 7=66958 21=17247 23=12559 29=4454 30=252 45=8516\\
18&3=119006 4=92642 7=66306 21=12587 23=4871 45=12548\\
19&1=85164 4=60824 7=40820 12=58823 14=26454 16=4573 20=6510 37=29925 46=6687 53=1944\\
20&1=87126 4=64211 7=44921 11=26311 14=31431 16=10868 20=12586 21=5875 24=1769 35=33394 37=732 38=15613 42=9227 48=1648 53=3883\\
21&1=90685 4=66758 7=45999 9=24709 14=31195 20=10452 21=3153 33=28719 38=30627 46=7765 53=1910\\
22&1=88181 4=68889 7=48651 10=34118 14=34150 18=15747 20=15428 21=8301 25=4455 36=28712 39=18648 45=9448 53=5318\\
23&1=86073 4=69289 7=52600 9=29172 14=39728 18=56813 20=17286 21=9740 24=3516 36=34026 46=11462 53=7459\\
24&1=107041 4=82526 7=56160 12=28005 14=37160 19=11441 20=13829 21=4550 36=35452 38=20666 44=19494 53=3203\\
25&1=111018 4=86828 7=60559 13=37368 14=42787 15=28314 20=19588 21=10488 24=4094 34=37462 37=38558 46=11631 53=6855\\
26&3=85554 4=63951 7=45054 8=1200 9=24630 14=31618 16=11379 20=13127 21=6550 26=2943 35=32621 38=15794 45=8699 47=1104 49=5501\\
27&3=86422 4=64754 7=45707 9=25281 14=32171 17=12508 20=13274 21=6685 24=2610 31=2879 32=3196 34=28623 40=16540 46=9288 49=6056 54=1915\\
28&3=84301 4=61755 7=41716 9=19811 14=27348 16=32255 20=7154 34=30445 42=7667 49=3148\\
29&3=93232 4=69925 7=48910 9=25584 14=33803 17=12191 20=14664 21=8265 33=31204 38=19401 41=18260 50=11817\\
30&3=92677 4=69147 7=52937 12=28165 14=38967 19=14364 20=16720 21=9206 25=4658 36=33538 40=20469 43=17150 53=7444\\
31&3=113925 4=86828 7=60559 12=32637 14=43781 18=20045 20=20431 21=12598 23=5302 36=36483 39=24108 45=12687 51=10706\\
32&3=113999 4=86895 7=60615 11=35321 14=44119 20=20714 21=12865 25=7223 28=1464 36=36746 38=48306 45=12882 53=8443\\
33&3=83370 4=61082 7=41055 9=19465 14=26674 18=5449 20=6708 33=29023 38=17107 46=7131 49=3159\\
34&3=86213 4=63774 7=44135 12=23867 14=30617 16=10486 20=11988 21=5321 23=1430 36=26939 38=15543 45=7947 50=5639\\
35&3=86838 4=65358 7=47334 12=31429 14=34692 16=18401 20=17287 21=11257 23=10203 27=6606 29=2517 36=21774 38=11183 45=3592\\
36&3=91874 4=68583 7=47593 12=24452 14=32613 16=9528 20=11964 21=4578 36=30230 38=17852 45=9811 52=5981\\
37&3=91137 4=67767 7=46189 12=24370 14=32669 16=10439 20=12389 21=5129 23=1012 36=29637 38=16950 45=8730 49=3698\\
38&3=110323 4=82932 7=56493 12=28323 14=38883 16=11821 20=15266 21=7216 23=512 36=35799 38=21583 45=12286 53=6876\\
39&3=113042 4=85292 7=59265 12=31427 14=40578 16=13591 20=15891 21=8308 23=3024 36=35220 38=19405 45=10375 53=6037\\
40&1=9116360 3=9458068 4=1601665 5=5445960 9=2714425 14=3406303 22=672598 23=389354 33=3146003 36=82592 45=985793\\
41&1=9386611 2=2375918 3=7377267 4=1858712 5=5426534 9=2736036 14=3602687 22=810175 23=449198 33=3073762 36=430108 45=1120365\\
42&1=9259208 2=856112 3=8746408 4=1386185 5=5796306 9=2716814 14=3489192 21=103858 22=617694 23=401206 33=3168844 36=191452 45=1060112\\
43&1=9110665 3=9368187 5=6951899 9=2226880 14=3064727 21=256313 33=3476398 45=1134307\\
44&1=9436658 3=10126809 4=7201719 5=367151 9=3511219 14=4165489 21=23976 22=1545604 23=1302903 29=523287 30=51037 36=3236857 45=917920\\
45&1=9821461 2=1979071 3=8263225 4=1159636 5=6549863 9=2846773 14=3733491 21=446879 22=348518 23=455697 33=3502274 36=122197 45=1169761\\
46&1=9408777 2=255765 3=9716406 4=6926890 5=501146 9=3565486 14=4050773 22=1522374 23=1327677 29=495264 30=24936 36=2994407 45=797945\\
47&1=9742932 3=10002683 4=1941147 5=5486610 9=2625737 14=3523578 21=610919 23=251692 33=3540320 45=1203462\\
48&1=9725640 3=11147422 4=8270309 6=494695 9=3959329 14=4779498 22=1830585 23=1515094 29=624786 30=106457 36=3738641 45=1044025\\
49&1=11813514 2=8051881 3=4697479 4=9445931 9=4190344 14=5010414 22=1850861 23=1486881 29=552575 33=613969 36=3334703 45=1084478\\
50&1=11674411 2=3688518 3=8758712 4=8505590 5=716347 9=3586154 14=4702045 22=1243015 23=686894 36=4304882 45=1376580\\
51&1=82751 3=80923 7=40090 14=26239 16=4911 20=6910 38=16301 45=6178 53=2243\\
52&1=84773 3=83729 7=44313 14=31310 16=11387 20=13209 21=6756 23=2470 38=15679 45=8168 52=5835\\
53&1=90031 3=89926 7=48618 14=34309 16=11429 20=14432 21=7570 23=2117 38=18208 45=10336 51=7223\\
54&1=100614 3=104264 7=55275 14=36963 16=10316 20=13000 21=5530 38=19617 45=10839 49=5484\\
55&1=103768 3=107344 7=58761 14=40684 16=13686 20=16282 21=7842 23=2627 38=19257 45=9688 51=5488\\
56&1=83287 3=82207 4=61083 7=42433 12=23175 16=10454 20=11847 21=5526 36=25728 38=14888 53=3555\\
57&1=82313 3=80406 4=58606 7=39229 12=18166 16=4381 20=6410 36=27662 38=16368 53=1027\\
58&1=85045 3=83238 4=61233 7=41723 12=21738 16=7482 20=8489 21=1725 36=26253 38=14892 53=1040\\
59&1=83034 3=84697 4=64227 7=45389 12=23721 16=11085 20=14149 21=8662 36=28560 38=17386 53=7212\\
60&1=104175 3=102743 4=76744 7=53991 12=32853 16=17345 20=16362 21=9277 27=3949 29=28 36=27520 38=13365\\
61&1=104947 3=104759 4=78475 7=53722 12=28479 16=11356 20=12729 21=4582 36=32135 38=16999 53=1694\\
62&1=83575 3=81185 4=59690 7=41227 12=21680 14=28362 16=9274 20=10675 21=4403 23=685 36=26255 38=14925 45=7387 53=2597\\
63&1=82277 3=80081 4=58682 7=40363 12=22110 14=27591 16=9395 20=10029 21=3789 23=711 36=24498 38=13678 45=6356 53=1189\\
64&1=81526 3=78838 4=56725 7=37260 12=17084 14=23542 16=3347 20=4803 36=26539 38=15292 45=4204\\
65&1=84898 3=83515 4=61759 7=42636 12=22748 14=29255 16=9535 20=10686 21=4032 23=396 36=26512 38=14924 45=7105 53=2120\\
66&1=81801 3=81610 4=61127 7=44086 12=28708 14=32189 16=16728 20=15833 21=10168 23=9091 27=5454 29=1805 36=21236 38=10951 45=3668\\
67&1=77626 3=82222 4=60772 7=40401 12=20683 14=25969 16=7664 20=7411 21=1011 36=25720 38=13916 45=5332\\
68&1=99711 3=97829 4=72231 7=50004 12=30704 14=34525 16=15512 20=13371 21=5972 23=5694 27=928 36=25370 38=11528 45=2094\\
69&1=99937 3=97736 4=71237 7=47603 12=25206 14=30853 16=8651 20=7881 21=129 36=28728 38=14143 45=3855\\
\end{longtable}
\endgroup

\subsection{Slopes in row 4}
The middle column gives \(\sigma\) of \Eq{prefix:centre}.
In the last column \texttt{m,n=w} gives the integer for
\(\sigma_{m,n}\) of \Eq{prefix:mixt}. The denominator
throughout this table is \(10^8\).
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rr>{\raggedright\arraybackslash\ttfamily}p{122mm}}
\toprule
No.&Centre&\normalfont\small Directions and slope numerators\\
\midrule
\endfirsthead
\toprule
No.&Centre&\normalfont\small Directions and slope numerators\\
\midrule
\endhead
\bottomrule
\endfoot
40&2390811816&1,1=649073214 1,2=644833846 1,3=698886730 1,6=2399293872 2,3=839235798 1,7=3176178369 1,13=4189265588 1,14=3720915892 2,7=4811314555 1,17=1917776811 3,7=962702851\\
41&2528958463&1,1=651042955 1,2=683308810 1,3=794293001 1,6=2366747856 2,3=808307512 1,7=3350521533 1,13=4317969431 1,14=4229557939 2,7=4995905457 1,17=3796678996 3,7=1168961563\\
42&2475235362&1,1=650114216 1,2=670150224 1,3=751576202 1,6=2436266902 2,3=800421836 1,7=3208794651 1,13=4249188981 1,14=3735381360 2,7=4915350742 1,17=2923658203 3,7=1151187731\\
43&2145281017&1,1=567608296 1,2=633904443 1,3=804177199 1,6=2454693963 2,3=809606709 1,7=2493144698 1,13=3279604036 1,14=1253010685 2,7=4816991992 3,7=1162920191\\
44&2143128334&1,1=836880714 1,2=621821082 1,3=650767901 1,4=1729071450 1,6=2110041147 2,3=934874107 1,7=5630612974 1,13=4260005358 1,14=5877298318 2,7=5415500262 1,17=4720665334 1,19=4287408793 1,21=3048004144\\
45&2682349675&1,1=677497130 1,2=708125002 1,3=829313014 1,6=2595819380 2,3=867846777 1,7=3316854949 1,13=4736432751 1,14=3365740670 2,7=5495931668 1,17=4311591559 3,7=1741494246\\
46&2118417327&1,1=829812707 1,2=603201775 1,3=616760453 1,4=471973746 1,6=2065973548 2,3=900775448 1,7=5583644560 1,13=4341008291 1,14=5787944177 2,7=5252435787 1,17=4664684930 1,19=4231216088 1,21=3150127044\\
47&2459080587&1,1=649606254 1,2=603951105 1,3=853205487 1,6=2477729257 2,3=882037690 1,7=3059419784 1,13=4104679078 1,14=2521185599 2,7=5458794371 1,17=625821861 3,7=1129332539\\
48&2393550586&1,1=947308010 1,2=702120059 1,3=740171011 1,4=2918918217 1,6=2334317205 2,3=1044855065 1,7=6393429816 1,13=4953793214 1,14=6871704699 2,7=6351166765 1,17=5743789293 1,19=5412734662 1,21=5558336569 3,7=200156762 1,23=47648992\\
49&2858168983&1,1=933195147 1,2=743088945 1,3=932061528 1,4=484031677 1,6=2137378288 2,3=1301871875 1,7=6562936875 1,13=5430669853 1,14=6901112799 2,7=6968453240 1,17=6156046645 1,19=5743762318 1,21=2109888435 3,7=176223151\\
50&2805237043&1,1=885970976 1,2=709497690 1,3=975938731 1,6=2298889778 2,3=1074585348 1,7=6175600001 1,13=3750118370 1,14=4794264962 2,7=6926627816 1,17=5730902790 3,7=261584143\\
\end{longtable}
\endgroup

\section{Reproducing the calculations}\slabel{verification}

The proof uses finite computations of four kinds. We give
the inputs in the body of the paper and Appendix~\ref{s:data:product}.
The separate verification files implement the enumerations and
inequalities. They include point coordinates to avoid a search
during verification. A reader implementing the tests independently
may instead find any of the indicated torsion bases. No information
about unknown rational points on a modular curve is used as
numerical input.

\subsection{Scope and order of the checks}
In the verification directory, the command
\texttt{sh verify.sh} checks the file digests and runs all
four parts, including both uses of the common height calculations.
It needs no network access or mathematical database.
The reference environment uses CPython 3.13.0,
\texttt{python-flint} 0.9.0 with FLINT 3.6.0, and NumPy 2.3.2.
The checks use assertions and require an interpreter without
optimization. Each named subdirectory contains its own instructions.
File names below are relative to the verification directory.

\begin{enumerate}
\item \emph{Height estimates.}
For Proposition~\ref{prop:descentheight} in the finite range
the modules under \texttt{descent/code} check the polynomial
identities, the bands and \Eq{finiteheight}. The directory
\texttt{descent/large} supplies the common spectral costs for
\Eq{largeheight} and Proposition~\ref{prop:pairheight}.
In particular \texttt{kernel.py} computes \(\Phi-G\) from
frequency intersections and the jumps at interval boundaries.
The two procedures of \Sec{2.5} check the same minima using
different recurrences. The last transfer to the height with real
floor \(22\) uses \texttt{bound.py}. For a pair,
\texttt{product/height.py} then computes the charges for
the pole cutoff \(311\), with the additional types at the small
primes.
\item \emph{Diagonal comparison.}
In \texttt{descent/graph} the files
\texttt{transform.py} and \texttt{radial.py} check Fourier and
real estimates. The file \texttt{ledger.py} uses
\texttt{projection.py} to take the common minima of
\Sec{projection:boxes} and then checks the inequalities of
\Sec{diag:comparison}. The file \texttt{descent/code/rounding.py}
reconstructs \Eq{diag:final} after shortening the entries to
six decimal places, with separate upper and lower endpoints
for the same quantity when necessary.
\item \emph{Finite levels.}
Under \texttt{descent/code}, \texttt{envelopes.py} verifies
the ten intervals of \Sec{det:table}. The files
\texttt{units.py} and \texttt{orientation.py} test the
unit images and the pairing convention. For each \(p\),
\texttt{finite.py} enumerates the required models, reads the
witnesses, and uses \texttt{residue.py} to verify the points
and form the records. It then checks the forced readings and
computes the products. The final comparison
\Eq{finite:integer} is repeated in \texttt{integer\_test.py}.
One can restrict the computation to a single level, for example
by \verb|sh verify.sh --level 19|.
\item \emph{Geometrically nonisogenous pairs.}
In \texttt{product}, \texttt{radial.py} verifies both pairs
of kernels. The file \texttt{analytic.py} evaluates in particular
the quadrature in \Sec{pos:quad}, and \texttt{integral.py}
supplies the lattice bounds at integral invariants.
The file \texttt{parameters.py} reads the rational choices in
\texttt{inputs/weights.json}, checks coverage and uses
\texttt{lattices.py} for the additional terms of \Sec{prefix}.
Finally \texttt{comparison.py} combines the terms at each
place and checks the two endpoints of \Eq{balance:test}
for every signed row, pair of types and pair of depth intervals.
\end{enumerate}

\subsection{Witness format and independent checks}
In \texttt{descent/witness} there is one compressed text file
per prime \(p\). Each successive field starts with
\(p,q,n_f,n_E\), followed by \(n_f\) monic polynomials in
increasing order of coefficients, including the leading one.
The next \(n_E\) lines specify the two curve coefficients, the
zero-based index of a polynomial and the coefficients of the
abscissa in its power basis. In the scalar case there are two
more entries as in \Sec{finite:witness}. All entries are integers.
In particular the files specify neither a trace nor a proposed
match between different places. The optional program
\texttt{descent/code/finder.py} generates these data independently
of the comparison.

The files in the two \texttt{results} directories give intermediate
values and comparison outputs. The full run recomputes these
quantities from their defining data, checking the files before
using their bounds in subsequent steps. A stand-alone call to
a later step can use the recorded earlier results. To compare
the principal printed tables directly with the files, use
\texttt{python3 -B tables.py} followed by the directory containing
\texttt{main.tex}.

Finite-field and lattice computations use exact arithmetic.
The interval calculations use rational enclosures or directed
real balls. In the projection of \Sec{projection:boxes} the
integer array bounds are checked before multiplication. The
continuous variables are handled by the inequalities in the proof,
including the covering of shapes and the interpolation in
\Sec{balance:affine}. The computation verifies the resulting finite
inequalities. The application of the spectral theorem and the
geometric arguments require the proofs given in the text.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6) was used extensively to develop and check
the mathematical arguments, to examine references, and to
write and test the verification programs. It generated and
revised the English text and the \LaTeX{} source. The arguments
in this paper have not been formally verified.

\newcommand{\OAIPaper}[2]{\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/#1-2026/paper.pdf}{\emph{#2}}}
\renewcommand{\bibliofont}{\small}


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 0.4pt minus 0.3pt}

\bibitem{AAC}
L. Alp\"oge, an anonymous collaborator and Claude,
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/tree/d4095ece07abc1a29b3b774a14932f72dc158b13/projects/07-polynomial-values/src/P/EllipticGaloisImages/SerreUniformityAndFreyMazur}{\emph{Serre uniformity and Frey--Mazur}},
project 07, in A. V. Sutherland's edition of the Lean sources,
revision \texttt{d4095ec}, 2026. See \texttt{RationalStatements.lean}
and \texttt{RationalTheorems.lean}.

\bibitem{BT}
B. Bakker and J. Tsimerman, \emph{On the Frey--Mazur conjecture over low genus curves},
\href{https://arxiv.org/abs/1309.6568v3}{arXiv:1309.6568v3}, 2015.

\bibitem{BP}
Y. Bilu and P. Parent, \emph{Runge's method and modular curves},
\href{https://arxiv.org/abs/0907.3306v1}{arXiv:0907.3306v1}, 2009.

\bibitem{Conrad}
B. Conrad, \href{https://math.stanford.edu/~conrad/248BPage/handouts/level.pdf}{\emph{Isogenies and level structures}},
Math 248B, Stanford University, Propositions 1.1, 1.3 and 1.5.

\bibitem{Deuring}
M. Deuring, \href{https://doi.org/10.1007/BF02940746}{\emph{Die Typen der Multiplikatorenringe elliptischer
Funktionenk\"orper}}, Abh. Math. Sem. Univ. Hamburg \textbf{14}
(1941), 197--272.

\bibitem{EP}
B. Edixhoven and P. Parent,
\href{https://websites.math.leidenuniv.nl/edixhoven/publications/2021/xpnonsplit_model_documenta.pdf}{\emph{Semistable reduction of modular curves associated with maximal subgroups in prime level}},
Doc. Math. \textbf{26} (2021), 231--269.

\bibitem{FL}
L. Furio and D. Lombardo, \emph{Serre's uniformity question and proper
subgroups of \(C_{\rm ns}^+(p)\)}, revised 2025,
\href{https://arxiv.org/abs/2305.17780v2}{arXiv:2305.17780v2}.

\bibitem{Goel}
D. Goel, \emph{Serre's open image and Frey--Mazur go uniform for abelian
families with enough rank-one degenerations},
\href{https://hexagonmath.org/2612.03335v1}{Hexagon 2612.03335v1}, 2026.

\bibitem{Jaswal}
M. Jaswal, \emph{The rational points of the non-split Cartan modular
curve of level 121},
\href{https://arxiv.org/abs/2611.25183}{arXiv:2611.25183}, 2026.

\bibitem{Ju}
Q. Ju, \emph{The inequality \(c<\operatorname{rad}(abc)^3\) for all
\(abc\)-triples}, \href{https://hexagonmath.org/2612.03879v1}{Hexagon 2612.03879v1}, 2026.

\bibitem{Katz}
N. M. Katz, \href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf}{\emph{Serre--Tate local moduli}},
in \emph{Surfaces alg\'ebriques}, Lecture Notes in Math. \textbf{868},
Springer, 1981, 138--202.

\bibitem{KM}
N. M. Katz and B. Mazur, \href{https://doi.org/10.1515/9781400881710}{\emph{Arithmetic moduli of elliptic curves}},
Annals of Mathematics Studies \textbf{108}, Princeton University Press, 1985.

\bibitem{LR}
M. Lahoz and A. Rojas, \emph{Chern degree functions},
\href{https://arxiv.org/abs/2105.03263v2}{arXiv:2105.03263v2}, 2022.

\bibitem{Li}
Y. Li, \emph{Frey--Mazur for a moving family of CM elliptic curves},
\href{https://hexagonmath.org/2612.02044v1}{Hexagon 2612.02044v1}, 2026.

\bibitem{Lich}
S. Lichtenstein,
\href{https://math.stanford.edu/~conrad/mordellsem/Notes/L03.pdf}{\emph{Tate's isogeny theorem for abelian varieties over finite fields}},
seminar notes, Stanford University, Theorem 1.1 and Corollary 2.3.

\bibitem{Maz}
B. Mazur,
\href{https://bpb-us-e1.wpmucdn.com/sites.harvard.edu/dist/a/189/files/2023/01/Questions-about-Number.pdf}{\emph{Questions about number}},
author's manuscript, pp.~44--45.

\bibitem{ATG}
OpenAI, \OAIPaper{Arithmetic-tensor-geometry-December-11}{Arithmetic tensor geometry},
dated December 9, 2026, in the December 11 directory of the
OpenAI Math Release, revision \texttt{25d68c0}.

\bibitem{SAC}
OpenAI, \OAIPaper{Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14}{Simultaneous adelic comparison and arithmetic tensor geometry},
OpenAI Math Release, December 14, 2026, revision \texttt{25d68c0}.

\bibitem{SHT}
OpenAI, \OAIPaper{Absolute-spectral-height-inequalities-on-the-projective-line-December-14}{Absolute spectral height inequalities on the projective line},
OpenAI Math Release, December 14, 2026, revision \texttt{25d68c0}.

\bibitem{Beal}
OpenAI, \OAIPaper{Beals-conjecture-and-primes-of-order-three-December-14}{Beal's conjecture and primes of order three},
OpenAI Math Release, December 14, 2026, revision \texttt{25d68c0}.

\bibitem{EMW}
OpenAI, \OAIPaper{The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions-December-14}{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions},
OpenAI Math Release, December 14, 2026, revision \texttt{25d68c0}.

\bibitem{Scope}
OpenAI, \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/docs/385.md}{\emph{Beal's conjecture and powerful progressions}},
Lean scope note 385, revision \texttt{25d68c0}, 2026.

\bibitem{Pap}
M. Papikian,
\href{https://math.stanford.edu/~vakil/snowbird/mihranjun21.pdf}{\emph{Rigid analytic geometry and abelian varieties}},
lecture notes, Theorems 2.1 and 2.2.

\bibitem{PM}
S. Pineda Montoya, \emph{Torsion maps, congruence levels and the Frey--Mazur
problem for abelian varieties}, \href{https://hexagonmath.org/2612.02301v1}{Hexagon 2612.02301v1}, 2026.

\bibitem{Covers}
S. Pineda Montoya, \emph{Three covers and a finite descent for the generalized
Fermat equation of signature \((2,3,n)\)},
\href{https://hexagonmath.org/2612.02710v1}{Hexagon 2612.02710v1}, 2026.

\bibitem{Ray}
M. Raynaud, \href{https://www.numdam.org/item/BSMF_1974__102__241_0.pdf}{\emph{Sch\'emas en groupes de type \((p,\ldots,p)\)}},
Bull. Soc. Math. France \textbf{102} (1974), 241--280.

\bibitem{Rojas}
A. Rojas, \emph{The basepoint-freeness threshold of a very general abelian surface},
\href{https://arxiv.org/abs/2107.01896v2}{arXiv:2107.01896v2}, 2021.

\bibitem{RSZ}
J. Rouse, A. V. Sutherland and D. Zureick-Brown,
\href{https://doi.org/10.1017/fms.2022.38}{\emph{\(\ell\)-adic images of Galois for elliptic curves over \(\Q\)}},
with an appendix with J. Voight,
Forum Math. Sigma \textbf{10} (2022), \S2.3.

\bibitem{Sajadi}
F. Sajadi, \emph{Frey--Mazur theorem for semistable elliptic curves over
function fields}, \href{https://arxiv.org/abs/2610.21529v1}{arXiv:2610.21529v1}, 2026.

\bibitem{Serre1981}
J.-P. Serre,
\href{https://doi.org/10.1007/BF02698692}{\emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}},
Publications Math\'ematiques de l'IH\'ES \textbf{54} (1981), 123--201.

\bibitem{AEC}
J. H. Silverman, \href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The arithmetic of elliptic curves}}, second edition,
Graduate Texts in Math. \textbf{106}, Springer, 2009.

\bibitem{Adv}
J. H. Silverman, \href{https://doi.org/10.1007/978-1-4612-0851-8}{\emph{Advanced topics in the arithmetic of elliptic curves}},
Graduate Texts in Math. \textbf{151}, Springer, 1994.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/02H6}{Tag 02H6}.

\bibitem{Suth22}
A. V. Sutherland,
\href{https://math.mit.edu/classes/18.783/2022/LectureNotes20.pdf}{\emph{The Hilbert class polynomial}},
MIT 18.783, lecture 20, spring 2022.

\bibitem{Suth25}
A. V. Sutherland,
\href{https://ocw.mit.edu/courses/18-783-elliptic-curves-fall-2025/mit18_783_f25_lec05.pdf}{\emph{Isogeny kernels and division polynomials}}
and \href{https://ocw.mit.edu/courses/18-783-elliptic-curves-fall-2025/mit18_783_f25_lec23.pdf}{\emph{Divisors and the Weil pairing}},
MIT 18.783, lectures 5 and 23, fall 2025.

\bibitem{Suth}
A. V. Sutherland, \href{https://math.mit.edu/~drew/alpoge-anon-claude/further/index.html\#FreyMazurRationals}{\emph{Verification of the Alp\"oge--Anonymous--Claude Lean proofs, the further theorems}},
entry \texttt{FreyMazurRationals}, December 2026.

\bibitem{Tate}
J. Tate, \href{https://doi.org/10.1007/BF01404549}{\emph{Endomorphisms of abelian varieties over finite fields}},
Invent. Math. \textbf{2} (1966), 134--144.

\bibitem{Voight}
J. Voight, \href{https://jvoight.github.io/quat/quat-book-v0.9.14.pdf}{\emph{Quaternion algebras}},
version 0.9.14, July 7, 2018. Numbering refers to this version.

\bibitem{ZY}
Y. Zhang and Y. Yang, \emph{An explicit conditional bound for the Frey--Mazur
conjecture over \(\Q\)}, \href{https://hexagonmath.org/2612.02051v1}{Hexagon 2612.02051v1}, 2026.

\bibitem{Zheng}
H. Zheng, \emph{Rational points on \(X_{\rm ns}^+(41)\) and
global Kummer localization on \(X_{\rm ns}^+(43)\)},
\href{https://hexagonmath.org/2612.00570v1}{Hexagon 2612.00570v1}, 2026.

\bibitem{Zyw}
D. Zywina, \emph{On the possible images of the mod \(\ell\) representations
associated to elliptic curves over \(\Q\)},
\href{https://arxiv.org/abs/1508.07660v1}{arXiv:1508.07660v1}, 2015.

\bibitem{Runge}
D. Zywina, \href{https://davidzywina.github.io/papers/Runge.pdf}{\emph{Improved bounds for integral points on modular curves using Runge's method}},
author's preprint, \S\S2--3.

\end{thebibliography}
\end{document}